\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\dd}{\,d}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\ep}{\varepsilon}

\newcommand{\N}{\mathcal N}

\hypersetup{pdftitle={Yang's eigenvalue conjecture for even cuts and families of odd cuts},pdfauthor={Zirun Nie}}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries Yang's eigenvalue conjecture for even cuts\\ and families of odd cuts\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 8.0, 31 December 2026
\end{center}
\noindent\textbf{Abstract.}
We prove Yang's eigenvalue conjecture for all positive even degrees $K,N-K,M-N$ whose median is sufficiently large. We also obtain the exact maximum and all equality cases for two odd degrees and one even degree in windows wider than the square-root scale about infinitely many proportions, including equal thirds. For the even problem Zhao and Yu treated sorted half-degrees $r\le s\le t$ with $r$ large and $s\le Cr^2$. Normalizing mixed operators removes the restriction on $s$. For odd inputs we cross the two factors in a weighted exterior product and use a quarter turn on two copies to get the sharp constant. A bound on discrete differences transports this estimate back to a single degree. We also prove the fifth-cut formula at every size in Open Quantum Problems B26 and the seventh and eighth for all sufficiently large even dimensions and even particle counts.

\section{Largest eigenvalues of fermionic density matrices}

For $N$ fermions on $M$ orbitals, consider the largest possible eigenvalue of the $K$-particle density matrix at trace $\binom NK$. Yang's conjecture \cite{Yang62,Yang63,Reuvers,B26} predicts the value given by a uniform superposition of complete pairs, with a modification at odd orders.

For even $M,N$ consider all the nontrivial even cuts $K$ at once. If $N$ and $M-N$ are sufficiently large, the maximum at every one of them is
\[
 \binom{N/2}{K/2}\binom{(M-N+K)/2}{K/2}\bigg/\binom{M/2}{K/2}.
\]
The equality condition is the same at every cut. The state must be pure and, in some basis, the normalized sum over all choices of $N/2$ of the $M/2$ orbital pairs. In fact it suffices that the median of the three positive even degrees $K,N-K,M-N$ be large (Corollary~\ref{cor:yang-median}).

Write the three degrees in increasing order as $2r,2s,2t$. At large $r$, Zhao and Yu \cite[Theorem~1.1]{ZY} prove the exact result for $s\le Cr^2$ with $C$ fixed and $t$ arbitrary. They use estimates from version 6.0 of this paper \cite{Nie6} and develop a concentration and rigidity argument. Our proof in Section~\ref{sec:yang-large} uses that argument. We control products of normalized test operators at a cost independent of the middle degree. This allows $s$ to grow arbitrarily fast with $r$. A shorter argument at the end of that section reaches $s\le Cr^3$ and then uses Theorem~\ref{main}. Both arguments leave only finitely many pairs $(r,s)$ in the all-even problem, with $t$ still unbounded.

The first new odd family in Section~\ref{sec:two-odd} has
$N=4r+2$, $M=6r+2$ and $K=2r+1$. The proposed pairing
has one singleton on each side of the cut. For large $r$ the
exact maximum is
\[
             \frac{(2r)!^3}{r!^3(3r)!}.
\]
All maximizing states are pure. Their state vectors consist of
two occupied orbitals times a uniform choice of $2r$ pairs among
the remaining $3r$. The result persists under changes of all three
degrees on a scale larger than $\sqrt M$, preserving parity and
total dimension. Theorem~\ref{thm:two-odd} also treats an infinite
sequence of other proportions. At general interior proportions with
two odd degrees we give the factor in \eqref{eq:odd-interior}.
For any parities in the interior a bounded factor already follows
by adjoining one distinct new orbital to each odd input, then
using the even theorem and comparing factorials.

For other parities a quantitative bound is useful. When $K$, $N-K$ and $M-N$ all grow in proportion to $M$, the entropy comparison of Kuprel \cite[Theorem A of the uniform bounds]{Kuprel} exceeds the proposed value by a factor of order $\sqrt M$.

The independent two-copy argument in Section~\ref{sec:powersave} reduces this factor to $O_\eta(M^{49/200})$ when each of the three degrees is at least $\eta M$. Theorem~\ref{thm:powersave} applies without a parity assumption or a restriction on the supports of the forms. In the two-copy comparison a determinant can have rotation coefficient one at every angle. We use stationarity of a maximizing triple to rule out concentration on a determinant in any basis. A bound on small spherical caps alone would then give a factor $M^{1/4}$ over the conjectured value by summing absolute values of the spin coefficients. To go further we estimate the width of a peak at the specified angle and use cancellation on an interval about it.

For $K=7,8$ and even $N,M$ we obtain Yang's exact value for all sufficiently large $M$, uniformly for $K\le N\le M$ (Theorems~\ref{thm:uniform7} and \ref{thm:reverse7}). Thus only finitely many parameter pairs remain at these two cuts. The thresholds in this assertion are existential. We prove the claim for the seventh cut first at large particle number and then in the reverse regime of fixed particle number with many holes.

Theorem~\ref{thm:profile} gives an equivalent finite-support problem for the corresponding large-dimension assertion on any fixed rectangle of input degrees. Theorems~\ref{thm:fourblocks}, \ref{thm:entropyblocks} and \ref{thm:residue} show how sign symmetries, fixed orbital counts or prescribed residues on blocks can force the Yang upper bound even when all three degrees grow.

For $N=2n$ fermions on $M=2m$ orbitals we also give results at every size for small fixed orders. At $K=2$ the optimal state is an equal superposition of configurations of complete pairs. At $K=5$ one particle in the selected group has no partner there. Open Quantum Problems B26 \cite{B26} singles out the sharp bound at this cut for arbitrary size. We prove that for every $m\ge n\ge3$ it is
\[
             \frac{\binom{n-1}{2}\binom{m-n+2}{2}}{\binom{m-1}{2}}
\]
at trace $\binom{2n}{5}$. At $n=7$, $m=12$ this is $63/11$. Theorems~\ref{allfive} and \ref{eq5all} give the value and, for $m>n\ge4$, all equality cases. In particular every maximizing state in this interior range is pure.

The proposed five-form is a product of a single orbital with two pairs. Suppose one could show that a maximizing five-form must contain some orbital with certainty. Removing the orbital would leave a four-form. But its partner in the exterior product would have odd degree and the ambient dimension would now be odd as well. Even the sharp even-dimensional paired bound at degree four would lose a factor if one rounded this dimension up. Both steps are needed.

In Section~\ref{twenty} we treat twenty particles with the number of holes free. A first certificate detects an orbital with occupation greater than $19/25$. If the occupation is less than one, stationarity forces a sum of two normalized squared norms of the remaining component to be at least one. A second certificate bounds the same sum by $99/100$. Section~\ref{reduction5} gives this argument with both particle and hole numbers free. Section~\ref{cones5} proves the required fourth-cut bound by comparing a four-particle contraction at successive degrees. A third moment identifies the remaining occupied orbital at equality.

Sections~\ref{seventh20} and \ref{all20} give the odd cuts still needed for twenty particles. Finally Section~\ref{thirdodd} settles the case of three odd degrees left open at the third cut in \cite{GL}. Here the two preceding estimates on the remainder need not be separated by a constant. We strengthen the lower estimate by retaining a loss in the principal component and use a covariance bound to improve the upper estimate by the corresponding amount.

Let $H$ be a complex Hilbert space of dimension $M$, with $2\le K\le N\le M$. Increasing basis products are orthonormal in $\bigwedge H$. Write $L_f X=f\wedge X$, $a(f)=L_f^*$ and $a_i=a(e_i)$ for an orthonormal basis $(e_i)$. For an increasing list $I$ put $a_I=a(e_I)$. We use inner products linear in the second argument. The particle density of a unit $n$-form $U$ is defined by
\[
 \langle f,\gamma_U^{(j)} f\rangle=\|a(f)U\|^2,\qquad
 \Tr\gamma_U^{(j)}=\binom nj .
\]
Set $\gamma_U^{(0)}=1$ and take the density to be zero for $j>n$. In particular
\begin{equation}\label{density}
 \gamma_U^{(j)}=\sum_{|I|=n-j}Q_{a_I U},\qquad Q_w=|w\rangle\langle w|.
\end{equation}
Indeed both sides give the same quadratic form by expanding $a(f)U$ in the determinant basis. The nonzero spectra at $j$ and $n-j$ agree by transposing the signed coefficient matrix of the two degrees.

Write $L=N-K$ and $B=M-N$. Let $D(K,L,B)$ be the maximum of $\|f\wedge X\|^2$ on unit forms of degrees $K,L$. By duality this is the largest possible eigenvalue of the $K$-particle density at particle number $N=K+L$. The density extends linearly to mixed states. The maximum is unchanged by convexity of the largest eigenvalue. Complementation by the conjugate-linear Hodge isometry identifies $D$ with the maximum of the squared volume coefficient of a product of three unit forms of degrees $K,L,B$. In particular $D$ is symmetric in the three arguments.

\begin{theorem}\label{main}
Let $K=2k+\tau$, $L=2a+\ep$, $B=2b+\eta$ with $\tau,\ep,\eta\in\{0,1\}$ and $k\ge1$. Use natural logarithms. If
\begin{equation}\label{range}
             \min(a,b)\ \ge\ 10^{23}k^3(1+\tau\log k) ,
\end{equation}
then
\[
 D(K,L,B)= Y(k,a,b)
 :=\frac{(k+a)!(k+b)!(a+b)!}{k!\,a!\,b!\,(k+a+b)!}.
\]
Choose $m=k+a+b$ orthonormal pairs, write $E_j=e_j\wedge e_{\bar j}$, and set
\[
 F_t=\binom mt^{-1/2}\sum_{|I|=t}\prod_{j\in I} E_j .
\]
For the three remainders $(\tau,\ep,\eta)$ choose factors $v,w,s$, respectively. Use a distinct remaining basis orbital for each remainder one and the scalar $1$ for each remainder zero. Up to basis change and phases, all maximizing inputs and their normalized output are
\[
             f=v\wedge F_k,\qquad X=w\wedge F_a,\qquad
             Z=v\wedge w\wedge F_{k+a}.
\]
\end{theorem}

The example gives the lower bound without a size assumption. Each full-pair monomial of size $k+a$ has $\binom{k+a}{k}$ decompositions, all with positive sign. Thus the squared norm is $\binom{k+a}{k}^2\binom m{k+a}/(\binom mk\binom ma)=Y(k,a,b)$. For the threshold $s_K$ on $\min(N-K,M-N)$ in \cite{Nie}, one may now take $2\lceil10^{23}k^3(1+\tau\log k)\rceil$. If $M=2m_0$, $N=2n$, the even and odd answers are respectively
\[
  \binom nk\binom{m_0-n+k}k\bigg/\binom{m_0}k,\qquad
  \binom{n-1}k\binom{m_0-n+k}k\bigg/\binom{m_0-1}k.
\]
The extra occupied orbitals in the second case form a filled pair. These are the values in the formulation of Yang's conjecture in \cite{Reuvers,B26}. 

\head{Finite results.}
In addition to the size condition above, the following statements hold with no lower threshold on the two remaining degrees. Write $q=N-K$, $r=M-N$.
\begin{itemize}
\item At $K=3$ we obtain the maximum for all $q,r$, and at $K=4$ in odd dimension. At $K=5$ we obtain it whenever $q$ or $r$ is even. For these cases and $q,r\ge2$, the maximizing pairs are exactly those in Theorem~\ref{main} and the maximizing mixed states are given by Corollary~\ref{mixed}. See Theorems~\ref{allthree}, \ref{allfive}, \ref{eq5all} and Corollary~\ref{odd4all}.
\item For even $N,M$ we obtain all cuts when $N\le20$ or $M\le28$. For odd $N,M$ we obtain all cuts when $N\le19$ or $M\le27$. These are statements about the values. See Corollary~\ref{through20} and the combined ranges below.
\end{itemize}
The unrestricted conjecture is open. In particular, the fifth cut with both $q$ and $r$ odd lies outside the even-dimensional formulation of B26 and is not covered in general here.

\head{Prior results and the range of the theorem.}
For the equivalent Schmidt coefficient problem see \cite{CLR,Schmidt}. Luo \cite{Luo} obtained sufficient conditions involving a fixed paired subspace. Reuvers \cite[Theorems 7 and 8]{Reuvers} proved the leading term for fixed order by a quantitative de Finetti theorem for fermion pairs. Our proof in \cite{Nie} used that theorem to locate an almost optimal pair function.

For even $M,N,K$, Zhang and Cui \cite{wide,ZC,stencil} proved a cubic threshold with a much smaller constant. For the value and all equality cases it suffices in \cite{stencil} to take $a,b\ge k+\tfrac12\max_{1\le i\le2k}i^2(2k+1-i)$. Their work covers the sixth cut in all even dimensions, including equality \cite{spectrum,ridge}, and gives the sharp values at all even cuts through 32 particles or 70 orbitals \cite{full32,close70}. Their subsequent results in 72 orbitals include all cuts of even order for 34 particles and the unequal even cuts for 36 particles \cite{cut72}. They have since settled the equal split at 36 particles, all cuts of orders 10 and 12 and the $14+24$ split at 38 particles in that dimension \cite{late72}. The consecutive-degree inequality gives a second proof of the sixth-cut value from our fifth-cut result.

Gallardo Loya \cite[Sections 3, 9 and 11]{GL} and Kuprel \cite{Kuprel} proved the third-cut formula for even $M,N$, giving the fourth as well by a comparison of consecutive degrees. Gallardo Loya obtained the third-cut formula whenever at least one of the two other degrees is even. Kuprel covers all cuts through 22 orbitals or twelve particles for even $M,N$. Our main extensions concern triples with at least one odd degree.

The first version \cite{Nie} proved the formula for fixed $K$ and sufficiently many particles and holes in all parities. The proof of Theorem~\ref{main} in version 2.0 \cite{Nie2} permits $K$ to grow and gives an explicit threshold also at odd orders, as requested in B26. It replaces the de Finetti step by two-copy inequalities and a moment bound, while keeping the critical pair and the estimates for singly occupied sites. Theorems~\ref{evenstability} and \ref{oddstability} quantify the loss away from the paired and occupied-orbital configurations, respectively.

\head{Finite-particle comparisons.}
At fourteen particles and 24 orbitals the odd cuts $K=5,7$ singled out in B26 give $63/11$ and $224/33$. Theorem~\ref{fourteentheorem} treats both cuts in every even dimension. It uses the two three-color identities of Kuprel \cite{Kuprel} at a maximizer for the cut under consideration. Placing the additional indices in a single symmetric power reduces ratios of factorials of unbounded order to polynomials of degree at most two.

Version 3.0 \cite{Nie3} treated sixteen particles and all even particle numbers in 24 and 26 orbitals. A change of colors followed by multiplication or contraction compares the maxima at different cuts. Ordering the comparisons allows us to substitute known bounds for the ratios of unknown maxima. In version 4.0 \cite{Nie4} we used an extra symmetry at the middle cut for eighteen particles. Two nine-forms anticommute, so every orthonormal basis of a maximizing plane is again a maximizing pair. Averaging over that plane yields 78 independent relations between three-color coefficients. These give the middle cut in every even dimension. Theorems~\ref{t18} and \ref{t28} complete the comparisons through eighteen particles and 28 orbitals.

\head{A quantitative use of the even problem.}
Suppose $K=4$ and $L$ is odd. Adding a new orbital to the input changes $L$ to the next even degree without changing the product norm. The even estimate with this new degree is larger than the conjectured value. However the small difference controls the first two constraints in a positive representation of the even deficit. This gives an almost maximal inner product between the two-particle densities of the two factors. A bound for the sum of the first sixteen pair occupations of the second factor then forces the first factor to have a pair occupation close to two. The same argument for $K=2k$ uses $4k^2$ pair occupations. We give the transfer argument of Zhang and Cui in the small-parameter regime with an explicit lower bound on the first two multipliers.

The remaining error has to be removed even when the loss from one broken pair is arbitrarily small. For $K=4$, the component $e_{\bar1}\wedge e_2\wedge g$, with $g$ paired on other sites, can turn a singleton at site 1 into a singleton at site 2 while filling the first pair. Counting singletons misses this transition. Lemma~\ref{exchange} estimates how often the first pair is full at the output. This allows us to bound the matrix element of every unpaired perturbation by the square root of a loss that vanishes for the paired state.

For $K=2k+1$ the odd anticommutator requires a sum of $4k$ eigenvalues at order $2k$. In that estimate we compare symmetric words of length proportional to $k$. An error of order $1/s$ at length $s$ is the source of the logarithm in \eqref{range}. A near-maximal odd form must then occupy one orbital almost completely. Theorem~\ref{oddstability} shows that the squared norm loses at least $10^{-3}$ of the optimal value times the sum of the missing occupation in the odd form and the unwanted occupation in the other input. Removing it reduces a maximum to the even case.

\section{Algebraic estimates}

\begin{lemma}[Normal ordering]\label{wick}
If $g,f$ have degrees $r,p$, then
\[
 a(g)L_f=\sum_{d=0}^{\min(r,p)}
 (-1)^{(r-d)(p-d)}\sum_{|I|=d} L_{a_I f} a(a_I g).
\]
For every form $g$ of degree $r$ we have
$\sum_{|I|=d}\|a_I g\|^2=\binom rd\|g\|^2$.
\end{lemma}
\begin{proof}
By sesquilinearity take two basis products. Move their common list $C$ to the front, producing the same factor on both sides. The middle product $a_C L_{e_C}$ equals $\prod_{i\in C}(1-L_{e_i}a_i)$. Expand it, indexing by the subset $I$ on which the scalar was chosen. Moving the surviving creators to the left and the annihilators to the right gives the sign $(-1)^{(r-|I|)(p-|I|)}$, including the signs of the $|C|-|I|$ number operators. The signs from removing $I$ from the common list occur twice. This proves the identity. Counting subsets in each determinant gives the last assertion.
\end{proof}

\begin{lemma}[Two copies]\label{purity}
For a unit $n$-form $U$ and $1\le j\le n$,
\[
                    \|\gamma_U^{(j)}\|_{\HS}\le(\mathrm e n/j)^{j/2}.
\]
\end{lemma}
\begin{proof}
On two copies of $H$ apply the matrix
$A_t=\left(\begin{smallmatrix}1&\sqrt t\\-\sqrt t&1\end{smallmatrix}\right)$
to the copy index, with $t>0$. For $V=U_1\wedge U_2$ on the two copies,
\begin{equation}\label{rotation}
 \langle V,\bigwedge(A_t\otimes\id_H)V\rangle
      =\sum_{j=0}^n t^j\Tr[(\gamma_U^{(j)})^2].
\end{equation}
Indeed $j$ particles must switch in each direction to restore both degrees. Write $U=\sum_I u_I e_I$ and $u_{S,T}=\langle e_S\wedge e_T,U\rangle$. Moving the exchanged lists of size $j$ past one another costs $(-1)^{j^2}$, cancelling the sign $(-1)^j$ in $A_t$. The coefficient is therefore
\[
 \sum_{|S|=|S'|=j}
 \sum_{|T|=|T'|=n-j}\overline{u_{S',T}u_{S,T'}}u_{S,T}u_{S',T'},
\]
which gives \eqref{rotation}. Since $A_t^*A_t=(1+t)\id$, the sum is at most $(1+t)^n$. Take $t=j/n$ and retain one nonnegative term.
\end{proof}
The same two-copy polynomial occurs in \cite{Kuprel}. For the order $n^{j/2}$ of the Hilbert--Schmidt bound see \cite{Visconti}.

\begin{lemma}[Consecutive degrees {\cite{GL,Kuprel}}]\label{transfer}
For $p\ge2$ and $M=p+l+b'$,
\[
 D(p,l,b')\le\frac{(p+l)(p+b')}{pM}\,D(p-1,l+1,b').
\]
\end{lemma}
\begin{proof}
For unit forms $f,X$ of degrees $p,l$ choose a basis with $\|a_i X\|^2=l/M$ for all $i$ by applying a discrete Fourier matrix to an eigenbasis of $\gamma_X^{(1)}$. Write $P_i=L_{e_i}a_i$, $V=f\wedge X$, $V_i=(P_i f)\wedge X$. Then $P_iV_i=V_i$, $\sum_i V_i=pV$ and
$\|V_i\|^2\le D(p-1,l+1,b')(1-l/M)\|a_i f\|^2$
by moving $e_i$ into $X$. Apply Cauchy--Schwarz to $\sum_i\langle V_i,P_i V\rangle=p\|V\|^2$ and use $\sum_i\|P_i V\|^2=(p+l)\|V\|^2$.
\end{proof}

\section{Successive moments of commuting operators}

The directional commutator of a single normalized combination of contractions can be much smaller than the norm of the full matrix of commutators. A word of length $s$ in commuting operators is symmetric in $s$ indices. Integrating a polynomial of this word allows us to pay a factor $1+2h/s$ in the directional bound. All spaces in the next lemma are finite dimensional.

\begin{lemma}\label{mom}
Let $B_1,\ldots,B_h$ be commuting operators on a graded Hilbert space, each shifting degree by the same integer. Write $T=\sum_i B_i^*B_i$, $B_z=\sum_i z_i B_i$. Start with a unit vector $X$ of one degree and let $n\ge1$. For all unit $z\in\C^h$ suppose that
\[
 \|B_z\|^2\le A
\]
on the first $n$ input degrees reached, including the initial one, and
\begin{equation}\label{comm}
                 \|[B_z,B_z^*]\|\le d
\end{equation}
on the corresponding output degrees. Then
\begin{equation}\label{momresult}
 \langle X,TX\rangle
 \le \big(1+(h-1)/n\big)A+\big(n+2h(1+\log n)\big)d.
\end{equation}
\end{lemma}
\begin{proof}
For a word $\mathbf a$ of length $s$ put $W_{\mathbf a}=B_{a_1}\cdots B_{a_s}X$ and $c_s=\sum_{|\mathbf a|=s}\|W_{\mathbf a}\|^2$, so $c_0=1$. Set $C_{ij}=[B_i,B_j^*]$. Expanding $T^2$ and commuting the $B_i$ gives
\[
 \sum_{ij}\|B_iB_j V\|^2
   =\|TV\|^2-\sum_{ij}\langle B_i V,C_{ij} B_j V\rangle.
\]
Summing on words of length $s-1$ and applying Cauchy--Schwarz gives
\[
 c_{s+1}\ge c_s^2/c_{s-1}-G_s,\quad
 G_s=\sum_{|\mathbf a|=s-1}\sum_{ij}
        \langle W_{i\mathbf a}, C_{ij}W_{j\mathbf a}\rangle
\]
when $1\le s<n$ and $c_{s-1}>0$.

Take probability measure on the complex unit sphere. Write
$D_s=\binom{h+s-1}s$ and $V_z=B_z^s X$. Then
\begin{align}
 D_s\int\|V_z\|^2\dd z &=c_s ,\label{moment0}\\
 (h+s)D_s\int\langle V_z,[B_z,B_z^*]V_z\rangle\dd z
   &=sG_s+\sum_{|\mathbf a|=s}
       \left\langle W_{\mathbf a},\sum_i C_{ii}W_{\mathbf a}\right\rangle .
       \label{moment1}
\end{align}
To verify the identities, the average of $\prod_{\ell=1}^q z_{i_\ell}\overline{z_{j_\ell}}$ is the number of permutations matching the two lists divided by $h(h+1)\cdots(h+q-1)$. This follows by integrating independent standard complex Gaussians in polar coordinates, since a monomial of multiplicities $\alpha$ has squared Gaussian norm $\alpha!$. In \eqref{moment0} the $s!$ permutations all contribute the same sum. In \eqref{moment1} expand the commutator as $\sum z_i\overline{z_j} C_{ij}$. The $s!$ matches pairing the extra coordinates with each other give the diagonal term. Each of the other $s\cdot s!$ matches gives $G_s$ by symmetry of the word.

By \eqref{comm} we obtain $G_s\le(1+2h/s)d c_s$. Thus the successive ratios $c_{s+1}/c_s$ fall by at most $(1+2h/s)d$ from $c_s/c_{s-1}$ while the denominators are positive. The total loss through $s=n-1$ is at most $(n+2h(1+\log n))d$. If $c_1$ is no larger than this, the claim follows. Otherwise all terms through $c_n$ are positive. Applying the directional norm bound to the last factor in \eqref{moment0} for $s=n$ gives
$c_n/c_{n-1}\le A D_n/D_{n-1}=A(h+n-1)/n$ and proves \eqref{momresult}.
\end{proof}

\section{A quantitative two-copy comparison}

We first work with even degrees $p=2j,2A,2B$ summing to the dimension. In this section write $f,X$ for unit forms of degrees $p,2A$. Define
\[
 T_i=\Tr(\gamma_f^{(i)}\gamma_X^{(i)}),\qquad
 U_i=\Tr(\gamma_f^{(i)}\gamma_{*X}^{(i)}),\qquad
 V=\|f\wedge X\|^2 .
\]
The following proof uses the two transfer systems and their scaling from Zhang and Cui \cite{wide,ZC}. We keep a quantitative part of the positive representation.

\begin{proposition}\label{dual}
Suppose $j\ge1$ and $\min(A,B)\ge10^6 j^3$. Then $V\le Y(j,A,B)$ and
\begin{equation}\label{dualest}
 \max(T_2,U_2)\ge
 \frac{p}{4\zeta}\left(1-2\frac{Y(j,A,B)-V}{Y(j,A,B)}\right),
 \qquad \zeta=\frac1{2B}+\frac1{2(A-j)}.
\end{equation}
\end{proposition}
\begin{proof}
For $0\le i\le p$,
\begin{equation}\label{change}
 U_i=\sum_{l=0}^i(-1)^l\binom{p-l}{i-l}T_l,\qquad U_p=V.
\end{equation}
Indeed $\|g\wedge X\|=\|a(g)*X\|$ by signed complementation, as one checks on basis products. Thus $U_i$ is the sum of $\|(a_J f)\wedge X\|^2$ over $|J|=p-i$ by \eqref{density}. Apply Lemma~\ref{wick} and count the choices of the first $p-i$ indices among the $p-l$ removed indices.

\head{Transfer rows.}
For $(d,W)=(B,T)$ or $(A-j,U)$ and $0\le l\le p$ put
\begin{equation}\label{qrows}
 Q_l^{(d)}(W)=\sum_{r=l}^p
  \frac{(-1)^{r-l}\binom rl^2}{\binom{2d+l+r+1}{r-l}}W_r .
\end{equation}
We claim that all these expressions are nonnegative, with equality at every odd $l$ on the common paired powers $F_j,F_A$. In addition,
\begin{equation}\label{firstrow}
        W_1\le Q_1^{(d)}(W)+\frac{4W_2}{2d+4}.
\end{equation}

To verify this, use $Y_0=*X$ or $X$ respectively, of degree $c=p+2d$, and place $f,Y_0$ in two consecutive copies of the orbitals. Let $E$ be the derivation moving a second-copy orbital to the first and zero on the first copy, and $D=E^*$ the reverse. The commutator $[D,E]$ is the second degree minus the first. Split the space in bidegree $(p,c)$ orthogonally into terms $E^{p-s}v_s$ with $Dv_s=0$ and $v_s$ of degrees $(s,p+c-s)$. This follows by recursively splitting off $\ker D$ and $\operatorname{im} E$. The formula
\[
        D E^a v_s=a(p+c-2s-a+1)E^{a-1}v_s
\]
follows from the commutator and proves orthogonality for distinct $s$ by adjunction. Write $w_s$ for the squared norms of the components of $f_1\wedge (Y_0)_2$.

The vector $D^i/i!$ applied to this product is the coefficient of $t^i$ under the substitution $e_r^{(1)}\mapsto e_r^{(1)}+t e_r^{(2)}$. For each remaining first-copy determinant $J$ the second-copy coefficient is $(a_J f)\wedge Y_0$. Hence its squared norm summed over $J$ is $W_i$. The commutation formula gives
\[
 W_i=\sum_{s=0}^p\binom{p-s}i\binom{c-s+i}i w_s
     =\sum_{l=i}^p\frac{\binom li^2}{\binom{2d+2l}{l-i}}q_l,
 \qquad q_l=\binom{2d+2l}{l}w_{p-l}.
\]
The inverse is \eqref{qrows}. Indeed the coefficient of $q_{l+n}$ in that expression, divided by $\binom{l+n}l^2$, is
\[
 \frac{n!(z+1)!}{(z+2n)!}\sum_{i=0}^n(-1)^i\binom ni
               \frac{(z+n+i)!}{(z+1+i)!},\qquad z=2d+2l .
\]
It equals one at $n=0$ and vanishes by finite differences for $n>0$. This proves positivity. For $l\ge2$ the ratio of the coefficients of $q_l$ in $W_1,W_2$ is $4/((l-1)(2d+l+2))$, proving \eqref{firstrow}.

On paired powers let $x,z$ be the two copies of $\sum_r E_r$ in the notation of Theorem~\ref{main}, and put $y=Ez=Dx$. Then $Ex=Dz=0$, $Ey=2x$, $Dy=2z$. In formal homogeneous polynomials in $x,y,z$ of degree $m^{\prime}=j+c/2$ a basis is
\[
 E^a\big(z^{m^{\prime}-2s}(y^2-4xz)^s\big),
 \qquad 0\le 2s\le m^{\prime},\quad 0\le a\le 2m^{\prime}-4s .
\]
The initial vectors are killed by $D$ and have even first degree $2s$. Within a bidegree, linear independence follows by applying the largest occurring power of $D$ using the commutation formula. The total count is $\binom{m^{\prime}+2}2$. Substitution in the exterior algebra intertwines both derivations. Thus $x^j z^{c/2}$ has only even starts, which proves vanishing at odd $l$ for both systems since $*F_A$ is also a paired power.

\head{Bounds on the first multipliers.}
Set $\alpha=1/(2B\zeta)$, $\beta=1/(2(A-j)\zeta)$, so $\alpha+\beta=1$. Put
\[
 s_0=1,\qquad s_i/s_{i-1}=
 \begin{cases}p+1-i&i\ {\rm odd},\\1/(i^2\zeta)&i\ {\rm even}.\end{cases}
\]
Use coordinates $v_i=T_i/s_i$ and call columns $2a,2a+1$ level $a$. For $0\le a<j$ let $R_a,S_a$ be the rows
\[
       Q_{2a+1}^{(B)}(T)/s_{2a+1},\qquad
       Q_{2a+1}^{(A-j)}(U)/s_{2a+1}
\]
acting on $v$, and set $S_j=U_p/s_p$. The leading rows, with notation $A_a'=v_{2a}$, $B_a'=v_{2a+1}$, are
\[
 R_a^0=B_a'-\alpha A_{a+1}',\qquad
 S_a^0=A_a'-B_a'-\beta A_{a+1}',\qquad S_j^0=A_j'.
\]

For a matrix mapping levels to levels, weight the absolute entry at row level $b$, column level $a$ by $2^{|a-b|}$ and use the maximum column sum, denoted by $\|\cdot\|_w$. This norm is submultiplicative by the triangle inequality. We verify that the full matrix of rows differs from the leading matrix by at most $100e_0$ in this norm, where $e_0=p^3\zeta<10^{-5}$.

First, \eqref{change} on the scaled coordinates has matrix $\exp(M_0)J$ where $J_{ii}=(-1)^i$ and $M_0$ has just the subdiagonal entries $(M_0)_{i,i-1}=1$ at odd $i$, $i^2(p+1-i)\zeta$ at even $i$. Indeed the products of consecutive entries divided by the factorial of the distance give the scaled binomial coefficients. Setting the even entries to zero gives the leading change $A_a', A_a'-B_a'$ of norm at most two. Each alternating pair of steps costs at most $2e_0$ including level weights. The omitted terms cost at most
$2e_0+\sum_{r\ge2}(2e_0)^{\lfloor r/2\rfloor}/r!\le 5e_0$.

Next consider \eqref{qrows} scaled in its own input coordinates and restricted to odd $l$, appending the final coordinate when needed. From column $r-1$ to $r>l$ in a given row, the ratio of successive absolute entries is
\[
 \frac{\theta}{(r-l)(1+(l+r+1)\theta\zeta)}
     \begin{cases}1&r\ {\rm even},\\r^2(p+1-r)\zeta&r\ {\rm odd},\end{cases}
 \quad \theta=\alpha\ \text{or}\ \beta .
\]
The first step differs from the leading coefficient in absolute value by at most $2p\zeta\le e_0$ before weighting. Each later pair contains one small factor, so the weighted total error in a column is at most
$2e_0+2\sum_{r\ge2}(2e_0)^{\lfloor r/2\rfloor}/r!\le 8e_0$.
The leading row matrix in its own coordinates has norm at most three. Multiplying the second system by the change matrix gives the claimed combined bound.

Solve for row multipliers $x_a,y_a$ such that
\begin{equation}\label{multipliers}
      \sum_{a<j} x_a R_a+\sum_{a\le j}y_a S_a=v_0 .
\end{equation}
Linearly interpolate the full row matrix from the leading one. At the start the multipliers are all one. Require
\[
 1/2\le y_0\le2,\qquad y_a/2\le x_a\le2y_a,\qquad
                  y_a/2\le y_{a+1}\le 2y_a
\]
where defined. At any solution in this region the error of the leading equation at a column of level $a$ is at most $200e_0 y_a$. Thus
\[
 |1-y_0|\le .002 y_0,\qquad |x_a-y_a|\le .002 y_a,\qquad
 |y_{a+1}-\alpha x_a-\beta y_a|\le .002 y_{a+1}.
\]
All the required inequalities are strict. The region is compact for fixed $j$, so the set of interpolation parameters admitting a solution there is closed. At any such parameter the square linear system is invertible, since otherwise a line of solutions would reach the boundary. Invertibility and strictness make the set relatively open. This gives a solution at the endpoint, with $x_0,y_0\ge1/2$.

Evaluation on paired powers gives $y_j/s_p=1/Y(j,A,B)$. Since $s_1=p$, positivity in \eqref{multipliers} proves
\[
 1-V/Y(j,A,B)\ge \frac{Q_1^{(B)}(T)+Q_1^{(A-j)}(U)}{2p}.
\]
Now use $p=T_1+U_1$ and \eqref{firstrow} to prove \eqref{dualest}.
\end{proof}

\section{Pair occupation near the even bound}

For the rest of the proof put
\[
                   P=\frac{ab}{a+b},\qquad C_j=\frac{P^j}{j!}.
\]
Use the dimensionless parameter
\[
 \chi=\sqrt{\frac{5\cdot10^{22} k^3(1+\tau\log k)}P}\le1 ,
\]
where the inequality follows from \eqref{range}. We use the product formula
\begin{equation}\label{yprod}
 Y(j,a',b')=\frac1{j!}\prod_{i=1}^j\frac{(a'+i)(b'+i)}{a'+b'+i}.
\end{equation}
Each factor is between $a'b'/(a'+b')$ and $a'b'/(a'+b')+i$, and the two partial derivatives of $xy/(x+y)$ are in $[0,1]$. In particular $C_k\le Y(k,a,b)\le(1+10^{-16}\chi)C_k$.

\begin{lemma}[One direction]\label{one}
On $M'$ orbitals let $R$ be an input degree and put $P_R=R(M'-R)/(2M')$. For $1\le j\le k$, $\min(R,M'-R)\ge 10^8k^3$, a unit $2j$-form $g$, and $T_g=L_g$ or $a(g)$,
\begin{equation}\label{oneeq}
             \|T_g\|^2\le (P_R+5j)^j/j! .
\end{equation}
On $M'=M$ or $M-1$ and $|R-L|\le10k$ this is at most $(1+10^{-15}\chi)C_j$.
\end{lemma}
\begin{proof}
For multiplication use the other degrees $R,M'-R-2j$. For contraction use its adjoint, with other degrees $R-2j,M'-R$. Add a separate orbital as a factor to each odd slot, keeping the absolute volume coefficient unchanged. The two resulting half-degrees differ from $R/2,(M'-R)/2$ by at most $j+1$. Hence Proposition~\ref{dual} and \eqref{yprod} give \eqref{oneeq}. The last bound follows from $|P_R-P|\le 20k$ and $(1+25k/P)^k\le1+10^{-15}\chi$.
\end{proof}

For $K=p=2k$ with $k\ge2$, take \emph{arbitrary} unit forms $f,X,Z$ of degrees $p,L,p+L$. Put
\begin{equation}\label{defDelta}
 Y=Y(k,a,b),\qquad
 \Delta=1-\Rea\langle Z,f\wedge X\rangle/\sqrt Y,\qquad
 \Delta_+=\max(\Delta,0).
\end{equation}
We allow for the possibility of a negative $\Delta$ until the sharp inequality is established.

\begin{proposition}\label{pairforce}
With $\lambda=\|\gamma_f^{(2)}\|$, we have
\begin{equation}\label{pairforcebound}
 \max(1,\lambda)\ge
 k-4k\Delta_+-\frac{1.25\cdot10^{-10}\chi}{1+\log k}.
\end{equation}
\end{proposition}
\begin{proof}
\head{Addition of occupied and vacant orbitals.}
Set $A=a+\ep$, $B'=b+\eta$. Add a new orbital to the input when $\ep=1$, making $X'$ of degree $2A$, and another unused orbital to the ambient space when $\eta=1$. Then $F=\|f\wedge X'\|^2=\|f\wedge X\|^2\ge(1-2\Delta_+)Y$ by Cauchy--Schwarz. The two-particle trace with $f$ is unchanged on replacing $X$ by $X'$, since $f$ avoids the new orbitals. By \eqref{yprod},
\[
       Y(k,A,B')/Y(k,a,b)\le(1+1/a)^k(1+1/b)^k\le1+2k/P .
\]
Apply Proposition~\ref{dual} to $f,X'$ with $j=k$ and $B'$ in place of $B$. We have $1/(2\zeta)\ge P-k$ and $|U_2-T_2|\le\binom p2$ by \eqref{change} and $0\le T_1\le p$. The normalized deficit for the enlarged system is at most $2k/P+2\Delta_+$. Thus $\max(T_2,U_2)\ge k(P-k)(1-4k/P-4\Delta_+)$, using nonnegativity if the right side is negative. We obtain
\begin{equation}\label{pairlower}
       \Tr(\gamma_f^{(2)}\gamma_X^{(2)})\ge kP-7k^2-4kP\Delta_+ .
\end{equation}

\head{Pair occupations on the input.}
Write $v_i$ for the decreasing eigenvalues of $\gamma_X^{(2)}/P$. For $1\le h\le 4k^2$ apply Lemma~\ref{mom} to $B_i=a(g_i)/\sqrt P$ for orthonormal two-forms $g_i$ and $n=\lceil\sqrt{Ph}\rceil$. A unit combination corresponds to a unit two-form $g$. By Lemma~\ref{wick},
\[
          [a(g),L_g]=\id-\sum_l L_{a_l g}a(a_l g).
\]
The sum is positive with norm at most $\sum_l\|a_l g\|^2=2$, so $d=1/P$ works in \eqref{comm}. Every degree reached is within $2n$ of $L$ and $n\le3k\sqrt P\le P/100$. Here $M^{\prime}=M$. For contraction by a unit two-form at input degree $R$, Lemma~\ref{transfer} and the norm-one bound at degree one give the squared norm bound $R(M^{\prime}-R+2)/(2M^{\prime})\le P_R+1$. As $|P_R-P|\le n+3k$ and $n\ge6k+2$, take $A=1+3n/(2P)$ in Lemma~\ref{mom}. With $r=\sqrt{h/P}$ we have $h/n\le r$, $n/P\le1.0001r$, and $r\le10^{-10}$. Maximization over the orthonormal lists gives
\[
 \sum_{i\le h}v_i\le
       1+4\sqrt{h/P}+2h(1+\log P)/P .
\]

\head{Weighted sum.}
Let $\mu_i$ be the decreasing eigenvalues of $\gamma_f^{(2)}$. By Lemma~\ref{purity} we have $\|\mu\|_2\le\mathrm e k$, and $\sum_i\mu_i=\binom{2k}2$. Replace the first $4k^2$ weights by $\nu_i=\max(1,\mu_i)$ and discard the later ones. The dot product with $v$ increases, since the added mass is at least the discarded mass and moves to earlier places. We have $\|\nu\|_2\le\sqrt{\mathrm e^2+4}\,k<3.5k$ since $\nu_i^2\le\mu_i^2+1$, and $\|\nu\|_1\le6k^2$. Rearrangement and summation by parts give
\begin{align*}
 \Tr(\gamma_f^{(2)}\gamma_X^{(2)})/P
 &\le \sum_i\mu_i v_i\le\sum_{i\le4k^2}\nu_i v_i\\
 &\le \nu_1+14 k\sqrt{\frac{5+\log(4k^2)}{4P}}
                         +12 k^2(1+\log P)/P .
\end{align*}
Indeed $(\sqrt i-\sqrt{i-1})^2\le 1/(4(i-1))$ for $i\ge2$, so the sum of these squares, including $i=1$, is at most $(5+\log(4k^2))/4$.

For clarity put $x=\log k$ and $P_0=5\cdot10^{22} k^3$. The two elementary bounds
\[
 (1+x)e^{-x/3}\le 3e^{-2/3}<1.55,\qquad
 (5+\log4+2x)e^{-x/3}\le 6.4
\]
follow by differentiation. Multiplying the square-root error by $1+\log k$ therefore gives the upper bound
\[
      14\cdot1.55\sqrt{1.6}\,\chi/\sqrt{5\cdot10^{22}}
                      <1.23\cdot10^{-10}\chi .
\]
The remaining loss satisfies
\[
 \frac{(1+\log k)k^2(19+12\log P)}P\le 10^{-18}\chi.
\]
To see this, divide by $\chi$ and use that $(19+12\log P)/\sqrt P$ decreases for $P\ge P_0$, then use $(1+x)^2e^{-x}\le 4/\mathrm e$. Combining the bounds with \eqref{pairlower} gives \eqref{pairforcebound}.
\end{proof}

\section{Sums of even-order eigenvalues}

We now allow both values of $\tau$. Put $H_0=2$ for $\tau=0$ and $H_0=4k$ for $\tau=1$. Only the latter case will require a growing number of directions. For a positive matrix $G$ write $\Sigma_h(G)$ for the sum of its first $h$ eigenvalues, padding by zeros.

\begin{proposition}\label{fan}
Let $M'=M$ or $M-1$ and $|R-L|\le10k$. For any unit $R$-form $U$, orthonormal $2j$-forms $g_1,\ldots,g_h$, $1\le j\le k$, $h\ge1$, and $T_g=L_g$ or $a(g)$,
\begin{equation}\label{fanbound}
           \sum_{i=1}^h\|T_{g_i}U\|^2\le\left[1+7.5\cdot10^{-11}\chi(1+h/H_0)\right] C_j .
\end{equation}
For a unit $2j$-form $g$ we also have
\begin{equation}\label{smallcomm}
          \|[a(g),L_g]\|_{\op}\le 10^{-15}\chi C_j
\end{equation}
on the same degree.
\end{proposition}

\begin{proof}
For any two positive operators $G,Z$ on the same space,
\begin{equation}\label{tracecap}
       \Tr(ZG)\le\max(\|Z\|,\Tr Z/h)\,\Sigma_h(G).
\end{equation}
Indeed in a decreasing eigenbasis of $G$ the diagonal entries of $Z$ have this upper bound and their sum is at most $h$ times that bound.

Let $n=\lceil 6\cdot10^{10} k^\tau/\chi\rceil$. For each input degree $R$ use the local scale
\[
       P_R=R(M'-R)/(2M'),\qquad C_j(R)=P_R^j/j! .
\]
First we prove by induction on $j$ that
\begin{equation}\label{weak}
 \Sigma_{H_0}(\gamma_U^{(2j)})\le (1+1.4\cdot10^{-10}\chi) C_j(R)
 \quad\text{if}\quad |R-L|\le20k+(k-j)2kn .
\end{equation}
Here $U$ is any unit $R$-form. At $j=0$ the assertion holds for the scalar density. Throughout these ranges $P_R\ge .99 P$, since the change from the central half-degrees is at most $30k+2k^2 n$ in each variable. All degrees used below satisfy the size hypothesis of Lemma~\ref{one}.

\head{Directional commutator.}
At level $j\ge1$ fix the input degree $R$ allowed in \eqref{weak}. For a unit $2j$-form $g$ and a unit $R'$-form $W$ with $|R'-R|\le 2kn$, put
\[
       S_d=\sum_{|I|=d}\|a(a_Ig)W\|^2 .
\]
The expectation of $[a(g),L_g]$ is $\sum_{d=1}^{2j}(-1)^d S_d$ by Lemma~\ref{wick}. For odd $r$, summing the anticommutators for the odd forms $a_I g$, $|I|=r$, and retaining the positive terms gives
\[
       S_r\le\sum_{\substack{d>r\\d\ {\rm even}}}\binom dr S_d .
\]
Indeed after the first $r$ indices have been removed, the anticommutator cancels the zero-removal term. An odd number of further removals gives positive sign. Thus the absolute commutator expectation is at most $\sum_{u=1}^j 4^u S_{2u}$.

For each such $u$, let $Z=\gamma_g^{(2j-2u)}$. Its norm equals that of $\gamma_g^{(2u)}$, at most $(\mathrm e j/u)^u$ by Lemma~\ref{purity}. Also $\Tr Z=\binom{2j}{2u}$. Consequently
\[
          \max(\|Z\|,\Tr Z/H_0)\le4^u k^{2u-\tau}.
\]
The rank $4k$ in the odd case saves a factor of $k$ in the trace term. By \eqref{density}, \eqref{tracecap}, and \eqref{weak} at $j-u$,
\[
 S_{2u}=\Tr(Z\gamma_W^{(2j-2u)})
           \le 3\cdot 4^u k^{2u-\tau} C_{j-u}(R).
\]
Here $R'$ is within the enlarged range at level $j-u$. We used $|P_{R'}-P_R|\le kn$ and $(1+kn/P_R)^k\le 1+1.3\cdot10^{-12}\chi$. The resulting absolute commutator bound, divided by $C_j(R)$, is at most
\begin{equation}\label{dircomm}
 3k^{-\tau}\sum_{u\ge1}(16 k^3/P_R)^u\le 50 k^{3-\tau}/P_R.
\end{equation}

\head{Moment comparison.}
Take $B_i=a(g_i)/\sqrt{C_j(R)}$ for an orthonormal list of arbitrary length $h$. These operators commute, and each unit linear combination corresponds to a unit $g$. On the $n$ input degrees the squared norm of such a combination is at most
\[
       \big(1+(kn+5k)/P_R\big)^k\le1+1.3\cdot10^{-12}\chi
\]
by Lemma~\ref{one}. Indeed $k(kn+5k)/P_R\le(6\cdot10^{10}+6)\chi/(.99\cdot5\cdot10^{22})$. On the output degrees use \eqref{dircomm}. Lemma~\ref{mom} bounds the normalized sum by
\begin{align*}
 &(1+h/n)(1+1.3\cdot10^{-12}\chi)
      +\big(n+2h(1+\log n)\big)50 k^{3-\tau}/P_R\\
 &\hspace{25mm}\le1+7\cdot10^{-11}\chi(1+h/H_0).
\end{align*}
Here $H_0/n\le4\chi/(6\cdot10^{10})$ and $1+\log n\le34(1+\tau\log k)/\chi$. In fact the term from $n$ in the second summand is at most $6.1\cdot10^{-11}\chi$, and that from $2H_0(1+\log n)$ is at most $3\cdot10^{-19}\chi$. Taking $h=H_0$ proves \eqref{weak} and closes the induction.

When $|R-L|\le20k$ we have $C_j(R)\le(1+10^{-15}\chi)C_j$. This gives \eqref{fanbound} for annihilation and \eqref{smallcomm} by \eqref{dircomm} at $R'=R$. For creation use $\|L_g U\|=\|a(g)*U\|$ and exchange $L,B$ and $a,b$. Since $|R-L|\le10k$ implies $|M'-R-B|\le20k$, the annihilation bound applies to the complement.
\end{proof}

\begin{corollary}\label{operatorweight}
Under the same size and degree assumptions, if $D$ is a positive operator on $2j$-forms, then
\begin{equation}\label{weightbound}
 \frac{\Tr(D\gamma_U^{(2j)})}{C_j}
 \le \|D\|+7.5\cdot10^{-11}\chi\big(\|D\|+\Tr D/H_0\big).
\end{equation}
\end{corollary}
\begin{proof}
Write $D$ as a sum of nested spectral projections with coefficients given by consecutive differences of its decreasing eigenvalues, ending in zero. Apply \eqref{fanbound} to each projection. The coefficients sum to $\|D\|$ and their rank-weighted sum is $\Tr D$.
\end{proof}

\section{A critical pair for the even problem}

Return to $K=2k$ with $k\ge2$ and the triple of \eqref{defDelta}. Define
\begin{equation}\label{E}
              E=\chi+10^{11} k(1+\log k)\Delta_+ .
\end{equation}
For a unit two-form $g$ set $u_j(g)=g^{\wedge j}/\sqrt{j!}$, with $u_0=1$. When $u_j(g)\ne0$ put $v_j(g)=u_j(g)/\|u_j(g)\|$. Choose a unit $g$ maximizing $|\langle f,u_k(g)\rangle|$ and adjust its phase to make the overlap positive. The maximum is positive since every determinant of degree $2k$ is proportional to the $k$th power of a two-form. We call such a $g$ a critical pair. We first give a direct estimate for its unnormalized power.

\begin{lemma}[Repeated contractions]\label{singlemode}
For a unit two-form $g$ and a unit $2k$-form $f$, let $\ell=\|a(g)f\|^2$. Then $\ell\le k$, $\|u_k(g)\|\le1$ and
\begin{equation}\label{iterated}
          |\langle f,u_k(g)\rangle|^2
               \ge 1-(1+\log k)(k-\ell).
\end{equation}
\end{lemma}
\begin{proof}
Write $D=a(g)$. By normal ordering $DD^*\preceq\id+D^*D$. Taking norms successively from the scalar space shows that the squared norm of $D$ on degree $2j$ is at most $j$, and multiplying the corresponding bounds for $D^*$ yields $\|u_k(g)\|\le1$.

Put $c_i=\|D^i f\|^2$. Cauchy--Schwarz applied to $\langle D^{i-1}f,D^*D^i f\rangle=c_i$ gives
$c_i^2\le c_{i-1}(c_i+c_{i+1})$. If $\xi_0=k-\ell<1$, the ratios through $c_k/c_{k-1}$ are positive and $c_i/c_{i-1}\ge k+1-i-\xi_0$. Hence
\[
   |\langle f,u_k(g)\rangle|^2=\frac{c_k}{k!}
    \ge\prod_{j=1}^k(1-\xi_0/j)
    \ge1-(1+\log k)\xi_0 .
\]
For $\xi_0\ge1$ the last expression is nonpositive.
\end{proof}

In a skew normal basis write $g=\sum_i g_i E_i$, allowing one remaining unpaired orbital. For completeness one obtains this form by maximizing $\|a(v)g\|$ over unit orbitals $v$ and taking $w$ in the direction $a(v)g$ when it is nonzero. The eigenvector equation gives $\langle a(v)g,a(z)g\rangle=0$ for $z\perp v$, so the remainder after removing the $v\wedge w$ term avoids both orbitals. Iterate. A site is a pair or the remaining unpaired orbital. A paired form is a linear combination of products of whole pairs.

\begin{lemma}\label{critical}
For every critical pair $g$, if $E\le2$ then
\begin{equation}\label{criticalloss}
 \frac{\|u_k(g)\|^2}{\|u_{k-1}(g)\|^2},\quad
 |\langle f,v_k(g)\rangle|^2,\quad
 |\langle f,u_k(g)\rangle|^2
          \ \ge\ 1-1.25\cdot10^{-10}E .
\end{equation}
For any value of $E$, in any skew normal basis for $g$ and for orbitals $i,j$ at distinct sites,
\begin{equation}\label{tangent}
           \langle f,e_i\wedge e_j\wedge v_{k-1}(g)\rangle=0 .
\end{equation}
\end{lemma}
\begin{proof}
When $E\le2$ the right-hand side of \eqref{pairforcebound} is greater than one. Take a two-form realizing the top occupation and apply Lemma~\ref{singlemode}. The loss of squared overlap is at most
$4k(1+\log k)\Delta_++1.25\cdot10^{-10}\chi\le1.25\cdot10^{-10}E$.
A critical pair does at least as well, and the first two quantities in \eqref{criticalloss} are no smaller than the third because the power norms are at most one. For \eqref{tangent}, both $e_i\wedge e_j$ and its imaginary multiple are tangent to the sphere at $g$. Differentiate the squared overlap in these two directions. It is nonzero at $g$ and stationary, so the derivative of the complex overlap along $e_i\wedge e_j$ vanishes. This is \eqref{tangent}.
\end{proof}

\section{Multiplication in a paired basis}

We give the estimates in this section for $k\ge1$ in any fixed paired basis.

\begin{lemma}[Subset convolution]\label{subset}
In a fixed basis of $k+a+b$ pairs the squared norm of the product of unit paired forms of $k$ and $a$ pairs is at most $Y(k,a,b)$. For $k,a,b>0$ the only maximizers are $F_k,F_a$ up to separate phases and a common choice of phases for the pairs.
\end{lemma}
\begin{proof}
The inequality is the subset convolution bound of Roos \cite{Roos}. We include its partition proof and the equality argument as in \cite{Nie}. By complementation take the volume product of three coefficient arrays of sizes $k,a,b$ on $m=k+a+b$ sites. Divide their entries by $\binom mk^{-1/2},\binom ma^{-1/2},\binom mb^{-1/2}$ respectively. The required bound follows if the expected product over a uniform partition is at most one in absolute value when each rescaled array has mean square one. Indeed the original constant arrays give $m!/(k!a!b!)$ equal summands with total $\sqrt{Y(k,a,b)}$.

Take absolute values. Induct on $m$, using Cauchy--Schwarz if a size vanishes. At a fixed site let $x,X'$ be the two conditional root mean squares in the first array according as the site is absent or present. Define $y,Y',z,Z'$ in the same way. By conditioning on the owner of the site the induction bound is $G/m$ where
\[
 G=(k X'y+a xY')z+bxy Z'.
\]
Write $U=k(X')^2+(a+b)x^2$, $V=a(Y')^2+(k+b)y^2$, $W=b(Z')^2+(k+a)z^2$. All are $m$. Expanding gives
\begin{align*}
 (k+a)(UVW-mG^2)
 &=Wka\big[(k+a)(X'Y'-xy)^2+b(X'y-xY')^2\big]\\
 &\quad+mb\big[(kX'y+axY')Z'-(k+a)xyz\big]^2 .
\end{align*}
At equality the first two differences sum to $(X'-x)(Y'+y)=0$, forcing $X'=x=1$ and cyclically the same conclusion for the other arrays. This holds for every site. At size one it gives all moduli. At larger sizes condition on a member of the subset. All three conditional sizes are positive for this induction and the relevant mean square is one, so equality gives every modulus again.

All original summands have a common phase. For two sites $i,j$ and disjoint $S,T$ of sizes $k-1,a-1$ avoiding them, comparing the two exchanges gives
$A_{S+i}/A_{S+j}=X_{T+i}/X_{T+j}$ for the original arrays $A,X$.
Two adjacent $S$ have a common choice of $T$ since $b>0$. Single exchanges connect all $S$, so the ratios depend only on $i,j$ and are the same for all three arrays. For any three sites choose a common $S$ avoiding them. The ratios then have the form $\theta_i/\theta_j$ with $|\theta_i|=1$. Removing these phases leaves each array constant.
\end{proof}

By symmetry assume $L\le B$, so $a\le b$ and $P\le a\le2P$. A label of a determinant specifies its singleton orbitals, including their orientations. Let $X_\ell,Z_\ell$ denote components with exactly $\ell$ such orbitals. For any unit paired $A$ of degree $2k$, put
\[
     T=L_A/\sqrt{Y(k,a,b)},\qquad \delta=1-\Rea\langle Z,TX\rangle.
\]
Here $X,Z$ are unit forms of degrees $L,L+2k$.

\begin{lemma}[Cost of singletons]\label{cost}
We have $\|T\|\le1$ and
\begin{align}
 1-\|TX\|^2,\quad 1-\|T^*Z\|^2 &\le 2\delta ,\label{deficits}\\
 \sum_{\ell>\ep}\min(k\ell/P,1)
       (\|X_\ell\|^2+\|Z_\ell\|^2)&\le144\delta .\label{labels}
\end{align}
Both deficits in \eqref{deficits} are sums of nonnegative deficits over labels.
\end{lemma}
\begin{proof}
A nonzero transition preserves every singleton. If $\ell=\ep+2v$ and $u$ indicates occupation of the final unpaired orbital, the number of active pair sites is $\lfloor M/2\rfloor-\ell+u$. Of these, $a-v$ are full at the input and
\[
 b'=b+\lfloor(\ep+\eta)/2\rfloor-\ep-v+u\le b
\]
are empty at the output. When $\ep=0,\eta=1$, occupation of the last orbital requires $v\ge1$. In the other cases the inequality follows directly. Restrict $A$ to the active sites, obtaining $A_{\rm act}$. Lemma~\ref{subset} bounds the squared block norm of $T$ by
$\|A_{\rm act}\|^2Y(k,a-v,b')/Y(k,a,b)$.
For $1\le i\le a$,
\begin{equation}\label{step}
          \frac{Y(k,i-1,b)}{Y(k,i,b)}
        =1-\frac{kb}{(k+i)(i+b)}\le1-\frac{k}{6P}.
\end{equation}
The same identity proves monotonicity in either of the last two variables. For $\ell>\ep$, $v\ge\ell/3$. Therefore the loss is at least
$1-(1-k/(6P))^v\ge\min(k\ell/P,1)/36$, by $(1-x)^v\le1/(1+vx)$. A zero block also satisfies this estimate. Now \eqref{deficits} follows from Cauchy--Schwarz, and summing the block losses gives \eqref{labels}.
\end{proof}

\begin{lemma}[Exchange of a single orbital]\label{exchange}
For $\ep=1$ write $X[i],Z[i]$ for the components with unique singleton $i$. Let $D_i$ be the projection onto a full pair at its site, set equal to zero at the unpaired orbital. Put
\[
 d_i=\|D_i A\|^2,\qquad w_i=\|X[i]\|^2,\qquad b_i=\sum_j\|D_i Z[j]\|^2.
\]
Then
\begin{equation}\label{exchangebounds}
              \sum_i w_i d_i\le2\delta,\qquad
              \frac{k}{P}\sum_i w_i b_i\le1200\delta .
\end{equation}
\end{lemma}
\begin{proof}
Terms of $A$ containing the pair at $i$ vanish on $X[i]$, proving the first estimate from \eqref{deficits}. Fix a paired site and separate the full part there within the one-singleton blocks. The full-to-full norm is at most $1-k/(12P)$ by deleting the pair and applying \eqref{step}. The only off-diagonal transition is into the full part. Its norm is bounded by
\[
 \sqrt{d_i}\sqrt{\frac{Y(k-1,a,b)}{Y(k,a,b)}}
 =\sqrt{d_i\,\frac{k(k+a+b)}{(k+a)(k+b)}}\le\sqrt{k d_i/P}.
\]
Indeed only $D_i A$ contributes, with that pair stripped. Both uses of Lemma~\ref{subset} have at most $b$ vacant active sites at the output. Bound the remaining diagonal block by one, including the other singleton counts in this block. The arithmetic--geometric mean inequality on the two diagonal terms gives
\[
   \delta\ge\frac{k b_i}{24P}-\sqrt{k b_i d_i/P}
           \ge\frac{k b_i}{48P}-12d_i .
\]
Weight by $w_i$, sum and use $\sum_i w_i\le1$.
\end{proof}

\section{Bounds in the critical basis}

Use a critical pair $g$ and fix any skew normal basis for it. Put $u=v_k(g)$ and $u'=v_{k-1}(g)$. The paired projection of $f$ is nonzero since the overlap with $u$ is positive. Write it as $\alpha A$ with $A$ unit and $\alpha>0$. Set
\[
 f=\alpha A+tR,\qquad t=\sqrt{1-\alpha^2},\qquad
 \xi=1-\Rea\langle A,u\rangle .
\]
If $t>0$, $R$ is unit and has no paired component. We take $R=0$ otherwise. Define $T,\delta$ using this $A$ as in Lemma~\ref{cost}. We will need the following estimates for $E\le2$:
\begin{equation}\label{small}
      t^2,\xi\le1.25\cdot10^{-10}E,\qquad 0\le\delta\le10^{-10}E.
\end{equation}
Indeed $\alpha(1-\xi)=\langle f,u\rangle$ gives the first two by \eqref{criticalloss}. Let $G$ represent the functional $p\mapsto \langle Z,p\wedge X\rangle/\sqrt Y$. By Lemma~\ref{one}, $\|G\|^2\le1+10^{-15}\chi$. Consequently
\[
 \|G-f\|^2\le 2\Delta_++10^{-15}\chi,\qquad
  \delta\le\Delta_++(1-\alpha)+\|G-f\|\,\|f-A\|.
\]
The second relation follows by writing
$\delta=\Delta+\Rea\langle G,f-A\rangle$ and subtracting $f$ from $G$. Now $\Delta_+\le E/(3\cdot10^{11})$ since $k\ge2$. Also
$\|f-A\|^2=2(1-\alpha)=2t^2/(1+\alpha)\le1.26\cdot10^{-10}E$. Substitution gives \eqref{small}.

From here through the cross term estimate we assume $E\le2$.
\begin{lemma}[One lower power]\label{lower}
Let $T_f=L_f$ on a unit input $U$ of degree $L$, or $T_f=a(f)$ on a unit input $U$ of degree $L+2k$. Set $d_U=1-\|T_A U\|^2/Y$. For a unit $(2k-2)$-form $p\perp u'$,
\begin{equation}\label{smallperp}
               \|T_p U\|^2/C_{k-1}\le2d_U+10^{-9}E.
\end{equation}
\end{lemma}
\begin{proof}
Put $\theta=10^{-13}\chi$. Lemma~\ref{one} gives the nonnegative quadratic form
$\mathcal D(f)=(1+\theta)\|f\|^2-\|T_f U\|^2/C_k$ on degree $2k$. Hence
\[
 \mathcal D(u)\le 2\mathcal D(A)+2\mathcal D(u-A)
                 \le 2d_U+2\theta+4(1+\theta)\xi .
\]
Since $u=L_g u'/(\sqrt{k}\,\rho)$ with
$\rho=\|u_k(g)\|/\|u_{k-1}(g)\|\ge\sqrt{1-1.25\cdot10^{-10}E}$, even-degree commutation and Lemma~\ref{one} applied to $T_g$ show that
\[
 \frac{\|T_{u'}U\|^2}{C_{k-1}}
   \ge \frac{1-1.25\cdot10^{-10}E}{1+\theta}\frac{\|T_u U\|^2}{C_k}
   \ge 1-2d_U-8\cdot10^{-10}E.
\]
Apply Proposition~\ref{fan} to $u',p$ and subtract. The error in this sum of two squared norms is at most $1.5\cdot10^{-10}\chi$.
\end{proof}

For $t>0$ write $R=\sum_q R_q$ according to the even singleton counts $2\le q\le2k$. In increasing orbital order,
\[
              R_q=\sum_{|J|=q} e_J\wedge p_J,\qquad d=k-q/2,
\]
where $J$ uses distinct sites and $p_J$ is a paired form of $d$ pairs avoiding those sites. Thus $\sum_{|J|=q}\|p_J\|^2=\|R_q\|^2\le1$ and \eqref{tangent} gives $p_J\perp u'$ for $q=2$.

\head{The representation of singleton transitions.}
On a torus with one coordinate $z_i$ for each pair, use Haar probability measure. As in \cite{Nie}, move the full pairs of each basis determinant to the front and send
\[
                       E_S\wedge e_D\ \longmapsto\ z^S e_D .
\]
Here $D$ lists the singletons. This is an isometry into square-integrable functions with values in the exterior algebra on the orbitals. Admissibility means that the monomial is squarefree and that the singleton labels are at distinct sites disjoint from its support. Denote the transformed input by $X_\ell(z)$, and the scalar polynomial of a paired form by $p(z)$.

The two possible actions of an orbital before projection onto the admissible terms are
\[
 L_{e_i}+z_i a(e_{\bar i}),\qquad L_{e_{\bar i}}-z_i a(e_i)
\]
on a pair in the order $i,\bar i$. Use creation alone on the last unpaired orbital. On an empty site only the creation term survives. On a singleton its partner closes the pair with the indicated sign, while creation on a full pair gives an inadmissible term. Passing earlier singletons supplies the ordinary exterior signs. When each of the added orbitals uses a distinct site avoiding the sites of $p_J$, subsequent operations cannot repair inadmissibility. Thus taking the product of these actions for $J$ and multiplying by $p_J(z)$ gives the right matrix element against each admissible target.

\begin{lemma}[Repetitions of pair sites]\label{repeated}
For a paired $p$ with $d\le k$ pairs put
\[
       B_\ell(p)=\int |p(z)|^2\|X_\ell(z)\|^2\dd z .
\]
Then
\begin{align}
 B_\ell(p)&\le 2 C_d\|p\|^2\|X_\ell\|^2,\\
 B_\ell(p)-\|p\wedge X_\ell\|^2
       &\le (3 k^2/P)C_d\|p\|^2\|X_\ell\|^2 .
\end{align}
\end{lemma}
\begin{proof}
Fix a singleton label $D$ and write $X[D]$ for the corresponding component. In any output of polynomial multiplication let $E$ be the set of sites used twice and $G$ the sites of the output meeting the singleton label. A site in $E$ was used by both factors, and one in $G$ by $p$ alone. The two sets are disjoint and determined by the output. Write $h=|E|+|G|$.

Remove the prescribed factors at $E,G$ from $p$ and those at $E$ from $X[D]$, restricting both to the remaining sites outside the singleton label. Only products with disjoint remaining supports contribute to this pattern. Their sum is the ordinary paired product. The two input sizes are $d-h$ and $a-v-|E|$, where $\ell=\ep+2v$. The output has $b'+k-d+h$ vacant sites, with $b'\le b$ as in Lemma~\ref{cost}. Thus its squared norm is at most
\[
        Y(d-h,a,b+k)\,
        \|p_{E,G}\|^2\|X[D]\|^2 ,
\]
where $p_{E,G}$ denotes the restricted and stripped form. For this fixed label and $h$, each monomial of $p$ can occur for at most $\binom dh$ choices, since $E\cup G$ determines $G$ by intersection with the blocked sites. Different output patterns are orthogonal by Parseval. The admissible product is exactly $h=0$.

The product formula bounds $Y(d-h,a,b+k)$ by
$(1+10^{-15}) C_{d-h}$ since the factors are at most $P+2k$.
Also $C_{d-h}/C_d\le(k/P)^h$. Summing over the patterns with $h\ge1$ costs at most
$(1+10^{-15})((1+k/P)^d-1)C_d\le (3k^2/P) C_d$.
Including $h=0$ and summing over labels proves both claims.
\end{proof}

\begin{lemma}[The cost of $q$ new singletons]\label{transition}
Write $m_*=\max(\ell,\ell')$, $B_{\ell,q}=\sum_{|J|=q}B_\ell(p_J)$. The matrix element $\langle Z_{\ell'},R_q\wedge X_\ell\rangle$ vanishes unless $|\ell'-\ell|\le q$ and $\ell+\ell'\ge q$. In the remaining cases
\begin{equation}\label{trans}
 |\langle Z_{\ell'},R_q\wedge X_\ell\rangle|
 \le \left(\frac{8\mathrm e\,m_*}{q}\right)^{q/4}
                         \|Z_{\ell'}\|\sqrt{B_{\ell,q}} .
\end{equation}
\end{lemma}
\begin{proof}
If there are $r$ creations and $s$ contractions then $r+s=q$, $\ell+r-s=\ell'$, and $s\le\ell$. These conditions give the two restrictions and determine $r,s$. For exterior vectors $x,y$ of degrees $\ell,\ell'$, the matrix with entries $\langle y,L_{e_I}a_J x\rangle$ for $|I|=r$, $|J|=s$ is a cross Gram matrix. Its squared Hilbert--Schmidt norm is
$\Tr(FG)$ for $F=\sum_I Q_{a_I y}$ and $G=\sum_J Q_{a_J x}$. For unit vectors the Hilbert--Schmidt norms of $F,G$ equal those of the densities of orders $r,s$ by transposing the two coefficient matrices. Cauchy--Schwarz and Lemma~\ref{purity} bound the norm of the cross Gram matrix by
\[
     (\mathrm e m_*/r)^{r/4}(\mathrm e m_*/s)^{s/4}
             \le (2\mathrm e m_*/q)^{q/4},
\]
with zero exponents giving the factor one.

At each torus point, expand the actions for the $q$ sites and move creations to the left. The resulting two lists determine the original set, since each contracted orbital must be replaced by its partner. The squared norm of the coefficients is at most $2^q\sum_{|J|=q}|p_J(z)|^2$. Apply the cross Gram estimate and Cauchy--Schwarz in $z$.
\end{proof}

\section{A quantitative deficit at even order}

\begin{proposition}\label{cross}
For $E\le2$, the normalized contribution of the unpaired form satisfies
\begin{equation}\label{crossbound}
            |\langle Z,R\wedge X\rangle|/\sqrt Y
                    \le 0.55\sqrt{\delta E} .
\end{equation}
\end{proposition}
\begin{proof}
We may take $t>0$. All bounds below include division by $\sqrt Y$ unless stated otherwise.

\head{Labels with many singletons.}
Put $U=P/(32k)$. If either count exceeds $U$, the other is at least $U-2k\ge P/(64k)$ by Lemma~\ref{transition}. Retain first the targets above $U$ with all possible sources, then the sources above $U$ with targets at most $U$. These are two rectangular compressions of the whole operator $L_R$, each with both projections supported at counts at least $P/(64k)$. By \eqref{labels} each projected vector has squared norm at most $9216\delta$. Lemma~\ref{one} bounds the whole normalized operator norm by $1.01$. The total contribution is at most $20000\delta$.

\head{At most $U$ singletons and $q\ge4$.}
Put $\omega_\ell=k\ell/P$ for $\ell\le U$. Lemmas~\ref{repeated} and \ref{transition} give a bound for each entry of
\[
        2\left(\frac{22}{q}\max(\omega_\ell,\omega_{\ell'})\right)^{q/4}
                         \|X_\ell\|\|Z_{\ell'}\|
\]
since $C_d/C_k\le(k/P)^{q/2}$. When both counts exceed $\ep$ their ratio is at most $q+1$. Extracting one power of the maximum and using $\omega_\ell,\omega_{\ell'}\le1/32$ bounds the coefficient of the two norms by
\[
 b_q\sqrt{\omega_\ell\omega_{\ell'}},\qquad
 b_q=\frac{44}{q}\left(\frac{22}{32q}\right)^{q/4-1}\sqrt{q+1}.
\]
When just one count is $\ep$, replace its weight inside the square root by $k/P$. Indeed the other count is at most $q+1$. Both counts cannot be $\ep$ in this case.

For each difference $\ell'-\ell$, Cauchy--Schwarz and \eqref{labels} bound the sum of the weighted norm products with both counts above $\ep$ by $72\delta$. If one is $\ep$, the corresponding bound in either direction is $\sqrt{144\delta\,k/P}$. There are at most $2q+1$ differences, and
\[
       \sum_{\substack{q\ge4\\q\ {\rm even}}}(2q+1)b_q<460 .
\]
Indeed for $q=4+2j$ the summand is at most
$100(\sqrt5+j/\sqrt5)(0.425)^j$, using $22/(32q)\le0.18$. The sum of these terms is less than $460$. We have thus bounded this part by
$460(72\delta+24\sqrt{\delta k/P})$.

\head{Two new orbitals with extra singletons at the output.}
For $q=2$, by Lemmas~\ref{repeated} and \ref{lower} and the orthogonality in \eqref{tangent},
\begin{equation}\label{smallB}
 \sum_\ell B_{\ell,2}\le 2\cdot10^{-9}E C_{k-1}.
\end{equation}
Indeed $p_J$ preserves labels, $d_X\le2\delta$, and
$4\delta+10^{-9}E+3k^2/P\le2\cdot10^{-9}E$.
For $\ell'>\ep$ one has $m_*\le2\ell'$. By \eqref{trans}, using $C_{k-1}/Y\le k/P$, the sum for each of the three possible differences is bounded by
\[
        \sqrt{8\mathrm e}\,\sqrt{144\delta}
                           \sqrt{2\cdot10^{-9}E} .
\]
Here we used $\omega_{\ell'}\le1$ on the retained labels. The total is at most $0.008\sqrt{\delta E}$.

\head{Extra singletons at the input only.}
For $q=2$, $\ell'=\ep$, $\ell>\ep$ we have $\ell=\ep+2$, and the two new orbitals complete two pairs. Move $p_J$ to the target side. Cauchy--Schwarz bounds this part before normalization by
\[
   \left(\sum_{|J|=2}\|a(p_J)Z_\ep\|^2\right)^{1/2}
   \left(\sum_{|J|=2}\|\Pi_\ep L_{e_J}X_{\ep+2}\|^2\right)^{1/2},
\]
where $\Pi_\ep$ selects the indicated count. The first squared factor is at most $2\cdot10^{-9}E C_{k-1}$ by Lemma~\ref{lower} on $Z$ and preservation of labels. The second is at most $3\|X_{\ep+2}\|^2$ since each input determinant has at most three choices and each fixed $J$ preserves orthogonality on the surviving determinants. After normalization, \eqref{labels} gives less than $0.001\sqrt{\delta E}$ as an upper bound when $\delta>0$.

\head{Exchange at the minimum count.}
It remains to take $\ell=\ell'=\ep=1$ and $q=2$. A transition from singleton $i$ to singleton $j$ requires different sites and $J=\{\bar i,j\}$, with $\bar i$ the partner of $i$. The target must be full at the site of $i$. Each $J$ arises in at most two orientations. Use Lemma~\ref{exchange} and for $w_i>0$ write $U_i=X[i]/\sqrt{w_i}$, $d_i'=1-\|TU_i\|^2$. We have $\sum_i w_i d_i'\le2\delta$. Applying $p_J$ first, then using the norm-one orbital multiplications, bounds the contribution by
\[
 \sqrt{\frac{k}{P}}\sum_{i,j}
       \|p_{\{\bar i,j\}}\|\sqrt{w_i}
       \sqrt{2d_i'+10^{-9}E}\,\|D_i Z[j]\|.
\]
By Cauchy--Schwarz, its square is at most
\[
 \frac{2k}{P}\sum_i w_i (2d_i'+10^{-9}E)b_i
 \le \left(8k/P+ 2\cdot1200\cdot10^{-9}E\right)\delta
 \le 3\cdot10^{-6}\delta E .
\]
All terms vanish for $\delta=0$. Otherwise, in units of $\sqrt{\delta E}$, \eqref{small} and $k/P\le E/(5\cdot10^{22})$ bound the sum by
\[
  (20000+460\cdot72)10^{-5}+
   \frac{460\cdot24}{\sqrt{5\cdot10^{22}}}
          +0.008+0.001+\sqrt{3\cdot10^{-6}}<0.55.
\]
This proves \eqref{crossbound}.
\end{proof}

\begin{theorem}[Deficit in a critical basis]\label{evenstability}
Let $K=2k$, $k\ge2$, $L\le B$ and assume \eqref{range}. For every unit triple as in \eqref{defDelta} choose a critical pair and any skew normal basis as in Section~7. Define $E$ by \eqref{E} and $t,\delta$ as in Section~9. If $E\le2$ then
\begin{equation}\label{evendef}
  \Delta\ge \big(\tfrac12-0.28\sqrt E\big)t^2+
                   \big(1-0.28\sqrt E\big)\delta .
\end{equation}
For all triples one has
\[
        \Delta\ge\frac{t^2+\delta}{3\cdot10^{11}k(1+\log k)} .
\]
\end{theorem}
\begin{proof}
When $E\le2$, Proposition~\ref{cross} yields
\[
  \Delta\ge 1-\alpha+\alpha\delta-0.55t\sqrt{\delta E}.
\]
Use $1-\alpha\ge t^2/2$, $\alpha\ge1-1.25\cdot10^{-10}E$ and $2t\sqrt\delta\le t^2+\delta$. Both coefficients in \eqref{evendef} exceed $0.1$. When $E>2$, the bound $\chi\le1$ gives $\Delta>1/(10^{11}k(1+\log k))$, and $t^2+\delta\le3$.
\end{proof}

For fixed $k$, \eqref{evendef} recovers Theorem~8.2 of \cite{Nie} with an error of order $O_k(\sqrt{\Delta_+}+P^{-1/4})$. The scale $N(1-N/M)/2$ used there differs from $P$ by at most $k+1$ by the derivative bound following \eqref{yprod}. More generally, $t^2\le (2+o(1))\Delta$ whenever $k^3/P$ and $k(1+\log k)\Delta$ tend to zero.

For $k\ge2$ choose a maximizing pair and take $Z$ to be its normalized product. The lower example gives $\Delta\le0$. The theorem forces $\Delta=t=\delta=0$, so $f$ is paired. For $k=1$ every two-form is paired in a skew normal basis and Lemma~\ref{cost} gives the same sharp bound. Complementation handles $L>B$. This proves the even value.

\section{An occupied orbital at odd order}

Take $K=2k+1$ and write $\epsilon_0=2\cdot10^{-10}\chi$. The following argument uses the full strength of the partial sum estimate with $H_0=4k$.

\begin{lemma}\label{oddjoint}
Let $e$ be a unit $(2k+1)$-form, and $U$ a unit vector of degree within $10k$ of $L$, on $M$ or $M-1$ orbitals. For $T=L$ or $a$ one has
\begin{equation}\label{odd1}
       \|T_e U\|^2\le(\|\gamma_e^{(1)}\|+\epsilon_0) C_k .
\end{equation}
If $b_0$ is a unit $2k$-form with $b_0\perp a(w)e$ for every orbital $w$, then
\begin{equation}\label{odd2}
       \|T_{b_0} U\|^2+\|T_e U\|^2\le (1+\epsilon_0)C_k .
\end{equation}
\end{lemma}
\begin{proof}
The odd anticommutator of $a(e)$ and $L_e$ bounds either squared norm by
\[
       \sum_i\|a(a_i e)U\|^2 + 10^{-15}\chi C_k .
\]
Indeed the first summand is the contribution of one removed index. At $d=2s+1\ge3$ removed indices the positive term is the trace of $\gamma_e^{(2k-2s)}$ against $\gamma_U^{(2k-2s)}$. The former matrix has trace $\binom{2k+1}{2s+1}$ and norm at most $(\mathrm e(2k+1)/(2s+1))^{s+1/2}$ by Lemma~\ref{purity} and the complementary spectra. Both the norm and the trace divided by $4k$ are at most $(3k)^{2s}$. Thus \eqref{tracecap} and Proposition~\ref{fan}, with the scalar case when $s=k$, bound the sum of these terms divided by $C_k$ by
\[
                 2\sum_{s\ge1}(9 k^3/P)^s<10^{-15}\chi.
\]

By \eqref{density} the first sum is the expectation of the positive weight $\gamma_e^{(2k)}$ against $\gamma_U^{(2k)}$. It has norm $\mu=\|\gamma_e^{(1)}\|\le1$ and trace $2k+1$. The upper bound one follows by separating determinants containing a fixed orbital. With $Q_{b_0}$ added, the norm of the weight is at most one because $b_0$ belongs to the kernel of the original weight. Since $2k+2\le H_0$, \eqref{weightbound} now proves both estimates for annihilation. For $T=L$ the even term in \eqref{odd2} differs from its annihilation version by at most $10^{-15}\chi C_k$ by \eqref{smallcomm}. The same estimates follow.
\end{proof}

For fixed $k$ this also gives the joint estimate of \cite[Lemma 4.2]{Nie} for arbitrary input degree $R$ on $M'$ orbitals. Indeed, if $P_R=R(M'-R)/(2M')$ tends to infinity, use $L=R$ and $B=M'-R-2k-1$. Then $P=P_R+O_k(1)$ and $\chi=O_k(P_R^{-1/2})$. Thus the right-hand side of \eqref{odd2} becomes $P_R^k/k!+O_k((1+P_R)^{k-1/2})$. For bounded $P_R$, one of $R,M'-R$ is bounded. Complementation and the determinant expansion bound the squared norm of either operation of degree $d$ by $\binom{d+\min(R,M'-R)}d$. The same order estimate follows after enlarging the constant for bounded sectors. The estimate \eqref{odd1} similarly recovers the almost occupied orbital bound of \cite[Lemma 4.1]{Nie}.

\begin{theorem}[Cost of a missing orbital]\label{oddstability}
Under \eqref{range} let $f,X$ be arbitrary unit inputs and $v$ any unit orbital of greatest occupation in $f$. Write
\[
           t^2=1-\|a(v)f\|^2,\qquad u^2=\|a(v)X\|^2 .
\]
Then
\begin{equation}\label{oddgap}
        \|f\wedge X\|^2\le Y(k,a,b)\big(1-10^{-3}(t^2+u^2)\big).
\end{equation}
\end{theorem}
\begin{proof}
Write $Y=Y(k,a,b)$ and $F=\|f\wedge X\|^2/Y$. If $F\le .998$, the bound follows from $t^2+u^2\le2$. Otherwise \eqref{odd1} and $Y\ge C_k$ give $t^2<.0021$. On $v^\perp$ write
\[
 f=\alpha\,v\wedge b_0+t e,\qquad X=\beta y+u\,v\wedge z,
 \qquad \alpha^2=1-t^2,\quad \beta^2=1-u^2,
\]
taking nonnegative coefficients and unit factors when present. The even bound on $v^\perp$ has the same $L,B$ and hence the same $Y$. If $t=0$ it gives $F\le1-u^2$. Take $t>0$. Since $v$ is an eigenvector of $\gamma_f^{(1)}$, the equality $\langle a(v)f,a(w)f\rangle=0$ for $w\perp v$ gives $b_0\perp a(w)e$.

By \eqref{odd1} on $X$ we have $\|e\wedge X\|^2\le (1+\epsilon_0)Y$. The triangle inequality gives
\[
          \frac{\alpha\beta\|b_0\wedge y\|}{\sqrt Y}
              \ge\sqrt F-t\sqrt{1+\epsilon_0}>.95.
\]
Thus $\beta>0$, $u^2<.1$ and $\|b_0\wedge y\|^2>.9025Y$. Set $x=b_0\wedge y/\|b_0\wedge y\|$. Since $\|a(b_0)x\|\ge\|b_0\wedge y\|$, applying \eqref{odd2} on $y$ and $x$ yields
\[
              \|e\wedge y\|^2,\ \|a(e)x\|^2\le .1Y .
\]
Also $\|e\wedge z\|^2\le(1+\epsilon_0)Y$ if $u>0$. Expand the orthogonal parts
\[
 f\wedge X=t\beta\,e\wedge y+
            v\wedge(\alpha\beta\, b_0\wedge y-tu\,e\wedge z).
\]
Using $|\langle b_0\wedge y,e\wedge z\rangle|
\le\sqrt Y\,\|a(e)x\|$ gives
\begin{align*}
 F&\le (1-t^2)(1-u^2)+.1t^2+
             (1+\epsilon_0)t^2u^2+2tu\sqrt{.1}\\
   &\le 1-.37(t^2+u^2),
\end{align*}
since $u^2<.1$ and $2tu\le t^2+u^2$. This proves \eqref{oddgap}.
\end{proof}

In particular every maximizing pair has $t=u=0$. Removing $v$ gives exactly the even problem on $v^\perp$, so the odd value equals $Y(k,a,b)$. This also gives Proposition~4.3 of \cite{Nie} with an explicit loss in the range \eqref{range}.

\section{Equality cases}\label{eqcases}

\begin{proof}[Proof of the classification in Theorem~\ref{main}]
For even $K$ and $L\le B$, $f$ is paired by Theorem~\ref{evenstability} or the two-form normal basis. The estimate on the blocks in Lemma~\ref{cost} shows that each contributing label must have $\ell=\ep$, $b'=b$ and $\|f_{\rm act}\|=1$. Here the monotonicities are strict since $k,a,b>0$. Lemma~\ref{subset} forces $f=F_k$ on the $m=k+a+b$ active sites of that label after choosing the pair phases, and the input there is a multiple of $F_a$ with its prescribed singleton.

For $\ep=0$ there is just the empty label. For $\ep=1,\eta=0$, the equality $b'=b$ forces the singleton to be the last unpaired orbital. For $\ep=\eta=1$ one paired site is blocked. Any other contributing label must block exactly this site since every active site occurs in $f$ with positive weight. Its two orientations can superpose, but the ratios of the pair phases are fixed by $f$ as in Lemma~\ref{subset}. Thus the superposition gives one unit orbital at the blocked site. This proves the stated classification for $L\le B$. For $L>B$ complement the input and output, using $F_j\mapsto F_{m-j}$ on the paired space and exchanging the extra orbitals. For odd $K$ use Theorem~\ref{oddstability} and reinsert $v$.

If $Z$ maximizes the pure-state eigenvalue, choose a unit top eigenvector $f$ of its density and take $X=a(f)Z/\sqrt Y$. Equality in Cauchy--Schwarz makes $Z$ the normalized product already classified. The examples counted after Theorem~\ref{main} prove the converse.
\end{proof}

\begin{corollary}\label{mixed}
With $U$ the span of the $m$ pairs and $W$ its orthogonal complement after removing $v$ if present, a mixed state attains the maximum exactly when, for some such basis, its support is contained in
\[
                  v\wedge F_{k+a}\wedge\bigwedge^\ep W .
\]
A maximizing $N$-particle state can have rank two only if $\ep=\eta=1$. In that case every density matrix on the indicated two-dimensional space attains the maximum.
\end{corollary}
\begin{proof}
With a top eigenvector $f$ of its $K$-particle density fixed, the positive operator $Y\id-L_f a(f)$ has expectation zero. Every support vector must therefore maximize for this same $f$. The one-particle occupations of $f$ on $v$ if present, $U$ and $W$ are $1,k/m,0$ respectively, as two distinct full-pair products cannot differ in a single orbital. Thus these subspaces are fixed by $f$. After stripping $v$, the line of the uniform pair function is also determined by $F_k$. Its two-particle density on the full-pair span has diagonal $k/m$ and constant off-diagonal $k(m-k)/(m(m-1))$. On the remaining two-forms it is scalar with value $k(k-1)/(m(m-1))$, because removing two singletons leaves their partners as a label. Counting the products gives these entries and zero cross terms. Hence the top eigenvalue $k(m-k+1)/m$ is simple with eigenvector proportional to $\sum_i E_i$. Its powers determine $F_{k+a}$ up to phase. Theorem~\ref{main} now gives the support assertion. Every vector in that support realizes the bound with the same $f$, proving sufficiency.
\end{proof}

\section{Fourteen particles in arbitrary even dimension}\label{fourteen}

We now prove a finite-particle result independent of \eqref{range}. For an even number of orbitals the sharp values were known at all cuts through twelve particles and at every particle number through 22 orbitals \cite{Kuprel}. At fourteen particles the two odd cases singled out in \cite{B26} have degrees $(9,5,10)$ and $(7,7,10)$ in dimension 24. The argument below treats the number of holes as a variable.

\begin{theorem}\label{fourteentheorem}
Let $N=14$ and $M=2m\ge14$. At every cut $1\le K\le14$ the maximum eigenvalue in the trace-$\binom{14}{K}$ convention is
\[
   \binom{7-\tau}k\binom{m-7+k}k\bigg/\binom{m-\tau}k ,
   \qquad K=2k+\tau,\quad k\ge0,\quad \tau\in\{0,1\}.
\]
The split $(1,13)$ uses $k=0$. The sharp bounds at cuts five and seven are respectively
\[
 \frac{15(m-6)(m-5)}{(m-2)(m-1)},\qquad
 \frac{20(m-6)(m-5)(m-4)}{(m-3)(m-2)(m-1)} .
\]
Yang's states attain these bounds. We make no uniqueness assertion in this range.
\end{theorem}

We use the three-color method of Kuprel \cite{Kuprel}, including the complement substitution and the two mixing identities. We combine both lists of nonnegative moments at a stationary pair in a single polynomial identity. The proof uses two integer certificates. To explain the dependence on dimension, consider a matrix coefficient in which one color has been complemented. Increasing $M$ by two adds two indices of that color. We put both into the first symmetric power of a test tensor. When all but two indices of that color already lie in this power, the normalized pairing is at most quadratic in $M$. This allows a short polynomial identity to cover arbitrarily large dimensions. For the $(9,5)$ split the larger form is repeated, and we use the vanishing of a contraction at a maximizer. This removes fifteen of the 115 independent real table coefficients.

\subsection{Stationarity in the fixed cut}\label{fixedcut}
Put $(p,q)=(9,5)$ or $(7,7)$ and write
\[
 M=24+2t,\quad t\in\mathbb Z_{\ge0},\qquad z=t/6,\qquad
 a=(p-1)/2,\quad b=(q-1)/2 .
\]
Choose unit forms $x,y$ of degrees $p,q$ that maximize $F=\|x\wedge y\|^2$ in this dimension. Write $Y(a,b,5+t)=U(z)/V(z)$, where
\[
 U(z)=\binom{a+b}b\prod_{j=1}^b(5+j+6z),\qquad
 V(z)=\prod_{j=1}^b(5+a+j+6z).
\]

Use three orthogonal copies of the one-particle space, labeled $0,1,2$. Write $\Psi=x_0\wedge x_1\wedge y_2$ and, for a complex matrix $D$ of size three, set
\[
 P(D)=\langle\Psi,\bigwedge(D\otimes\id)\Psi\rangle.
\]
Its monomials $D^A=\prod D_{ij}^{A_{ij}}$ have nonnegative integer exponent tables $A$ whose row and column sums are both $(p,p,q)$. Indexing the wedge basis by color first and orbital second makes the exchange of the two $x$ factors have sign $(-1)^p=-1$. Thus exchanging rows 0 and 1 of $A$, or columns 0 and 1, negates the coefficient. Transposition conjugates it.

For $i=1,2$, let $D_i(s)$ act by
$\left(\begin{smallmatrix}1&1\\-s&1\end{smallmatrix}\right)$ on colors $0,i$ in this order, and by the identity on the remaining color. Let $J$ act by the all-ones matrix on colors $1,2$ and fix color 0. Define
\[
 g_{i,j}=[s^j]P(D_i(s)),\qquad
 h_{i,j}=[s^j]P(D_i(s)J).
\]
For the two index sets
\[
 \mathcal I_1=\{0,\ldots,\lfloor p/2\rfloor\},
 \qquad \mathcal I_2=\{1,\ldots,q\}
\]
we have
\begin{equation}\label{stationlist}
        g_{1,0}=1,\quad g_{i,j}\ge0,\qquad h_{i,j}=F g_{i,j}.
\end{equation}
Indeed, writing $w_1=x,w_2=y$, the coefficient $g_{i,j}$ is
$\Tr(\gamma_x^{(j)}\gamma_{w_i}^{(j)})$. Exactly $j$ particles must switch in both directions. Their exchange has sign $(-1)^{j^2}$, cancelling $(-1)^j$, and summing the two signed cut matrices gives the trace as in \eqref{rotation}. For the last equality, with $L(u\otimes v)=u\wedge v$ in degrees $p,q$, the compression of $\bigwedge(J\otimes\id)$ to these two degrees is $L^*L$. This follows by factoring the all-ones block as the column $(1,1)^t$ times its transpose. After the merge the spectator color $3-i$ keeps its degree, so the other merged color also has its original degree. Contracting the spectator against its original vector in $L^*L(x\otimes y)$ returns $Fw_i$ by the maximizing eigenvector equation with that spectator fixed. This proves \eqref{stationlist}. All these equations concern the maximum at the chosen cut.

\subsection{Positive tests after complementation}

Write $P_{-1}=P$ and let $P_c$ for $c=0,2$ be obtained by replacing the form in color $c$ by its conjugate Hodge complement. Order the complemented color last in both matrices for the following formula. On the slice where its diagonal entry is one,
\begin{equation}\label{colorcross}
 P_c\begin{pmatrix}A&b\\d&1\end{pmatrix}
       =P\begin{pmatrix}A-bd&b\\-d&1\end{pmatrix}.
\end{equation}
The row and column sums for $P_c$ recover the omitted exponent, so the slice determines all coefficients.

Here are the signs in \eqref{colorcross}. In orbital-first order the matrix element is the product of the occupied minors at each orbital. Let $C,C'$ be the input and output sets in the last color before complementation. In the new polynomial these are replaced by $(C')^c,C^c$ respectively, accounting for conjugation. At an orbital with last-color bits $(i,j)$ in the original input and output, the minor on the right equals the new minor on the left times $-1$ if $(i,j)=(0,1)$, and with sign $+1$ in the three other cases. For $(0,0)$ this is the Schur complement, for $(1,1)$ it is elimination of the last entry, and in the two rectangular cases the added multiple of the final row or column leaves the minor unchanged. Thus the local signs multiply to $(-1)^{|C'\setminus C|}$.

To pass between the two orders, write $n_l,n'_l$ for the numbers of particles of the other colors at orbital $l$. Nonzero minors require $n_l+C_l=n'_l+C'_l$ in indicator notation. The change in the shuffle exponent at $l>j$ is $(n_l+n'_l)(1+C_j+C'_j)$ modulo two. The two Hodge signs add $\sum_{l>j}(C_l+C'_l)$ modulo two, since the two sets have equal size. The total change is therefore $\binom{|C\triangle C'|}2$ modulo two. This cancels the local sign.

For polynomials of equal degree define the bilinear Fischer pairing
\[
   [P,R]=\sum_A A!\,[D^A]P\,[D^A]R,\qquad
   A!=\prod_{i,j} A_{ij}! .
\]
If $P(D)=\langle u,D^{\otimes n}u\rangle$ and $R(D)=\langle v,D^{\otimes n}v\rangle$, then
\[
   [P,R]=\sum_{\sigma\in S_n}\left|\sum_\alpha u_\alpha v_{\sigma\alpha}\right|^2\ge0,
\]
where $\alpha$ runs over words in three letters. The factorial in the pairing counts the permutations identifying both words of one matrix entry with the two words of the other. This applies also to $P_c$ by antisymmetrizing in tensor space and resolving the identity on the orbital indices. Hence if $R_{ij}$ is a matrix of coefficients between a list of test vectors in a tensor power, the real matrix $\big(\Rea[P_c,R_{ij}]\big)_{ij}$ is positive semidefinite.

For a triple $A$ of nonnegative integers set $A!=\prod_i A_i!$ and $|A|=\sum_i A_i$. For $|A|=|A'|$ write
\[
 S_{A,A'}(D)=
  \sum_{\substack{B\mathbf{1}=A\\ B^t\mathbf{1}=A'}}
   \frac{A!A'!}{B!}D^B .
\]
These are the matrix coefficients between sums of all words of the indicated occupancies, with the sum for $A$ scaled by $A!/\sqrt{|A|!}$. Let $D^\#_{ij}=(-1)^{i+j}\det D_{\hat i,\hat j}$. As $D^\#$ and $\det D$ are exterior powers in signed bases, the following products are again matrices of tensor coefficients. A sector in a certificate specifies $c$, the four degrees $u,v,w,h$ at $t=0$, and rows $r=(A,B,C)$ with respective sums $u,v,w$. The coordinate condition is
\[
        A_i+B_i+w-C_i+h=m_i\qquad(0\le i\le2),
\]
where $m=(p,p,q)$ with $m_c$ changed to $24-m_c$ when $c\ge0$. For $c\ge0$ put $\widehat A=A+2t\,e_c$, $l_r=\widehat A_c!$, and require $m_c-A_c\le2$. For $c=-1$ set $\widehat A=A$, $l_r=1$. The real matrix used in this sector is
\begin{align}
 B_{r,r'}^{\rm test}&=
 \frac{\Rea[P_c,R_{r,r'}]}{l_rl_{r'}}, \label{fischertest}\\
 R_{r,r'}&=S_{\widehat A,\widehat A'}(D)\,S_{B,B'}(D)\,
     S_{C,C'}(D^\#)\det(D)^h .\nonumber
\end{align}
In particular $B^{\rm test}$ is positive semidefinite at each allowed dimension.

\subsection{Polynomial certificates}\label{finiteverify}

We view each matrix \eqref{fischertest} as a linear functional of the real parts of the original table coefficients of $P$. We explain why the coefficient of each such variable is a polynomial of degree at most two in $z$. When $c=-1$ there is no dimension dependence. For $c=0,2$, first set every diagonal entry of the matrix variable to one. The map \eqref{colorcross} expresses all coefficients of $P_c$ through those of $P$ with no dependence on $t$. With these entries set to one, a monomial is uniquely indexed by its six off-diagonal exponents since all margins are prescribed.

Fix the off-diagonal exponents in each factor. Let $N$ and $B_0$ be the exponent tables at $t=0$ for the product and its first symmetric power, respectively. We allow the entry $(B_0)_{cc}$ to be negative when the term first appears at a larger $t$. Only the two entries $(c,c)$ increase, each by $2t=12z$. Put $\ell=N_{cc}-(B_0)_{cc}$, the contribution of the other powers at $(c,c)$. It satisfies $0\le\ell\le m_c-A_c\le2$. The row normalizations in \eqref{fischertest} cancel the two growing factorials in the numerator of the first symmetric coefficient. The only remaining dependence on $t$ is therefore
\[
       \frac{(N_{cc}+12z)!}{((B_0)_{cc}+12z)!}
                  =\prod_{\nu=0}^{\ell-1}(N_{cc}+12z-\nu).
\]
Here $N_{cc}\ge m_c-\sum_{i\ne c}m_i=24-2p-q\ge1$. The product, which defines the ratio when the denominator factorial is undefined, equals zero if $(B_0)_{cc}+12z<0$ at an admissible argument. In that case there is no such term in the first symmetric power. This proves the polynomial assertion including the endpoint.

For $q=5$ we use one further relation. The top equation
$L_y^*L_yx=Fx$ and $(L_y^*)^2=0$ imply $L_y^*x=0$ since $F>0$. Consequently an exponent table with $A_{i2}=q$ or $A_{2i}=q$ for $i=0,1$ has zero coefficient. Indeed if all particles of $y$ go to one output color carrying $x$, place the $y$ block first within that color. For each fixed assignment of the other two input blocks the resulting factor is, up to sign, $\langle x,y\wedge\xi\rangle=\langle L_y^*x,\xi\rangle=0$. Transposition gives the other case.

Concatenate the two lists in \eqref{stationlist} in increasing order of $j$, starting with $\mathcal I_1$. Denote them by $(g_i)$ and $(h_i)$ with $i$ now starting at zero. The identity in the two files \texttt{finite-5.json} and \texttt{finite-7.json} has the form
\begin{equation}\label{certid}
 \sum_{k,i} b_{ki}z^k\big(U(z)g_i-V(z)h_i\big)
   =\sum_{s,k}\frac{z^k}{d_s}
      \Tr\!\left(H_{sk}\,Q_{sk}(z)^t B_s^{\rm test} Q_{sk}(z)\right).
\end{equation}
Every listed $b_{ki}$ and $d_s$ is a positive integer and $b_{00}>0$. All $H_{sk}$ are positive definite integer matrices. Each column of $Q_{sk}$ is a polynomial linear combination of the test vectors of sector $s$.

\begin{center}
\begin{tabular}{rrrrrr}
\hline
$(p,q)$ & Sectors & Blocks & Weights & Degree on left & Orbits\\
\hline
(9,5) & 119 & 238 & 36 & 5 & 100\\
(7,7) & 82 & 341 & 22 & 4 & 123\\
\hline
\end{tabular}
\end{center}

Here an orbit is a class of signed table coefficients remaining after the row and column exchanges, transposition and the zero relations above. The integer verification is part of the proof. All indices in the files start at zero. We describe its entire comparison so that the data may be checked without repeating the search.

Each file records the nonzero $b_{ki}$ in \texttt{weights}, followed by sectors. For each sector, \texttt{rows} gives the triples $(A,B,C)$ at $t=0$ and \texttt{divide} gives $d_s$. A column is a list of its monomials, each given by exponent, row index and coefficient. The variable is \texttt{column\_scale} times $z$, equal to $z$ for $(9,5)$ and $6z$ for $(7,7)$. For a block, the first two fields give $k$ and the selected column indices. The last field stores the lower triangle of $H_{sk}$ row by row. Multiply the first list by \texttt{common} and replace the listed zero positions by the entries in the second list.

The checker \texttt{verify\_finite.py} performs the following operations.
\begin{enumerate}
\item Reconstruct each matrix and certify its positive definiteness by the integer Schur test below. Multiply out $z^k Q_{sk} H_{sk} Q_{sk}^t$, clearing the common denominator of the sectors.
\item For each resulting row pair enumerate the tables with the stated margins in the three symmetric powers. Expand the cofactor entries and determinants as signed minors. Multiply by the Fischer factorials, retaining the product of at most two linear factors displayed above. Row pairs related by transposition contribute twice their real part when distinct.
\item Apply \eqref{colorcross} by the binomial theorem. On the left of \eqref{certid}, for the original color index $i=1,2$ and spectator $l=3-i$, the $j$th coefficient of a table $A$ is $(-1)^j$ if $A_{i0}=j$ and the spectator is unchanged for $g_{i,j}$, or $A_{l0}=0$ for $h_{i,j}$, and is zero otherwise. This follows by substituting $D_i(s)$ or $D_i(s)J$.
\item Sum signed coefficients on each orbit. Every coefficient of every power of $z$ in the difference vanishes, including the terms above the degree of the left side.
\end{enumerate}
For the Schur test, a symmetric $n\times n$ matrix $A$ satisfies the following inequality for every $s\ge0$
\[
           2^{-s}A\succeq\lfloor 2^{-s}A\rfloor-n\id ,
\]
with entrywise floor, since a symmetric error with every entry bounded by one has norm at most $n$. The checker chooses $s=\max(0,L-160)$, where $L$ is the maximum bit length of the absolute entries of $A$. Starting from the right side, it requires a positive first entry $a$. For remaining block $B$ and off-diagonal column $u$ it continues with $B-\lfloor uu^t/a\rfloor-n\id$. By the same error bound this lies below the exact Schur complement. If all pivots are positive, the original matrix is positive definite. Every division uses the mathematical floor, including for negative entries.

For the additions in step 2 the checker packs finite coefficient lists as integers to a common radix. It verifies that twice the sum of absolute contributions bounding any position is smaller than the radix. Balanced remainders then recover each signed list exactly. No floating-point condition enters the verification.

\begin{proof}[Proof of Theorem~\ref{fourteentheorem}]
For $M\ge24$ both right sides of \eqref{certid} are nonnegative. By \eqref{stationlist} the left side is $(U(z)-F V(z))\sum b_{ki}z^k g_i$, with the second factor at least $b_{00}>0$. This proves the claimed upper bounds at cuts five and seven in this range.

For even dimensions through 22 we invoke Kuprel \cite{Kuprel}. At every even dimension the first two cuts follow from Pauli exclusion and Yang's two-particle bound. Gallardo Loya and Kuprel proved the bound at cut three \cite{GL,Kuprel}. Lemma~\ref{transfer} gives cuts four and six from three and five respectively. Its multiplier is exactly the ratio of the proposed values at those consecutive cuts. The nonzero spectra of complementary degrees give the remaining proper cuts for pure states. The full cut has maximum one. Convexity extends each bound to mixed states. The paired examples after Theorem~\ref{main} attain them.
\end{proof}

\Needspace{10\baselineskip}
\section{All reductions in 24 orbitals}\label{all24}

\begin{theorem}\label{t24}
For every even $N=2n\le24$ and $1\le K=2k+\tau\le N$, where $\tau\in\{0,1\}$, the largest possible eigenvalue on 24 orbitals in the trace-$\binom NK$ convention is
\[
        \binom{n-\tau}k\binom{12-n+k}k\bigg/\binom{12-\tau}k .
\]
Yang's states attain these bounds.
\end{theorem}

Together with Kuprel's theorem \cite{Kuprel} this gives the conjectured values for every even number of orbitals through 24 and every even particle number in that range. The proof below treats the eight odd splits left after Theorem~\ref{fourteentheorem}. It uses Kuprel's device of matching two three-color polynomials in 22 orbitals \cite{Kuprel}. Our additional comparison allows us to split two of the colors, after possibly complementing one of them, and then multiply or contract the resulting form by the third color. This gives a matrix inequality for each allocation of the total degree. The maximizing equations make the expression linear in the two coefficient tables.

\subsection{The order of comparison and the two coefficient tables}

For nonnegative degrees summing to 24 set
\[
  Y_{pqr}=Y(\lfloor p/2\rfloor,\lfloor q/2\rfloor,\lfloor r/2\rfloor),
  \qquad
  \rho_{pqr}=D(p,q,r)/Y_{pqr}.
\]
All triples of degrees have either zero or two odd entries. In the first case, if $p\ge2$, the factor of Lemma~\ref{transfer} equals $Y_{pqr}/Y_{p-1,q+1,r}$. By symmetry it therefore suffices to treat $p\le q$ both odd. A zero degree gives ratio one. The cases $p=1,3$ and $r=2$ follow from Pauli exclusion, the three-particle bound \cite{GL,Kuprel} and the two-hole bound \cite{Kuprel}, respectively. Theorem~\ref{fourteentheorem} and \cite{Kuprel} cover $p+q\le14$. The remaining triples are
\begin{equation}\label{remaining24}
\begin{array}{c|l}
p & (q,r)\\ \hline
5 &(11,8),\ (13,6),\ (15,4)\\
7 &(9,8),\ (11,6),\ (13,4)\\
9 &(9,6),\ (11,4)
\end{array}
\end{equation}

We prove these eight bounds in three stages. In the following array a pair gives the two odd degrees, and the third degree is determined by their sum.
\[
\begin{array}{c|l}
1&(7,9),\ (7,11),\ (9,9),\ (9,11)\\
2&(5,11),\ (5,13),\ (7,13)\\
3&(5,15)
\end{array}
\]
The first stage uses only the fixed-cut tests from Section~\ref{fourteen}. Each later comparison uses the current split, a split covered in an earlier stage or one of the initial cases outside \eqref{remaining24}. The checker verifies this order for every comparison.

At a given stage assume $\rho=\rho_{pqr}>1$ for the current triple. Choose unit forms $x,y$ with
$F=\|x\wedge y\|^2=D(p,q,r)$ and let $z=*(x\wedge y)/\sqrt F$. Then $x,z$ are a maximizing pair as well. Indeed the squared volume coefficient of $x\wedge y\wedge z$ is $F$, and the same maximum applies in all three orders.

Write $P^0,P^1$ for the polynomials of Section~\ref{fixedcut} on $(x,x,y)$ and $(x,x,z)$ respectively. Use the superscript $\sigma=0,1$ also on their moments, and let $q_0=q,q_1=r$. Throughout this section take real parts of all coefficients. We use the identities of \eqref{stationlist} for all $0\le j\le p$ in each list, setting impossible coefficients to zero. The proof there applies also when the third degree is even. The two polynomials have the same self moments $g_{1,j}^0=g_{1,j}^1$, and hence $h_{1,j}^0=h_{1,j}^1$.

Let $J_3$ be the matrix with all entries equal to one. Define
\[
 C_j^\sigma=[s^{p-j}]P^\sigma(J_3+sE_{00})
          =\sum_A\binom{A_{00}}{p-j}[Z^A]P^\sigma(Z).
\]
We have $C_j^\sigma=h_{2,j}^{1-\sigma}$. Indeed merging the last two colors in both arguments gives the two-color polynomial on $x$ and the normalized merged form, multiplied by $F$. The latter form is the Hodge complement of the other third input up to phase. Applying the two-color version of \eqref{colorcross} to
$\left(\begin{smallmatrix}1+s&1\\1&1\end{smallmatrix}\right)$
replaces it by
$\left(\begin{smallmatrix}s&1\\-1&1\end{smallmatrix}\right)$.
The coefficient is therefore $F g_{2,j}^{1-\sigma}$, as claimed.

We again drop the terms with a full contraction between the third input and one of the repeated inputs when the smaller form has odd degree. If that form is $a$ and the other is $b$, then $L_a^*b=0$ follows from $L_a^*L_ab=Fb$ and $(L_a^*)^2=0$. Thus the deleted tables have an entry equal to $\min(p,q_\sigma)$ at $(0,2),(1,2),(2,0)$ or $(2,1)$, and we use this deletion only if $\min(p,q_\sigma)$ is odd.

\subsection{Comparisons after a change of two colors}\label{compare24}

In $P^\sigma$ select colors $0,i$, where $i=1,2$. Leave the spectator color $3-i$ unchanged. We set $c=-1$ for the original inputs. We also allow a Hodge complement in color $c$ for $(i,c)=(1,0)$ or $(2,2)$. Write $f,g,w$ in the order of the two selected colors and the spectator, with degrees $u,t,\ell$. Reordering gives the same sign on both sides of the inner product.

For $0\le d_0\le u+t$ put $d=u+t-d_0$. Apply the matrix
$\left(\begin{smallmatrix}1&s\\1&1\end{smallmatrix}\right)$
to the two selected colors of $f\wedge g$ in separate copies of $H$ and project to degrees $(d_0,d)$. Denote the coefficient of $s^k$ by $V_k$, where
$\max(0,d_0-u)\le k\le\min(t,d_0)$. These are vectors in $\bigwedge^{d_0} H\otimes\bigwedge^d H$. Let $A$ be the real part of their Gram matrix. Let $B$ be the corresponding matrix after applying $\id\otimes T$, with one of the following choices.
\[
\begin{array}{c|c|c}
 T &\text{condition}& \text{comparison degrees }(p',q',r')\\ \hline
 L_w& d+\ell\le24&(\ell,24-d-\ell,d)\\
 L_w^*&\ell\le d\le24&(\ell,d-\ell,24-d)
\end{array}
\]
Writing $Y_{p'q'r'}/Y_{pqr}=\alpha/\beta$ in lowest terms with $\beta>0$, we obtain
\begin{equation}\label{ratio24}
                   \alpha F A-\beta B\succeq0 .
\end{equation}
Indeed $\|T\|_{\op}^2\le D(p',q',r')\le\rho Y_{p'q'r'}$, using the adjoint in the second case. Multiplication by $\beta$ gives the assertion since $\rho Y_{pqr}=F$. For the current triple the bound on $D(p',q',r')$ is equality. For a different triple an earlier stage or an initial case gives the stronger bound with $1$ in place of $\rho$.

We specify the entries in \eqref{ratio24}. For a table $S$ on the selected colors in the indicated order, put
\[
  W_{kl}(S)=[a^k b^l s^{d_0}]\,
     (1+s)^{S_{00}}(1+sb)^{S_{01}}
     (1+sa)^{S_{10}}(1+sab)^{S_{11}}.
\]
If $T=L_w$, then $B_{kl}$ is the sum over the tables of $P_c^\sigma$ of their coefficients times $W_{kl}(S)$, where $S$ is the selected two-by-two subtable. If $T=L_w^*$, retain only tables with zero spectator diagonal entry and multiply by $(-1)^\ell$. For the first formula put the degree marker $s$ on the first output color and merge the other output with the spectator. With $J(b)=\left(\begin{smallmatrix}1&b\\1&1\end{smallmatrix}\right)$, the selected block is
\[
        J(a)^t\begin{pmatrix}s&0\\0&1\end{pmatrix}J(b)
                 =\begin{pmatrix}1+s&1+sb\\1+sa&1+sab\end{pmatrix},
\]
and every entry involving the spectator is one. For the second formula replace the all-ones merge block by $\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$. All $\ell$ spectator particles must then exchange with the second color. This gives the contraction Gram matrix times $(-1)^{\ell^2}$ by the two-copy expansion in \eqref{rotation}. The calculation holds for distinct vectors on the two sides by polarization.

For $A$ the spectator is unchanged. Put
\[
  a_j=(-1)^j W_{kl}\begin{pmatrix}u-j&j\\j&t-j\end{pmatrix}
       \qquad (0\le j\le\min(u,t)).
\]
The two-copy expansion gives $A_{kl}=\sum_j a_j\Tr(\gamma_f^{(j)}\gamma_g^{(j)})$. If $c=-1$, multiplication by $F$ replaces these traces by $h_{i,j}^\sigma$. For $c\ge0$ it replaces them by
\[
          \sum_{b=0}^j(-1)^b\binom{p-b}{j-b}h_{i,b}^\sigma .
\]
Indeed the uncomplemented selected form has degree $p$. Applying \eqref{colorcross} to the two-color rotation defining the moments replaces its top left entry by $1+s$ and its bottom left entry by $s$ when the complemented color is placed last. Expanding gives the displayed coefficients. Thus every entry of \eqref{ratio24} is a linear functional on the original table of $P^\sigma$.

\subsection{Integer identities and their verification}\label{integer24}

Write $Y_{pqr}=U/V$ in lowest terms. For each triple in \eqref{remaining24} the file \texttt{orbitals24.json} specifies an identity
\begin{equation}\label{certificate24}
 \sum_{\sigma,i,j} b_{\sigma i j}(U g_{i,j}^\sigma-V h_{i,j}^\sigma)
  =\sum_a \frac{\Tr(H_a Q_a^t B_a Q_a)}{d_a}
     +\sum_\nu e_\nu M_\nu .
\end{equation}
All listed weights $b_{\sigma i j}$ and divisors $d_a$ are positive integers with $b_{010}>0$. Each $H_a$ is a positive definite integer matrix. The matrices $B_a$ are either the comparison matrices \eqref{ratio24} or the Fischer tests \eqref{fischertest} with $t=0$ and both row normalizations omitted. For the latter we use rows $(A,0,C)$ of shapes $(u,0,v,h)$ at margins $(p,p,q_\sigma)$, changed to $24-m_c$ in entry $c$ upon complementation. The matching relations $M_\nu$ are
\[
    g_{1,j}^0-g_{1,j}^1,\quad h_{1,j}^0-h_{1,j}^1,\quad
    h_{2,j}^0-C_j^1,\quad h_{2,j}^1-C_j^0 .
\]

\begin{center}
\begin{tabular}{rrrrr}
\hline
$(p,q,r)$ & Fischer tests & Comparisons & Weights & Relations\\
\hline
$(5,11,8)$&106&48&14&22\\
$(5,13,6)$&102&47&14&22\\
$(5,15,4)$&89&54&14&22\\
$(7,9,8)$&111&0&10&0\\
$(7,11,6)$&122&0&10&0\\
$(7,13,4)$&195&63&18&30\\
$(9,9,6)$&197&0&13&0\\
$(9,11,4)$&227&0&13&0\\
\hline
\end{tabular}
\end{center}

The checker \texttt{verify\_24.py} uses the positive definiteness test of Section~\ref{finiteverify}. It computes the two sides of \eqref{certificate24} as linear forms on the real table coefficients. The two slots are kept separate. After the complement substitution, the signed exchanges, transposition and the full-contraction deletions, the difference has zero coefficient on every orbit. The verification guide gives the record layout.

For efficiency the checker first computes the Fischer test polynomials at $Z=L^t R$, where $L,R$ are independent upper unitriangular matrices. In the symmetric power of the defining space use monomials $X^A$ of squared norm $A!$, and in the symmetric power of the cofactor representation use monomials $Y^C$ of squared norm $C!$. These are exactly the bases used for $S$ in Section~\ref{fourteen}. An upper transvection $\id+sE_{ij}$ sends $X_j$ to $X_j+sX_i$ and $Y_i$ to $Y_i-sY_j$. Apply the three transvections in the order $(0,1),(0,2),(1,2)$ on each side. Their product is the upper unitriangular matrix with the three independent parameters in the indicated positions. The determinant is one. Multiplication of the two expansions using the monomial norms therefore gives the desired coefficient polynomial at $L^tR$.

To recover the ordinary monomial coefficients, observe that each off-diagonal entry of $L^tR$ starts with its own distinct variable and the diagonal entries start with one. Among monomials with fixed margins, every lowest-degree term is therefore distinct. Successive subtraction in increasing total degree recovers the coefficients, which are then multiplied by the table factorials for the Fischer pairing. This procedure uses exact integers.

\begin{proof}[Proof of Theorem~\ref{t24}]
At any stage with $\rho>1$ the right side of \eqref{certificate24} is nonnegative. The left side is
\[
      (U-VF)\sum_{\sigma,i,j} b_{\sigma i j}g_{i,j}^\sigma<0
\]
since $F=\rho U/V$ with $\rho>1$ and $g_{1,0}^0=1$. This contradiction proves the bound at the current split. Applying the argument in the stated order completes all three stages. The paired examples and convexity give the stated maximum for arbitrary states.
\end{proof}

\Needspace{10\baselineskip}
\section{Sixteen particles in arbitrary even dimension}\label{sixteen}

\begin{theorem}\label{t16}
Let $M=2m\ge16$ and $N=16$. At every cut $1\le K=2k+\tau\le16$, where $\tau\in\{0,1\}$, the largest possible eigenvalue in the trace-$\binom{16}K$ convention is
\[
        \binom{8-\tau}k\binom{m-8+k}k\bigg/\binom{m-\tau}k .
\]
The paired examples attain these bounds.
\end{theorem}

The two odd cuts to treat are again five and seven. In both cases we use the fixed-cut identity \eqref{certid}. For the cut at five, we record the test vectors at dimension 28 and start the identity at dimension 26. This creates a boundary term in the polynomial calculation. For example, after complementing a form of degree eleven in dimension 26 the margins are $(15,11,5)$. The two smaller margins sum to 16. The formal diagonal power left in the first color can therefore be $-1$. We explain why the corresponding coefficient vanishes.

\subsection{The two polynomial identities}

Let $p$ be the repeated degree in the three-color polynomial, and write $q=16-p$. In the following table $M_0$ specifies the margins for the stored rows, $M_*$ is the first dimension under consideration and $L$ bounds the degree contributed by the other powers in \eqref{fischertest}.
\[
\begin{array}{c|rrrrr}
 K &p&q&M_0&M_*&L\\ \hline
 5&11&5&28&26&3\\
 7&7&9&24&24&2
\end{array}
\]
Set $z=(M-M_*)/12$, $\Delta=M-M_0$ and $d=(M_*-16)/2$. With $a=\lfloor\max(p,q)/2\rfloor$ and $b=\lfloor\min(p,q)/2\rfloor$, use
\[
  U(z)=\binom{a+b}b\prod_{j=1}^b(d+j+6z),\qquad
  V(z)=\prod_{j=1}^b(d+a+j+6z).
\]
Thus $U/V=Y(a,b,d+6z)$. In \eqref{stationlist} use $0\le j\le\lfloor p/2\rfloor$ for the first list and $1\le j\le\min(p,q)$ for the second. The full-contraction deletion in Section~\ref{finiteverify} applies to the smaller of the two odd forms in each case. In particular, when $(p,q)=(7,9)$ we use $L_x^*y=0$.

Use the tests \eqref{fischertest} with the following changes. For $c=0,2$ the recorded margins are $m=(p,p,q)$ with $m_c$ replaced by $M_0-m_c$. In each row set $\widehat A=A+\Delta e_c$, require $m_c-A_c\le L$ and use $l_r=\widehat A_c!$. All recorded rows satisfy $A_c\ge M_0-M_*$, so the shifted powers are always defined. When $c=-1$ the test is unchanged.

At the recorded margins, for $c=0,2$, the full product table $T$ (denoted by $N$ in Section~\ref{finiteverify}) satisfies $T_{cc}\ge M_0-2p-q=1$. The only variable factor in the coefficient is
\[
          \prod_{\nu=0}^{\ell-1}(T_{cc}+\Delta-\nu),
          \qquad 0\le\ell\le m_c-A_c\le L.
\]
If $T_{cc}+\Delta\ge0$, the argument of Section~\ref{finiteverify} applies verbatim. If $T_{cc}+\Delta<0$, the six off-diagonal powers would force a negative diagonal in the polynomial $P_c$ at dimension $M$. The coefficient obtained by the substitution \eqref{colorcross} for these powers is zero, since the left side of that identity is a polynomial with the prescribed margins. Its product with the displayed factor is therefore zero as well. This proves that the polynomial calculation gives the true Fischer pairing even at $M=26$.

The certificates use the format of Section~\ref{finiteverify} with column variable $z$. The two files are \mbox{\texttt{particles16-5.json}} and \mbox{\texttt{particles16-7.json}}.
\begin{center}
\begin{tabular}{rrrrrr}
\hline
$(p,q)$ & Sectors & Blocks & Weights & Degree on left & Orbits\\
\hline
(11,5)&151&302&50&6&128\\
(7,9)&120&240&30&5&137\\
\hline
\end{tabular}
\end{center}
The program \texttt{verify\_16.py} expands the two identities over the integers as in Section~\ref{finiteverify}. It checks the row conditions above and every coefficient in every degree, including degrees above those on the left.

\Needspace{9\baselineskip}
\head{Choice of polynomial columns.}
For the cut at five, the highest powers of the parameter create dependencies among the trial columns. The following operation on a polynomial matrix $B$ of test entries was useful in the search. Write $d_i=\deg B_{ii}$ for a nonzero diagonal. In a set $I$ of indices with the same parity of $d_i$, let $d=\max_{i\in I}d_i$. If
\[
   \sum_{i,j\in I} u_i u_j
      [z^{(d_i+d_j)/2}]B_{ij}(z)=0
\]
as a linear functional on the surviving coefficients, a new test column $\sum_{i\in I}u_i z^{(d-d_i)/2}e_i$ cancels the coefficient at degree $d$ in its diagonal entry. When $\deg B_{ij}\le(d_i+d_j)/2$ on this set, its degree has thus decreased. The operation is a polynomial change of test vectors, so positivity at each allowed parameter is preserved. The checker needs only the resulting columns.

\begin{proof}[Proof of Theorem~\ref{t16}]
Both identities have $b_{00}>0$. In the respective ranges $M\ge M_*$, the right side of \eqref{certid} is nonnegative, while its left side equals $(U-FV)\sum_{k,i} b_{ki} z^k g_i$. The sum is positive. This gives $F\le U/V$ for the two cuts. Theorem~\ref{t24} supplies the cut at five when $M=24$, and \cite{Kuprel} treats the even dimensions through 22. Pauli exclusion and the three-particle theorem \cite{GL,Kuprel} give the remaining odd cuts up to the middle. Lemma~\ref{transfer} gives the even cuts through eight. Complementary spectra for pure states, convexity and the paired examples complete the proof.
\end{proof}

\Needspace{10\baselineskip}
\section{All reductions in 26 orbitals}\label{all26}

\begin{theorem}\label{t26}
For every even $N=2n\le26$ and $1\le K=2k+\tau\le N$, where $\tau\in\{0,1\}$, the largest possible eigenvalue on 26 orbitals in the trace-$\binom NK$ convention is
\[
        \binom{n-\tau}k\binom{13-n+k}k\bigg/\binom{13-\tau}k .
\]
Yang's states attain these bounds.
\end{theorem}

To see how two cuts at the same particle number enter the proof, consider $(p,q,r)=(5,13,8)$. In the polynomial on $(x,x,z)$ the two copies of $x$ have total degree ten. Leave one particle in the first output color and multiply the other nine by the spectator $z$ of degree eight. The resulting comparison in \eqref{ratio24} uses $(8,9,9)$ and has the form $14 F A-9B\succeq0$, since $Y_{8,9,9}/Y_{5,13,8}=14/9$. Leaving three particles uses $(8,7,11)$. Both of these cuts admit proofs by the fixed-cut tests alone.

We also use the freedom to repeat an even degree. For instance, at $N=22$ we repeat the four-hole form in both polynomials, whatever the two odd degrees. This keeps the first two margins at four before complementation. The exchange sign of the two repeated colors is then positive, and we keep the full-contraction terms.

\begin{proof}
Use $Y_{pqr}$ and $\rho_{pqr}$ as in Section~\ref{all24}, with $p+q+r=26$. A zero degree gives ratio one. For three positive even degrees $a\le b\le c$ we have $c\ge10$, so $a+b\le16$. Lemma~\ref{transfer} gives $\rho_{abc}\le\rho_{a-1,b+1,c}$, and Theorems~\ref{fourteentheorem} and \ref{t16} together with \cite{Kuprel} give the required bound on the latter ratio. For two odd degrees the same results apply if their sum is at most sixteen. If one odd degree is at most three or the even degree is two, we use the initial cases of Section~\ref{all24}.

The remaining sums of the two odd degrees are $18,20,22$, with respectively three, three and four unordered pairs. The table lists the ten triples in the order of proof. In each row $p$ denotes the repeated degree, $q$ the third degree in slot zero and $r$ the third degree in slot one. The last four columns give the numbers of terms in the certificate \eqref{certificate24}.
\begin{center}
\begin{tabular}{crrrrr}
\hline
Stage & $(p,q,r)$ & Fischer tests & Comparisons & Weights & Relations\\
\hline
1 & $(7,11,8)$ &122&0&10&0\\
1 & $(9,9,8)$ &161&0&13&0\\
2 & $(7,13,6)$ &197&62&20&30\\
2 & $(5,13,8)$ &106&48&14&22\\
3 & $(6,9,11)$ &153&40&20&28\\
4 & $(5,15,6)$ &102&51&14&22\\
5 & $(4,9,13)$ &58&34&14&20\\
6 & $(4,5,17)$ &56&40&14&20\\
6 & $(4,7,15)$ &59&38&14&20\\
6 & $(4,11,11)$ &58&36&14&20\\
\hline
\end{tabular}
\end{center}

For each row use the two polynomials, matching equations and comparison matrices of Section~\ref{all24} with the ambient dimension changed to 26 throughout. To check the parity conventions, recall that the exchange of the first two copies of $x$ in either argument has sign $(-1)^{p^2}=(-1)^p$. Equation~\eqref{stationlist} uses the exchange of $j$ particles with sign $(-1)^j$, independently of $p$. The identity $C_j^\sigma=h_{2,j}^{1-\sigma}$ uses a normalized merged form up to phase, so the same proof applies in either parity. We delete full contractions only when $\min(p,q_\sigma)$ is odd. In all five rows with even $p$ both third degrees exceed $p$, so there is no deletion.

The integer identities in \texttt{orbitals26.json} are checked by \texttt{verify\_26.py} using the expansion in Section~\ref{integer24}. The checker reconstructs the degrees of every comparison, sorts its two odd degrees when present and verifies that it uses the current triple, an initial case or a strictly earlier stage. Thus, if the current ratio exceeded one, each comparison would be positive semidefinite by \eqref{ratio24}. The right side of \eqref{certificate24} would be nonnegative, while its left side would be strictly negative by \eqref{stationlist} and the positive weight of $g_{1,0}^0$. This proves the ten bounds in order. The paired examples and convexity complete the proof.
\end{proof}

\Needspace{10\baselineskip}
\section{Eighteen particles in arbitrary even dimension}\label{eighteen}

\begin{theorem}\label{t18}
Let $M=2m\ge18$ and $N=18$. At every cut $1\le K=2k+\tau\le18$, with $\tau\in\{0,1\}$, the largest possible eigenvalue in the trace-$\binom{18}K$ convention is
\[
        \binom{9-\tau}k\binom{m-9+k}k\bigg/\binom{m-\tau}k .
\]
The paired examples attain these bounds.
\end{theorem}

The proof proceeds in the order $9,5,7$. At the middle cut we may rotate a maximizing pair within its two-dimensional span. Averaging over these rotations gives additional linear equations on the three-color coefficients. For the other cuts we need comparisons that remain polynomial as the number of holes varies. For example, if $x$ has degree five, wedging $x$ with each of its one-particle contractions produces forms of degree nine. The bound at the middle cut then controls a fourth moment of the original pair.

\subsection{Unitary averaging at an equal odd split}

\begin{lemma}\label{averageodd}
Let $p$ be odd and let $x,y$ be unit $p$-forms maximizing $\|x\wedge y\|^2=F>0$. Write $\overline P$ for the average of the polynomial $P$ of Section~\ref{fixedcut} over all ordered orthonormal bases of $\operatorname{span}\{x,y\}$, with invariant probability measure. For permutation matrices $R_\pi$ on the three colors,
\begin{equation}\label{rotateodd}
 \sum_{\pi\in\mathfrak S_3}\operatorname{sgn}(\pi)\overline P(R_\pi D)
 =
 \sum_{\pi\in\mathfrak S_3}\operatorname{sgn}(\pi)\overline P(D R_\pi).
\end{equation}
The averaged polynomial satisfies \eqref{stationlist} with the original $F$ and all the positive tests \eqref{fischertest}.
\end{lemma}
\begin{proof}
Since $x\wedge x=0$, removing the component of $y$ along $x$ leaves the product unchanged. Maximality and $F>0$ imply $x\perp y$. Every unitary change of basis multiplies the product by its determinant. It therefore preserves maximality, and averaging preserves all the asserted linear equations and inequalities.

Put $E=\operatorname{span}\{x,y\}$. On $E^{\otimes j}$ let $S_j$ be the orthogonal projector onto the symmetric tensors. For a uniform unit vector $u\in E$, the average of $(uu^*)^{\otimes j}$ is $S_j/(j+1)$. Indeed in an orthonormal basis the phases remove the off-diagonal terms in the normalized symmetric monomial basis. The squared modulus of the first coordinate is uniform on $[0,1]$, so the diagonal entry at multiplicity $l$ is
\[
       \binom jl\int_0^1 t^l(1-t)^{j-l}\dd t=\frac1{j+1}.
\]
For an orthonormal basis $u,v$ of $E$, use $vv^*=\id_E-uu^*$ to obtain
\[
 \int uu^*\otimes uu^*\otimes vv^*
       =\frac13(S_2\otimes\id_E)-\frac14 S_3 .
\]
This operator commutes with $S_3$. Under the isometry sending $u_0\otimes u_1\otimes u_2$ to the product of the three forms in separate colors, a color permutation acts by the corresponding tensor permutation times $\operatorname{sgn}(\pi)$ because $p$ is odd. Thus the alternating sum of the color permutations acts on this subspace by $6S_3$. Moving it across the averaged density inside the trace gives \eqref{rotateodd}.
\end{proof}

\subsection{Comparisons that preserve a polynomial dependence on dimension}

Let $p=2a+1\le q=2b+1$, $r=2c$ and $M=p+q+r$. Use $Y_{pqr}$ and $\rho_{pqr}$ as in Section~\ref{all24} at dimension $M$. Let $x,y$ maximize $F=\|x\wedge y\|^2=D(p,q,r)$ and put $w=*(x\wedge y)/\sqrt F$. The argument for \eqref{stationlist} applies to all indices $0\le j\le p$ in both lists, including indices omitted from the weighted sum on the left of \eqref{certid}. The two comparisons below require the ratio for the indicated triple to be at most $\rho_{pqr}$.

\begin{lemma}\label{oneleft}
If $\rho_{2p-1,q-p+1,r}\le\rho_{pqr}$, then
\begin{equation}\label{double18}
    U_0 \sum_{j=0}^p(-1)^j(p-j)h_{1,j}-V_0 h_{2,p-1}\ge0 ,
\end{equation}
where
\[
 U_0=\binom{a+b}{2a}\prod_{i=1}^a(c+a+i),\qquad
 V_0=\binom{a+b}{a}\prod_{i=1}^a(c+b-a+i).
\]
\end{lemma}
\begin{proof}
For contractions $a_i$ in an orthonormal basis put $v_i=(a_i x)\wedge x$. By \eqref{wick}, counting which of the $p-j$ contracted indices is removed first, we have
\[
   \sum_i\|v_i\|^2=\sum_{j=0}^p(-1)^j(p-j)g_{1,j}.
\]
The product $x\wedge w$ is a phase times $\sqrt F\,*y$ by maximality in the other order. Thus
\[
  \sum_i\|v_i\wedge w\|^2
    =F\sum_i\|L_{a_i x}^*y\|^2=F g_{2,p-1}.
\]
The sum on the left is at most $D(2p-1,q-p+1,r)\sum_i\|v_i\|^2$. The ratio of the two paired values is $U_0/V_0$. Now apply \eqref{stationlist} for all $0\le j\le p$.
\end{proof}

For the second comparison choose an odd $d_0$ with $1\le d_0\le p$ and put $s=(p-d_0)/2$. Use the construction of Section~\ref{compare24} with selected forms $x,*y$ of degrees $p,p+r$ and spectator $x$. After leaving $d_0$ particles in the first output, apply $L_x^*$ to the second. In the notation of that section the comparison is
\begin{equation}\label{short18}
          U_s' F A - V_s' B\succeq0
\end{equation}
provided $\rho_{p,q-2s,r+2s}\le\rho_{pqr}$. Indeed the second output has degree $2p+r-d_0$, so contraction compares with $(p,q-2s,r+2s)$. The ratio of the paired values is $U_s'/V_s'$ with
\[
 U_s'=\binom{a+b-s}a\prod_{i=1}^s(c+a+i),\qquad
 V_s'=\binom{a+b}a\prod_{i=1}^s(c+i).
\]
For $d_0=1$ we use only the first diagonal entry.

As a functional on the real coefficients of $P$, every entry of \eqref{short18} has degree at most $d_0+s$ in $c$ when $r\ge p$. In the formula for $F A$ the selected table has diagonal entries $p-j,p+r-j$ and off-diagonal entries $j,j$. The change of moments for the complemented color in Section~\ref{compare24} is independent of $c$. The coefficient $W_{kl}$ there uses at most $d_0$ factors from the growing diagonal entry. For $B$ the complemented margins are $(p,p,p+r)$, and the growing diagonal is at least $r-p\ge0$. Again only $W_{kl}$ introduces dependence on $c$, of degree at most $d_0$. Multiplication by $U_s'$ and $V_s'$ proves the assertion.

\subsection{The three integer certificates}

Theorems~\ref{t24}, \ref{t26} and \cite{Kuprel} settle the even dimensions below 28. For the remaining dimensions write
\[
       M=28+12z,\qquad c=5+6z,\qquad 6z\in\mathbb Z_{\ge0}.
\]
The proofs use \eqref{certid} with
\[
       U=\binom{a+b}a\prod_{i=1}^a(c+i),\qquad
       V=\prod_{i=1}^a(c+b+i).
\]
The self moments used on the left have indices $0,\ldots,a$ and the mixed moments have indices $1,\ldots,p$. The right side allows positive rational multiples of the Fischer tests, the scalar \eqref{double18} and the matrices \eqref{short18}. As before, each is tested on polynomial columns with positive definite integer matrices of weights. The three files \texttt{particles18-9.json}, \texttt{particles18-5.json} and \texttt{particles18-7.json} have the following sizes. The block count includes the comparisons.

\begin{center}
\begin{tabular}{rrrrrr}
\hline
$(p,q)$ & Fischer sectors & Comparisons & Blocks & Weights & Left degree\\
\hline
$(9,9)$   & 133 & 0 & 553 & 13 & 4\\
$(5,13)$  &  91 & 4 & 184 & 28 & 5\\
$(7,11)$  & 115 & 4 & 579 & 30 & 5\\
\hline
\end{tabular}
\end{center}

In each complemented Fischer sector the reference dimension is 30. Add $12z-2$ to the distinguished entry of the first symmetric power as in Section~\ref{sixteen}. All such entries start at least at two, and the remaining powers use at most three indices of that color. The smallest possible complemented diagonal at the actual dimension is $M-2p-q\ge1$. Thus the falling products of Section~\ref{finiteverify} apply at the endpoint as well.

The column variable is $z$ throughout. Each Fischer sector carries the positive factor \texttt{multiply} divided by \texttt{divide}. For the comparisons the numerator is one, except that \eqref{short18} with $d_0>1$ uses the factor $(d_0+s)!$ to clear binomial denominators. The rows in \eqref{short18} are indexed by the selected exponents $k$ in the definition of $V_k$ in Section~\ref{compare24}. In the file the scalar \eqref{double18} is labeled \texttt{double}.

The checker \texttt{verify\_18.py} expands \eqref{certid} as in Section~\ref{finiteverify}, including the full-contraction deletions since $p$ is odd and $p\le q$. For \eqref{short18} it uses the degree marker of Section~\ref{compare24}, expanding the binomial coefficients of the varying diagonal as falling products. At cuts five and seven the differences vanish separately on the 51 and 143 signed table orbits, respectively. At cut nine we use the averaged polynomial. There are 262 orbits before applying \eqref{rotateodd}. Expanding \eqref{rotateodd} on them gives 78 independent equations. For each power of $z$ the checker reduces the residual by these equations using integer row operations. The result is zero for every power in all three cases.

\begin{proof}[Proof of Theorem~\ref{t18}]
For $M\ge28$ first use the averaged polynomial of Lemma~\ref{averageodd} at $(9,9)$. There are no comparisons in this identity. At $(5,13)$ the scalar \eqref{double18} uses $(9,9)$, and at $(7,11)$ it uses $(13,5)$. In each of the last two identities, \eqref{short18} uses $d_0=1,3,5$. The comparison is with the current cut or with an even particle number at most sixteen. These cases are already covered by Theorems~\ref{fourteentheorem} and \ref{t16} and by \cite{Kuprel}.

At each step, if $F>U/V$ then the right side of \eqref{certid} is nonnegative, while the left side is negative by $b_{00}>0$ and \eqref{stationlist}. This proves the bounds in order. The initial odd cuts, Lemma~\ref{transfer}, complementary spectra and convexity give all remaining bounds. Yang's states give equality.
\end{proof}

\Needspace{10\baselineskip}
\section{All reductions in 28 orbitals}\label{all28}

\begin{theorem}\label{t28}
For every even $N=2n\le28$ and $1\le K=2k+\tau\le N$, where $\tau\in\{0,1\}$, the largest possible eigenvalue on 28 orbitals in the trace-$\binom NK$ convention is
\[
        \binom{n-\tau}k\binom{14-n+k}k\bigg/\binom{14-\tau}k .
\]
Yang's states attain these bounds.
\end{theorem}

The comparisons can now start from a whole family of bounds with eighteen particles. For example, at $(p,q,r)=(7,13,8)$ we can compare with $(7,11,10)$ without knowing any of the other cuts for twenty particles. The order of proof within a given particle number matters. At twenty-two particles we first treat cuts nine and eleven. The estimate for cut nine then enters the proof for cut five, together with the estimate for cut seven from the third stage.

\begin{proof}
Use the ratios of Section~\ref{all24} with $p+q+r=28$. The ratio is one if any entry is zero. For three positive even entries $a\le b\le c$ we have $c\ge10$ and hence $a+b\le18$. Apply Lemma~\ref{transfer} to the first two entries to reduce to $(a-1,b+1,c)$. For two odd entries, their sum being at most eighteen is covered by Theorems~\ref{fourteentheorem}, \ref{t16}, \ref{t18} and \cite{Kuprel}. We also have the initial cases of Section~\ref{all24} when one odd entry is at most three or the even entry is two.

The remaining sums of the two odd entries are $20,22,24$, with respectively three, four and four unordered pairs. We apply the identities \eqref{certificate24} in the order given below. As in the proof of Theorem~\ref{t26}, the first entry of a triple is the repeated degree and the next two give the third degrees of the two polynomials.

\begin{center}
\begin{tabular}{crrrrr}
\hline
Stage & $(p,q,r)$ & Fischer tests & Comparisons & Weights & Relations\\
\hline
1 & $(7,13,8)$  &214&59&20&30\\
1 & $(8,9,11)$  &261&47&26&36\\
2 & $(5,15,8)$  &106&49&14&22\\
2 & $(6,9,13)$  &152&40&20&28\\
2 & $(6,11,11)$ &156&34&20&28\\
3 & $(6,7,15)$  &143&39&20&28\\
3 & $(4,11,13)$ &58&32&14&20\\
4 & $(5,17,6)$  &102&51&14&22\\
5 & $(4,5,19)$  &56&35&14&20\\
6 & $(4,9,15)$  &58&42&14&20\\
7 & $(4,7,17)$  &59&45&14&20\\
\hline
\end{tabular}
\end{center}

The eight rows with even $p$ have $q,r>p$ and retain all full contractions. In the other three rows the smaller degree in each slot is odd, and the full-contraction terms vanish as in Section~\ref{finiteverify}. The program \texttt{verify\_28.py} checks the integer identities in \texttt{orbitals28.json} by the method of Section~\ref{integer24}. It verifies that each comparison uses an initial case, the current triple or a strictly earlier stage.

At any stage suppose the current ratio exceeds one. All comparison matrices in the identity are positive semidefinite by \eqref{ratio24}. The left side of \eqref{certificate24} is strictly negative by \eqref{stationlist} and the positive weight of $g_{1,0}^0$, whereas every summand on the right is nonnegative. This contradiction proves each bound in turn. The paired examples and convexity finish the proof.
\end{proof}

\section{The fifth and sixth cuts at twenty particles}\label{twenty}

\begin{theorem}\label{five20}
For every even $M=2m\ge20$, the exact largest eigenvalues at $N=20$ and cuts $K=5$ and $K=6$ are respectively
\[
 36\frac{(m-9)(m-8)}{(m-2)(m-1)},\qquad
 120\frac{(m-9)(m-8)(m-7)}{(m-2)(m-1)m}.
\]
The same values hold at the complementary cuts $15$ and $14$. The paired states attain all four bounds.
\end{theorem}

At eighteen particles we used the equal odd degrees $9,9$. At twenty particles the middle cut is even. We instead separate an occupied orbital from the five-form. The principal term has degree four on the orthogonal complement. A possible remainder has degree five there and is orthogonal to every one-particle extension of the principal term. We show that a nonzero remainder forces two squared norms to have sum at least one after normalization. A three-color inequality bounds the same sum by $99/100$.

\subsection{A necessary inequality for a nonzero remainder}

\begin{lemma}\label{residualtest}
Let $x,y$ be unit forms of positive degrees $p,q$ with $\|x\wedge y\|^2=F=D(p,q,r)$, and let $e$ be a natural orbital of $x$ of occupation $\mu>0$. Put $\epsilon=1-\mu$. For $\epsilon>0$, write
\[
  x=\sqrt\mu\,e\wedge\omega+\sqrt\epsilon\,\theta,\qquad
  y=\sqrt{1-l}\,t+e\wedge u,\qquad l=\|u\|^2,
\]
where the displayed components $\omega,\theta,t,u$ are on $e^\perp$ and the first three have unit norm. Then $l<1$, $a(\omega)\theta=0$, and
\begin{align}
 \|\omega\wedge t\|^2 &\ge F\left(1-\frac{\epsilon^2}{4\mu}\right),\label{wtest}\\
 \frac{\|\theta\wedge t\|^2}{F}
  +\frac{\|a(\theta)(\omega\wedge t)\|^2}{F^2}&\ge1.\label{twoterms}
\end{align}
\end{lemma}
\begin{proof}
Orthogonality of $a(e)x$ and $a(f)x$ for every $f\perp e$ gives $a(\omega)\theta=0$. Set $W=x\wedge y/\sqrt F=e\wedge s+z$ with $s,z$ on $e^\perp$ and $n=\|z\|^2$. The maximizing equations state that the adjoints of $v\mapsto v\wedge y$ and $v\mapsto x\wedge v$ take $W$ to $\sqrt F x$ and $\sqrt F y$, respectively. Testing the first equation against $e\wedge\omega$ shows that $l<1$ and gives
\[
 \sqrt{1-l}\,\langle s,\omega\wedge t\rangle=\sqrt{F\mu}.
\]
Testing both equations against the components containing $e$ and adding gives $1-n=\mu+l$. Indeed the number projection $L_ea(e)$ acts as a derivation on a wedge product, and its expectation in $W$ is $1-n$. Cauchy--Schwarz now yields
\[
 \|\omega\wedge t\|^2\ge\frac{F\mu}{(1-l)(1-n)}
   =\frac{F\mu}{\mu+ln}\ge F\left(1-\frac{\epsilon^2}{4\mu}\right),
\]
since $l+n=\epsilon$.

Write $D=L_\theta$ on $\bigwedge^{q-1}e^\perp$ and $\sigma=(-1)^p$. The two components of the product and the component containing $e$ in its second maximizing equation give
\[
 \sqrt F\,s=\sqrt{\mu(1-l)}\,\omega\wedge t+\sigma\sqrt\epsilon\,D u,\qquad
 \sqrt F\,z=\sqrt{\epsilon(1-l)}\,\theta\wedge t,\qquad
 \sqrt F\,u=\sigma\sqrt\epsilon\,D^*s.
\]
For a unit input $v$ of degree $q-1$ on $e^\perp$, $\|Dv\|=\|\theta\wedge(e\wedge v)\|\le\sqrt F$. Hence $I-\epsilon D^*D/F\ge\mu I$. Substituting for $u$ and applying $D^*$ gives
\[
 \sqrt{\mu(1-l)}\,a(\theta)(\omega\wedge t)
   =\sqrt F\,(I-\epsilon D^*D/F)D^*s.
\]
The two terms in \eqref{twoterms} are therefore $n/(\epsilon(1-l))$ and at least $\mu l/(\epsilon(1-l))$. Their sum is at least one.
\end{proof}

\subsection{Occupation and contraction inequalities}

For even $r\ge10$, put $b=r/2$ and
\[
    Y_0=Y(2,7,b)=\frac{36(b+1)(b+2)}{(b+8)(b+9)}.
\]
We use the following three estimates. Their integer certificates are proved below.

\begin{proposition}\label{three20}
For each even $r\ge10$ the following statements hold.
\begin{enumerate}
\item If $D(5,15,r)\ge Y_0$, then in every maximizing pair of degrees $5,15$ the five-form has an orbital of occupation strictly greater than $19/25$.
\item On $19+r$ orbitals let $\omega,\theta,t$ be unit forms of degrees $4,5,15$ with $a(\omega)\theta=0$. If $\|\omega\wedge t\|^2\ge981Y_0/1000$, then
\[
 \frac{\|\theta\wedge t\|^2}{Y_0}
 +\frac{\|a(\theta)(\omega\wedge t)\|^2}{Y_0^2}\le\frac{99}{100}.
\]
\item $D(4,15,r)\le Y_0$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{five20} from Proposition~\ref{three20}]
For $M\le28$ use the preceding results. For $r=M-20\ge10$ choose a maximizing pair of degrees $5,15$. We have $F\ge Y_0$ by the paired example. Use part 1 and choose the indicated orbital $e$. If $\mu<1$ then
\[
 \frac{(1-\mu)^2}{4\mu}<\frac{9}{475}<\frac{19}{1000}.
\]
By \eqref{wtest} part 2 applies. Its upper bound contradicts \eqref{twoterms} since $F\ge Y_0$. Thus $x=e\wedge\omega$ and $y$ avoids $e$ by the number projection identity in the proof of Lemma~\ref{residualtest}. Part 3 gives $F\le Y_0$. Applying Lemma~\ref{transfer} with $p=6$ and $l=14$ proves the six-particle bound. Complementary spectra, convexity and the paired states give the other assertions.
\end{proof}

\subsection{Positive functionals on three-color polynomials}\label{harmonic20}

In Section~\ref{fixedcut} we used selected positive matrices in the Fischer pairing. Here we give a different test. The three forms may have different degrees. We split a proposed inequality into linear functionals, one for each choice of a Hodge complement. In each channel it is enough to check the functional on the matrix coefficients of irreducible representations of $\mathrm{GL}_3$. We give the details to specify every polynomial tested in the proof.

Let $E=\C^3$, with indices $0,1,2$, and write $D^\#$ for the cofactor matrix of $D$. For an ambient dimension $d$ and three degrees $m=(m_0,m_1,m_2)$ the color action on $\bigwedge^{|m|}(E\otimes\C^d)$ has a weight space of weight $m$. A three-color polynomial is a diagonal matrix coefficient at a vector of this weight. A real functional $\mathcal L$ is specified by its values on the monomials $D^T$ with both margins $m$. We take $\mathcal L(D^T)=\mathcal L(D^{T^t})$.

\begin{lemma}\label{irrep20}
For $u,v,h\ge0$ with
\[
 u+2v+3h=|m|,\qquad u+v+h\le d,
\]
consider the polynomial representation on
\[
 \operatorname{Sym}^u E\otimes\operatorname{Sym}^v(\bigwedge^2 E)
               \otimes\det^h .
\]
Use variables $X_i$ for $E$ and $Y_i$ for the signed basis of $\bigwedge^2 E$ in which $D$ acts by $D^\#$. Put
\[
 R=\sum_i X_iY_i,\qquad \Delta=\sum_i\partial_{X_i}\partial_{Y_i}.
\]
Give the monomials $X^aY^b$ squared norm $a!b!$ and make distinct monomials orthogonal. Let $\Pi$ be orthogonal projection onto $\ker\Delta$.

Put
\[
 a_i=(m_i-v-h)_+,\qquad b_i=(v+h-m_i)_+,\qquad
 k=u-|a|=v-|b|.
\]
If $k<0$ there is no test. Otherwise choose an index $g$ and take the columns
\[
   \Pi\frac{X^{a+l}Y^{b+l}}{(a+l)!(b+l)!},
   \qquad |l|=k,\quad l_g=0.
\]
If applying $\mathcal L$ entrywise to the matrix coefficients between these columns gives a positive semidefinite matrix for every listed triple, then $\mathcal L$ is nonnegative on the real part of every three-color polynomial of weight $m$.
\end{lemma}

\begin{proof}
The inner product is unitary invariant. Multiplication by $R$ has adjoint $\Delta$ and transforms with the determinant character. Thus $\ker\Delta$ is invariant, first under the unitary group and hence under its complexified Lie algebra and all invertible matrices. On the weight space in question the columns span the kernel since, modulo multiples of $R$, one may eliminate every factor $X_gY_g$.

We recall a short proof that these kernels suffice. Any polynomial tensor representation splits orthogonally into irreducibles by unitary invariance, and the splitting extends to all matrices. A lexicographically maximal weight vector is fixed by the upper unitriangular group. Its weight $\lambda$ is decreasing, since permutation matrices also act. Each coordinate is between zero and $d$ in the exterior representation. Two irreducibles with the same maximal weight are equivalent by an isometry. Indeed on a lower-diagonal-upper factorization with unitriangular outer factors the matrix coefficient at a highest unit vector is $\prod_j d_j^{\lambda_j}$, where $d_j$ are the diagonal entries of the middle factor. The lower factor acts trivially on the left by adjointness. This determines the polynomial everywhere by density. Substitution of $A^*B$ gives equal Gram matrices for the orbits of the two unit vectors, which span by irreducibility.

In the displayed symmetric powers the upper unitriangular invariants are spanned by
$X_0^{u-i}Y_2^{v-i}R^i$, $0\le i\le\min(u,v)$. Indeed where $X_0Y_2\ne0$, upper unitriangular substitutions set $X_1,X_2,Y_1$ to zero, leaving $Y_0=R/X_0$. Bihomogeneity gives the displayed expression there. A negative exponent of $X_0$ would give a pole at $X_0=0$ with $R Y_2\ne0$, so no such term occurs. The commutator $[\Delta,R]=3+\sum_i(X_i\partial_{X_i}+Y_i\partial_{Y_i})$ shows that just the $i=0$ term survives in the kernel. The kernel is therefore irreducible, with maximal weight $(u+v+h,v+h,h)$. These exhaust the possible maximal weights.

Resolve a given color vector into the irreducible summands. Its components still have weight $m$. After the isometries just constructed, each component is a linear combination of the indicated columns. Applying $\mathcal L$ to its coefficient is nonnegative by the assumed matrix test, also for complex combinations because the test matrix is real symmetric. Summing over summands proves the lemma.
\end{proof}

\subsection{Integer verification of the two separating inequalities}

For $p=5,4$ the original degrees in this subsection are $(p,5,15)$, the ambient dimension is $d=p+15+r$, and
\[
 z=\frac{r-10}{20},\qquad A=36(6+10z)(7+10z),\qquad
 B=(13+10z)(14+10z),\qquad Y_0=A/B.
\]
The variables $z$ used here and in the four-form comparison below are scaled separately. Let $\phi_c$ be the substitution in \eqref{colorcross}, with color $c$ put last, and let $\phi_{-1}$ be the identity. On the slice $D_{cc}=1$ the substitution is an involution. Thus $P=P_c\circ\phi_c$, where $P_c$ has the complemented weight $m$. Apply the substitution first, then set the remaining diagonal entries of the argument $D$ to one. The off-diagonal exponents determine a monomial in each prescribed weight.

The certificate assigns to each channel $c$ a functional $L_c$ in the original coefficient coordinates. We use Lemma~\ref{irrep20} on the functional $Q\mapsto L_c(Q\circ\phi_c)$ of weight $m$. A positive result yields $L_c(\Rea P)\ge0$. From now on all coefficients are real parts. The polynomials representing $L_c$ are stored in \texttt{particles20-5.json}. Each row lists the values on the lexicographically ordered smaller members of pairs $T,T^t$, with a symmetric table listed once. The rows are ordered by increasing powers of $z$. The channel order is $-1,2,0$ for $p=5$ and $-1,2,1,0$ for $p=4$.

\head{The matrix entries.}
Write $[a,a']_D=\sum_N D^N/N!$ over tables with margins $a,a'$, and $(s)_{\underline j}=s(s-1)\cdots(s-j+1)$. For column indices $(x,y)=(a+l,b+l)$ and $(x',y')=(a+l',b+l')$ in the lemma, the required matrix entry before substitution is
\begin{align*}
 \sum_{i=0}^k
 \frac{(-1)^i i!\,(\det D)^{h+i}}{(u+v+1)_{\underline i}}
 \sum_{\substack{|J|=|J'|=i\\J\le x,y,\ J'\le x',y'}}
  \frac{[x-J,x'-J']_D\,[y-J,y'-J']_{D^\#}}{J!\,J'!}.
\end{align*}
Indeed on this weight space
\[
 \Pi=\sum_{i=0}^k\frac{(-1)^i R^i\Delta^i}
                         {i!\,(u+v+1)_{\underline i}}.
\]
The commutator in the proof of Lemma~\ref{irrep20} gives $\Delta\Pi=0$, and $\Pi$ fixes every vector in the kernel and is self-adjoint. Move $R^i$ to the other argument and use
$\Delta^i\rho(D)=(\det D)^i\rho'(D)\Delta^i$ for the two symmetric powers of the reduced degrees. Expanding the two derivatives on divided monomials gives the formula.

Take $g=c$ in a complemented channel and $g=2$ in the original channel. At $z=0$ we have $m_g=\max m_i$ and $b_g=0$. Indeed $v+h\le |m|-\max m_i-h\le m_g$ for these margins. In the original channel the list of triples is constant, since $d\ge |m|$. In a complemented channel
\[
 0\le h\le\min m_i,\qquad
 \max(0,|m|-d-2h)\le v\le |m|-\max m_i-2h
\]
give a fixed list, omitting $k<0$. The lower bound on $v$ follows from $u+v+h\le d$. For the latter, the largest entry of a weight cannot exceed $u+v+h$. Only $m_g,u,x_g,x'_g$ increase by $20z$. In particular $k$ stays fixed. For the original channel one imposes the same bounds at the reference dimension.

Multiply the entry by the positive factor
\[
 (u+v+1)_{\underline k}\, x_g!\,(2(u-x_g))!\,v!\,(k!)^2 .
\]
The only varying factorial quotient in the first symmetric power is $x_g!/N_{gg}!$, with $N$ its table. It is the falling product of $x_g-N_{gg}$ factors starting at $x_g$. Here $J_g=J'_g=0$ and $0\le x_g-N_{gg}\le u-x_g\le10$. The verifier enumerates the off-diagonal data with ten extra indices in row and column $g$, so an impossible diagonal at the reference point has vanishing falling product. The other factorials in the scaling clear all remaining denominators. This gives a polynomial with integer coefficients in $z$. For each power the program applies the specified functional, including its polynomial multiplication, and checks the resulting nonzero coefficient matrices by exact positive pivots. Thus the test holds at every allowed $z\ge0$.

\head{The occupation bound.}
For the three forms $x,x,y$ of degrees $5,5,15$, use \eqref{stationlist}. Denote the seven listed moments and their partners by $g_i,h_i$, in order $(1,0),(1,1),(1,2),(2,1),\ldots,(2,4)$, starting at index zero. Put
\[
 T=g_{2,4}\ \text{in the two-index notation},\qquad
 U=-[D^{N_*}]P,\qquad
 N_*=\begin{pmatrix}0&1&4\\1&4&0\\4&0&11\end{pmatrix}.
\]
In a natural basis of $x$ with occupations $\mu_j$ these numbers satisfy
\[
 T=\sum_j\|a(a_jx)y\|^2,\qquad
 U=\sum_j\mu_j\|a(a_jx)y\|^2.
\]
The first identity follows from \eqref{density}. For the second, contracting the four indices that stay in the middle color gives the one-particle matrix of $x$ between its incoming and outgoing single indices. Its diagonal entry $\mu_j$ leaves the four indices of $a_j x$ exchanged with the last color in both directions. The shuffle of blocks has sign $-1$ since $\sum_{a<a',b>b'}(N_*)_{ab}(N_*)_{a'b'}$ is odd. This gives the stated coefficient.

The first part of the file gives a positive integer $Q$, seven nonnegative integers $w_i$ and the identity
\begin{equation}\label{occup20}
 \sum_c L_c(P)=1000\sum_{i=0}^6 w_i(A g_i-B h_i)
     +Q\bigl[B(1000U-760T)-A g_0\bigr].
\end{equation}
Use the real signed orbits of the two repeated odd inputs. We delete the full-contraction terms as in Section~\ref{finiteverify}, since $a(x)y=0$ at a maximizer. If $F\ge Y_0$, each term in the first sum is nonpositive. Thus $U-(19/25)T\ge Y_0/1000>0$, which proves part 1.

\head{The two squared norms.}
For the three forms $\omega,\theta,t$ of degrees $4,5,15$ put
\[
 X=\|\omega\wedge t\|^2,\qquad V=\|\theta\wedge t\|^2,\qquad
 Z=\|a(\theta)(\omega\wedge t)\|^2.
\]
Write $g$ for the diagonal table coefficient. It equals one. For each of $X,V$ sum the coefficients with unchanged spectator, respectively $N_{11}=5$ and $N_{00}=4$. For $Z$ take the negative of the sum over $N_{11}=0$. Indeed merge colors zero and two and exchange all five particles of color one with the merged form. This is the same signed two-color contraction as in \eqref{stationlist}. The sign is $(-1)^5$. A table with $N_{01}=4$ or $N_{10}=4$ vanishes by $a(\omega)\theta=0$, since it contracts all four indices of $\omega$ with $\theta$ on one side. There is no repeated input in this polynomial.

The second part of the file supplies $Q>0$ and $w\ge0$ and verifies
\begin{equation}\label{gap20}
 \sum_c L_c(P)
   = (990Q+981w)A^2g-1000AB(QV+wX)-1000Q B^2 Z.
\end{equation}
The nonnegative left side yields part 2 when $X\ge981Y_0/1000$.

The program \texttt{verify\_20.py} checks \eqref{occup20} on 51 signed orbits, with 36 sectors per channel and 649 positive definite coefficient matrices in all. It checks \eqref{gap20} on 130 transpose orbits, with 30 sectors per channel and 950 positive definite coefficient matrices. Zero coefficients are omitted in these counts.

\subsection{The four-form estimate on the orthogonal complement}

It remains to prove part 3 of Proposition~\ref{three20}. Choose a maximizing pair of unit forms $x,y$ of degrees $4,15$ on $19+r$ orbitals and put $G=\|x\wedge y\|^2$. Assume $G>Y_0$. Use $P$ on $x,x,y$ and the moments in \eqref{stationlist}. The repeated degree is now even. In the notation of this subsection write
\[
 z=(r-10)/12,\qquad b=5+6z,\qquad
 A=36(b+1)(b+2),\qquad B=(b+8)(b+9).
\]
The only comparison with another cut is
\[
 \mathcal C=42(b+3)(b+4)h_{2,4}
          -72(b+1)(b+2)\|a(x)(x\wedge *y)\|^2\ge0 .
\]
Indeed $h_{2,4}=G\|x\wedge *y\|^2$. The squared norm of $a(x)$ on degree $r+8$ is bounded by
\[
 D(4,11,r+4)\le D(5,11,r+4)
   =Y(2,5,b+2)=Y_0\frac{42(b+3)(b+4)}{72(b+1)(b+2)} .
\]
For the inequality add a new orbital to the four-form and to the ambient space. The equality is the sixteen-particle theorem. This proves the comparison under our assumption.

The file \texttt{particles20-4.json} uses the Fischer tests \eqref{fischertest} with reference dimension $29$ and the shift $12z$ on the complemented coordinate. Columns are in powers of $z$. Its identity is
\[
 \sum_{i,j} b_{ij}(z)(A g_{i,j}-B h_{i,j})
       = \sum_{\nu}\mathcal F_\nu(z)+c(z)\mathcal C ,
\]
where $\mathcal F_\nu$ denotes the positive tests including their weights as in \eqref{certid}. All multiplier coefficients are nonnegative and $b_{1,0}(0)>0$. The program \texttt{verify\_20\_four.py} checks the identity by the calculation of Section~\ref{finiteverify}. For the comparison, complement the last color, merge it with color zero, and sum the coefficients for which the middle color has no diagonal entry. The four-particle exchange sign is positive and the sum gives $\|a(x)(x\wedge *y)\|^2$. The real orbits now have unsigned row and column swaps of the first two colors. The 38 orbit identities have degree at most four on the left. The calculation checks all powers on the right, including the cancellation of any higher powers. There are 21 positive weights on the left, 210 positive definite blocks in 59 Fischer sectors and three positive coefficients of $c$. By \eqref{stationlist} the left side is negative and the right side nonnegative. This proves part 3 and completes the proof of Proposition~\ref{three20}.

\section{Reduction of the fifth cut to the fourth in one fewer dimension}\label{reduction5}

\begin{theorem}\label{fivefour}
For every positive odd $q$ and every nonnegative even $r$,
\[
                         D(5,q,r)=D(4,q,r).
\]
If $q\ge15$, $r\ge4$ and $q+r\ge25$, then in every maximizing pair $x,y$ of degrees $5,q$ there is a unit orbital $e$ such that
\[
          x=e\wedge\omega,\qquad a(e)y=0,\qquad a(e)\omega=0 .
\]
In particular, the fifth-cut conjecture for even particle and orbital counts is equivalent to the fourth-cut conjecture with an odd particle count in an odd dimension.
\end{theorem}

The distinction between the two fourth-cut problems is important. The known theorem at the fourth cut for even particle and orbital counts gives $D(4,q-1,r)$. Here we must allow the $q$-form a further orbital and a further particle. The theorem removes the entire fifth-degree obstruction without assuming the fourth-cut conjecture in this larger space.

\begin{proof}
Put
\[
 Y=Y(2,(q-1)/2,r/2)
   =\frac{(q+1)(q+3)(r+2)(r+4)}{8(q+r+1)(q+r+3)}.
\]
By the paired example and extension of a four-form by a new orbital,
$Y\le D(4,q,r)\le D(5,q,r)$. If $q\le13$ or $q+r\le23$, our results through eighteen particles or 28 orbitals and those of Kuprel give $D(5,q,r)=Y$. At $r=0$ use duality. At $r=2$ use the two-hole bound of Kuprel \cite{Kuprel}.

It remains to consider the range in the second assertion. We prove below the following two statements with the same constants as in Proposition~\ref{three20}.
\begin{enumerate}
\item At a maximum $F=D(5,q,r)\ge Y$, some occupation of the five-form exceeds $19/25$.
\item For unit forms $\omega,\theta,t$ on $4+q+r$ orbitals, of degrees $4,5,q$ with $a(\omega)\theta=0$, put
\[
 X=\|\omega\wedge t\|^2,\qquad V=\|\theta\wedge t\|^2,\qquad
 Z=\|a(\theta)(\omega\wedge t)\|^2.
\]
Then $X\ge981Y/1000$ implies $V/Y+Z/Y^2\le99/100$.
\end{enumerate}
Choose a natural orbital $e$ as in the first statement. If its occupation $\mu$ were less than one, Lemma~\ref{residualtest} would give $X>981Y/1000$ and $V/Y+Z/Y^2\ge1$, contrary to the second statement. Hence $\mu=1$. The number projection identity gives $a(e)y=0$. The remaining product is on $e^\perp$ and its squared norm is bounded by $D(4,q,r)$. This proves both conclusions subject to the two estimates.
\end{proof}

\subsection{The two polynomial inequalities}

We give integer certificates for the two statements in the proof. Use the two sets of inputs from Section~\ref{twenty}, now of degrees $(p,5,q)$ on $d=p+q+r$ orbitals. For $p=5$ take $x,x,y$ and for $p=4$ take $\omega,\theta,t$. Use the channels $-1,2,0$ in the first case and $-1,2,1,0$ in the second. Define $g_i,h_i,T,U$ as in \eqref{occup20} and its derivation, replacing the last diagonal entry of $N_*$ by $q-4$. All the coefficient rules there and for \eqref{gap20} are unchanged. Indeed the last diagonal determines the number of particles staying in color two. Increasing $q$ adds just this many particles to that entry in each table. The off-diagonal exponents still determine the whole table.

The data specify functionals $L_c$ on the original real coefficient coordinates as in Section~\ref{harmonic20}. We will verify $\sum_c L_c(P)\ge0$. After division by a common positive factor the two identities have right sides
\begin{align}
 &\tau+\frac{U-(19/25)T}{Y}
   +\sum_{i=0}^6\left(\alpha_i+\beta_i\frac{Y_*}{Y}\right)
                 \left(g_i-\frac{h_i}{Y}\right),\label{bivocc}\\
 &\tau+\alpha\left(\frac{981}{1000}-\frac{X}{Y}\right)
                      -\frac VY-\frac{Z}{Y^2}.\label{bivgap}
\end{align}
Here $Y_*$ is the value at the initial point of the relevant region, the multipliers $\alpha_i,\beta_i,\alpha$ are nonnegative and $\tau$ is at most $-1/1000$ in \eqref{bivocc} and at most $99/100$ in \eqref{bivgap}. Constants stand for multiples of the diagonal coefficient $1$. As $h_i=F g_i$ and $g_i\ge0$, the first inequality gives $U-(19/25)T\ge Y/1000$, proving the occupation assertion. The second gives the required bound for the sum.

\head{Regions and coordinates.}
For $p=5$ take $(q_0,r_0)=(19,14)$ and for $p=4$ take $(q_0,r_0)=(25,20)$. The two regions with initial point $(Q,R)=(q_0,r_0)$ are parametrized by $z,w\ge0$ as follows.
\[
\begin{array}{c|cc}
\text{chart}&q&r\\\hline
4 & Q+20z & R+20z+20w\\
5 & Q+20z+20w & R+20z
\end{array}
\]
Together they contain all $q\ge q_0$, $r\ge r_0$. The remaining parameters lie on the following rays, where $z\ge0$.
\[
\begin{array}{c|cc|l}
\text{chart}&q&r&\text{initial points}\\\hline
6 & Q+20z & R & R=4,6,\ldots,r_0-2,\quad Q=\max(15,25-R)\\
7 & Q & R+20z & Q=15,17,\ldots,q_0-2,\quad R=10
\end{array}
\]
Only integer degrees of the indicated parities are used in the representations.

For the polynomial coordinates put $A=D_0E_0$ and $B=GH$, where
\[
 D_0=(q+1)(r+2),\quad E_0=(q+3)(r+4),\quad G=q+r+1,\quad H=G+2.
\]
In charts 4 and 5 use
\[
 (P_0,\ldots,P_4)=(A^2,AB,B^2,D_0^2 E_0 G,D_0G^2H).
\]
Write $P_i^*$ for the value at $(Q,R)$. The nine rows in each functional multiply $P_i/P_i^*$ for $0\le i\le4$, then $20wP_i/(GP_i^*)$ for $1\le i\le4$. The common positive factor in the two identities is $P_0/P_0^*$. In particular, dividing the second and third coordinates by this factor yields $Y_*/Y$ and $(Y_*/Y)^2$. In \eqref{bivocc} only $\alpha_0,\alpha_1,\alpha_2$ are used along with all seven $\beta_i$. On rays the rows are in increasing powers of $z$. The common factor is $A/A^*$ in \eqref{bivocc} and $(A/A^*)^2$ in \eqref{bivgap}, with $A^*=A(Q,R)$. Here all $\beta_i$ are zero.

In \texttt{reduction.json} the rows use the transpose representatives of Section~\ref{twenty} for $(p,5,15)$. Divide them by \texttt{denominator}. Divide \texttt{tau} and \texttt{weights} by \texttt{scale} to obtain $\tau$ and the listed multipliers in order. As before, the identities are checked on 51 signed or 130 transpose orbits, respectively, after deleting the coefficients that vanish by full contraction.

\subsection{Polynomial tests with two varying degrees}

We use the projected columns and the formula for their matrix entries in Section~\ref{harmonic20}. We explain how two unbounded degrees enter this computation, and which columns are needed. Throughout, we make the substitution $\phi_c$ before setting the remaining diagonal variables to one.

\head{Reference sectors.}
Take $q=15,r=14$ as reference and use the margins $m=(p,5,15)$, replacing $m_c$ by $d-m_c$ when $c\ge0$. Set $g=2$ for the original channel and $g=c$ otherwise. The chosen index has the largest margin. In channels $0,1$ set $s=1-c$. For the actual parameters the shifts of the reference data are
\[
\begin{array}{c|ccc|cc}
 c & \Delta u & \Delta v & \Delta h & \Delta a_g & \Delta b_s\\\hline
 -1 & q-15 &0&0&q-15&\text{--}\\
  2 & r-14 &0&0&r-14&\text{--}\\
 0,1 & r-14&q-15&0&r-14&q-15
\end{array}
\]
All other components of $a,b$ and $k$ stay fixed. To check this, use
\[
 0\le h\le\min m_i,\quad
 \max(0,|m|-d-2h)\le v\le |m|-m_g-2h,\quad
 u=|m|-2v-3h.
\]
For $p=4$ the lower endpoint in channels $0,1$ is respectively $q+1-2h$ and $q-1-2h$. For $p=5$ the lower endpoint in channel $0$ is $q-2h$. In all three cases $v+h\ge m_s$. In every channel $v+h\le m_g$ for admissible sectors. In fact the excess of the other two margins together over $m_g$ is at most one. If it is one the only possible exception has $h=0$ and $u=-1$, which is excluded. At $r=4$ some sectors may disappear, including the original channel with $h=v=0$. Keeping the extra tests is harmless. This proves that every actual sector is represented.

Index the columns by $0\le j\le k$. In channels $-1,2$ take $l=(j,k-j,0)$. In channels $0,1$ take
\[
\begin{array}{c|ccc}
 \text{charts}&l_2&l_s&l_g\\ \hline
 4,7 &j&k-j&0\\
 5,6 &j&0&k-j .
\end{array}
\]
Write the exponents as $(\xi,\eta)=(a+l,b+l)$, and put
\[
 X_0=\max_j \xi_g,\quad L_x=2(u-X_0+k),\qquad
 Y_1=\max_j \eta_s,\quad L_y=2(v-Y_1+k).
\]
In channels $-1,2$ use $Y_1=0$, $L_y=v$ instead. Multiply each matrix in the harmonic formula by the same positive scalar for all its entries,
\[
       (u+v+1)_{\underline k}(k!)^2 X_0!\,Y_1!\,L_x!\,L_y! .
\]
The entry with index $gg$ in the first symmetric power is one after substitution. In channels $0,1$ the cofactor entry $ss$ is also one, by the two-by-two determinant on indices $g,2$. The variable factorials thus give just $X_0!/N_{gg}!$ in the first power and, in channels $0,1$, $Y_1!/N'_{ss}!$ in the second, where $N,N'$ are the two tables. Their falling product lengths are invariant under the shifts above. All remaining factorials are cleared by the fixed factors of the scaling.

For completeness, the verifier checks after every differentiation at the reference that both margins at the distinguished index are at least half the total of that table. Hence any off-diagonal assignment that occurs after increasing the margins was already included at the reference. Indeed the smallest possible distinguished diagonal is at least the sum of those two margins minus the total. Upon decreasing a margin, the falling product is zero whenever that diagonal would be negative. Consequently the scaled matrices are exact polynomials on the full stated regions.

\head{Restrictions at a vanishing contraction.}
On the rays we test all columns. For charts 4 and 5 we can use the linear equations satisfied by each vector before forming its diagonal matrix coefficient. They hold separately in every invariant summand of Lemma~\ref{irrep20}. Write $e_j$ for the $j$th projected divided column and $E_{ij}$ for the infinitesimal transfer from color $j$ to color $i$. In the harmonic representation
\[
                 E_{ij}=X_i\partial_{X_j}-Y_j\partial_{Y_i}\quad(i\ne j).
\]
It commutes with projection onto the harmonic kernel, by the invariant splitting. On exterior weight spaces $E_{ij}^t/t!$ transfers each choice of $t$ particles from the source to the destination with its exterior sign. This follows by expanding the change of colors $I+zE_{ij}$. Transferring all particles of one input into a complemented input computes the wedge with that complement. Filling the complemented input to the top degree instead contracts the transferred particles with its original form, leaving the other particles in the source color. Both assertions follow by expanding in the determinant basis, where only the complementary indices can fill the top degree.

For the repeated five-form, $a(x)y=0$ by the maximizing equation and $a(x)^2=0$. In channels $-1,2$ swapping colors zero and one acts by $-1$ on the input. It sends the projected column $e_j$ to $(-1)^{v+h}e_{k-j}$, using the cofactor and determinant factors. We therefore use
\[
            e_j+(-1)^{5+v+h}e_{k-j}\qquad (0\le j\le k/2)
\]
and keep a central column only when its sign is positive. In channel $2$, $E_{20}^5$ and $E_{21}^5$ kill the input since $x\wedge *y=0$. When $h=0$ and $v\le5$ this deletes the two endpoints. Indeed $k=v$ and $\eta_2=0$, and the two operators act nontrivially just at $j=k$ and $j=0$ respectively. Their images there are nonzero since after the transfer the corresponding monomial has no common $X_i,Y_i$ factor and is already harmonic.

For $p=4$, the condition $a(\omega)\theta=0$ gives $E_{01}^4=0$ on the input in channel $0$, and $E_{10}^4=0$ in channel $1$. As $\xi_s+\eta_g=k-j$, for $k=4$ the only column with a nonzero image is $e_0$. In either chart the transfer leaves no common factor, so the image stays nonzero after projection. We delete this column.

For $p=5$ in channel $0$ we have $E_{02}^5=0$ on the input. We restrict the test when $u+v+h=d$. Here $v=q-2h$, $k=5-h$, $a_2=h$ and $b_2=0$. In chart 4 just $e_k$ has nonzero image, so we delete it. In chart 5 the image of $e_j$ is a fixed divided monomial times
\[
 C_j=(-1)^{k-j}\binom5{h+j}
              \frac{(X_0+h)!}{(X_0-j)!}\frac{k!}{j!}.
\]
Indeed $h+j$ derivatives act on $X_2$ and $k-j$ on $Y_0$, and the resulting monomial is harmonic. Since all $C_j$ are nonzero, the kernel is spanned by the $k$ independent columns
\[
          (k-j)(X_0-j)e_j+(h+j+1)(j+1)e_{j+1},
                   \qquad 0\le j<k .
\]

\head{Coefficient tests.}
Finally, in channels $0,1$ of charts 4 and 5, rescale the columns by positive factors $(T_0+20z)^i T_0^{i_{\max}-i}$ with $T_0=Q$ in chart 4 and $T_0=R$ in chart 5. The exponents $i\in\{0,1,2\}$ are given by \texttt{mx} at each reference $(c,u,v,h)$, after the five-form restrictions and before the four-form deletion. This changes the polynomial coefficients while preserving positivity at each parameter.

The program \texttt{verify\_reduction.py} applies the functionals and the indicated column operations, then tests every nonzero coefficient matrix by exact integer pivots after deleting identically zero rows and the matching columns. The counts for charts 4 and 5 and for each ray are respectively $7719,8000,649$ for \eqref{bivocc}, and $9712,9712,950$ for \eqref{bivgap}. The 24 regions give $52\,036$ positive definite matrices after these deletions. The two identities and coefficientwise positivity prove both estimates, completing Theorem~\ref{fivefour}.

\section{The fifth and sixth cuts in every even dimension}\label{cones5}

\begin{theorem}\label{allfive}
For every positive odd $q$ and every nonnegative even $r$,
\begin{equation}\label{sharp45}
 D(4,q,r)=D(5,q,r)=Y(2,(q-1)/2,r/2)
   =\frac{(q+1)(q+3)(r+2)(r+4)}{8(q+r+1)(q+r+3)}.
\end{equation}
In particular, Yang's conjecture holds at both $K=5$ and $K=6$ for all even $M=2m\ge N=2n\ge6$. The sharp maxima, in order, are
\[
 \binom{n-1}{2}\binom{m-n+2}{2}\bigg/\binom{m-1}{2},
 \qquad
 \binom n3\binom{m-n+3}{3}\bigg/\binom m3 .
\]
The same maxima hold at the complementary cuts of positive degree.
\end{theorem}

Theorem~\ref{fivefour} leaves a four-form and an odd form in odd dimension. Adding an orbital to the odd form would increase the proposed bound. We instead contract four particles out of that form, keeping the ambient dimension fixed. The multiplier of the fourth contraction can have either sign. The comparison bounds that contraction tightly enough to keep the sum of the weighted moments positive.

\begin{proof}
By Theorem~\ref{fivefour} it suffices to prove the upper bound for $D(4,q,r)$. For $q\le13$, $q+r\le23$ or $r\le2$ use the initial cases in its proof, including the matching bound for $D(5,q,r)$. We proceed by induction on $q$, with all even $r$ allowed. Henceforth
\[
              q\ge15,\qquad r\ge4,\qquad q+r\ge25 .
\]
Put
\[
\begin{aligned}
  A&=(q+1)(q+3)(r+2)(r+4),& B&=8(q+r+1)(q+r+3),\\
  X&=(q-1)(q-3)(r+6)(r+8).
\end{aligned}
\]
By induction and symmetry,
\begin{equation}\label{lowerfour}
               D(4,q-4,r+4)=D(4,r+4,q-4)=X/B .
\end{equation}
Let $x,y$ be a maximizing pair of unit forms of degrees $4,q$ and set $F=\|x\wedge y\|^2$. Use $P$ on $x,x,y$. In \eqref{stationlist} take the indices $(1,0),(1,1),(1,2),(2,1),\ldots,(2,4)$, in that order, and denote the two lists by $g_i,h_i$ starting at $i=0$. Thus $g_0=1$, $g_i\ge0$ and $h_i=Fg_i$.
Put
\[
        g_6=\|a(x)y\|^2=\|x\wedge *y\|^2,\qquad
        Z=\|a(x)(x\wedge *y)\|^2 .
\]
The first norm formula for $g_6$ follows by using the rank-one fourth density of $x$ in the trace formula. The second follows by Hodge duality. The adjoint of multiplication by $x$ has squared norm at most $X/B$ on the output degrees $q$ and $r+8$ by \eqref{lowerfour}. Consequently
\begin{equation}\label{conecompare}
         C_0=Xg_0-Bg_6\ge0,\qquad C_1=Xg_6-BZ\ge0 .
\end{equation}

The polynomial identities proved below have the form
\begin{equation}\label{coneid}
 \sum_{i=0}^6 \beta_i(A g_i-Bh_i)
       =L_{-1}(P)+L_0(P)+\beta_7 C_0+\beta_8 C_1 ,
\end{equation}
where both functionals are nonnegative on the indicated inputs and
\begin{equation}\label{conesigns}
  \beta_i>0\quad(0\le i\le8,\ i\ne6),\qquad B\beta_0+X\beta_6>0 .
\end{equation}
These signs suffice even where $\beta_6<0$. Indeed $0\le g_6\le X/B$, so
\[
     \beta_0+\beta_6g_6
          \ge \min\{\beta_0,\ \beta_0+(X/B)\beta_6\}>0 .
\]
The left side of \eqref{coneid} is $(A-BF)\sum_{i=0}^6\beta_i g_i$. Its second factor is positive and the right side is nonnegative. This gives $F\le A/B$. The paired example attains this bound.

For the sixth cut apply Lemma~\ref{transfer} with $p=6$, $l=N-6$ and $b'=M-N$. Its factor $N(M-N+6)/(6M)$ takes the fifth value to the sixth. The paired states give equality. Complementary spectra and convexity give the remaining conclusions.
\end{proof}

Two consequences will be useful. First, in the inductive range, equality forces both comparisons in \eqref{conecompare} to be equalities. In particular, for any maximizing $x,y$ above, the pair
\[
                  x,\qquad (B/X)^{1/2}a(x)y
\]
maximizes the problem with $q$ replaced by $q-4$ and $r$ by $r+4$. Indeed the second form has unit norm, and the absolute inner product of the new product with $y$ is $(X/B)^{1/2}$.

Second, by symmetry \eqref{sharp45} settles the fourth cut in every odd dimension and the fifth whenever the two other degrees have opposite parity. If both other degrees are even, append a fresh orbital to one of them. This leaves the product norm and the proposed value unchanged and gives the upper bound at the fifth cut in this case as well. Thus at $K=5$ the value $Y(2,\lfloor(N-5)/2\rfloor,\lfloor(M-N)/2\rfloor)$ holds whenever $M$ is even or $N$ is odd.

\subsection{The two polynomial regions and the boundary rays}

We prove \eqref{coneid} and \eqref{conesigns} with integer polynomial coefficients. In the two regions and on each ray use $t=t_0+z$, where $z,w\ge0$. The letters $Q,R$ in the last two rows denote fixed integer degrees.
\[
\begin{array}{c|ccc|l}
\text{chart}&q&r&t_0&\text{fixed degrees}\\ \hline
4&t&t-1+w&25&\\
5&t+1+w&t&14&\\
6&t&R&\max(15,25-R)&R=4,6,8,10,12\\
7&Q&t&\max(4,25-Q)&Q=15,17,19,21,23
\end{array}
\]
These twelve sets cover the inductive range. Indeed after the rays it suffices to treat $q\ge25$ and $r\ge14$, and we split at $r=q-1$.

\head{The coefficient identity.}
Take real parts throughout. Tables of margins $(4,4,q)$ are indexed by the off-diagonal entries at $q=15$, since the last margin is at least the sum of the other two. The $155$ tables give $105$ representatives under transpose and $38$ representatives under transpose and separate swaps of rows or columns zero and one. Take the lexicographically least table of each orbit, reading by rows. The repeated four-form gives sign $+1$ for either swap.

The file \texttt{four-cones.json} lists the charts in the displayed order, with the fixed degrees increasing in each family. The keys $8,-1,0$ give the nine $\beta_i$, the weights of $L_{-1}$ on the $38$ representatives and those of $L_0$ on the $105$ representatives, respectively. A record $(i,j,V)$ adds $q^i r^j V$ on the two regions and $t^i V$ on a ray, where $j=0$ on the rays. Degrees are at most nine on the regions and three on the rays. Each functional reads the real coefficient of just the stated representative with the specified weight. In its symmetric extension to monomials split the weight equally between a representative and its transpose if they differ. Give all other monomials weight zero.

Use the expansion of the moments in Section~\ref{finiteverify}. To compute $Z$ complement the last color by \eqref{colorcross} and sum the coefficients with middle diagonal entry zero as in Section~\ref{twenty}. The exchange sign is positive since the repeated degree is four. The new margins are $(4,4,r+4)$, whose last entry is again at least eight. The off-diagonal data therefore suffice in this sum as well. Substitute in \eqref{coneid}, collect terms on each of the $38$ unsigned orbits and compare all polynomial coefficients. They agree in each chart. The nine polynomials in \eqref{conesigns} have nonnegative coefficients in $z,w$ and strictly positive constant terms.

\subsection{Positivity of the two functionals}

For $c=-1,0$ apply Lemma~\ref{irrep20} to $Q\mapsto L_c(Q\circ\phi_c)$. Use the projected divided columns and matrix scaling of Section~\ref{reduction5} with the following margins and conventions.

\head{Sectors and columns.}
At the reference $q=15,r=14$ the ambient dimension is $33$ and the margins are $(4,4,15)$ and $(29,4,15)$. For $0\le h\le4$ the ranges of $v$ at the actual degrees are
\[
          0\le v\le8-2h\quad(c=-1),\qquad
          q-2h\le v\le q+4-2h\quad(c=0).
\]
Indeed $v$ has the bounds of Section~\ref{reduction5} with $d=q+r+4$. Use $u=|m|-2v-3h$ and discard $k<0$. In channel $-1$ the index $g=2$ has the largest margin, and $u,a_2$ shift by $q-15$. In channel $0$ take $g=0$, $s=1$. Then $v+h\ge4$ and $v+h\le q+r$. Thus $u,a_0$ shift by $r-14$ and $v,b_1$ by $q-15$. In particular $k$ does not change. The falling products of Section~\ref{reduction5} apply also for $4\le r<14$ since negative distinguished diagonal entries give zero.

For $0\le j\le k$ use $l=(j,k-j,0)$ in channel $-1$. In channel $0$ use $l=(0,k-j,j)$ except on chart 6 where $l=(k-j,0,j)$. In channel $-1$ the input is invariant under exchange of the first two colors. Use the columns $e_j+(-1)^{v+h}e_{k-j}$ for $j<k/2$ and, when $k$ is even and $v+h$ is even, $e_{k/2}$ itself. These span the required subspace by the swap calculation of Section~\ref{reduction5}. In channel $0$ retain all columns at this stage.

\head{Polynomial null vectors.}
Denote the resulting symmetric matrix by $H$. The file gives a vector $v_*$ in each of $38$ sectors per chart. Its label $(c,u,v,h)$ uses the reference degrees. The first list applies to charts 4, 5 and 7, the second to chart 6. A triple $(i,j,s)$ adds $s q^i r^j$ to the indicated coordinate. We check $Hv_*=0$ identically. Delete the row and column with index zero, except in sector $(0,19,13,1)$ of charts 4 and 5, where we delete index one. In each case the deleted coordinate of $v_*$ is a nonzero polynomial on the chart. The remaining principal matrix suffices for positivity. Wherever that coordinate is nonzero one can subtract a multiple of $v_*$ from any vector to set its deleted coordinate to zero without changing its quadratic form. Continuity handles the zero set. This argument uses the polynomial matrix on the real parameter region. Only the final application to exterior powers requires integer degrees.

\head{Changes of columns.}
Write $e_i$ for the remaining columns in order, renumbering from zero. The degree of a column matters when testing polynomial coefficients. For example, in the second region the degrees in $w$ of the four diagonal entries for $(0,18,15,0)$ after the first change below are $10,12,14,16$. The corresponding off-diagonal degrees are their pairwise averages. Multiplying the columns by $q^3,q^2,q,1$ places the leading quadratic form at a single degree.

Use simultaneous changes of rows and columns. In charts 4 and 5 replace $e_2$ for $(0,18,15,0)$ by
\[
                         -3q e_0+q e_1+9 e_2 .
\]
In the three sectors
\[
                (0,14,17,0),\quad (0,20,11,2),\quad (0,16,13,2)
\]
use the ordered pair $(-e_0+e_1,e_1)$ on chart 4 and $(-e_0+e_1,q e_0)$ on chart 5. On chart 7 replace $e_2$ for $(0,19,13,1)$ by $r((q-4)e_0+9e_2)$. All unmentioned columns stay fixed. These changes are invertible on their regions.

On chart 5 let $d_i$ be the $w$-degree of the new diagonal entry $i$ and $d_*=\max_i d_i$. Multiply column $i$ by $q^{(d_*-d_i)/2}$. The exponents are nonnegative integers. On both regions expand the resulting matrix as $\sum_j w^j H_j(t)$. For each nonzero $H_j$ separately let $s_i$ be the degree in $t$ of diagonal entry $i$, $s_*=\max_i s_i$. In this matrix multiply column $i$ by $t^{\lfloor(s_*-s_i)/2\rfloor}$. This last change may depend on $j$, since it suffices to prove $H_j(t)\succeq0$ separately for every $j$.

\head{Coefficient tests.}
After these operations take all coefficients in $z=t-t_0$. Each nonzero coefficient matrix is positive definite after removal of zero rows and matching columns. The program \texttt{verify\_cones.py} checks this by exact integer pivots. The numbers of matrices in charts 4 and 5 are $2493$ and $3435$, and each ray of charts 6 and 7 contributes $232$ and $178$ respectively. Thus the computation checks $7978$ matrices, $456$ polynomial null vectors and $456$ orbit identities. The nine sign tests in each chart have $468$ nonzero coefficients in total. This proves positivity and completes the verification of Theorem~\ref{allfive}.

\subsection{A third moment and equality at cuts four and five}

\begin{proposition}\label{eq45}
In \eqref{sharp45} suppose $q\ge15$, $r\ge4$ and $q+r\ge25$. Write $a=(q-1)/2$ and use $m=2+a+r/2$ pairs. Up to phases and a common change of orthonormal basis, all maximizing input pairs are
\[
  (F_2,w\wedge F_a)\quad\text{at degree four},\qquad
  (v\wedge F_2,w\wedge F_a)\quad\text{at degree five},
\]
where $v,w$ denote distinct extra orbitals as in Theorem~\ref{main}. At these cuts every maximizing state is pure and is given by the normalized product.
\end{proposition}

\begin{proof}
By Theorem~\ref{fivefour} the degree-five statement for pairs follows from the degree-four one. Let $x,y$ be a maximizing pair of degrees $4,q$ and put $d=4+q+r$. Write $S=\gamma_x^{(1)}$, $T=\gamma_y^{(1)}$. We show
\begin{equation}\label{trace45}
             \Tr\bigl(((d-1)S-4\id)^2(\id-T)\bigr)=0.
\end{equation}
In the paired example $S$ is $4/(d-1)$ on the paired space and $T$ is one on the remaining orbital. The point of the third moment is that it detects the latter orbital without specifying it in advance.

Let $[A]$ denote the real coefficient of table $A$ in $P$ on $x,x,y$. Use the four tables
\[
\begin{aligned}
 A&=\begin{pmatrix}1&3&0\\3&1&0\\0&0&q\end{pmatrix},&
 B&=\begin{pmatrix}1&3&0\\3&0&1\\0&1&q-1\end{pmatrix},\\
 C&=\begin{pmatrix}0&3&1\\4&0&0\\0&1&q-1\end{pmatrix},&
 D&=\begin{pmatrix}0&4&0\\4&0&0\\0&0&q\end{pmatrix}.
\end{aligned}
\]
Interchanging the first two rows gives respectively a single exchange, a three-cycle, a single exchange and the identity. The two exchanges have sign $-1$, the cycle sign $+1$. Indeed moving each selected orbital to the front of its own list in both determinants produces the entries of the one-particle densities. Permuting the selected orbitals then gives the sign and summing their indices gives a cyclic trace, as in \eqref{rotation}. Thus
\[
 [A]=-\Tr S^2,\qquad [B]=\Tr(S^2T),\qquad
 [C]=-\Tr(ST),\qquad [D]=1 .
\]
The left side of \eqref{trace45} is the functional
\[
 \mathcal T(P)=-(d-1)^2([A]+[B])
        -8(d-1)(4[D]+[C])+16(d-q)[D].
\]

Apply the channel $0$ calculation above to $\mathcal T$, splitting the weights between transposed tables as before. In the projected divided columns all sector matrices vanish identically except for
\[
               (0,18,15,0)\qquad\text{and}\qquad (0,16,16,0).
\]
In the first sector the matrix of $\mathcal T$ annihilates the same vector $v_*$ as the matrix of $L_0$, with strictly positive first coordinate on each chart. In the second sector there is no deletion. For $L_0$ both remaining matrices have order four and are positive definite at $z=w=0$ on each chart. These are direct polynomial tests, supplied in \texttt{verify\_equality.py}.

In fact the two remaining matrices of $L_0$ are positive definite throughout the chart. For a ray this follows from the coefficient tests and invertibility of the changes of columns. In either region the coefficient of $w^0$ is positive definite at $z=0$. Its own change of columns is invertible and all its higher coefficients in $z$ are positive semidefinite. Adding the higher powers of $w$ preserves strict positivity. Consequently the kernel of $L_0$ in either sector lies in that of $\mathcal T$. Equality in \eqref{coneid} implies $L_0(P)=0$. Each vector in the decomposition of Lemma~\ref{irrep20} must then lie in the kernel of the corresponding positive semidefinite matrix. This gives \eqref{trace45}.

In an eigenbasis of $S$, every vector with eigenvalue different from $4/(d-1)$ must have occupation one in $y$, since $0\le T\le\id$. Such a vector $w$ has occupation zero in $x$. Indeed $y$ is divisible by $w$, so projecting $x$ onto the forms avoiding $w$ leaves the product unchanged, and maximality forces the projection to have norm one. Since $\Tr S=4$, there is exactly one such basis vector. Removing it reduces the problem to $D(4,q-1,r)$ with the same maximum. The equality theorem of Zhang and Cui \cite{fourall} gives the asserted common pairing. The pure-state argument in Section~\ref{eqcases} and the proof of Corollary~\ref{mixed} now apply to these maximizing pairs. Here $w$ spans the only extra line after removing $v$ when present, so the support has dimension one.
\end{proof}

\subsection{Equality at the fourth cut in all odd dimensions}

\begin{corollary}\label{odd4all}
For every odd $q\ge3$ and every even $r\ge2$, the classification at degree four in Proposition~\ref{eq45} holds. Thus for the fourth cut in odd dimension, if both remaining degrees are at least two, the paired examples of Theorem~\ref{main} exhaust the maximizers, including mixed states.
\end{corollary}

\begin{proof}
When $q=3$, extend the four-form by a new orbital. The problem becomes $D(3,5,r)$ with no change in the optimal value. When $r=2$, use the maximizing triple of degrees $4,q,2$ and extend its two-form by a new orbital, giving $D(3,q,4)$ with the same value. In either case the equality proof for the third cut in \cite{GL} gives common pairing with one filled orbital in each of the odd factors. The new orbital is the unique filled line of the extended factor since each orbital in its paired space has occupation less than one. Removing it gives the claim.

For $q\ge5$ and $r\ge4$, only the rays with $q=5,7,\ldots,19$ need further treatment. We already know the sharp value by Theorem~\ref{allfive}. Hence the left side of \eqref{coneid} vanishes for any multipliers. We use eight additional identities in the format of chart 7, now with $r=4+z$ and $z\ge0$. The weights in \texttt{eq-rays.json} are in order of increasing $q$. Only $\beta_7,\beta_8$ need be positive, and both have positive constant terms and nonnegative coefficients in $z$. The bounds \eqref{conecompare} hold by Theorem~\ref{allfive} applied to $q-4,r+4$.

Here are the details for shorter margins. In the orbit identity keep the same formal coordinates of margins $(4,4,15)$. At the actual degree $q$ a negative last diagonal gives a zero coordinate, and the comparison in these formal coordinates still holds before such terms are dropped. In the sector tests take the actual fixed $q$ from the start and use $r=14$ as reference. For each channel take the full list of Lemma~\ref{irrep20} for these margins, with $l=(j,k-j,0)$ in channel $-1$ and $l=(0,k-j,j)$ in channel $0$. Keep the same exchange subspace in channel $-1$. The first and second symmetric powers there have only fixed degrees. Multiply their harmonic formula by
\[
              (u+v+1)_{\underline k}(k!)^2u!\,v!.
\]
For channel $0$ the margins are $(q+r,4,q)$. The largest entry is always the first one and $v+h\le q+4$, so only $u,a_0$ change with $r$. With $X=a_0$, use the factor
\[
        (u+v+1)_{\underline k}(k!)^2X!\,(2(u-X))!\,v!.
\]
The same falling products as before apply in the first power. The second power has fixed degree.

For the vector and column rules label the reference sector by $(c,u+15-q,v,h)$ in channel $-1$ and $(c,u,v+15-q,h)$ in channel $0$. Skip a zero matrix. For every other matrix with a stored vector in the first list of \texttt{four-cones.json}, use the initial segment of that vector of length equal to the matrix size. Check the null equation and the nonvanishing of its first coordinate as a polynomial before deletion. Use the chart 7 column rule and test every coefficient. For $\mathcal T$ repeat the two-sector check in Proposition~\ref{eq45} with these same labels. At $z=0$ the two indicated principal matrices for $L_0$ are positive definite, and the first coordinate of the common null vector has positive constant term and nonnegative coefficients. The program \texttt{verify\_odd4.py} checks these identities and the $1397$ coefficient matrices, $151$ for $q=5$ and $178$ for each remaining ray.

Thus \eqref{trace45} holds, and the same argument removes the unique extra orbital. Permuting the two remaining degrees exchanges the roles of the input and the complemented output. The support argument of Corollary~\ref{mixed} gives purity in either order.
\end{proof}

\subsection{The fifth cut in even dimension and at odd particle number}

\begin{theorem}\label{eq5all}
Let $q,r\ge2$, with at least one of $q,r$ even. Write
$a=\lfloor q/2\rfloor$, $b=\lfloor r/2\rfloor$. Then
$D(5,q,r)=Y(2,a,b)$. All maximizing pairs are, up to phases and a common change of orthonormal basis,
\[
               x=v\wedge F_2,\qquad y=w\wedge F_a
\]
on $2+a+b$ pairs with the extra factors of Theorem~\ref{main}. Every maximizing $(5+q)$-particle state is pure and given by the normalized product.
\end{theorem}

\begin{proof}
Take first $q$ odd and $r$ even. By Theorem~\ref{allfive} the value is known. We will show that some orbital has occupation one in the five-form $x$. The other input avoids it by maximality. Stripping that orbital then gives equality in the fourth-cut problem on one fewer orbital, and Corollary~\ref{odd4all} gives the classification.

For $q=3$ the equality proof for optimal three-forms in \cite{GL} gives the pair directly. For $r=2$ put $2m=5+q+2$, so $m\ge5$. In a maximizing triple take the two-form in its normal pair basis and multiply it by $x$. Split $x$ by its singleton labels as in Lemma~\ref{cost}. If there are $j=1,3,5$ singletons, there are $l=(5-j)/2$ full input pairs on $m-j$ active sites. For a nonzero block Lemma~\ref{subset} bounds the squared norm of the multiplication map by
\[
        \frac{(l+1)(m-j-l)}{m-j}
\]
times the squared norm of the active part of the two-form. The value for $j=1$ is $3(m-3)/(m-1)$, strictly larger than $2(m-4)/(m-3)$ and $1$. Thus only $j=1$ contributes. The two-form vanishes at the blocked site and is uniform on all other sites by equality in Lemma~\ref{subset}. Both orientations at this one site multiply the same $F_2$, so $x$ has the required occupied orbital.

For $q\ge15$, $r\ge4$ and $q+r\ge25$, apply Theorem~\ref{fivefour}. Its proof also applies when $q=13$ and $r\ge12$ using an additional pair of certificates for \eqref{bivocc} and \eqref{bivgap} in chart 7 with initial point $(13,12)$. In the original channel $13\ge p+5$, and in channels $0,1$ the lower bounds for $v+h$ are $q+1-h$ and $q-1-h$ when $p=4$, and $q-h$ when $p=5$. Thus the same reference sectors suffice, with all columns retained as on the other rays. The checks give $649$ and $950$ positive coefficient matrices, respectively.

\head{Two comparisons at the sharp value.}
It remains to treat the following sets, with the stated parities.
\[
\begin{array}{c|c}
 q&r\\ \hline
 5,7,9,11&4\ \text{or}\ r\ge6\\
 13,15,17,19&4\le r\le23-q
\end{array}
\]
In each case either $5+q\le18$ or $5+q+r\le28$. Hence the ninth cut at particle number $5+q$ is known. This allows us to use the two comparisons of Section~\ref{eighteen} simultaneously.

Use the seven moments $g_i,h_i$ and the numbers $T,U$ from \eqref{occup20}, with last diagonal $q-4$ in $N_*$. Put
\[
\begin{aligned}
 A&=(q+1)(q+3)(r+2)(r+4), & B&=8(q+r+1)(q+r+3),\\
 X&=(q-1)(q-3)(r+6)(r+8), & H&=48(q+r-3)(q+r-1).
\end{aligned}
\]
At a maximizing pair $F=A/B$ and $h_i=Fg_i$. Define
\[
 V=\sum_j\|(a_jx)\wedge x\|^2=5g_0-3g_1+g_2,\qquad
 Z=\sum_j\|x\wedge a(a_jx)y\|^2 .
\]
The formula for $V$ follows from Lemma~\ref{oneleft}, since complementary reductions of $x$ have equal purities. We have
\begin{equation}\label{twocontacts}
                      XV-HT\ge0,\qquad XT-BZ\ge0.
\end{equation}
Indeed, the first comparison is \eqref{double18} since $U_0/V_0=X/H$ for $p=5$. For the second, $D(5,q-4,r+4)=X/B$ by Theorem~\ref{allfive}, and the sum of the squared norms before multiplication by $x$ is $T$.

To read $Z$ from $P$, take $d_0=1$ in \eqref{short18}. The first selected output keeps one particle of $x$ and the second contains $(a_jx)\wedge *y$ at index $j$. Contracting the latter with $x$ gives the Hodge dual of the product in $Z$ up to a phase. Thus
\[
               Z=-\sum_{N_{11}=0} N_{00}[D^N]P_2 .
\]
Here $P_2$ denotes the polynomial with the last color complemented. In this sum only $N_{00}\ge1$ matters, so the two off-diagonal entries in the last row sum to at most nine, even at $r=4$. The coefficient rule is independent of $r$ throughout this range.

For each row of the table we use two identities of the form
\begin{align}
 \sum_{i=0}^6 b_i(Ag_i-Bh_i)
   &=\sum_{c\in\{-1,2,0\}}L_c(P)+b_7(XV-HT)+b_8(XT-BZ)\notag\\
   &\quad+b_9(T-U)+b_{10}(BT-Xg_0).\label{twoidentities}
\end{align}
In each identity $b_7,b_8,b_9$ are strictly positive. The signs of $b_{10}$ are opposite. All three functionals are nonnegative on the inputs under consideration. Since $g_0=1$ and $T\ge U$, the two identities first give $BT=X$ and then $T=U$. In particular $T>0$. In a natural basis of $x$,
\[
                  0=T-U=\sum_j(1-\mu_j)\|a(a_jx)y\|^2 .
\]
A nonzero summand of $T$ therefore supplies the required occupied orbital.

\head{Verification of \eqref{twoidentities}.}
The file \texttt{fifth-equality.json} gives the two identities at fourteen points and on four rays. The rows are coefficients in increasing powers of $r$, with constant rows at the points. Key $8$ lists the eleven multipliers. For channels $-1,2$ use the lexicographically least representatives under the signed swaps and transpose, omitting orbits with conflicting signs. Channel $0$ uses transpose representatives. All three lists use the actual margins $(5,5,q)$. As in Section~\ref{harmonic20}, the functional reads the real coefficient at each representative. The identity test uses the full-contraction deletions.

Apply Lemma~\ref{irrep20} at fixed $q$ with reference $r=14$. In the original channel take the columns and scaling of Corollary~\ref{odd4all} with both repeated degrees now five. For channels $2,0$ the margins are $(5,5,5+r)$ and $(q+r,5,q)$. Use $l=(j,k-j,0)$ and $l=(0,k-j,j)$, respectively. Only $u,a_c$ shift by $r-14$, and the scaling is that of channel $0$ in Corollary~\ref{odd4all} with $X$ there replaced by $a_c$. At $r=4$ omit sectors with $u<0$ or $u+v+h>5+q+r$. These lists are exhaustive since the other two margins together exceed the distinguished one by at most one in the complemented channels, as in Section~\ref{reduction5}.

In channels $-1,2$ use the exchange columns of Section~\ref{reduction5} and in channel $2$ make its endpoint deletion when $h=0$, $v\le5$. In channel $0$ delete $e_k$ when $v=q-2h$ and $k+h=5$. Indeed here $a_2=h$, $b_0=b_2=0$, and $\xi_2=h+j$. Only $j=k$ survives $E_{02}^5$, with nonzero harmonic image as before. All other columns in channel $0$ are retained.

For each resulting real symmetric matrix $M$ compute $\det(I+tM)$ by Newton's identities. At a point every coefficient is nonnegative. On the rays every coefficient is a polynomial in $r-6$ with nonnegative coefficients. Hence this determinant is positive for $t>0$, excluding a negative eigenvalue. The program \texttt{verify\_fifth\_equality.py} checks all $36$ identities, the multiplier signs and the $3104$ nonzero coefficients of positive $t$-degree from $2036$ nonzero matrices. It also checks the additional chart at $q=13$.

\head{Other parities and mixed states.}
Interchanging $q,r$ in a maximizing triple exchanges the input and the complemented output. If both are even, extend the $q$-form by one new orbital. The upper bound for $D(5,q+1,r)$ equals the paired lower bound for $D(5,q,r)$. At equality the new orbital must be the unique filled line of the extended factor, so removing it gives the stated classification. Finally, in every case the support argument of Corollary~\ref{mixed} applies. The five-form determines the filled line and the paired space, and the remaining space has dimension at most one. Thus every maximizing state is pure.
\end{proof}

\section{The seventh cut at twenty particles}\label{seventh20}

\begin{theorem}\label{thmseven13}
For every even $r\ge0$,
\[
 D(7,13,r)=D(6,13,r)=D(7,12,r)=D(6,12,r)
   =84\,\frac{(r+2)(r+4)(r+6)}{(r+14)(r+16)(r+18)} .
\]
In particular, this gives the sharp bounds at $K=7,13$ for twenty particles in any even dimension.
\end{theorem}

The first comparison in Lemma~\ref{oneleft} usually leads to a new cut at the same particle number. At $p=7$, $q=13$ it interchanges the two inputs, so it costs no additional hypothesis. The second comparison uses only the middle cut at fourteen particles. This gives a proof without any information about the other new cuts at twenty particles.

\begin{proof}
It suffices to treat $D(7,13,r)$. Each of the other products embeds isometrically into this problem by adjoining a new orbital to each input of even degree, using different orbitals if both degrees are even. The paired lower bounds agree. Through $r=8$ the value follows from the results through 28 orbitals. Take $r\ge10$. Put
\[
\begin{aligned}
 A&=14\cdot16\cdot18(r+2)(r+4)(r+6),\\
 B&=48(r+14)(r+16)(r+18),\\
 X&=8\cdot10\cdot12(r+8)(r+10)(r+12).
\end{aligned}
\]
Write $F=D(7,13,r)$, so $F\ge A/B$, and choose maximizing inputs $x,y$. For their color polynomial $P$ on the three inputs $x,x,y$ use the moments of \eqref{stationlist}, now in the order
\[
  (g_0,\ldots,g_9)=(g_{1,0},\ldots,g_{1,3},g_{2,1},\ldots,g_{2,6}),
 \qquad h_i=Fg_i.
\]
Use $T=g_9$ and $U$ as in \eqref{occup20}, replacing $N_*$ by the table whose rows are $(0,1,6)$, $(1,6,0)$ and $(6,0,7)$. In particular
\[
 T=\sum_j\|a(a_jx)y\|^2,\qquad
 U=-[D^{N_*}]P,\qquad T\ge U
\]
by the same computation in a natural orbital basis of $x$. Define
\[
 V=\sum_j\|(a_jx)\wedge x\|^2=7g_0-5g_1+3g_2-g_3,\qquad
 Z=\sum_j\|x\wedge a(a_jx)y\|^2.
\]
Complementary reductions of $x$ have equal purities, giving the displayed formula for $V$ from Lemma~\ref{oneleft}. That lemma and Theorem~\ref{fourteentheorem} give
\begin{equation}\label{seventhcomparisons}
                    V-T\ge0,\qquad XT-BZ\ge0 .
\end{equation}
Indeed $D(13,7,r)=F$ and $D(7,7,r+6)=X/B$.

The coefficient rule for $Z$ simplifies in the original variables:
\[
 Z=-\sum_{N_{11}=0}N_{00}[D^N]P_2
   =\sum_{\substack{N_{00}=1\\ N_{01}=N_{10}=0}}[D^N]P .
\]
The first identity is the same complemented contraction as in \eqref{twocontacts}. To get the second, set all entries equal to one except $D_{11}=0$, $D_{00}=1+s$, and take the negative coefficient of $s$ in $P_2$. By \eqref{colorcross} the upper left block of the argument of $P$ is $\operatorname{diag}(s,-1)$. The sign before the outer minus is $(-1)^{N_{11}+N_{20}+N_{21}}=-1$ on the selected tables.

\head{Additional nonnegative combinations of moments.}
For $d=7,13$ form the matrix with indices $0\le i,j\le7$
\[
 C(d)_{ij}=\sum_{s=0}^i(-1)^s
        \binom{7-j}{s}\binom{d-j}{s}\binom{j}{i-s}.
\]
Then $C(d)^{-1}G$ is entrywise nonnegative for
$G_i=g_{1,i}$ if $d=7$, or $G_i=g_{2,i}$ if $d=13$. Indeed apply the two-color representation to the two inputs of degrees $7,d$. On the matrix with first row $(1,1)$ and second row $(t,1)$ the polynomial is $\sum_i(-1)^iG_it^i$. In the summand
$\det^j\otimes\operatorname{Sym}^{7+d-2j}$ the given weight is a line. Its diagonal coefficient equals
\[
 (1-t)^j\sum_s\binom{7-j}{s}\binom{d-j}{s}t^s .
\]
Thus the coordinates of $C(d)^{-1}G$ are the squared projection norms. The distinct orders at $t=1$ prove invertibility.

Use rows $7,5,3,1$ of the inverse for $d=7$ and rows $7,6,\ldots,0$ for $d=13$, each scaled to a primitive integer row by a positive factor. In the first case replace $G_i$ by $g_{\min(i,7-i)}$. In the second take $G_0=g_0$, $G_i=g_{3+i}$ for $1\le i\le6$ and $G_7=0$ by $a(x)y=0$. Denote the resulting twelve rows of length ten by $R_j$.

\head{Certificate identity.}
Use the channels and real coefficients of Section~\ref{reduction5}, now with margins $(7,7,13)$ and the signed orbits for odd repeated degree seven. The certificate gives $25$ nonnegative multipliers $b_0,\ldots,b_{24}$, with $b_0>0$. Set
\[
 (\lambda_0,\ldots,\lambda_9)
    =(b_0,\ldots,b_9)+\sum_{j=0}^{11}b_{13+j}R_j .
\]
The checked identity is
\begin{align}
 \sum_{i=0}^9 \lambda_i(Ag_i-Bh_i)
   &=\sum_{c\in\{-1,2,0\}}L_c(P)
       +b_{10}(V-T)+b_{11}(XT-BZ)\notag\\
   &\qquad +b_{12}(T-U).\label{seventhidentity}
\end{align}
Every term on the right is nonnegative. The left side is $(A-BF)\sum_i\lambda_i g_i$, and the last sum is at least $b_0$ since $g_0=1$. Hence $F=A/B$.

\head{Verification.}
The file \texttt{seventh-13.json} has separate entries for $r=10,12,\ldots,38$ and one entry for $r\ge40$. The rows in each array multiply increasing powers of $r$. The key $8$ supplies the multipliers. The keys $-1,2,0$ supply the functionals with exactly the ordering and normalization in the proof of Theorem~\ref{eq5all}. Delete full contractions at the four positions linking a repeated input to the last one, since $a(x)y=0$. The identity holds on every remaining signed orbit.

Use the columns and harmonic scaling from that proof with repeated degree seven, $q=13$ and reference $r=14$. In the complemented channels the distinguished margin exceeds the sum of the others by $r-7$, so the same labels apply throughout. In channel $2$ delete the exchange endpoint for $h=0$, $v\le7$, and in channel $0$ delete $e_k$ for $v=13-2h$, $k+h=7$. These are the same transfer conditions, with seven applications of the transfer operator. In channel $-1$ the margins are fixed and their sum is at most the ambient dimension.

The program \texttt{verify\_seventh\_13.py} checks the $16$ identities and the signs. It tests the coefficients of $\det(I+tM)$ as in Theorem~\ref{eq5all}. On the ray the coefficients in $t$ are expanded in $r-40$. All resulting coefficients are nonnegative. There are $1968$ nonzero matrices and $3824$ nonzero coefficients of positive $t$-degree.
\end{proof}

\section{All cuts through twenty particles}\label{all20}

\begin{theorem}\label{nine11}
For every even $r\ge0$,
\[
\begin{aligned}
 D(9,11,r)&=D(8,11,r)=D(9,10,r)=D(8,10,r)\\
   &=126\,\frac{(r+2)(r+4)(r+6)(r+8)}
                  {(r+12)(r+14)(r+16)(r+18)} .
\end{aligned}
\]
\end{theorem}

At the ninth cut both comparisons lead to the third cut, one at the original particle number and one at a smaller particle number. A single complemented channel suffices to complete the argument.

\begin{proof}
Once again it suffices to treat the first triple, and the results through 28 orbitals cover $r\le8$. Let $r\ge10$ and write
\[
\begin{aligned}
 A&=126(r+2)(r+4)(r+6)(r+8),\\
 B&=(r+12)(r+14)(r+16)(r+18),\\
 C&=14(r+4)(r+6)(r+8),\\
 D_0&=(r+12)(r+14)(r+16),\qquad X=5(r+10).
\end{aligned}
\]
Choose a maximizing pair $x,y$ and put $F=D(9,11,r)\ge A/B$. Use $P$ on $x,x,y$ and the moments
\[
 (g_0,\ldots,g_{12})=(g_{1,0},\ldots,g_{1,4},g_{2,1},\ldots,g_{2,8}),
 \qquad h_i=Fg_i .
\]
Take $T,U,V,Z$ as in Section~\ref{seventh20} with the new degrees. In particular $T=g_{12}$, the table for $U$ has rows $(0,1,8)$, $(1,8,0)$ and $(8,0,3)$, and
\[
 V=9g_0-7g_1+5g_2-3g_3+g_4,\qquad
 Z=\sum_{\substack{N_{00}=1\\N_{01}=N_{10}=0}}[D^N]P .
\]
The argument for $Z$ is unchanged, since $N_{11}+N_{20}+N_{21}=17$ on these tables.

The third-cut bound of \cite{GL} gives
\[
 D(17,3,r)=\frac{9(r+2)}{r+18}=\frac AB\frac{D_0}C,
 \qquad D(9,3,r+8)=\frac X{r+18}.
\]
By the proof of Lemma~\ref{oneleft}, $FT\le D(17,3,r)V$. Multiplication by $x$ on the three-forms $a(a_jx)y$ gives $Z\le D(9,3,r+8)T$. We obtain
\[
          D_0 V-CT\ge0,\qquad XT-(r+18)Z\ge0.
\]
The identity in \texttt{ninth-11.json} is
\begin{align}
 \sum_{i=0}^{12}b_i(Ag_i-Bh_i)
   &=L_0(P)+b_{13}(D_0V-CT)\notag\\
   &\qquad +b_{14}\bigl(XT-(r+18)Z\bigr)+b_{15}(T-U).
 \label{ninthidentity}
\end{align}
All $b_i$ are nonnegative with $b_0>0$. Since $L_0(P)\ge0$, $T\ge U$, $g_0=1$ and all moments $g_i$ are nonnegative, we get $F=A/B$.

The verification uses the same fifteen points and the same ray as in Section~\ref{seventh20}. Entries under key $8$ give the sixteen multipliers. Entries under key $0$ give the functional on transpose representatives for margins $(9,9,11)$. Each list is in ascending powers of $r$. The test uses the signed orbits with full contractions deleted. In the complemented channel the margins are $(11+r,9,11)$ and $11+r\ge9+11$. Use the same harmonic formula at reference $r=14$, now deleting $e_k$ for $v=11-2h$, $k+h=9$, by the transfer condition $E_{02}^9=0$ on the input. The program \texttt{verify\_ninth\_11.py} checks the $16$ identities and all signs, including the $3792$ nonzero determinant coefficients of positive degree from $1152$ nonzero matrices.
\end{proof}

\begin{corollary}\label{through20}
Yang's bound is sharp at every cut for even particle number $N\le20$ in every even dimension. It is also sharp at every cut for odd particle number $N\le19$ in every odd dimension.
\end{corollary}
\begin{proof}
In even dimension, the even cuts for even $N$ follow from Zhang and Cui \cite{full32}. For the odd cuts it remains after Theorem~\ref{t18} and the earlier results to take $N=20$. By symmetry the smaller degree is one of $1,3,5,7,9$. Apply the one-particle bound, the third-cut theorem of \cite{GL}, and Theorems~\ref{allfive}, \ref{thmseven13} and \ref{nine11}, respectively.

If $M,N$ are both odd and $N\le19$, one of the input degrees $K,N-K$ is even. Adjoin one new orbital to that input, leaving the other input unchanged. Both counts increase by one while the product norm and the three integer parts of the half-degrees are unchanged. This proves the upper bound. The paired examples attain it.
\end{proof}

\section{The third cut with three odd degrees}\label{thirdodd}

\begin{theorem}\label{allthree}
For every $q,r\ge0$, write $a=\lfloor q/2\rfloor$ and $b=\lfloor r/2\rfloor$. Then
\[
                  D(3,q,r)=\frac{(a+1)(b+1)}{a+b+1}.
\]
If $q,r\ge2$, the maximizing pairs and the maximizing mixed states are precisely those of Theorem~\ref{main} and Corollary~\ref{mixed} with $k=1$, without a size condition.
\end{theorem}

Gallardo Loya \cite{GL} proves the value when at least one of $q,r$ is even and singles out the remaining parity class, starting with $(3,3,3)$ and $(3,3,5)$. For three odd degrees the paired example has an extra empty orbital in the normalized output. Here the two terms of Lemma~\ref{residualtest} alone give a poor estimate at small degrees. We keep the loss in the first inequality of that lemma and relate it to the gain in the second. A further constraint couples two multiplication operators on the same input. Both refinements apply to arbitrary degrees.

\subsection{Two inequalities for a residual form}

\begin{lemma}\label{resgain}
Use the setting and notation of Lemma~\ref{residualtest} with $0<\mu<1$. Put
\[
 X=\|\omega\wedge t\|^2,\qquad V=\|\theta\wedge t\|^2,\qquad
 Z=\|a(\theta)(\omega\wedge t)\|^2.
\]
Then
\begin{equation}\label{resgainineq}
          \frac{V}{F}+\frac{Z}{F^2}
          \ge 1+\frac{2\mu}{\epsilon}\left(1-\frac{X}{F}\right).
\end{equation}
\end{lemma}
\begin{proof}
Recall $W=x\wedge y/\sqrt F=e\wedge s+z$, $n=\|z\|^2$, $l+n=\epsilon$ and $D=L_\theta$ on degree $q-1$ in $e^\perp$. Set
\[
 u_0=s/\sqrt{1-n},\qquad P=DD^*/F,\qquad
 b_j=\langle u_0,P^j u_0\rangle,\qquad c=\frac{1-n}{\mu(1-l)}.
\]
Here $0\le P\le I$. Substitution for $u$ in the two equations for the components containing $e$ gives
\[
 l=\epsilon(1-n)b_1,\qquad
 \omega\wedge t=\sqrt{Fc}\,(I-\epsilon P)u_0 .
\]
Consequently
\[
 \frac{X}{F}=c(1-2\epsilon b_1+\epsilon^2 b_2),\qquad
 \frac{Z}{F^2}=c(b_1-2\epsilon b_2+\epsilon^2 b_3).
\]
Since $1=c(1-2\epsilon b_1+\epsilon^2 b_1)$ and
$1-V/F=1-n/(\epsilon(1-l))=c\mu^2b_1$, subtraction yields
\[
 \frac{V}{F}+\frac{Z}{F^2}-1-\frac{2\mu}{\epsilon}
    \left(1-\frac XF\right)
       = c\epsilon^2\langle u_0,P(I-P)^2u_0\rangle\ge0 .
 \qedhere
\]
\end{proof}

For unit forms $\omega,\theta,t$ define
\[
 C=\Rea\langle L_\omega^* L_\omega t,L_\theta^* L_\theta t\rangle .
\]
Suppose the squared norms of both multiplication maps on the degree of $t$ are bounded by $Y>0$. With $d_0=1-X/Y$ we have for every $\rho>0$
\begin{equation}\label{rescov}
 \frac C{Y^2}-\frac VY+
       \left(\frac12+\frac1{4\rho}\right)d_0+\frac{\rho}{4}\ \ge\ 0.
\end{equation}
Indeed $A_0=L_\omega^* L_\omega/Y$ and $B_0=L_\theta^* L_\theta/Y$ are positive contractions. Thus $\|(I-A_0)t\|\le\sqrt{d_0}$ and $\|(B_0-I/2)t\|\le1/2$. Subtracting $V/Y$ from $C/Y^2$ gives at least $-d_0/2-\sqrt{d_0}/2$. Use $2\rho\sqrt{d_0}\le d_0+\rho^2$.

The quantity $C$ has a particularly simple three-color expansion on $(\omega,\theta,t)$. It is the sum of the real coefficients for which $N_{01}=0$. To see this, denote by $J_{i2}$ the identity matrix with its $i,2$ principal block replaced by ones. The action of $J_{i2}$ compressed to the given weight is the Gram operator of merging colors $i,2$, as in \eqref{stationlist}. In the product $J_{12}J_{02}$ the intermediate weight is forced to be the original one. The first map preserves the number in color one, and the last preserves that in color zero. With the spectator factors contracted, the product of the two compressed maps gives the stated inner product up to conjugation. The product matrix has all entries one except for its zero at $(0,1)$.

\subsection{Proof at the third cut}

We first record the needed two-form equality case. Let $q=2a+1$, $r=2b+1$ with $a,b\ge1$, and put
\[
 Y=\frac{(q+1)(r+1)}{2(q+r)}=\frac{(a+1)(b+1)}{a+b+1}.
\]
In a skew normal basis for the two-form on $2+q+r$ orbitals there are $a+b+2$ sites. A block of the input with $2j+1$ singletons has $a-j$ full pairs on $a+b+1-2j$ active sites. By Lemma~\ref{subset} the squared norm of multiplication on every nonzero block is bounded by
\[
  Y(1,a-j,b-j)=1+\frac{(a-j)(b-j)}{a+b+1-2j}
\]
times the squared norm of the active part of the two-form. This is strictly less than $Y$ for $j>0$. Thus $D(2,q,r)=Y$, and equality requires a single blocked site and a uniform two-form on all the other sites. Its unique zero site fixes the blocked plane. Both orientations there multiply the same $F_a$ by equality in Lemma~\ref{subset}.

\begin{proposition}\label{twotests3}
For odd $3\le q\le r$ set
\[
\begin{array}{c|ccc}
     &\alpha&\delta&\beta\\ \hline
 q=3 &19/25&981/1000&63/10\\
 q\ge5&11/15&975/1000&11/2
\end{array}
\]
Every maximizing pair of degrees $3,q$ on $3+q+r$ orbitals has a natural occupation greater than $\alpha$ in the three-form. On $2+q+r$ orbitals, take unit forms $(\omega,\theta,t)$ of degrees $(2,3,q)$ with $a(\omega)\theta=0$. For $q=3$ require also $\langle\theta,t\rangle=0$. If $X\ge\delta Y$, then
\begin{equation}\label{stronggap}
               \frac VY+\frac Z{Y^2}
                     \le\frac{997}{1000}+\beta(1-X/Y).
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{allthree} from Proposition~\ref{twotests3}]
If a remaining degree is zero or one, duality or the one-particle bound gives one. For $q,r\ge2$ with opposite parities use the value and equality argument for the third cut in \cite{GL}. When both are even, extend the $q$-form by a new orbital. The upper bound is unchanged, and at equality the new orbital is the unique filled line of the extended factor. This also proves the classification for two even degrees.

By symmetry take $3\le q\le r$ both odd. In a maximizing pair $x,y$ put $F=\|x\wedge y\|^2\ge Y$. For $q=3$ we make a preliminary rotation. Since $x\wedge x=0$, maximality gives $x\perp y$. A unitary change of the pair preserves the product up to phase. Among unit vectors in their span choose $x$ with largest possible top natural occupation, and take $y$ to be the orthogonal companion. If $e$ is a top natural orbital of this $x$, then $x$ maximizes $\|a(e)x\|^2$ on that span, so
$\langle a(e)x,a(e)y\rangle=0$. In the decomposition of Lemma~\ref{residualtest}, $x\perp y$ now gives $\theta\perp t$ whenever the remainder is present.

For all $q$ let $\mu$ be the largest occupation of $x$. By the proposition $\mu>\alpha$. If $\mu<1$, \eqref{wtest} yields $X\ge\delta Y$, since $(1-\alpha)^2/(4\alpha)\le1-\delta$. The two-form bound gives $X\le Y$. As $2\mu/(1-\mu)>\beta$, Lemma~\ref{resgain} implies
\[
 \frac VY+\frac Z{Y^2}\ge 1+\beta(1-X/Y),
\]
contrary to \eqref{stronggap}. Hence $x=e\wedge\omega$ and $y$ avoids $e$. The two-form result gives $F=Y$ and the common paired basis, with distinct orthogonal singleton lines in the three factors of the volume product. If we rotated two three-forms, undoing the rotation simply rotates their singleton lines. Corollary~\ref{mixed} applies by the same support argument.
\end{proof}

\subsection{Exact verification of the two tests}

\begin{proof}[Proof of Proposition~\ref{twotests3}]
For the occupation test use $(x,x,y)$ with the four moments of \eqref{stationlist} in order $(1,0),(1,1),(2,1),(2,2)$. Put $T=g_{2,2}$ in the two-index notation and
\[
         U=-[D^{N_*}]P,\qquad N_*=
           \begin{pmatrix}0&1&2\\1&2&0\\2&0&q-2\end{pmatrix}.
\]
As in \eqref{occup20}, $T$ is a sum of squared norms of contractions by $a_jx$ and $U$ is the same sum weighted by the respective natural occupations. For the second test use $(\omega,\theta,t)$ and the rules of \eqref{gap20}, replacing $4,5$ by $2,3$. In \eqref{rescov} take $\rho=7/50$. Its two norm hypotheses hold by the two-form bound and $D(3,q,r-1)=Y$ from \cite{GL}. Denote the left side of \eqref{rescov} by $H$.

After a common positive scaling in each case, we express the following quantities as sums of nonnegative channel functionals.
\begin{align}
 &-\frac1{10000}+\frac{U-\alpha T}{Y}
     +\sum_{i=0}^3 \left(b_i+\frac{b_{i+4}}Y\right)
                  (g_i-h_i/Y),\label{occ3id}\\
 &\frac{997}{1000}+\beta d_0-\frac VY-\frac Z{Y^2}
          +b_0(\delta-X/Y)-b_1d_0-b_2 H .\label{gap3id}
\end{align}
All $b_i$ are nonnegative. The first expression forces $U>\alpha T$ by \eqref{stationlist}, and the second gives \eqref{stronggap}. We detail the polynomial verification so that the full range of integer parameters is explicit.

Use respectively $p=3,2$ in the margins $(p,3,q)$ with $p+q+r$ orbitals. For $p=3$ use the channels $-1,2,0$ and the signed orbits with full contractions deleted as in \eqref{occup20}. For $p=2$ use $-1,2,1,0$ and the transpose orbits, deleting $N_{01}=2$ or $N_{10}=2$ by $a(\omega)\theta=0$. When $q=3$ also delete $N_{12}=3$ or $N_{21}=3$ by orthogonality. Set $A=(q+1)(r+1)$, $B=2(q+r)$ and write $A_*,B_*$ for the initial values in each chart. The common scaling is $(A/A_*)^2$. The charts, with $z,w\ge0$, are
\[
\begin{array}{c|cc|rr}
\text{chart}&q&r &p=3&p=2\\ \hline
0&3&3&36&40\\
7&3&5+8z&160&176\\
7&5&5+8z&212&220\\
4&7+8z&7+8z+8w&1411&1304
\end{array}
\]
The last two columns count positive coefficient matrices. At a point each functional is constant and on a ray its rows multiply $1,z,z^2$. In chart 4 the rows multiply
\[
       (A/A_*)^2,\quad AB/(A_*B_*),\quad
       (B/B_*)^2,\quad w A/A_*,\quad w B/B_* .
\]
In \texttt{third-odd.json} divide \texttt{weights} by \texttt{scale} to obtain the $b_i$ in order, separately for each identity. Divide \texttt{forms} by \texttt{denominator} for the channel functionals on transpose representatives. The program checks each identity as a polynomial on every indicated orbit.

In chart 4 use the reference $q=r=9$ and the entry formula and column choices of Section~\ref{reduction5}, with $p,3$ replacing the first two degrees. All columns are retained. The shifts are $q-9,r-9$ in place of $q-15,r-14$. In channels $0,1$ the lower bounds for $v+h$ are $q+3-p-h$ and $q+p-3-h$, at least the respective small margins $3,p$. In all channels the largest margin is at least the sum of the other two. Thus the sector rules and polynomial scaling apply without exceptions. In channels $0,1$ multiply column $j$ by $q^{i_j}$ before taking coefficients, with the nonnegative exponents given by \texttt{levels} at each reference $(c,u,v,h)$.

For the point and rays take the actual fixed $q$ and reference $r=9$. Use all columns of the same form. In channel $-1$ the margins and the sector list are fixed since $r\ge3$. Use the positive scaling
$(u+v+1)_{\underline k}(k!)^2u!\,v!$. In a complemented channel the largest margin is the complemented one, at least the sum of the others. Only $u$ and $a_c$ shift by $r-9$. With $X_0=a_c$ use the scaling
\[
 (u+v+1)_{\underline k}(k!)^2 X_0!\,(2(u-X_0))!\,v!.
\]
Here the cofactor power is fixed and the first power uses the same falling products as in Section~\ref{reduction5}. As before, off-diagonal data requiring a negative original diagonal have functional value zero.

The program \texttt{verify\_third\_odd.py} checks the eight polynomial identities and all $3559$ coefficient matrices by integer arithmetic, deleting zero rows and their columns before positive pivot tests. Lemma~\ref{irrep20} now proves the two inequalities.
\end{proof}

\head{Combined ranges.}
For even $N,M$ the value is now sharp at every cut if $N\le20$ or $M\le28$. Indeed use Corollary~\ref{through20} for the particle bound and Theorems~\ref{t24}, \ref{t26}, \ref{t28} with \cite{Kuprel} for the dimension bound. For these parities, even with no size bound on $N,M$, we have the value whenever $\min(K,N-K)\le6$. This uses Theorem~\ref{allfive} and the known smaller cuts. If one of $p,q,r$ is three we have the value in every parity by Theorem~\ref{allthree}.

If exactly one of the three degrees $p,q,r$ is odd, say $p$, then
\[
       D(p,q,r)\le D(p,q+1,r).
\]
Adjoining one orbital to the second factor preserves both the product norm and the conjectured value. Interchanging $q,r$ if necessary gives the sharp value when $p+q+r\le27$ or $p+\min(q,r)\le19$. In particular the dimension statement holds for all odd $N,M$ with $M\le27$. The paired states attain each of the displayed bounds. For the scope of the equality classifications see Section~\ref{eqcases}, Theorems~\ref{allfive}, \ref{eq5all}, \ref{allthree} and Corollary~\ref{odd4all}.

\head{Scope of verification.}
In version 5.0 \cite{Nie5} we reached twenty particles and the unrestricted fifth cut of B26. Sections~\ref{sec:normalgap}--\ref{sec:powersave} contain the subsequent results, including the proportional regime. The exact checks for Sections~\ref{sec:uniform7}, \ref{sec:reverse7} and \ref{sec:fourblocks} concern finite linear systems and positivity. The rotation estimates and the selection arguments in Section~\ref{sec:powersave} are proved analytically. Section~\ref{sec:yang-large} is also analytic. The Lean files concern earlier auxiliary statements.

The Lean files retained from version 2.0 verify 28 supporting statements. They include the scalar identity for the subset inequality, two ratios of the paired value, the active-site count, a complex cross Gram bound, and scalar inequalities for transfer, exchange and deficits. The moment identity, the two-copy comparison, the uniform estimates, the stability theorems and the classifications are proved in the text. Separate checks test exterior signs, normalized traces, rational transfer matrices and numerical constants. The exact certificates in Sections~\ref{fourteen}--\ref{thirdodd} are verified by the accompanying programs. They establish polynomial identities and positivity in the stated coordinates. The representation arguments, reductions, parameter coverage and deductions from the certificates are mathematical proofs in the paper. The verification guide records the inputs and checks for each part.

\Needspace{9\baselineskip}

\section{Separation of critical triples from the paired orbit}\label{sec:normalgap}

Write $p_i=2a_i+\epsilon_i$ for $i=1,2,3$, where $a_i\ge1$ and $\epsilon_i\in\{0,1\}$. Set
\[
 m=\sum_i a_i,\qquad t=\sum_i\epsilon_i,\qquad d=2m+t,\qquad
 Y_*=\frac{\prod_i(m-a_i)!}{m!\prod_i a_i!}.
\]
On $H=\C^d$ normalize the trilinear volume functional by
\[
 \tau(X_1,X_2,X_3)=Y_*^{-1/2}[X_1\wedge X_2\wedge X_3]_{\rm vol},
        \qquad X_i\in\bigwedge^{p_i}H .
\]
For a paired decomposition $H=W\oplus E$, with $m$ orthonormal pairs on $W$, write $\Omega$ for the sum of the corresponding pair determinants and $F_j=\Omega^j/(j!\sqrt{\binom mj})$. Choose an orthonormal basis of $E$ indexed by the odd positions. Let $\mathcal O$ denote the orbit of the unit triple
\[
 P_i=F_{a_i}\quad(\epsilon_i=0),\qquad
 P_i=e_i\wedge F_{a_i}\quad(\epsilon_i=1)
\]
under simultaneous one-body unitaries and separate phases. Here $e_i$ denotes the extra orbital indexed by $i$ when $\epsilon_i=1$. Then $|\tau(P)|=1$.

Zhang and Cui \cite{ZClocal} proved local maximality for three even degrees by decomposing the perturbations into primitive forms. They also showed that, in equal even degrees, a diagonal maximizer of larger value has overlap amplitude less than $1/3$ with every paired input. Their subsequent fixed-volume estimate \cite{ZCcross} controls individual inputs at even maxima. We extend the normal space calculation to all choices of parity. A simultaneous use of the three critical equations gives a separation bound also for unequal degrees. The estimate uses stationarity and the lower bound $|\tau|\ge1$ alone.

Define
\[
 \pi_*=\prod_{i=1}^3\frac{a_i}{m-a_i},\qquad
 g=\frac{1-\sqrt{1-8\pi_*}}{2}.
\]
Let $a_-\le a_0\le a_+$ be the increasing rearrangement of the half-degrees, and set
\[
 \rho^2=\frac{a_-}{a_-+a_0},\qquad
 \chi=\min\left\{\frac{1-g}{1+5g},\
                   \frac{1}{\min\{2,1+g+g/\rho^2\}}\right\}.
\]
The three arithmetic-geometric mean inequalities $a_i+a_j\ge2\sqrt{a_ia_j}$ give $0<g\le1/2$.

\begin{theorem}\label{thm:normalgap}
On the product of the three complex unit spheres the critical manifold $\mathcal O$ is locally maximizing. The Hessian of $|\tau|$ has kernel exactly its tangent space and largest normal eigenvalue $-g$, for the real Hilbert metric.
Let $X$ be any critical triple with $|\tau(X)|\ge1$. If $X\notin\mathcal O$, then for every $P\in\mathcal O$,
\begin{equation}\label{eq:productoverlap}
 \prod_{i=1}^3|\langle P_i,X_i\rangle|\le\chi .
\end{equation}
More precisely, at a triple $P$ maximizing the product, all three inner products are nonzero and
\begin{equation}\label{eq:tanseparation}
 \sum_{i=1}^3\left(|\langle P_i,X_i\rangle|^{-2}-1\right)
 \ \ge\ \frac{12g}{(1-g)^2}.
\end{equation}
Both inequalities are strict if $|\tau(X)|>1$.
\end{theorem}

In particular, the squared distance to $\mathcal O$ is at least $2(1-\chi)$ for such a triple outside the orbit. Indeed, $\sum_i(1-z_i)\ge1-\prod_i z_i$ for $0\le z_i\le1$. For equal half-degrees the product in \eqref{eq:productoverlap} is at most $1/7$ in every parity. On the equal even diagonal, \eqref{eq:tanseparation} recovers the $1/3$ bound of \cite{ZClocal}.

The second bound in $\chi$ matters when the three degrees have different orders of magnitude. For $a_-/a_0\to0$ and $a_+/a_0\to R<\infty$, the normal Hessian gap tends to zero, yet the limit of $\chi$ is $(1+R)/(3+R)$. In particular it is $1/2$ when $a_0=a_+$. To retain a separation in this range, we use a single row of the Hessian in addition to its largest normal eigenvalue.

\subsection{The horizontal Hessian}

Fix a paired triple, choosing the volume phase so that $\tau(P)=1$. Work first in the complex orthogonal complements of the three lines $\C P_i$. For $h=(h_1,h_2,h_3)$ in this space write $B_{ij}(h_i,h_j)$ for the value with arguments $i,j$ replaced by $h_i,h_j$, respectively, and put $B(h)=\sum_{i<j}B_{ij}(h_i,h_j)$. Define the real self-adjoint operator $A$ by
\[
                (h,Ah)_{\mathbb R}=2\Rea B(h).
\]
Complex bilinearity gives $AJ=-JA$ for $J h=\mathrm i h$. The linear terms vanish, as will also follow from the decomposition below. Expansion along $(P_i+s h_i)/\|P_i+s h_i\|$ gives the Hessian $A-\id$.

We give the decomposition explicitly to track the additional zero modes when a degree is odd. Put $G_j=\Omega^j/j!$, $L=L_\Omega$, $\Lambda=L^*$ and
\[
      \mathcal P_s=\ker\Lambda\cap\bigwedge^s W .
\]
The identity $[\Lambda,L]=m-j$ on degree $j$ follows by summing the relations for individual pairs. It gives
\[
 \|G_\alpha h\|^2=\binom{m-s}{\alpha}\|h\|^2
              \qquad(h\in\mathcal P_s,\quad 0\le\alpha\le m-s).
\]
In fact $\Lambda L^\alpha h=\alpha(m-s-\alpha+1)L^{\alpha-1}h$. The next power vanishes. No nonzero primitives occur above degree $m$. Splitting off $\ker\Lambda$ orthogonally at each degree and iterating gives the orthogonal decomposition into these strings. Orthogonality also follows by moving the powers of $L$ across an inner product. On $\mathcal P_s$ the complex bilinear form
\[
                     C_s(h,h')=[h\wedge h'\wedge G_{m-s}]_W
\]
is unitary. Indeed multiplication by $G_{m-s}$ is an isometry there, and signed conjugate complementation takes its image into $\mathcal P_s$ since multiplication by $\Omega$ kills that image. All these spaces have finite dimension. The form $C_s$ is symmetric for even $s$ and alternating for odd $s$.

Split a perturbation according to the subset of occupied extra orbitals, and apply the preceding decomposition to its active degree. A term in $B_{ij}$ requires complementary extra subsets in the two variable positions after the fixed third position has been accounted for. The primitive degrees in the two variable positions must coincide, by the orthogonality of the strings under complementation. In particular, fixing any two original positions leaves only the original line in the third, proving stationarity.

If the common primitive degree is $s$ and the string exponents of the perturbations in positions $i,j$ are $\alpha,\beta$, then $\alpha+\beta+a_k=m-s$ for the remaining position $k$. Up to a sign the bilinear form in these coordinates is a positive multiple of $C_s$. The square of this multiplier is
\begin{equation}\label{eq:stringconstant}
 \frac{a_i!a_j!(m-s-\alpha)!(m-s-\beta)!}
      {\alpha!\beta!(m-a_i)!(m-a_j)!}.
\end{equation}
This follows by multiplying $G_\alpha,G_\beta,G_{a_k}$, dividing by the two string norms and $\sqrt{\binom m{a_k}Y_*}$. We omit components with impossible indices.

Set $w_{ii}=0$, $w_{ij}=\sqrt{a_i a_j/((m-a_i)(m-a_j))}$ for $i\ne j$, and $W_0=(w_{ij})$. The three eigenvalues of $W_0$ are $1,-g,-(1-g)$. Indeed the vector with entries $\sqrt{a_i(m-a_i)}$ is a $1$-eigenvector, the trace is zero and the determinant is $2\pi_*$. In particular $w_{ij}\le1-g$ by the two-coordinate compression. Write $(b)_{\underline l}=b(b-1)\cdots(b-l+1)$.

\head{Unchanged extra occupations.}
The common primitive degree is $2l$ with $l\ge1$ on the horizontal space. The multiplier is
\[
 w_{ij,l}=\sqrt{\frac{(a_i)_{\underline l}(a_j)_{\underline l}}
                 {(m-a_i)_{\underline l}(m-a_j)_{\underline l}}}.
\]
For $l=1$, the signs from the extra positions agree with the chosen volume convention. A real orthonormal basis for the conjugation defined by the symmetric unitary $C_2$ splits $A$ into copies of $W_0$ and $-W_0$. The $1$-eigenspace has real dimension $\dim_{\C}\mathcal P_2=\binom{2m}{2}-1$. Moreover $1-g$ occurs. For $l\ge2$, the additional factors are at most $w_{ij}$, because each fraction $(a_i-u)/(a_i+a_k-u)$ decreases with $u$. Consequently $w_{ij,l}\le(1-g)w_{ij}$. Bounding the bilinear pairings by products of norms and using $\lambda_{\max}(W_0)=1$ bounds the operator norm by $1-g$.

\head{Interchanged extra orbitals.}
For each pair of odd positions the two sectors which exchange their extra orbitals couple only to one another. The same multiplier $w_{ij,l}$ now occurs for $l\ge0$. At $l=0$ it is one, giving two real dimensions at eigenvalue $1$ of $A$. All other multipliers are at most $1-g$.

\head{One missing extra orbital.}
For each odd position $i$, the sector missing $e_i$ couples to the sectors in the other two positions which add $e_i$ to their usual extra subset. Each of these latter sectors couples only to the former. The common primitive degree is $2l+1$, with exponents $a_i-l$ and $a_j-l-1$. The two multipliers, for $j\ne i$, have squares
\[
       v_{ij,l}^2=
       \frac{(a_i)_{\underline l}(a_j)_{\underline{l+1}}}
            {(m-a_i)_{\underline{l+1}}(m-a_j)_{\underline l}}.
\]
The operator coupling the first sector to the other two has all its singular values equal to $(\sum_{j\ne i}v_{ij,l}^2)^{1/2}$, since the component maps are multiples of real isometries. For $l=0$ the sum is $\sum_{j\ne i}a_j/(m-a_i)=1$. The positive eigenvalue $1$ thus has real multiplicity $2\dim_{\C}\mathcal P_1=4m$. At $l\ge1$ the additional squared factors are bounded by
\[
       \frac{a_i}{m-a_j}\frac{a_j-1}{m-a_i-1}
                        \le w_{ij}^2 .
\]
This proves the norm bound $1-g$ on those sectors as well.

These are all possible couplings. In a pair of variable positions, the extra orbitals initially belonging to them must be distributed between the two. The possibilities are retention, exchange, or moving one to the other position. Remaining sectors are uncoupled and give eigenvalue zero for $A$.

The total real dimension at eigenvalue $1$ is therefore
\[
              \binom{2m}2-1+t(t-1)+4mt .
\]
This equals the dimension of the projective unitary orbit. In fact the one-body reductions of the three original inputs single out $W$ and every extra line, since $0<a_i/m<1$. A unitary preserving the projective triple restricts on $W$ to a unitary preserving $\C\Omega$. This follows from the simple highest line of the two-body reduction of a paired power, including $a_i=1$. Indeed the full-pair block has diagonal $a_i/m$ and constant off-diagonal $a_i(m-a_i)/(m(m-1))$, while the remaining pair determinants give the scalar $a_i(a_i-1)/(m(m-1))$, by counting pair subsets. Conversely every such unitary, and an arbitrary phase on each extra line, preserves the triple projectively. On $W$ this group has dimension $m(2m+1)+1$. The phase gives one dimension. With the two halves of the pair basis grouped separately, the Lie algebra fixing $\Omega$ has blocks  $\left(\begin{smallmatrix}U&V\\-\overline V&\overline U\end{smallmatrix}\right)$ with $U$ skew-Hermitian and $V$ complex symmetric, giving $m^2+m(m+1)$ dimensions. Subtracting the stabilizer dimension from $(2m+t)^2$ gives the claimed number. Orbit tangents belong to the Hessian kernel by invariance and stationarity. The dimensions identify the kernel, and restoring the three independent phase directions proves the Hessian assertion in Theorem~\ref{thm:normalgap}. The negative normal Hessian gives local maximality, by Taylor expansion in normal coordinates.

\subsection{The three critical equations}

Choose $P$ maximizing the overlap product with $X$. This product is positive. For each position the unitary images of $P_i$ span the full exterior power, since diagonal phases isolate determinant coordinates and permutations act transitively on the determinants. The nonvanishing set of each overlap is thus open and dense in the connected unitary group by real analyticity. After separate phases of the inputs and a choice of volume phase, write
\[
 X_i=(P_i+h_i)/n_i,\qquad h_i\perp_{\C}P_i,\quad
 n_i^2=1+\|h_i\|^2,\qquad \tau(P)=1 .
\]
Put $N=n_1n_2n_3$ and $s=\sum_i\|h_i\|^2$. Differentiating the logarithm of the overlap product along the projective orbit gives
$\sum_i\Rea\langle\dot P_i,h_i\rangle=0$. Thus $h$ is orthogonal to the horizontal tangent space $\mathcal T$.

Since $AJ=-JA$, the space $J\mathcal T$ has eigenvalue $-1$, and $A$ has norm at most $1-g$ on the orthogonal complement of $\mathcal T\oplus J\mathcal T$. Write $h=h_-+h_0$ in these latter two components, with $h_-\in J\mathcal T$. The mixed bilinear term is zero in both real and imaginary parts, by orthogonality and $J$-invariance of the complement. We have $2B(h_-)=-\|h_-\|^2$ and $2|B(h_0)|\le(1-g)\|h_0\|^2$, the latter by a common phase rotation of $h_0$. Consequently
\begin{equation}\label{eq:normalB}
 |3+B(h)|\le
 \max\left\{|3-s/2|,\ 3+(1-g)s/2\right\}.
\end{equation}
Indeed the right side bounds the convex function $|3-u/2|+(1-g)(s-u)/2$ at the two endpoints of $0\le u\le s$.

Let $T=\tau(P_1+h_1,P_2+h_2,P_3+h_3)$. Stationarity of $|\tau|$ at $X$ says that in each position the complex linear functional with the other two inputs fixed is $\tau(X)\langle X_i,\cdot\rangle$. Testing on $P_i$ gives the three equations
\begin{equation}\label{eq:threecritical}
                1+B_{jk}(h_j,h_k)=T/n_i^2
                   \qquad(\{i,j,k\}=\{1,2,3\}).
\end{equation}
In their sum the cubic remainder never appears. Write $z_i=N/n_i^2$. Since $|T|\ge N$ and $z_i z_j=n_k^2$, we have
\[
 |3+B(h)|\ge\sum_i z_i
             \ge\sqrt{3\sum_{i<j}z_i z_j}
             =\sqrt{9+3s}.
\]
If $s>0$, comparison with \eqref{eq:normalB} gives either $s\ge24$ or $s\ge12g/(1-g)^2$. The latter bound is no larger than $24$, proving \eqref{eq:tanseparation}.

To obtain the product estimate, take $i$ with $z_i\ge1$, possible since $z_i z_j\ge1$. The fixed-position singular values computed above are at most one. By \eqref{eq:threecritical},
\[
 (z_i-1)^2\le |B_{jk}|^2\le(n_j^2-1)(n_k^2-1)
                    =Nz_i-z_i(z_j+z_k)+1 .
\]
It follows that
\[
 N\ge \sum_i z_i-2
    \ge\sqrt{9+3s}-2\ge\frac{1+5g}{1-g}.
\]
The product at the chosen orbit point is $N^{-1}$. Strictness for $|\tau(X)|>1$ follows from the strict lower bound on $|T|$ in the sum of \eqref{eq:threecritical}.

\subsection{A bound from the smallest degree}

It remains to prove the second bound in $\chi$. Let $i$ be a position of smallest degree parameter $a_i$, and write
\[
 a=\|h_i\|^2,\qquad b=\|h_j\|^2,\qquad c=\|h_k\|^2,\qquad
 r=\sqrt{1+a},\quad u=\sqrt{(1+b)(1+c)} .
\]
Then $s=a+b+c$ and $N=ru$. The conclusion follows when $N>2$, so assume $N\le2$. In particular $s\le3$. By \eqref{eq:normalB} and \eqref{eq:threecritical},
\[
 \frac ur+\frac{r(2+b+c)}u
                       \le3+(1-g)s/2 .
\]
It follows that
\begin{align}
 gs&\le a+4-2u/r+(2+b+c)(1-2r/u) \notag\\
   &\le a+4-2u/r+2u-4r\notag\\
   &=\frac{r-1}{r}\big((r-1)(r-2)+2(u-1)\big)
     \le\frac{2a(N-r)}{r^2(r+1)} .\label{eq:smallrow1}
\end{align}
Indeed $u\le2r$ and $2+b+c\ge2u$. In particular $a>0$.

We bound the two terms of $B$ involving slot $i$. In that slot separate the exchanged sectors at $l=0$ and the sectors centered at $i$ with one missing extra orbital at $l=0$. On this part the $i$-th component of the Hessian operator $A$ applied to $h$ equals the negative of the corresponding part of $h_i$. For an exchanged sector this follows from orthogonality to the $1$-eigenspace. In a missing-orbital sector the map from the center to the two leaves is a real isometry $D$, and the $1$-eigenspace consists of $(v,Dv)$. Orthogonality therefore gives $D^*h_{\rm leaves}=-h_{\rm center}$. In both cases the sum of the corresponding complex bilinear terms is real and equals minus the squared norm of this part of $h_i$. This follows by testing the real pairing against that component and against its multiple by $\mathrm i$.

On the remaining sectors the row from the other two positions to position $i$ has operator norm at most $\rho$. Indeed
\[
 w_{ij}^2+w_{ik}^2
 =\frac{a_j}{a_j+a_k}\frac{a_i}{a_i+a_k}
  +\frac{a_k}{a_j+a_k}\frac{a_i}{a_i+a_j}
 \le\rho^2 .
\]
This bounds the unchanged sectors and the higher exchanges. When $i$ is a leaf the squared multiplier is at most $a_i/(m-a_j)$ or $a_i/(m-a_k)$, both at most $\rho^2$. When $i$ is the center at a higher level, the preceding bounds on $v_{ij,l}^2$ and $v_{ik,l}^2$ suffice. All these row maps act between orthogonal blocks.

Write $a_*$ for the squared norm of the first part of $h_i$. Using $a_*\le3$ and \eqref{eq:threecritical} gives
\[
 2r\ \le\
 \left|2+B_{ij}+B_{ik}\right|
 \le |2-a_*|+\rho\sqrt{(a-a_*)(b+c)}
 \le 2+\rho\sqrt{a(s-a)}.
\]
The first inequality uses $z_jz_k=r^2$ and the common phase in the two critical equations. Thus $s/a\ge1+4/(\rho^2(r+1)^2)$. Substituting in \eqref{eq:smallrow1},
\[
 N\ge r+g\left(\frac{r^2(r+1)}2+
                     \frac{2r^2}{\rho^2(r+1)}\right)
                      >1+g+g/\rho^2,
\]
since $r>1$. This completes the proof of Theorem~\ref{thm:normalgap}.

\subsection{Tests on a single input}

We also extend the fixed-volume argument of Zhang and Cui \cite[Pair caps]{ZCcross} to the additional tangent spaces at odd positions. It gives a second way of controlling a single input. Put
\[
 M=\frac{1-g}{1+g}.
\]
At a critical triple $X$ off the paired orbit with $|\tau(X)|\ge1$, choose the volume phase so that $\tau(X)>0$. Then
\begin{equation}\label{eq:phasemean}
 \mu=\max_{P\in\mathcal O,\ \tau(P)=1}
             \frac13\sum_i\Rea\langle P_i,X_i\rangle\le M.
\end{equation}
In fact at a maximizing $P$ write $X_i=c_iP_i+h_i$ with $h_i$ complex orthogonal to $P_i$. Varying opposite phases shows the imaginary parts of $c_i$ agree. The vector $h$ is orthogonal to the horizontal tangent space, since every orbit tangent with the three phase components removed is a tangent to the fixed-volume orbit. Thus
$2\Rea B(h)\le(1-g)\sum_i\|h_i\|^2$.
Testing stationarity on each $P_i$ and adding real parts gives
\[
       3\tau(X)\mu\le 3\mu^2+\frac{3(1-g)}2(1-\mu^2).
\]
Here $\Rea\sum_{i<j}c_i c_j\le3\mu^2$ by the common imaginary part and $\sum_i|c_i|^2\ge3\mu^2$. If $\mu>0$, the quadratic inequality gives $\mu\le M$ or $\mu\ge1$. The latter would force $X=P$.

Fix a position $i$. For the other two positions $j,k$, define
\[
 \sigma_i=\max\left\{
 w_{jk},\
 \epsilon_j\sqrt{\frac{a_k}{m-a_j}},\
 \epsilon_k\sqrt{\frac{a_j}{m-a_k}}
                 \right\}<1 .
\]
Let $b_i$ be the unique number in $[\sigma_i,1)$ satisfying
\[
 b_i+2\sqrt{\frac{b_i-\sigma_i}{1-\sigma_i}}=3M,
\]
which exists since $1\le3M<3$. Set
\[
 \beta_i=\min\left\{b_i,\
    \frac{\sigma_i+\sqrt{\sigma_i^2+4(1-\sigma_i)\chi}}2\right\}.
\]
\begin{corollary}\label{cor:singleinput}
Under the assumptions of Theorem~\ref{thm:normalgap}, every critical triple off the paired orbit with $|\tau(X)|\ge1$ satisfies
\[
                    |\langle P_i,X_i\rangle|\le\beta_i
              \qquad(P\in\mathcal O,\ i=1,2,3).
\]
\end{corollary}
\begin{proof}
Choose phases so that $\tau(X)>0$, $\tau(P)=1$ and $w=\langle P_i,X_i\rangle\ge0$. The critical equation gives $\tau(P_i,X_j,X_k)=w\tau(X)\ge w$, where the displayed arguments are taken in their original positions.
In the bilinear form with $P_i$ fixed the singular value one arises from the original paired lines and, if $j,k$ are both odd, also the exchanged lines. The other singular values are at most $\sigma_i$ by the decomposition above. In the two-dimensional case the top pairing is the determinant on the two remaining extra orbitals. Thus the contribution of these top spaces equals $yz$ for
$y=\langle P'_j,X_j\rangle$, $z=\langle P'_k,X_k\rangle$
with a compatible pair of orbit representatives $P'_j,P'_k$ retaining $\tau(P')=1$ and $P'_i=P_i$. To see this, take $P'_j$ along the first top projection and take its maximizing partner for $P'_k$, using an orthonormal basis of the two extra lines. If that projection is zero, take any such pair. For one-dimensional top spaces the original pair suffices.

Let $v_j,v_k$ be the norms of the top projections. Then $|yz|\le v_jv_k$ and
\[
 w\le \Rea(yz)+\sigma_i\sqrt{(1-v_j^2)(1-v_k^2)}
                 \le \Rea(yz)+\sigma_i(1-|yz|).
\]
Since $w|yz|\le\chi$ by \eqref{eq:productoverlap}, this gives $w^2-\sigma_i w\le(1-\sigma_i)\chi$. If $w>\sigma_i$, it also gives $\Rea(yz)\ge(w-\sigma_i)/(1-\sigma_i)$. Choose opposite phases of $P'_j,P'_k$ so their real contributions sum to $|y+\overline z|\ge2\sqrt{\Rea(yz)}$. By \eqref{eq:phasemean} this yields $w\le b_i$, as required.
\end{proof}

Only first and second reductions are needed for a useful sufficient test. Let $N_E$ count occupations of the extra space $E$. For a unit form $U$ of degree $p_i$ put
\[
 \mathcal E_i(U)=\frac{a_i(m-a_i+1)}m
    -\|a(F_1)U\|^2+\langle U,(N_E-\epsilon_i)^2 U\rangle .
\]
Here the choice of the $m$ pairs is arbitrary. The final term equals
\[
 \epsilon_i+(1-2\epsilon_i)\Tr(\gamma_U^{(1)}|_E)
           +2\Tr(\gamma_U^{(2)}|_{\wedge^2 E}),
\]
where restrictions denote compressions.

\begin{corollary}\label{cor:twoinputtest}
If $X$ is a critical triple with $|\tau(X)|\ge1$ and for some position and some paired basis
\[
                       \mathcal E_i(X_i)<1-\beta_i^2 ,
\]
then $X$ is a paired triple.
\end{corollary}
\begin{proof}
In the sector with $r$ extra orbitals occupied the active degree is $2a_i+\epsilon_i-r$. At active degree $2h+\eta$, $\eta=0,1$, the largest eigenvalue of $L_{F_1}a(F_1)$ is $h(m-h+1-\eta)/m$ by the string calculation. At $r=\epsilon_i$ it is simple on the active space and has gap at least one, as the next even string starts at primitive degree two and has eigenvalue $(a_i-1)(m-a_i)/m$. Its top space in the full sector consists of $F_{a_i}$ with the prescribed number of extra orbitals. At $|r-\epsilon_i|=1$ the active maximum is at most $a_i(m-a_i+1)/m$. For larger differences the active degree drops by two or three. Dropping by two can raise this maximum by less than one, and dropping by three gives no larger value than dropping by two. The penalty $(r-\epsilon_i)^2$ covers either change. Hence $\mathcal E_i(U)$ bounds from above the squared distance to the top subspace at $r=\epsilon_i$. Every unit vector in that subspace occurs as $P_i$ for some $P\in\mathcal O$, proving the result by Corollary~\ref{cor:singleinput}.
\end{proof}

\section{A uniform stability estimate for the two-particle bound}\label{sec:twostability}

Let $2\le a\le m-1$, let $\epsilon,\eta\in\{0,1\}$ and let $U$ be a unit $(2a+\epsilon)$-form on $2m+\epsilon+\eta$ orbitals. Write $\Pi(U)$ for the largest modulus of its overlap with
\[
 F_a\quad(\epsilon=0),\qquad u\wedge F_a\quad(\epsilon=1),
\]
where the $m$ pairs and the possible extra unit vector $u$ are mutually orthonormal. Set
\[
 C_{a,m}=\frac{a(m-a+1)}m,\qquad
 \kappa_{a,m}=\frac{\min\{a-1,m-a+1\}}m.
\]

\begin{theorem}\label{thm:pairstab}
With the reductions of binomial trace,
\begin{equation}\label{eq:pairstab}
 C_{a,m}-\|\gamma_U^{(2)}\|_{\op}
            \ \ge\ \kappa_{a,m}\big(1-\Pi(U)^2\big).
\end{equation}
For $\epsilon=\eta=0$ the best coefficient lies between $\kappa_{a,m}$ and $m\kappa_{a,m}/(m-1)$. Thus the estimate is asymptotically optimal uniformly in the filling fraction.
\end{theorem}

The inequality converts a restriction on paired overlaps directly into a spectral restriction. Zhang and Cui \cite{ZCtwenty} used a paired projection and weighted pair removals to constrain the spectrum at specific even maxima. Here a decomposition into sums of squares gives a bound for an arbitrary input. The point is that the edge weights in that decomposition can be very small. A random phase on every pair allows us to retain the entire smaller weight of the two squares. The resulting expression is an average of graphs with a common spectral gap.

\begin{lemma}\label{lem:stargap}
On complex functions $x$ on the $a$-subsets of $[m]$, $1\le a<m$, fix $i\in[m]$. Join $I$ to $J$ if $J$ is obtained from $I$ by interchanging $i$ and some other label, and $J\ne I$. Then
\[
 \sum_{\{I,J\}\ {\rm joined}} |x_I-x_J|^2
                         \ge\sum_I|x_I-\overline x|^2,
 \qquad \overline x=\binom ma^{-1}\sum_I x_I .
\]
\end{lemma}
\begin{proof}
Vertices containing $i$ are indexed by $(a-1)$-subsets of the remaining $n=m-1$ labels, and the others by $a$-subsets. With $B$ the inclusion matrix the Laplacian is
\[
 \begin{pmatrix}(m-a)\id&-B\\ -B^*&a\id\end{pmatrix}.
\]
To compute its spectrum, let $R$ send a subset to the sum of its immediate supersets on these $n$ labels. On level $k$, $[R^*,R]=(n-2k)\id$ by cancellation of exchanges. Splitting each level into $\ker R^*$ and the image from the preceding level gives strings starting at $v\in\ker R^*$ on level $j$. The commutator gives
$R^* R^l v=l(n-2j-l+1)R^{l-1}v$.
Thus $BB^*=R^*R$ on level $a-1$ has eigenvalues $(a-j)(m-a-j)$ on the strings reaching that level. Its largest eigenvalue $a(m-a)$ is simple, and the others are at most $(a-1)(m-a-1)$. For each nonzero singular value $s$ of $B$ the corresponding Laplacian eigenvalues solve $(m-a-\lambda)(a-\lambda)=s^2$. This gives a simple zero and no eigenvalue in $(0,1)$. Uncoupled eigenvalues are positive integers. The result follows by removing the constant function.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pairstab}]
First take $\epsilon=\eta$. In a canonical orthonormal pair basis write a unit two-form as
$f=\sum_{i=1}^{m+\epsilon}\mu_i E_i$, with $E_i$ the pair determinants, $\mu_i\ge0$ and $\sum_i\mu_i^2=1$. Split the input according to its singly occupied pairs, recording which orbital of each is occupied. Different classes remain orthogonal under $a(f)$.

Choose a single random real number $T$ of density $1/(2\cosh(\pi t/2))$. Put $\xi_i=\exp(\mathrm iT\log\mu_i)$ for positive coefficients, using independent uniform phases for the zero coefficients. Thus for $\mu_i^2+\mu_j^2>0$,
\begin{equation}\label{eq:phasekernel}
               \mathbb E\,\xi_i\overline{\xi_j}
                       =\frac{2\mu_i\mu_j}{\mu_i^2+\mu_j^2}.
\end{equation}
Indeed, integrating $e^{\mathrm i z s}/(2\cosh(\pi z/2))$ around the rectangle with horizontal sides at heights $0,2$ gives $(1+e^{-2s})$ times the real-line integral in the limit. The vertical integrals vanish and the pole at $\mathrm i$ contributes $2e^{-s}$. This proves the Fourier identity and the normalization at $s=0$. We use the same phases in all the following classes.

In a class with $\epsilon$ singly occupied pairs there are $m$ available pairs. Normalize the coefficients of $f$ on these pairs to have square sum one. This can only increase the squared output norm and leaves \eqref{eq:phasekernel} unchanged there. If the restriction vanishes the required estimate follows from $C_{a,m}\ge1$. Relabel these coefficients $\mu_i$ and write the input as $x=(x_I)_{|I|=a}$ in the available pair basis, placing the possible single orbital first. Write $Ki=K\cup\{i\}$ and set
\[
 E=\sum_{|K|=a-1}\left|\sum_{i\notin K}\mu_i x_{Ki}\right|^2,
 \qquad D=\sum_{|I|=a}|x_I|^2\sum_{i\in I}\mu_i^2 .
\]
In the next two identities sum over $|K|=a-1$ and $i<j$ outside $K$. Expansion gives
\begin{align*}
 (m-a+1)D-E&=\sum|\mu_i x_{Ki}-\mu_j x_{Kj}|^2,\\
 a\|x\|^2-(a-1)D-E&=\sum|\mu_j x_{Ki}-\mu_i x_{Kj}|^2.
\end{align*}
Indeed, the cross terms coincide. Before subtracting those of $E$, the second sum has diagonal part $a(\|x\|^2-D)$, since a coefficient at $I$ is counted for each $i\in I$ and each $j\notin I$ with weight $\mu_j^2$.

Combine the first identity with weight $\alpha=(a-1)/m$ and the second with weight $1-\alpha$. The $D$ terms cancel. Retain weight $\kappa_{a,m}=\min(\alpha,1-\alpha)$ in both sums. By \eqref{eq:phasekernel},
\begin{align*}
  &|\mu_i x_{Ki}-\mu_j x_{Kj}|^2+
    |\mu_j x_{Ki}-\mu_i x_{Kj}|^2\\
  &\qquad =(\mu_i^2+\mu_j^2)\,
          \mathbb E\,|\xi_i x_{Ki}-\xi_j x_{Kj}|^2 .
\end{align*}
For $y_I=x_I\prod_{i\in I}\xi_i$ the final absolute value equals $|y_{Ki}-y_{Kj}|$. Applying Lemma~\ref{lem:stargap} at each center with weight $\mu_i^2$ gives
\[
 C_{a,m}\|x\|^2-E
       \ge\kappa_{a,m}\,\mathbb E\sum_I|y_I-\overline y|^2 .
\]
Thus the phases convert both the small edge weights and the cross terms into a variance about a paired line.

For classes with $2h+\epsilon$ singly occupied pairs, $h\ge1$, there are $m-2h$ available pairs and $a-h$ occupied ones. If there is no occupied pair the output vanishes. Otherwise the same two identities bound the squared norm ratio by $C_{a-h,m-2h}$, including the cases of one or all available pairs occupied. The loss is
\[
 C_{a,m}-C_{a-h,m-2h}
 =\frac{h[m(m+1-h)-2a(m-a+1)]}{m(m-2h)}
 \ge\frac h2\left(1-\frac1{m(m-2h)}\right),
\]
using $4a(m-a+1)\le(m+1)^2$. For $h\ge2$ this is at least $1/2$. For $h=1$ and odd $m$ it is at least $(m-1)/(2m)$. For $h=1$ and even $m$ the stronger integer bound $4a(m-a+1)\le m(m+2)$ gives a loss of at least $1/2$. These bounds cover $\kappa_{a,m}$ in each case.

For each realization apply the one-body diagonal unitary which multiplies one orbital of each pair by $\xi_i$ and leaves its partner fixed. In any minimal class its action on $x$ is precisely $y$, up to an overall phase from a possible single orbital. Consequently $C_{a,m}-\|a(f)U\|^2$ is at least $\kappa_{a,m}$ times the expected squared distance of the rotated input to the direct sum of the constant lines of the minimal classes. For $\epsilon=0$ this is the paired line. For $\epsilon=1$, let $\Omega$ now be the sum of all $m+1$ pairs, with $G_l=\Omega^l/l!$. The direct sum is the image of the isometry
\[
                         u\longmapsto u\wedge G_a/\sqrt{\binom ma}.
\]
Every unit vector in the image has the required paired form. Indeed let $J_0$ be the antiunitary sending each first orbital to its partner and each partner to the negative of the first. Starting with $u,J_0u$ and iterating on the orthogonal complement gives a pair basis with the same $\Omega$, since contraction of $\Omega$ by $v$ is $J_0v$. This proves \eqref{eq:pairstab} in both cases by maximizing over $f$.

For the two odd-dimensional cases adjoin a unit orbital $v$ to the space. If $\epsilon=0$ replace $U$ by $v\wedge U$, and if $\epsilon=1$ keep $U$ unchanged. In either case its two-body norm cannot decrease, by testing the old two-forms. We check that the maximal paired overlap does not increase.

A paired test in the enlarged space has the form $u\wedge G_a/\sqrt{\binom ma}$ as above. Take $v,J_0v$ as the first pair. Write
$u=b v+c J_0 v+e w$ with $w$ a unit vector orthogonal to this pair. Use $w,J_0w$ as the next pair, and let $H_l$ be the divided powers on the remaining $m-1$ pairs. For the input $v\wedge U$ the numerator of the test contracts to
\[
                  b H_a+w\wedge(b J_0w-e J_0v)\wedge H_{a-1}.
\]
The two coefficients after normalizing the displayed pair have moduli $|b|$ and $\sqrt{|b|^2+|e|^2}$. For the input $U$ in odd degree, project the test instead onto $v^\perp$. Its numerator becomes
\[
           u'\wedge (H_a+w\wedge J_0w\wedge H_{a-1}),
                     \qquad u'=cJ_0v+e w .
\]
After factoring out the unit direction of $u'$ and projecting $w$ perpendicular to it, the two coefficients have moduli $\|u'\|$ and $|c|$. If $u'=0$ the projection vanishes. In both calculations the two moduli are at most one. Up to phases, any expression of this form is a linear combination of the two paired tests obtained by choosing opposite signs for the final pair, with sum of absolute coefficients at most one. Indeed for nonnegative moduli $r,s$ use the coefficients $(r+s)/2,(r-s)/2$, absorbing phases in the final pair and the common factor. This gives the desired overlap comparison.

Finally take $U=F_a$ on just $m-1$ pairs embedded in $2m$ orbitals. Its two-body norm is $C_{a,m-1}$ by the two identities and the uniform trial, also for $a=m-1$. Its squared maximal overlap in $2m$ orbitals is $(m-a)/m$. In fact every paired trial has occupation $a/m$ at each orbital and $U$ avoids a fixed orbital, giving the upper bound. Extending by one pair attains it. Hence the quotient of the left side of \eqref{eq:pairstab} by $1-\Pi(U)^2$ is $(a-1)/(m-1)$. Conversely, occupying one fixed pair and taking $F_{a-1}$ on the other $m-1$ pairs gives squared overlap $a/m$ by the same occupation argument. Testing the two-body norm on the uniform two-form on the other pairs gives at least $C_{a-1,m-1}$, so the quotient is at most $(m-a+1)/(m-1)$. Taking the smaller upper bound proves the assertion.
\end{proof}

\begin{corollary}\label{cor:excludetwo}
In Theorem~\ref{thm:normalgap}, take any position $i$ with $a_i\ge2$. If $X$ is critical, $|\tau(X)|\ge1$ and $X\notin\mathcal O$, put
\[
 l=\left\lfloor(t-\epsilon_i)/2\right\rfloor,\qquad
 m'=m+l,\qquad \theta=\binom m{a_i}\big/\binom{m'}{a_i}.
\]
Then
\[
  \|\gamma_{X_i}^{(2)}\|_{\op}\le C_{a_i,m'}
        -\kappa_{a_i,m'}\max\{0,1-\beta_i^2/\theta\}.
\]
For $l=0$, in particular for all even triples and for the odd inputs of a triple with two odd degrees, the subtracted quantity is strictly positive.
\end{corollary}
\begin{proof}
If $l=0$, apply Corollary~\ref{cor:singleinput} directly. If $l=1$, delete each pair of a trial on $m+1$ pairs in turn and average the resulting unit trials on $m$ pairs. Each pair monomial occurs $m+1-a_i$ times, so the average equals $\sqrt\theta$ times the initial trial. The paired overlap on $m+1$ pairs is therefore at most $\beta_i/\sqrt\theta$. Now apply Theorem~\ref{thm:pairstab}.
\end{proof}

For example, an equal even diagonal critical point off the paired orbit with $|\tau|\ge1$ has $\Pi\le1/3$ by \eqref{eq:tanseparation}. At half-degree $a\ge2$, its two-particle spectral loss is at least $8(a-1)/(27a)$, which tends to $8/27$ as $a$ increases.

\section{A test for common pairing from reductions of order at most three}
\label{sec:pairtest}
We give a criterion for the two inputs to have a common pairing space. 
At the odd cuts of Yang's problem the first three reductions suffice, independently of the degrees of the inputs. 
The criterion applies before one knows the optimal value at those degrees.

Take $2\le a\le b$, $c\ge1$, $m=a+b+c$. 
Write $R_i(x)=\gamma_x^{(i)}$, $S_x=R_1(x)$ and $[u]=|u\rangle\langle u|$.
For a matrix $B$ on $\bigwedge^i H$ put
\[
 B^{\uparrow s}=\sum_{I,J} B_{I,J}L_{e_I}a(e_J)
          \quad\text{on }\bigwedge^s H .
\]
All inputs are unit vectors. If $W$ has $m$ orthonormal pairs, put
\[
 \Omega=\sum_{i=1}^m e_{2i-1}\wedge e_{2i},\qquad
 F_j=\frac{\Omega^j}{j!\sqrt{\binom mj}}.
\]
First take $p=2a+1$, $q=2b+1$, $d=\dim H=2m+2$ and
$x\in\bigwedge^pH$, $y\in\bigwedge^qH$. On $\bigwedge^3H$ set
\begin{align*}
 M_3(x)&=R_3(x)-\frac{a-1}{m-2}R_2(x)^{\uparrow3}\\
 &\quad+\frac{a(a-1)}{(m-1)(m-2)}
             \left(S_x^{\uparrow3}-\frac{a+1}{m}\id\right),\\
 A_3(y)&=\id-\frac{m}{b(m-b+1)}R_3(y)
             -\frac{m}{(m-b)(b+1)}R_3(*y).
\end{align*}
The last reduction is determined by the first three reductions of $y$, since
$R_3(*y)=\sum_{i=0}^3(-1)^i R_i(y)^{\uparrow3}$ by normal ordering.

\begin{theorem}\label{thm:lowpair}
For the odd degrees above, $\Delta_3(x,y)=\Tr(M_3(x)^2 A_3(y))\ge0$. 
Equality holds precisely when there is a common paired space $W$ of dimension $2m$ and unit vectors $u,v\in W^\perp$ such that
\[
                    x=u\wedge F_a,\qquad y=v\wedge F_b.
\]
In this case
\[
 \|x\wedge y\|^2=(1-|\langle u,v\rangle|^2)
                \frac{(a+b)!(b+c)!(c+a)!}{a!b!c!m!}.
\]
In particular, on any maximizing pair where $\Delta_3$ vanishes the conjectured value follows and $u,v$ are orthogonal.
\end{theorem}

\begin{proof}
We first determine the kernel of $A_3(y)$. For every unit three-form $f$, the two quadratic forms of the reductions are $\|a(f)y\|^2$ and $\|f\wedge y\|^2$, respectively. The two maps on $q$-forms use orthogonal initial spaces, since $L_f^2=0$. Their squared operator norms are bounded by the sharp values
\[
 D(3,q-3,d-q)=\frac{b(m-b+1)}m,\qquad
 D(3,q,d-q-3)=\frac{(m-b)(b+1)}m
\]
from the third cut \cite{GL}. This proves $A_3(y)\succeq0$.

If $f$ belongs to its kernel, decompose $y$ into the two orthogonal initial spaces and their common complement. The third component is zero, and every nonzero component, normalized, attains the corresponding operator bound. The equality result for the third cut \cite[Section on the maximisers]{GL} gives $f=u_0\wedge F_1$ with $W$ of dimension $2m$, $u_0\perp W$. In the contraction case, apply that result after interchanging the second and third factors of the volume product. The complementary factor has odd degree $d-q$, and the output of the resulting multiplication has even degree $d-q+3$. The two even particle counts used here, $d-q+3$ and $q+3$, lie between $6$ and $d-2$.

The filled line and the zero line of $S_f$ are $\C u_0$ and the other line $\C v_0$ in $W^\perp$, so $f$ fixes both lines and the uniform pair on $W$ up to phases. The contraction component of $y$ is proportional to $u_0\wedge F_b$, and the multiplication component to $v_0\wedge F_b$. Thus $y=v\wedge F_b$ for some unit $v\in W^\perp$. In turn $S_y$ determines $W$ as its eigenspace at $b/m$, and contracting $y$ by its filled orbital determines $F_b$. The pair line is the simple highest eigenspace of $R_2(F_b)$ on $W$, as also follows from the formula below. Both extra directions wedged with $F_1$ give equality, so
\[
  \ker A_3(y)=W^\perp\wedge F_1
       \quad\text{when } y=v\wedge F_b,
\]
and otherwise the kernel is zero.

We next compute $M_3$ on a paired input. On $W$ the three reductions of $F_a$ are
\begin{align*}
 S_{F_a}&=\frac am\id,\\
 R_2(F_a)&=\frac{a(a-1)}{m(m-1)}\id+\lambda [F_1],\\
 R_3(F_a)&=\frac{a(a-1)(a-2)}{m(m-1)(m-2)}\id
                  +\frac{a-1}{m-2}\lambda [F_1]^{\uparrow3},
 \qquad \lambda=\frac{a(m-a)}{m-1}.
\end{align*}
Indeed, at order $i\le3$, entries between distinct determinants can be nonzero only for the exchange of one whole pair, with any singly occupied orbital unchanged. Direct counting gives
\[
 R_i(F_a)=
 \frac{\binom{m-i}{a-i}}{\binom ma}\id+
 \frac{\binom{m-i}{a-i+1}}{\binom ma} L_\Omega a(\Omega)
 \qquad (i=2,3).
\]
For the diagonal without a full pair one must complete all $i$ singles. With one full pair the count is $\binom{m-i+1}{a-i+1}$ by completing $i-2$ singles. An exchange requires avoiding both exchanged pairs in the common remainder, giving the second displayed coefficient. Whole pairs commute with all other orbitals, so their exchange contributes a positive sign.

Let $u,u'$ be an orthonormal basis of $E=W^\perp$. Substitution gives
\begin{equation}\label{eq:ranktwo}
 M_3(u\wedge F_a)=\frac{\lambda}{m-2}
       \left((m-a-1)[u\wedge F_1]-(a-1)[u'\wedge F_1]\right).
\end{equation}
For detail, on the space avoiding $u$ use the above reductions on $W$ extended by zero across $u'$. This gives zero on $\bigwedge^3 W$ and the negative term on $u'\wedge\bigwedge^2 W$. On the space containing $u$, after removing this orbital, each coefficient at $R_i(F_a)^{\uparrow 2}$ is the sum of the coefficients at $i$ and $i+1$ in $M_3$. The resulting operator is
\[
 \frac{m-a-1}{m-2}
 \left(R_2(F_a)-\frac{a-1}{m-1}S_{F_a}^{\uparrow2}
                   +\frac{a(a-1)}{m(m-1)}\id\right)
\]
on $\bigwedge^2(W\oplus\C u')$. Its restriction to $u'\wedge W$ vanishes. This proves \eqref{eq:ranktwo} and one direction of the theorem.

For the converse, the trace of every lifted reduction depends only on the degrees, since
$\Tr R_i(x)^{\uparrow s}=\binom{d-i}{s-i}\binom pi$.
Thus $\Tr M_3(x)=\lambda(m-2a)/(m-2)>0$ by \eqref{eq:ranktwo}. 
The identity
$\Delta_3(x,y)=\|A_3(y)^{1/2}M_3(x)\|_{\HS}^2$
now shows that equality forces $y=v\wedge F_b$ and $M_3(x)$ to be supported on $E\wedge F_1$.

For an operator on exterior degree $j$ use the contraction
$\mathcal C B=\sum_i a_i B L_{e_i}$ in degree $j-1$. 
We have $\mathcal C R_i(x)=(p-i+1)R_{i-1}(x)$ and
\[
  \mathcal C(B^{\uparrow s})=(\mathcal C B)^{\uparrow(s-1)}
                      +(d-s-i+1)B^{\uparrow(s-1)}
\]
for $B$ on degree $i$, with impossible terms zero. The first identity counts the orbital removed last. For the second, the adjoint operation $\mathcal D B=\sum_j L_{e_j} B a_j$ satisfies $[\mathcal C,\mathcal D]B=(d-2i)B$ by the canonical anticommutation relations, and $B^{\uparrow s}=\mathcal D^{s-i}B/(s-i)!$. Therefore
\begin{equation}\label{eq:tracedM3}
 \mathcal C M_3(x)=
   \frac{m-2a}{m-2}R_2(x)
        +\frac{a(a-1)}{(m-1)(m-2)}(S_x^{\uparrow2}-\id).
\end{equation}
After one more contraction the coefficient of $S_x$ is strictly positive.

For any matrix $B$ supported on $E\wedge F_1$, the compressions of $\mathcal C B$ to $\bigwedge^2 W$ and of $\mathcal C^2B$ to $W$ are $(\Tr B)[F_1]$ and $2(\Tr B)\id_W/m$. This follows first on the matrix units $|u_i\wedge F_1\rangle\langle u_j\wedge F_1|$ by removing the extra orbital, then by linearity. Compare $M_3(x)$ to $M_3(u\wedge F_a)$, which has the same trace. The twice contracted identity gives $S_x|_W=(a/m)\id_W$ in compression. Equation \eqref{eq:tracedM3} then gives $R_2(x)|_{\wedge^2 W}=R_2(F_a)$. In particular
\[
                      \|a(F_1)x\|^2=\frac{a(m-a+1)}m .
\]

To conclude, the squared norm of $a(F_1)$ in active degree $2h+\eta$, $\eta=0,1$, is $h(m-h+1-\eta)/m$ in the degrees used here. Indeed $[a(\Omega),L_\Omega]$ equals $m-j$ in degree $j$ by summing the pair relations, so the squared norm at degree $j$ of $a(\Omega)$ is its value at $j-2$ plus $m-j+2$. The initial values are zero at degrees zero and one. In the even sector the largest eigenvalue is simple by the same recursion, starting with the vacuum. The three possible active degrees of $x$ are $2a+1,2a,2a-1$. Only $2a$ gives the required norm, and its maximizing line is $\C F_a$. This forces $x=u\wedge F_a$ for a unit $u\in E$. The final product formula follows by multiplying the two paired powers.
\end{proof}

\begin{corollary}\label{cor:loweven}
For $p=2a$, $q=2b$, $d=2m$ with the same conditions on $a,b,c$, set
\[
 M_2(x)=R_2(x)-\frac{a-1}{m-1}S_x^{\uparrow2}
                  +\frac{a(a-1)}{m(m-1)}\id,\qquad
 A_2(y)=\id-\frac{m R_2(y)}{b(m-b+1)}.
\]
Then $\Tr(M_2(x)^2 A_2(y))\ge0$, with equality precisely for $x=F_a$, $y=F_b$ in a common paired basis, up to separate phases.
\end{corollary}
\begin{proof}
The two-particle theorem gives $A_2(y)\succeq0$. Its kernel is nonzero exactly for $y=F_b$ up to phase, and then equals $\C F_1$. The trace of $M_2(x)$ is $\lambda=a(m-a)/(m-1)$, and $M_2(F_a)=\lambda[F_1]$ by the displayed reductions. Thus equality forces $M_2(x)=M_2(F_a)$. Since $\mathcal C M_2(x)=S_x-a(a-1)\id/(m(m-1))$, we obtain $S_x=S_{F_a}$ and then $R_2(x)=R_2(F_a)$. The same pair recursion yields $x=F_a$ up to phase.
\end{proof}

For an odd maximizing pair, the additional orientation condition can be tested by the first reductions alone. At $\Delta_3=0$ one has $\Tr(S_xS_y)=2ab/m+|\langle u,v\rangle|^2$. Hence the sum of $\Delta_3$ and $(\Tr(S_xS_y)-2ab/m)^2$ vanishes exactly on the usual orthogonal singleton examples. The two criteria are unconditional statements about the zero sets. Applying them to prove the conjecture at a new cut would require forcing the corresponding trace to vanish at a maximizer.

\section{Local rigidity at fixed degrees, uniformly in dimension}\label{sec:spread}

Fix $a,c\ge1$ and $\epsilon,\eta,\delta\in\{0,1\}$. Write
\[
 p=2a+\epsilon,\qquad r=2c+\eta,\qquad
 d=2m+\epsilon+\eta+\delta,\qquad Y_m=Y(a,c,m-a-c).
\]
In this section $m\to\infty$, while both input degrees stay fixed. The normal spectral gap of Section~\ref{sec:normalgap} then tends to zero. The slow directions have a simple description. They vary the same two-form in both inputs, with no requirement that its nonzero singular values remain equal. We first fit this larger family, then estimate the components outside the paired subspaces in its own basis.

For a unit two-form $\omega=\sum_i\mu_i E_i$ in skew normal form, $\mu_i\ge0$, set
\[
        \nu(\omega)=\max_i\mu_i,\qquad
        P_j(\omega)=\frac{\omega^j}{\|\omega^j\|}.
\]
If a factor has odd degree let its singleton be a unit orbital. If it has even degree use the scalar one in place of its singleton. Let $s,t$ be the singletons or scalars in the two positions. The chosen orbitals are orthogonal and $\omega$ is supported on the orthogonal complement of their span.

\begin{theorem}\label{thm:spread}
Suppose unit forms $x,z$ of degrees $p,r$ satisfy
\[
 \|x\wedge z\|^2\ge Y_m,\qquad
 \|x-s\wedge P_a(\omega)\|+\|z-t\wedge P_c(\omega)\|+\nu(\omega)\to0
\]
for some choices depending on $m$, allowing separate phases. For all sufficiently large $m$ these forms are exactly a common paired example, up to separate phases. In particular $\|x\wedge z\|^2=Y_m$.
\end{theorem}

This sequential formulation gives a positive neighborhood independent of the dimension for all large $m$. It also applies to highly nonuniform two-forms, provided the largest coefficient tends to zero. No critical point condition is required.

\subsection{Estimates for powers of a two-form}

Let $L=L_\omega$ and let $N_i$ count the occupied orbitals at pair $i$. On each exterior degree
\begin{equation}\label{eq:spreadccr}
        L^*L-LL^*=\id-\sum_i\mu_i^2 N_i.
\end{equation}
Indeed distinct pair operators commute and the single-pair commutator is $1-N_i$. On degree $d'$ the omitted positive operator has norm at most $d'\nu(\omega)^2$. Also $\|L\|^2\le1+\lfloor d'/2\rfloor$ there, by induction using the upper bound $\id$ in \eqref{eq:spreadccr}.

For fixed $d'$ decompose forms on the active space orthogonal to the singleton orbitals by the map
\begin{equation}\label{eq:spreadstrings}
 (h_j)_{0\le j\le d'/2}\longmapsto
        \sum_j L^j h_j/\sqrt{j!},\qquad
        h_j\in\ker L^*\cap\bigwedge^{d'-2j}.
\end{equation}
The map is onto by repeatedly splitting off $\ker L^*$. Its Gram operator is $\id+O(\nu(\omega)^2)$ in operator norm, with the constant depending only on $d'$. Indeed commuting a single $L^*$ past $j$ powers on a primitive vector gives $j L^{j-1}$ with error of this order, by \eqref{eq:spreadccr} and the bounds just proved. Iterating gives the diagonal factors $j!$ and vanishing off the diagonal, up to that error. In particular $\|\omega^j\|^2=j!+O(\nu(\omega)^2)$.

We also use the following estimate for a cut of $\omega^j$, with $j$ fixed. Expand the contraction against $u\wedge v$ by assigning, for each copy of $\omega$, its two indices to the two inputs. All terms in which at least one copy is split have total modulus at most
\begin{equation}\label{eq:splitpower}
                 O(\nu(\omega))\,\|u\|\,\|v\|.
\end{equation}
To verify this, embed exterior powers isometrically into tensor powers by normalized antisymmetrization. The expansion of the antisymmetrizers has a number of terms and coefficients bounded in terms of $j$. In each term the cut of a whole copy is a unit vector or its adjoint, and the cut of a split copy is a matrix of norm at most $\nu(\omega)$. Permutations within each side do not change the norm of the tensor product of the cut maps. This proves \eqref{eq:splitpower}. With no splits, the term when $u,v$ have degrees $2i,2j-2i$ is
\[
 \binom ji\langle\omega^i,u\rangle
                  \langle\omega^{j-i},v\rangle .
\]
This follows by choosing the copies assigned to $u$ in the exterior product. Fixed orthogonal singletons can be assigned separately, with their exterior signs.

\subsection{Fitting the singletons and the common two-form}

Write $A$ for the span of the singleton orbitals and $J=A^\perp$. We justify that near the given trial one can choose another trial
\[
               X=s\wedge P_a(\omega),\qquad Z=t\wedge P_c(\omega)
\]
including phases, still satisfying the limits of Theorem~\ref{thm:spread}, at which $x-X,z-Z$ together are real orthogonal to all trial variations.

Here is a uniform local parametrization at the initial trial. Take a skew-Hermitian matrix $B$ with $J,J$ block zero and zero diagonal on $A$ in the chosen basis, a complex two-form $w$ on $J$ orthogonal to $\omega$, and two real phase parameters. Replace $\omega$ by the normalization of $\omega+w$, apply $\exp B$ to all factors and insert the phases. Give the parameters the Euclidean norm using the Hilbert--Schmidt norm for $B$. On a fixed small ball the second derivative is uniformly bounded. In fixed degrees the norm of exterior multiplication is bounded by the square root of the corresponding binomial coefficient, by antisymmetrization. The powers being normalized have norms bounded below at the center by \eqref{eq:spreadstrings} and hence on a small ball. The induced infinitesimal unitary on each fixed degree has norm at most the degree times $\|B\|_{\op}$.

The differential at the center has smallest singular value bounded below independently of $m$. To see this, the change of $\omega$ caused by $B$ has norm $O(\nu(\omega))\|B\|_{\HS}$, since only its block from $J$ into the at most two singleton lines acts. The changes of the singleton orbitals themselves have squared norms in the two forms summing to
\[
           (1+o(1))\sum_{e\text{ a singleton}}\|Be\|^2
          \ \ge\ (1+o(1))\|B\|_{\HS}^2/2
\]
by \eqref{eq:spreadstrings} in primitive degree one, and directly for a move between the two singletons. These changes have different singleton occupations from the phase and two-form variations. The latter two types are real orthogonal up to an $o(1)$ operator error. Indeed $w$ is primitive and the derivative of $P_j$ in that direction is
\[
          \sqrt j\, L^{j-1}w/\sqrt{(j-1)!}+o(1)\|w\|
\]
by \eqref{eq:spreadstrings}, including the differentiation of the norm. The phase variations have norm one in their respective factors. This proves the lower bound.

Consequently the distance from the central trial is at least a fixed positive multiple of the parameter norm on a sufficiently small ball. Minimize squared distance to $(x,z)$ on the closed ball. The minimum occurs in the interior and the parameters tend to zero. The same differential bounds give all the trial directions there. More explicitly, the differential stays injective. Its real dimension is the dimension of the orthonormal singleton frame modulo individual phases, plus that of the projective two-form on its orthogonal complement, plus two independent phases. The map into these parameters is smooth in local phase charts. Its derivative has full rank since the composite differential is injective. This gives the claimed orthogonality. After phase changes we take $X,Z$ as displayed. The new $\nu(\omega)$ still tends to zero, by continuity in two-form norm.

Take now a skew normal basis for the fitted $\omega$ on $J$, completing it to $m$ pairs and possibly an unused orbital. A paired subspace in either factor consists of products of full pairs with exactly its prescribed singleton. Write
\[
     x=x_0+\xi,\qquad z=z_0+\zeta,\qquad
     h^2=\|\xi\|^2+\|\zeta\|^2,
\]
with $x_0,z_0$ the orthogonal projections onto these subspaces. Then $\|x_0-X\|+\|z_0-Z\|+h=o(1)$. We prove a bound with a constant $\lambda<1$ depending only on $a,c$,
\begin{equation}\label{eq:spreadperp}
 \frac{\|\xi\wedge Z+X\wedge\zeta\|^2+
      2\Rea\langle X\wedge Z,\xi\wedge\zeta\rangle}{Y_m}
                    \le (\lambda+o(1)) h^2 .
\end{equation}

\subsection{The transverse estimate}

First consider the squared norm in \eqref{eq:spreadperp}. Components containing the other singleton are killed by the fixed factor. Split the remaining terms according as they retain or omit their own singleton, with omission possible only in an odd position. These give mutually orthogonal output types, except that the two retaining components have the same type.

On the retaining component of $\xi$ strip off $s$ and apply \eqref{eq:spreadstrings} with $j=a-l$. The primitive degrees are $2l$. Only the part outside the span of full-pair products occurs, since both that span and its orthogonal complement are preserved in the appropriate degrees by $L,L^*$. In particular $l\ge1$. Write $\xi_l$ for these primitive coordinates, and use $\zeta_l$ similarly. Multiplication by $P_c(\omega)$, divided by $\sqrt{Y_m}$, increases the exponent by $c$ with multiplier tending to
\[
 d_{a,l}=\sqrt{\frac{\binom{a+c-l}{c}}{\binom{a+c}{c}}}.
\]
Use zero for impossible indices. As $Y_m\to\binom{a+c}{c}$, the retaining contribution is
\[
      \sum_{l\ge1}\|d_{a,l}\xi_l+d_{c,l}\zeta_l\|^2+o(1)h^2 ,
\]
where $d_{c,l}$ interchanges $a,c$. The signs agree since the active degrees are even. At $l=1$ vary $\omega$ by an arbitrary two-form outside the span of the pair determinants. This is a primitive direction and both derivatives are in the unpaired complements. The fitted orthogonality and \eqref{eq:spreadstrings} give
$\|\sqrt a\,\xi_1+\sqrt c\,\zeta_1\|=o(1)h$, using arbitrary complex variations. Hence this term is $o(1)h^2$. For $l\ge2$ the sum $d_{a,l}^2+d_{c,l}^2$ is at most
\[
                   \frac{a(a-1)+c(c-1)}{(a+c)(a+c-1)}<1.
\]

If the first singleton is omitted, the active degree of the perturbation is $2a+1$. Its primitive degrees are $2l+1$, again with exponent $a-l$ and multiplier tending to $d_{a,l}$. The term $l=0$ has coordinate of norm $o(1)h$. Indeed vary $s$ into an arbitrary active direction by an infinitesimal unitary. Its direct contribution is that direction times $P_a(\omega)$, and its effect on the two-form is $o(1)$ in operator norm as above. Both derivatives are in the unpaired complements, since the changes of $\omega$ introduce $s$ and hence vanish in the first factor and change singleton occupation in the second. The fitted orthogonality therefore applies to $\xi,\zeta$ alone. The remaining squared multipliers are bounded in the limit by $a/(a+c)$. The argument for the second singleton gives $c/(a+c)$.

It remains to bound the mixed inner product in \eqref{eq:spreadperp}. By \eqref{eq:splitpower} the terms with split pairs are $o(1)h^2$. With no splits each odd factor must receive one singleton and each even factor none, since there are at most two. The original allocation vanishes by orthogonality to $X,Z$. For two odd factors the exchanged allocation gives, after division by $Y_m$,
\[
       -\alpha\beta+o(1)h^2,\qquad
       \alpha=\langle t\wedge P_a(\omega),\xi\rangle,\quad
       \beta=\langle s\wedge P_c(\omega),\zeta\rangle .
\]
The sign is the transposition of the two singleton lines and the coefficient tends to one by the no-split formula. Varying $s,t$ by $\dot s=w t,\ \dot t=-\overline w s$ shows $\beta=\overline\alpha$ by real orthogonality. Thus the real part of this contribution is nonpositive up to $o(1)h^2$. This establishes \eqref{eq:spreadperp}, with $\lambda$ the largest of the three strict bounds.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:spread}]
The vector $x_0\wedge z_0$ is orthogonal to $\xi\wedge z_0+x_0\wedge\zeta$. A surviving singleton at a pair site cannot be completed by a product of full pairs. A change of singleton occupation either gives zero or misses a prescribed orbital. The possible unused orbital likewise cannot disappear. Lemma~\ref{subset} gives
\[
        \|x_0\wedge z_0\|^2\le Y_m(1-\|\xi\|^2)(1-\|\zeta\|^2).
\]
Replace $X,Z$ by $x_0,z_0$ in \eqref{eq:spreadperp} with error $o(1)h^2$ by the dimension-independent bound on exterior multiplication. The remaining terms after expanding the squared product have size $O(h^3+h^4)$. Therefore
\[
       \|x\wedge z\|^2/Y_m\le1-(1-\lambda-o(1))h^2 .
\]
It follows that $h=0$ for all sufficiently large $m$. Equality in Lemma~\ref{subset} proves the assertion.
\end{proof}

\subsection{A dimension-free criterion on the output}

\begin{corollary}\label{cor:spreadoutput}
Assume $\epsilon+\eta\le1$ in the notation of this section. Set $u=a+c$, $w=x\wedge z/\|x\wedge z\|$, and suppose $\|x\wedge z\|^2\ge Y_m$. If
\[
                   \|\gamma_w^{(2)}\|_{\op}\longrightarrow u ,
\]
then $x,z$ are exactly a common paired example for all sufficiently large $m$. The same conclusion follows if $\|\gamma_{*w}^{(2)}\|_{\op}\to u+1$.
\end{corollary}
\begin{proof}
For a unit two-form $\omega$, complementing $w$ interchanges contraction by $\omega$ with multiplication by $\omega$ in norm. Thus \eqref{eq:spreadccr} gives
$\|\gamma_{*w}^{(2)}\|_{\op}\le1+\|\gamma_w^{(2)}\|_{\op}\le u+1$.
Choose $\omega$ attaining the norm for $w$ and put $w_u=w$. Recursively write
\[
 w_{j-1}=L^*w_j/\|L^*w_j\|,
          \qquad j=u,\ldots,1 .
\]
By induction $\|L^*w_j\|^2\to j$ for $j\ge1$ and
\[
 \|L^*w_j\|^2\le\|Lw_{j-1}\|^2
       = 1+\|L^*w_{j-1}\|^2
             -\sum_i\mu_i^2\langle N_i\rangle_{w_{j-1}}\le j .
\]
Consequently $w_j=Lw_{j-1}/\sqrt j+o(1)$ in norm and the occupation sum is $o(1)$ at every level from zero to $u-1$. Here $w_0$ is a scalar or a unit orbital. Since $u\ge2$, the occupation sum on $Lw_0$ is also $o(1)$ by the level one estimate. At site $i$ its full-pair probability before normalization is $\mu_i^2(1-\langle N_i\rangle_{w_0})$, by the determinant expansion. Choosing the index of largest $\mu_i$ and using the level zero estimate now gives $\nu(\omega)\to0$. We obtain
\[
                   w=w_0\wedge\omega^u/\sqrt{u!}+o(1).
\]
For a singleton $w_0$ project $\omega$ onto $\bigwedge^2 w_0^\perp$ and renormalize, a change of norm $o(1)$ since its contraction with any unit vector has norm at most $\nu(\omega)$. Assign $w_0$ to the odd input, or absorb the scalar phase when both inputs are even. Write $X=s\wedge P_a(\omega)$, $Z=t\wedge P_c(\omega)$ with these choices. In the inner product of $w$ against $x\wedge z$ estimate \eqref{eq:splitpower} removes all split terms with error $o(1)$. The only remaining allocation gives
\[
 \sqrt{Y_m}\le\|x\wedge z\|=
           \sqrt{\binom ua}\,|\langle X,x\rangle\langle Z,z\rangle|+o(1).
\]
Both overlaps tend to one in modulus. Theorem~\ref{thm:spread} applies.
\end{proof}

\section{The seventh and eighth cuts at large particle or orbital number}\label{sec:uniform7}

Theorem~\ref{main} requires both particle and hole numbers to grow. When seven particles are retained we remove the condition on the holes. At the next cut this leaves only finitely many parameter pairs.

\begin{theorem}\label{thm:uniform7}
There is an integer $n_0$ such that for even $N=2n$, $M=2m'\ge N$ the following hold.
\begin{enumerate}
\item For $n\ge n_0$,
\[
 D(7,N-7,M-N)=Y(3,n-4,m'-n).
\]
\item For $n\ge4$ and $\max(n-4,m'-n)\ge n_0-4$,
\[
 D(8,N-8,M-N)=Y(4,n-4,m'-n).
\]
\end{enumerate}
In each case, when the last two degrees are positive the maximizing pairs and the maximizing states are exactly those of Theorem~\ref{main} and Corollary~\ref{mixed}. In particular the maximizing states are pure.
\end{theorem}

The threshold here is existential. In the second assertion it suffices to have $m'\ge 2n_0-4$. For comparison, Zhang and Cui give explicit ranges for the eighth cut, including all even particle numbers through 32 and all even dimensions through 70 \cite{ridge,full32,close70}. We make no size restriction on one degree when the other grows.

\subsection{Limiting moments at a fixed number of holes}

Put $q=2b+1$, $r=2c$ and take maximizing unit forms $x,y$ of degrees $7,q$ in dimension $7+q+r$. Write
\[
       u=c+3,\qquad m=b+u,\qquad F=\|x\wedge y\|^2 .
\]
We first fix $r\ge4$ and let $q$ tend to infinity. Up to phase there is a unit $r$-form $z$ with
\[
       \|x\wedge z\|^2=F,\qquad
       y=*(x\wedge z)/\sqrt F .
\]
Indeed take the normalized complement of $x\wedge y$ and use the volume interpretation of the maximum. By Corollary~\ref{cor:spreadoutput}, it suffices to prove
\begin{equation}\label{eq:output7}
                    \|\gamma_y^{(2)}\|_{\op}\longrightarrow u+1 .
\end{equation}
We shall prove this by determining a limiting three-color polynomial. The reason to take the limit first is that the paired example has many small but positive matrix entries before the limit. In the limit its matrices have large kernels, on which strict separation becomes possible.

Use $P$ on $(x,x,y)$ from \eqref{stationlist}, taking real parts of coefficients. For $q\ge15$ index the exponent tables by the margins $(7,7,15)$, adding $q-15$ to the last diagonal entry. This is a bijection since the last color can transfer at most fourteen orbitals. There are 876 tables, or 540 up to transposition. Exchanging the two copies of $x$ in the rows or columns negates the coefficient. Also $a(x)y=0$ since $L_x^2=0$ and $y$ lies in the range of $L_x^*$. A table transferring seven orbitals between $y$ and a copy of $x$ therefore has zero coefficient, by performing that contraction first. Keeping one representative per surviving signed orbit gives a vector $f_q$ of 144 real coordinates, with $g_{1,0}=1$.

These vectors are bounded for fixed $r$. Set the diagonal variables to one, so the six remaining exponents still determine a table. By \eqref{colorcross} the polynomial is the substitution of a fixed quadratic map into the polynomial with the last color complemented. The latter has fixed degrees $(7,7,7+r)$. On bounded matrices it is uniformly bounded by the operator norm of the matrix to the power $21+r$. Coefficient bounds follow on the torus. Pass to any convergent subsequence and call its limit $f$.

For $f$ use the sixteen nonzero scalar tests
\begin{equation}\label{eq:scalar7}
         h_{i,j}-\binom u3 g_{i,j}\quad(i=1,2,\ 0\le j\le7),
          \qquad T-U ,
\end{equation}
where $T=g_{2,6}$ and $U$ is minus the coefficient of
$\left(\begin{smallmatrix}0&1&6\\1&6&0\\6&0&q-6\end{smallmatrix}\right)$.
All these tests are nonnegative. In fact the proof of \eqref{stationlist} works for every $0\le j\le7$, and $F\ge Y(3,b,c)\to\binom u3$. For the last test, contract the six indices staying in color one to obtain the one-body matrix of $x$, as in the calculation preceding \eqref{occup20}. In a natural basis its diagonal entry $\lambda_i$ leaves six indices exchanged between colors zero and two. The shuffle has odd sign from interchanging the two remaining single indices. Thus
\[
             T-U=\sum_i(1-\lambda_i)\|a(a_i x)y\|^2 .
\]

Let $f_*(u)$ be the limit of the moments of the paired trial
$x=e_1\wedge F_3$, $y=e_2\wedge F_b$ on $m$ pairs with orthogonal singleton orbitals $e_1,e_2$. Its coordinates are polynomials in $u$ of degree at most six. To compute them, each pair contributes the square of a minor of the three-color matrix, the two index sets recording its occurrences in the bra and ket. Omit sites unused or used only by color two on both sides. On the other $k$ sites take all ordered lists of nonempty equal-size index sets with row and column totals $(3,3,l)$. Each site uses at least one occurrence of color zero or one, hence $k\le12$. There are $2l$ occurrences of color two, and on each site their number is at most the total of the other occurrences. Thus $l\le6$. Multiply by the principal minor on colors zero and one for the common singleton in the two copies of $x$. The weight of each ordered list is
\[
 \frac{\binom mk\binom{m-k}{b-l}}{\binom m3^2\binom mb}
       =\frac{(b)_{\underline l}(u)_{\underline{k-l}}}
                      {\binom m3^2 k!}.
\]
Only $l=6$ survives, with weight $36(u)_{\underline{k-6}}/k!$.

\begin{lemma}\label{lem:onlypair7}
For every integer $u\ge5$, each subsequential limit $f$ above equals $f_*(u)$.
\end{lemma}

We give the proof in the next two subsections. First we deduce \eqref{eq:output7}. Write $R_x=\gamma_x^{(2)}$, $R_y=\gamma_y^{(2)}$. The trace $\Tr R_x^2$ is $g_{1,2}$, and $\Tr(R_x^2R_y)$ is the coefficient of
\[
                   \begin{pmatrix}5&2&0\\0&5&2\\2&0&q-2\end{pmatrix}.
\]
Indeed cycling three pairs gives positive sign. The permutations inside the transferred pairs cancel the three factors $1/2!$ for ordered pair indices. For the paired trial, on the space of the $m$ pairs the eigenvalues of $R_x$ on the common pair line and its orthogonal complement in degree two are $3(m-2)/m$ and $6/[m(m-1)]$, respectively, as in the proof of Corollary~\ref{mixed}. The additional nonzero eigenvalues are $3/m$ on the $2m$ products with $e_1$. The pair line has $R_y$-eigenvalue $b(u+1)/m$. Since $\|R_y\|_{\op}\le u+1$ by \eqref{eq:spreadccr} applied to $*y$, Lemma~\ref{lem:onlypair7} gives
\[
     \Tr R_x^2\to9,\qquad \Tr(R_x^2 R_y)\to9(u+1).
\]
Their ratio gives the matching lower bound in \eqref{eq:output7}.

\subsection{Two positive matrix expansions}

Consider channels $-1$ and $0$ of Section~\ref{harmonic20}, the latter with the first copy of $x$ complemented. By the proof of Lemma~\ref{irrep20}, the real polynomial in each channel is a sum of the indicated matrix coefficients with positive semidefinite real symmetric weights. Indeed each component of the color vector gives a rank-one Hermitian weight, whose real part suffices. In channel zero substitute back by \eqref{colorcross} before setting the remaining diagonal entries to one.

Here are the two expansions in coordinates. For $r\ge6$ use reference values $q=15$, $r_0=14$. For $r=4$ use $q=15$, $r_0=4$. Take margins $n=(7,7,15)$ in channel $-1$, $n=(15+r_0,7,15)$ in channel zero. For $h=0,\ldots,7$ take
\[
 \max(0,\textstyle\sum n_i-22-r_0-2h)\le v\le
                  \textstyle\sum n_i-\max n_i-2h .
\]
Put $s=\sum n_i-2v-3h$, $a_i=(n_i-v-h)_+$, $b_i=(v+h-n_i)_+$ and $k=s-\sum a_i=v-\sum b_i$, omitting $k<0$. Use the projections of the divided monomials with exponent pairs
\[
  (a+d_j,b+d_j),\qquad d_j=(j,k-j,0)\ \text{or}\ (0,k-j,j),
                  \qquad 0\le j\le k ,
\]
in channels $-1,0$ respectively. Here $a,b$ are local multi-indices.

Write $z'=q-15$, $\Delta'=r-r_0$. In channel $-1$ increase $s,a_2$ by $z'$. In channel zero increase $s,a_0$ by $\Delta'$ and $v,b_1$ by $z'$. Direct substitution in the weight conditions shows that the lists remain valid except for one missing scalar sector in each channel when $r=6$. In channel $-1$ the lower bound for $v$ then excludes $(v,h)=(0,0)$. In channel zero, $v+h$ exceeds $q+r$ only at reference label $(22,0)$, giving negative shifted $s$. Retain these two formal columns by the polynomial formulas with zero matrix weights.

Denote the shifted $s,v$ by $S,V$. In the harmonic projection multiply a whole block by the positive scalar $(S+V+1)_{\underline k}$. At contraction index $\ell$ the factor becomes
\[
              (-1)^\ell\ell!\,(S+V+1-\ell)_{\underline{k-\ell}} .
\]
For each choice of row and column contractions $I,J$ of size $\ell$ divide by $I!J!$ in multi-index notation. Subtract $I$ from both exponent lists at one endpoint and $J$ at the other. Sum the monomials of the two symmetric powers with the resulting margins, dividing by the factorials of both tables and multiplying by $\det^{h+\ell}$. The second power acts by the cofactor matrix. This is the projection formula of Section~\ref{harmonic20}.

One diagonal factorial varies in channel $-1$, in color two of the first power. Channel zero has two, in color zero of the first power and color one of the second. Their matrix entries are all one on the chosen slice, including the middle diagonal of the cofactor after substitution. For each, multiply the block by the factorial of the largest corresponding exponent among its columns, before contractions. The quotient is a falling product. Its length is that largest exponent minus the table diagonal at the reference point, with first factor the shifted largest exponent.

The reference lists include every possible transfer. It suffices that the sum of the row and column margins at the moving diagonal be at least the total degree of its power, since even sending every other index to that diagonal color then leaves a nonnegative diagonal. After contractions, the pivot margins of the first power are both $15-v-h$ in channel $-1$, and both $29-v-h$ in channel zero when $r_0=14$. The excesses over the required total $s-\ell$ are $1+h+\ell$ and $7+h+\ell$, respectively. For $r_0=4$ the first power in channel zero does not move. For the second power in channel zero, each pivot margin is at least $v+h-7$ after contractions, since the corresponding first-power exponent comes entirely from the shift $d_j$. The excess over $v-\ell$ is at least $v+2h-14+\ell\ge1$. When $\Delta'<0$, a forbidden transfer gives a zero falling product, apart from the unused formal sector. The verifier clears the fixed factorials by $(32!)^2(k!)^2$.

The resulting matrix coefficients are polynomials in $z'$. The degree bounds for entry $i,j$ are
\[
       2\min(7-h,14-2h-v)\quad(-1),\qquad
       7-h+i+j\quad(0).
\]
Indeed add $k-\ell$ to the length of the falling product moving with $z'$. In channel $-1$ that length is at most $14-v-2h-\ell$, with $k=\min(v,14-2h-v)$. In channel zero the largest second-power pivot exponent is $v+h-7+k$, and its table diagonal is at least
\[
       2(v+h-7+k)-i-j-2\ell-(v-\ell).
\]
These give the bounds. Dividing each entry by the corresponding power of $z'$ is a scalar rescaling and a diagonal congruence, preserving positivity of the associated weights under the inverse transformation.

Collect coefficients into 540 rows, summing the two transposed entries for a nonsymmetric table. Let $J$ be this operation on the 144 signed coordinates. Make each lower triangular matrix entry one column, doubling off-diagonal entries, since the transposed column has the same row sums. Denote the limiting column matrices by $A_{-1}$ and $A_0(u)$, taking only the top powers just specified. Within each sector divide by the common greatest divisor of the leading entries at the reference values before off-diagonal doubling, and for $u\ge6$ multiply by the positive integer in the field \texttt{scale} of \texttt{ledger.json}. This fixes positive scalar normalizations.

The verifier checks that both matrices have full column rank, with 529 columns at $u=5$ and 540 otherwise. Consequently, if $A$ is either matrix, the limiting weights $H$ are determined by
\begin{equation}\label{eq:columns7}
                            AH=Jf .
\end{equation}
Indeed any invertible row minor stays invertible along the sequence. Solving on those rows shows convergence of the weights, so the limiting sector matrices assembled from $H$ remain positive semidefinite and all rows of \eqref{eq:columns7} hold.

\subsection{Exact separation of the limiting moments}

\begin{proof}[Proof of Lemma~\ref{lem:onlypair7}]
We give the verification in detail. All the data below are checked by \texttt{verify\_uniform7.py}. A matrix test means a sector of \eqref{eq:columns7} restricted to a principal submatrix and then transformed by a real congruence, with an optional positive scalar factor. Its entries are linear forms on the 144 coordinates. Store a matrix test in lower triangular order by rows with off-diagonal entries doubled, so that ordinary multiplication by a weight vector gives the trace pairing with the symmetric matrix of its undoubled weights.

The goal is a zero linear combination of the scalar and matrix tests with strictly positive scalar weights and positive definite matrix weights. We can add any linear combination of compatibility equations from \eqref{eq:columns7}. Since all summands evaluated at $f$ are nonnegative or zero, each test then vanishes at $f$. We check that the combined rows have rank 143 and annihilate $f_*(u)$. As $g_{1,0}=1$ on both vectors, this gives the claim.

\head{Four holes.}
Use the lexicographically first independent rows of each 540 by 529 system, with the table order of \texttt{verify\_finite.py}, keeping the lexicographically smaller transpose. Solving and substituting back gives three independent compatibility equations in channel zero. Put them in reduced row echelon form and multiply by the least common denominator. The file \texttt{edge4.json} gives weights for \eqref{eq:scalar7}, records of 102 matrix tests and weights for the three equations. Each record gives the sector by channel and reference $v,h$, zero-based principal indices, the left congruence matrix, a positive rational factor and the lower triangle of the weight. The program checks the identity, positive definiteness by leading principal minors and the rank and kernel assertions above.

\head{Polynomial matrices for six or more holes.}
Use all integers $u=6,\ldots,35$ as interpolation nodes. Here $A_{-1}$ is constant and invertible. Each entry of $A_0(u)$ has degree at most seven, verified by the lengths of the first-power falling products contributing to the leading power of $z'$. Let
\[
                   D(u)=\prod_{j=-11}^{8}(2u+j)>0 .
\]
The entries of $D(u)A_0(u)^{-1}$ at the nodes have vanishing differences of order 21. The interpolating matrix of degree at most 20 multiplied by $A_0(u)$ therefore agrees with $D(u)\id$ at 30 points, hence identically by the degree bound 27. This proves invertibility throughout the range.

Form the matrix $P(u)$ of tests by taking six times \eqref{eq:scalar7} and 87 matrix tests from \texttt{blocks} in \texttt{ledger.json}. A record gives the sector, principal indices, the coefficients in increasing powers of $u$ of a left multiplier $E(u)$ of degree at most one and a scalar polynomial $Q(u)$ of degree at most seven. Use $Q E H_{\rm sub} E^t$ on the indicated submatrix of a sector. The coefficients of $Q$ in $u-6$ are nonnegative with positive constant term. The field \texttt{reps} specifies a signed permutation of the 144 coordinates. The resulting 450 by 144 matrix $P$ has degree at most seven. In fact eighth differences vanish at the nodes, and after multiplication by $D$ the interpolated identity has degree at most $20+2+7=29$ on either side. The identity $P(u)f_*(u)=0$ in the indicated coordinates has degree at most thirteen and is checked on the same nodes.

\head{Rescaling at infinity.}
Put $w=u^{-1/4}$ and $s=w^4$. The limiting tests have different orders of magnitude as $u$ grows. To obtain strict weights on a compact interval we make changes of rows and columns by Laurent polynomials in $w$. The field \texttt{rows} specifies positive monomial scalings for the scalar tests, and for the matrix tests diagonal congruences with entries $w^j$ followed by the indicated sequence of constant congruences $T\mapsto H^t T H$ and diagonal congruences. The powers are stored as exponents. Undo the off-diagonal doubling before these operations and restore it afterwards. Call the resulting test matrix $\widetilde P$. It still kills $f_*(u)$.

The first record of \texttt{cols} gives the exponents of an initial column scaling. Each further record replaces the indicated columns simultaneously by $w^j$ times the indicated linear combinations of the previous columns, retaining the others. Drop the last column. The verifier expands the result as
\begin{equation}\label{eq:regular7}
               \operatorname{diag}(w^{R_i})\,G(s)\,
                         \operatorname{diag}(w^{C_j}),
\end{equation}
where $G$ has size $450$ by $143$ and degree at most ten, $0\le R_i\le3$, and $C_j\in\{-2,0\}$. Only the inclusion of its column space in that of $\widetilde P$ is needed. Once \eqref{eq:regular7} has rank 143, the two spaces are equal.

The fields \texttt{minor} and \texttt{match} specify 143 rows and a permutation of the columns. For the selected submatrix of $G$, let $d_{ij}$ be the degree of entry $i,j$, with zero entries assigned $-10^5$. The verifier constructs integers $x_i,y_j$ with $x_i+y_j\ge d_{ij}$ and $\sum x_i+\sum y_j\le109$, using equality along the permutation. The determinant thus has degree at most 109. Its values at $s=0,\ldots,109$ give by interpolation a polynomial $L(s)$ of degree 104. The reverse $u^{104}L(1/u)$ is nonzero at integers $7$ through 231 and has coefficients of one sign with nonzero constant in $u-232$. At $u=6$ direct elimination on the whole matrix gives rank 143.

\head{Polynomial weights.}
The interval $0\le w\le16/25$ contains all the required $w$. Its subdivision in \texttt{grid} consists of 31 nodes of the form $16a/25000$. At each node we specify two row polynomials $b^{(j)}(s)$, $j=0,2$, of degree at most four, satisfying the identities
\[
          b^{(j)}(s)G(s)=0 .
\]
In the $i$th entry omit each power $s^k$ for which $4k+j<R_i$. The files \texttt{rawdual0.json.gz} and \texttt{rawdual2.json.gz} store the free coefficients and the equations used to solve for the others, indexing variables by $(k,i)$ and equations by power and column in lexicographic order. After solving, the verifier checks every coefficient of both identities. Thus the row polynomial
\[
              B_i(w)=\sum_{j=0,2} w^{j-R_i} b^{(j)}_i(w^4)
\]
has degree at most 18 and annihilates \eqref{eq:regular7} for all positive $w$. There is one such polynomial vector at each node.

For adjacent nodes $a',b'$ write $w=(1-t)a'+tb'$, $0\le t\le1$. Use the weights
\[
      (1-t)B^{a'}(w)+tB^{b'}(w).
\]
Both polynomials are evaluated at the same $w$, so the identity is exact. We verify positivity of every Bernstein coefficient in degree 19. To keep the integers small, round the coefficients in powers of $w$ of each $B$ down to integers for this positivity check alone. Every degree-18 Bernstein coefficient of $w^h$ on the interval lies in $[0,1]$ for $0\le h\le18$, by multiplying out $((1-t)a'+tb')^h$ and elevating degree. Rounding therefore changes each entry by at most 19 in Bernstein coordinates. The interpolation with $1-t,t$ preserves this bound, since each resulting coefficient is a convex combination.

Explicitly, substitute $t=v/(1+v)$, multiply by $25000^{18}(1+v)^{19}$ and use the ordinary coefficients of $v^k$. In every rounded matrix of size $d'$ subtract
\[
                    19 d'\binom{19}{k}25000^{18}\,\id ,
\]
using size one for a scalar. This dominates the operator norm of the rounding error. All the resulting leading principal minors are positive, giving 132000 strict tests on 30 intervals. The exact weights are therefore strictly positive on scalars and positive definite on matrices, as required.
\end{proof}

\subsection{Equality under the passage to an even cut}

We state the equality step for general degrees. We use the scalar one-body matrices proved by Gallardo Loya in the equality argument for the fourth cut \cite[Section 9]{GL}. We include the argument and identify all the pairs by contracting once more.

\begin{lemma}\label{lem:evenlift7}
Let $p=2k\ge4$, $l=2a\ge2$, $r=2c\ge2$, $M=p+l+r$. Suppose the value at $(p-1,l+1,r)$ is $Y(k-1,a,c)$, with just the paired maximizing inputs of Theorem~\ref{main}. Then the value at $(p,l,r)$ is $Y(k,a,c)$ with just the paired maximizing inputs.
\end{lemma}
\begin{proof}
The factor of Lemma~\ref{transfer} is exactly the ratio of the two proposed values, so the bound is attained. Let $f,X$ be maximizing inputs at $(p,l,r)$, $V=f\wedge X/\sqrt\lambda$, with $\lambda=Y(k,a,c)$, $C=Y(k-1,a,c)$. For any unit orbital $e$ let $P_e=L_e a(e)$ and write $b,t$ for its occupations in $f,X$. Stationarity, by varying one input at a time, gives
\[
 \langle V,(P_e f)\wedge X\rangle=\sqrt\lambda\, b,
 \qquad \langle V,P_e V\rangle=b+t ,
\]
the second identity using the derivation rule for $P_e$. The product in the first identity contains $e$. Moving $e$ to $X$ and applying Cauchy--Schwarz gives
\[
          \lambda b^2\le (b+t) C b(1-t).
\]
Hence $b\le t(1-t)/(\lambda/C-1+t)$. This function is strictly concave since $\lambda/C-1=lr/(pM)>0$, and at $l/M$ it takes the value $p/M$. Averaging over any basis forces $b=p/M$, $t=l/M$ and equality throughout. Thus $a(e)f$ and $e\wedge X$ after normalization are maximizing inputs at $(p-1,l+1,r)$ for every $e$.

By hypothesis $e\wedge X$ has just one fully occupied line, necessarily $e$. Thus $a(e)f$ has a singleton $s_e$ perpendicular to $e$, followed by $k-1$ uniform pairs on $\{e,s_e\}^\perp$. Since $s_e$ has occupation $p/M$ in $f$, all its occurrences already lie in $P_e f$. Thus $e$ and $s_e$ occur together in $f$. Also $s_e$ is absent from $(1-P_e)X$. The two occupations in $X$ are equal, so $e,s_e$ occur together there as well.

Fix one such pair $e,s_e$ and take the paired basis just obtained on its orthogonal complement. For any orbital $i$ of that basis let $\bar i$ be its partner. The nonzero component $P_e a_i f$ is proportional to $e\wedge s_e\wedge\bar i$ times $k-2$ uniform pairs on the remaining sites. Its fully occupied space is exactly the span of the three listed orbitals. The singleton $s_i$ of $a_i f$ lies in this space and is perpendicular to $e,s_e$. Indeed the one-body matrix of $a_i f$ is block diagonal across $\operatorname{span}\{e,s_e\}$ and its complement, since both orbitals occur together or neither occurs. On the first block the normalized occupation is $(p-2)/(M-2)<1$, by the paired formula for $a(e)f$ and the equality of the norms of $a_i f,a(e)f$. Hence $s_i$ lies in the complement, and projecting onto $e$ occupied retains this singleton. This proves $s_i=\bar i$ up to phase. All indices therefore occur in full pairs in both $f$ and $X$. Lemma~\ref{subset} gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform7}]
For each fixed $r\ge4$ even, \eqref{eq:output7} and Corollary~\ref{cor:spreadoutput} show that $x,z$ are paired for all sufficiently large odd $q$. Otherwise choose a sequence of exceptions with $q\to\infty$. Complementing their normalized product gives the asserted form of $y$. For $r=2$ use the two-form argument preceding Proposition~\ref{twotests3}. For $r=0$ the maximum is one.

Now apply Theorem~\ref{main} with $k=3$. Once $b$ is at least the threshold there, only finitely many $c$ remain below it. Take the maximum of the finitely many required thresholds for $b$, including the one of Theorem~\ref{main}, and increase it by four to obtain $n_0$.

For the eighth cut with both remaining degrees positive, permute those degrees so that the larger one is $l$. Then $l/2\ge n_0-4$ and the first assertion applies to $(7,l+1,r)$. Lemma~\ref{lem:evenlift7} gives the second assertion. The volume formulation preserves the paired equality classification under the permutation. A zero degree again gives value one. In both assertions the support argument of Corollary~\ref{mixed} proves purity in the stated range.
\end{proof}

\section{The seventh cut at fixed particle number and large dimension}\label{sec:reverse7}

\begin{theorem}\label{thm:reverse7}
There is an integer $m_0$ such that for even $M=2m'\ge N=2n\ge8$
and $m'\ge m_0$,
\[
 D(7,N-7,M-N)=Y(3,n-4,m'-n).
\]
For $N\ge22$ and $M>N$ the maximizing inputs and states in this range
are exactly those of Theorem~\ref{main} and Corollary~\ref{mixed}.
\end{theorem}

Together with Theorem~\ref{thm:uniform7}, this leaves only finitely many
integer pairs $(M,N)$ for the seventh and eighth cuts with $M,N$ even.
The proof gives no numerical bound on the size of this set.

Theorem~\ref{thm:uniform7} already covers large $N$. For fixed $N$ the
two odd forms have bounded degree and the number of holes grows. This
time a limiting argument has to identify two separate occupied orbitals.
We first force one of them by estimating a common two-form. We can then
use the remaining even form twice, as a contraction and as a multiplier.
The second use raises the particle number, which prevents a direct
induction on $N$. We make both comparisons at a maximum of the ratio
to the paired value.

\subsection{Comparison in both directions}

We give the comparisons in arbitrary degrees. Keep $M$ fixed and write
$Y(p,b;M)=Y_{p,b,M-p-b}$, with the notation of Section~\ref{all24}.
Suppose unit forms $x,z$ in degrees $p,q$ realize $F=D(p,q,M-p-q)$.
For every $b$ under comparison assume
\begin{equation}\label{eq:bothratio}
 D(p,b,M-p-b)\le F C_b,\qquad C_b=Y(p,b;M)/Y(p,q;M).
\end{equation}
This holds simultaneously for all admissible $b$ if $q$ maximizes
$D(p,q,M-p-q)/Y(p,q;M)$ at fixed $p,M$. If the maximum is taken over
all triples in dimension $M$, we also have the comparisons after any
permutation of the maximizing triple and its maximizing forms. For a
family of $b$-forms $v_i$ we have the matrix inequality
\[
 (\langle x\wedge v_i,x\wedge v_j\rangle)_{ij}
       \ \le\ F C_b\,(\langle v_i,v_j\rangle)_{ij},
\]
by applying \eqref{eq:bothratio} to every linear combination.

Use the moments of \eqref{stationlist} for $(x,x,z)$. For
$0\le j\le\min(p,q)$ put
\[
 m_j=\sum_{|I|=p-j}\|x\wedge a(a_I x)z\|^2,\qquad
 n_j=\sum_{|I|=p-j}\|x\wedge(a_I x)\wedge z\|^2.
\]
When their respective comparisons are available, we have
\begin{align}
 m_j&\le C_{q-j}\, h_{2,j},\label{eq:downbid}\\
 n_j&\le C_{q+j}\sum_{i=0}^j(-1)^i\binom{p-i}{p-j}h_{2,i}.
                                                    \label{eq:upbid}
\end{align}
Indeed $\sum_I\|a(a_I x)z\|^2=g_{2,j}$ by \eqref{density}.
For the other inequality expand $\sum_I\|(a_I x)\wedge z\|^2$ by
Lemma~\ref{wick}, counting the choices of $I$ among the $p-i$ removed
indices. In both cases use $F g_{2,i}=h_{2,i}$. In particular
$F^2=\sum_{i=0}^p(-1)^i h_{2,i}$ with impossible indices set to zero.

If $x=s\wedge v$ for a unit orbital $s$ and $v,z$ on $s^\perp$, the
two comparisons at distance $p-1$ give stronger tests,
\begin{equation}\label{eq:sharpbid}
 g_{2,p-1}\le C_{q-p+1}F,\qquad n_{p-1}\le C_{q+p-1}F^2 .
\end{equation}
In a basis starting with $s$, only $a(s)x=v$ contributes to
$g_{2,p-1}=\|a(v)z\|^2$ and to $n_{p-1}=\|x\wedge v\wedge z\|^2$.
For the first claim take the adjoint of multiplication by $v$ on
degree $q-p+1$ on $s^\perp$. The norm is unchanged upon appending
$s$ to $v$. For the second apply the upper comparison to $v\wedge z$,
whose squared norm is $F$.

\head{Reading the tests from a polynomial.}
Write $P[A]$ for the real part of the coefficient at table $A$ in
the three-color polynomial on $(x,x,z)$, with colors $0,1,2$. We have
\begin{equation}\label{eq:readbid}
 m_j=(-1)^j\sum_{\substack{A_{01}=A_{10}=0\\ A_{02}=j}} P[A],
 \qquad
 n_j=\sum_A\binom{A_{00}}{p-j}P[A].
\end{equation}
For the first identity, keep a determinant $I$ of size $p-j$ in
color zero. Its remaining $j$ indices are exchanged with a list of
$j$ indices in color two. The two lists pass one another and each passes
the middle block of size $p$, giving sign $(-1)^{j^2+2pj}$.
This exchange contracts $a_I x$ into $z$ in each argument. Summing all
remaining transfers merges the middle block and the rest of color two
by the all-ones matrix, giving the squared norm in $m_j$.
For the second identity mark $p-j$ of the transfers from zero to zero.
After keeping those indices the all-ones matrix merges all remaining
blocks in each argument. The order of the first two blocks has no effect
on the squared norm. This proves \eqref{eq:readbid}.

\subsection{The largest limiting ratio}

For fixed $b$ let $D_\infty(7,b)$ be the limit of $D(7,b,M-7-b)$
as $M$ tends to infinity through even values. It exists by embedding
and the determinant bound $\binom{7+b}7$. Put
\[
 B(b)=\binom{3+\lfloor b/2\rfloor}3,\qquad
 R=\max_{b\ge0}\frac{D_\infty(7,b)}{B(b)}.
\]
The paired examples give ratios at least one. For large odd $b$ the
ratio is one by Theorem~\ref{thm:uniform7}. For each even $b$ the same
theorem applies after interchanging $b$ and $M-7-b$, so the ratio
is again one. For odd $b\le13$ use Section~\ref{all20} and the earlier
small-particle cases. Thus $R$ is attained, and it suffices to treat
a maximizing argument
\[
              q=2c+1,\qquad c\ge7,\qquad u=c+3,\qquad Y=B(q).
\]
If $R>1$ there must be such an argument, while if $R=1$ we can
use every such $q$.

Let $x,z$ be maximizing inputs at $7,q$ and $F_M=\|x\wedge z\|^2$,
so $F_M\to F=RY$. In \eqref{eq:bothratio} we may use
$C_b=RB(b)/F_M$ since every finite-dimensional maximum is bounded by
its limit. Thus in the limiting comparisons we can take
\begin{equation}\label{eq:bidlimit}
                  C_b=B(b)/Y .
\end{equation}
This choice applies even when $b>q$.

Index $P$ as in Section~\ref{sec:uniform7} by tables of margins
$(7,7,15)$, adding $q-15$ to the last diagonal entry. The same
signed symmetries and the vanishing $a(x)z=0$ leave 144 coordinates.
Their values are bounded since the color matrix coefficient on
matrices of norm at most $L$ has modulus at most $L^{14+q}$.
Pass to a subsequence on which the vector converges to $f$.
We use the same notation for linear forms on this limit. Put
\[
 R_x=\gamma_x^{(2)},\quad R_z=\gamma_z^{(2)},\qquad
 Z=\Tr(R_x^2R_z)
   =P\!\left[\begin{smallmatrix}5&2&0\\0&5&2\\2&0&q-2\end{smallmatrix}\right]
\]
as in Section~\ref{sec:uniform7}.

\begin{lemma}\label{lem:bidmom}
The limiting moments satisfy
\begin{align}
 Z&>2.98\, g_{2,2},\qquad
 Z>c\, g_{1,2}-0.176\,g_{1,0} &&(10\le u\le49),\label{eq:bidmoment1}\\
 Z&>(3-0.27/u)\, g_{2,2} &&(u\ge50).\label{eq:bidmoment2}
\end{align}
If $x$ has a filled orbital along the sequence, the limiting
coefficients are exactly those of the paired examples.
\end{lemma}

We prove the lemma below by positive matrix tests. To see the role of
the constants, choose a unit eigenvector $\omega$ for the top eigenvalue
$\lambda_x$ of $R_x$ and put $\lambda_z=\langle\omega,R_z\omega\rangle$.
The inequality $Z\le\lambda_x g_{2,2}$ holds at each finite dimension.
The strict inequalities of the lemma hold eventually on the subsequence,
so they give the corresponding lower bounds on $\lambda_x$.
For $u\le49$ use $R_z\le c\,\id$ from Lemma~\ref{lem:hardcore} below
and expand the trace in an eigenbasis of $R_x$. Then
\[
 c-\lambda_z\le\frac{c\,g_{1,2}-Z}{\lambda_x^2}
                    <\frac{0.176}{(2.98)^2}<0.02 .
\]
The next estimates turn these bounds into exact occupation of one
orbital. They do not require the polynomial tests.

\subsection{A filled orbital from a common two-form}\label{commonpair7}
We need an estimate with a fixed tolerance. Replacing that tolerance by
an unspecified $o(1)$ would require the limiting coefficient matrices to
determine a paired input before we know that either factor has a filled orbital.

\begin{lemma}\label{lem:hardcore}
Let $\omega$ be a unit two-form and put $Q_j=\omega^j/\sqrt{j!}$,
without further normalization. For any form $b$ of degree $2a$ or $2a+1$,
where $a\ge1$, and any $c\ge1$,
\begin{align}
 \|a(\omega)b\|^2&\le (a-1)\|b\|^2+\|a(Q_a)b\|^2,\label{hcdown}\\
 \|Q_c\wedge b\|^2&\le
 \binom{c+a-1}{c}\|b\|^2+
 \binom{c+a-1}{c-1}\|a(Q_a)b\|^2.\label{hcup}
\end{align}
\end{lemma}
\begin{proof}
Choose a skew normal basis $\omega=\sum_i\mu_i E_i$ with $\mu_i\ge0$,
where $E_i$ is the exterior product of the two orbitals at site $i$.
Fix the singly occupied sites and their orientations, including the
unpaired orbital if the dimension is odd. In this sector identify a
basis vector with a normalized symmetric occupation vector, one boson
at each completely occupied site and zero elsewhere. There are at most
$a$ bosons. Contraction by $\omega$ acts exactly as annihilation in the
unit mode $(\mu_i)_i$. Multiplication by $Q_c$ acts as the $c$-th power
of creation in that mode divided by $\sqrt{c!}$, followed by orthogonal
projection onto allowed configurations. Occupation of a forbidden site,
or occupation exceeding one, persists under further creation.
In mode occupation $j$ the squared norms of the two bosonic operators
are $j$ and $\binom{j+c}c$. The squared norm of the component with
$j=a$ is measured by annihilation $a$ times divided by $\sqrt{a!}$,
which is precisely contraction by $Q_a$. Summing over the sectors proves
both estimates. The same identification at the vacuum gives $\|Q_j\|\le1$.
\end{proof}

\begin{proposition}\label{prop:commonpair}
Suppose $x,z$ maximize the squared wedge norm $F$ in degrees $7,2c+1$
on their ambient space, with $c\ge7$. Write $u=c+3$ and $Y=\binom u3$.
If $F\ge0.99Y$ and some unit two-form $\omega$ satisfies
\[
  \|a(\omega)x\|^2\ge 2.98,\qquad
  \|a(\omega)z\|^2\ge c-0.02,
\]
then $x$ has a filled orbital and $z$ avoids that orbital.
\end{proposition}

\begin{proof}
Write $\delta=0.02$ and use the notation of Lemma~\ref{lem:hardcore}.
By \eqref{hcdown} there are unit orbitals $s',t'$ such that
\[
 \|x-s'\wedge Q_3\|,\ \|z-t'\wedge Q_c\|
 \le \sqrt{2-2\sqrt{1-\delta}}<0.142 .
\]
Indeed normalize the two contractions by $Q_3,Q_c$, respectively.
In particular $\|Q_c\|^2\ge1-\delta$.

\head{Concentration of a single site.}
Set $p_i=\mu_i^2$, $\rho=\max_i p_i$ and $\sigma=\sum_i p_i^2$.
Separate the site of mass $\rho$. On the components of $z$ with this
site empty or full, the squared norm of contraction by $\omega$ is bounded
by the quadratic form on the two component norms with matrix
\[
 A=\begin{pmatrix}
 c(1-\rho)&\sqrt{c\rho(1-\rho)}\\
 \sqrt{c\rho(1-\rho)}&\rho+(c-1)(1-\rho)
 \end{pmatrix}.
\]
Here we have used the annihilation bound on the remaining sites and
Cauchy--Schwarz in the empty output component. The singly occupied
components give at most $c(1-\rho)$ times their squared norm.
Thus $\lambda_{\max}(A)\ge c-\delta$.
The trace and determinant of $cI-A$ are $1+2(c-1)\rho$ and
$c(c-1)\rho^2$. The larger eigenvalue of $cI-A$ exceeds $\delta$, so
$\det((c-\delta)I-A)\le0$. It follows that
\[
 c\rho\le\delta+\sqrt{\delta(c-\delta)/(c-1)}<0.173 .
\]
Also $\|Q_c\|^2$ is the probability of distinct labels in $c$ independent
draws with probabilities $p_i$. Counting outcomes with precisely one
coincident pair and using a union bound for the other draws gives
\[
 \delta\ge \binom c2\sum_i p_i^2(1-\delta-(c-2)\rho),
 \qquad \sigma\le\frac{0.05}{c(c-1)}.
\]

\head{The natural orbital.}
Let $s$ be a top natural orbital of $x$, of occupation $\mu$. The overlap
with $s'\wedge Q_3$ gives $\mu\ge1-\delta$. On $(s')^\perp$ all occupations
are at most $(\sqrt{3\rho}+0.142)^2<0.174$, since the one-body matrix of
$Q_3$ is diagonal in the skew normal basis and each entry is at most $3\rho$.
Thus the second eigenvalue is less than $0.174$. Put $v=a(s)x/\sqrt\mu$.
For a natural orbital basis $s_i$ with positive occupations $m_i$, the
six-forms $v_i=a(s_i)x/\sqrt{m_i}$ are orthonormal. Consequently
\[
 1-\delta\le\|a(Q_3)x\|^2
 =\sum_i m_i|\langle Q_3,v_i\rangle|^2\le r+0.174(1-r),
 \qquad r=|\langle Q_3,v\rangle|^2 .
\]
Hence $r>0.9757$ and, after a phase choice, $\|v-Q_3\|<0.157$.

Suppose $\mu<1$. Apply Lemma~\ref{residualtest} with $e=s$ and
six-form $v$, writing the normalized residual as $\theta$ and
$\Pi z=\sqrt{1-l}\,t$ for the projection $\Pi$ onto forms on $s^\perp$.
We have $1-l\ge\mu$, $a(v)\theta=0$ and
$\|a(Q_3)\theta\|<0.157$, the last by duality with multiplication
by a unit orbital. We next bound both terms of \eqref{twoterms}.

\head{A contraction of the paired power.}
We claim that
\begin{equation}\label{qcut7}
 B=\frac{\|a(\theta)(t'\wedge Q_u)\|}{\sqrt Y}<0.449.
\end{equation}
Project $\omega$ onto $(t')^\perp$. The resulting skew coefficients
$\nu_i\ge0$ satisfy $\sum_i\nu_i^2\le1$, $\max_i\nu_i^2\le\rho$,
$\sum_i\nu_i^4\le\sigma$ by singular value monotonicity under compression.
Write $\theta=\theta_A+t'\wedge\theta_B$ on that complement.
Their contraction outputs are orthogonal. For either input degree
$d=7,6$, fix a set $S$ of $h$ singletons with their orientations and
put $k=(d-h)/2$, $l'=u-h-k$. The output contains the opposite
orientations of precisely those singletons. In the complete pair
coordinates $I,J$ of sizes $k,l'$ outside $S$, the scaled cut
has entries of absolute value
\[
  \sqrt{3!c!}\,\nu_S\nu_I\nu_J\,{\bf1}_{I\cap J=\varnothing},
  \qquad \nu_I=\prod_{i\in I}\nu_i .
\]
Any unpaired orbital gives a zero block. Discarding disjointness bounds
the squared norm by $3!c!\rho^h/(k!l'!)$. When $h$ increases by two this
bound is multiplied by $kl'\rho^2<1$. Thus the squared norm bound for
degree seven is $c\rho<0.173$, and in degree six for $h\ge2$ it is
$3c\rho^2<0.019$.

For degree six and $h=0$ the signs are positive. Dropping disjointness
gives a rank-one operator whose value on the input has norm at most
$|\langle t'\wedge Q_3,\theta\rangle|<0.157$. The error is bounded
entrywise in absolute value by $U^{(3)}(U^{(c)})^t$ or its transpose,
where
\[
 U^{(k)}_{I,i}=\sqrt{k!}\,\nu_I{\bf1}_{i\in I}.
\]
The Gram entries are bounded by $k\nu_i^2$ on the diagonal and
$k(k-1)\nu_i^2\nu_j^2$ off the diagonal. Therefore the squared error
norm is at most $3c(\rho+2\sigma)(\rho+(c-1)\sigma)<0.019$.
Combining the blocks, with $b=\|\theta_B\|$, yields
\[
 B^2\le0.173(1-b^2)+(\sqrt{0.019}\,b+0.157)^2
 \le 0.173+\frac{0.173(0.157)^2}{0.173-0.019}<(0.449)^2 .
\]

\head{Excluding the residual.}
Put $T=t'\wedge Q_c$. Replacing $\Pi z$ by $\Pi T$ costs less than
$0.142$ in each of the quantities
\[
 \frac{\|\theta\wedge\Pi z\|}{\sqrt F},\qquad
 \frac{\|a(\theta)(v\wedge\Pi z)\|}{F}.
\]
Indeed the multiplication operator for $\theta$ on degree $2c+1$
has norm at most $\sqrt F$. On $s^\perp$ the same bound holds for
multiplication by $v$ on degree $2c+1$ and by $\theta$ on degree $2c$,
by appending $s$ to the six-form and the $2c$-form, respectively.
The projection commutes with multiplication by $v,\theta$ and contraction
by $\theta$. By \eqref{hcup} and $3/u\le0.3$, the first quantity is at most
\[
 0.142+\sqrt{(0.3+0.7(0.157)^2)/0.99}.
\]
For the second, write $v=\alpha Q_3+D$ with $D\perp Q_3$,
$|\alpha|\le1/\sqrt r<1/0.987$ and $\|D\|\le\sqrt{1-r}<0.157$.
Use \eqref{hcup} on $D$ before projecting, and use
$Q_3\wedge Q_c=\sqrt Y Q_u$ and \eqref{qcut7} on the other term.
This gives the upper bound
\[
 0.142+0.157\sqrt{0.3/0.99}+\frac{0.449}{0.987\cdot0.99}.
\]
The sum of the squares of these two bounds is less than $0.975$.
By \eqref{twoterms} it is at least $1-l\ge0.98$, a contradiction.
The number projection identity now gives $a(s)z=0$.
\end{proof}

\begin{corollary}\label{cor:onepair}
For $u=c+3\ge50$ the same conclusion holds if
\[
 F\ge (1-0.003/u)Y,\qquad
 \|a(\omega)x\|^2\ge3-0.27/u .
\]
No estimate on $z$ is assumed.
\end{corollary}

\begin{proof}
The maximizing equation for $x$ and \eqref{hcup} give
\[
 (1-0.27/u)F\le\|s'\wedge Q_3\wedge z\|^2
 \le\|Q_3\wedge z\|^2
 \le Y\left(\frac c u+\frac3u\|a(Q_c)z\|^2\right).
\]
Here $s'$ is again the normalized contraction of $x$ by $Q_3$.
Thus $\|a(Q_c)z\|^2\ge0.909$. The larger tolerance on $z$ requires
retaining the loss from collisions. With $w=c\rho$ and $0\le y\le\min(1,w)$,
\[
 1-\|Q_c\|^2\ge\Pr\{\mathrm{Bin}(c,y/c)\ge2\}
 =\int_0^y t(1-1/c)(1-t/c)^{c-2}\,dt
 \ge L(y),
\]
where
\[
 L(y)=\frac{46}{47}\left(\frac{y^2}2-\frac{y^3}3
                 +\frac{y^4}8-\frac{y^5}{30}\right).
\]
We used $(1-t/c)^{c-2}\ge e^{-t}$ on $[0,1]$, followed by the cubic
Taylor lower bound. Since $L(0.52)>0.091$, we get $w<0.52$.
The one-collision estimate gives $\sigma\le0.468/[c(c-1)]$.
For the normalized contraction $t'$ of $z$ by $Q_c$ the error now satisfies
\[
 \|z-t'\wedge Q_c\|^2\le 2-2\sqrt{0.909}-L(w)<0.094-L(w).
\]

In the natural orbital argument the error bound on $x$ is
$\sqrt{2-2\sqrt{1-0.0054}}<0.074$, so $\mu\ge0.9946$ and the
second occupation is less than $0.067$.
This gives $r>0.9942$, $\|v-Q_3\|<0.077$ and $|\alpha|<1/0.997$.
In the proof of \eqref{qcut7} both degree-six squared error bounds are
less than $0.035$. Therefore for $W\ge\max(w,0.1)$
\[
 B^2\le W(1-b^2)+(\sqrt{0.035}b+0.077)^2
 \le W+\frac{(0.077)^2W}{W-0.035}.
\]
For completeness, take $a=0.04j$, $W=\max(0.1,a+0.04)$ when
$a\le w\le a+0.04$. The sum of the two squared upper bounds in the
residual argument is less than
\[
 \left(D+0.257\right)^2+
 \left(D+0.019+1.005\sqrt{W+\frac{(0.077)^2W}{W-0.035}}\right)^2,
 \qquad D=\sqrt{0.094-L(a)} .
\]
Here we used $3/u\le0.06$ and $F/Y\ge0.999$. For $j=0,\ldots,12$
the ceilings of this last expression times $1000$ are
\[
 751,\ 748,\ 776,\ 833,\ 881,\ 919,\ 948,\ 967,\ 976,\ 974,\ 959,\ 927,\ 867 .
\]
All are below $994$, which again contradicts \eqref{twoterms} if $\mu<1$.
\end{proof}

\subsection{Three positive matrix expansions at a fixed particle number}

\begin{proof}[Proof of Lemma~\ref{lem:bidmom}]
We use the three channels $-1,0,2$ of Section~\ref{harmonic20}.
Channel $-1$ has no complement. The other two complement the color of
the indicated index, followed by \eqref{colorcross}. In each case the
vector $Jf$ of 540 coefficients, grouped under transposition as in
\eqref{eq:columns7}, must have the form
\begin{equation}\label{eq:bidmaps}
                      Jf=A H
\end{equation}
where $H$ consists of the lower triangles of positive semidefinite
matrices. In particular, any principal submatrix and any congruence
of it gives a positive semidefinite matrix test.

\head{Expansion and inversion.}
We describe the calculation in \texttt{reverse\_channels.py}.
Write $r=M-7-q$, $d=q-15=2(u-10)$, $e=r-14$. Use the reference
lists and the letters $s,v,h,k,a,b$ of Section~\ref{sec:uniform7}
with $r_0=14$. In channel $-1$ the margins $(7,7,15)$ change by
adding $d$ to the last entry, and we add $d$ to $s,a_2$.
In channel two start with the same reference lists and add $r-8$
in place of $d$, since the last degree becomes $7+r$. In channel zero
the margins $(29,7,15)$ change by adding $e+d$ to the first entry
and $d$ to the last, and we add $e$ to $s,a_0$ and $d$ to $v,b_1$.
All three lists are complete for $r\ge14$, by substitution in the
limits on $v,h$ and in the formulas for $a,b,k$.

Compute the scaled projected matrix coefficients exactly as in
Section~\ref{sec:uniform7}, with the fixed factorials cleared by
$(32!)^2(k!)^2$. Thus the term with $\ell$ contractions has the factor
$(S+V+1-\ell)_{\underline{k-\ell}}$, with $S,V$ the shifted values
of $s,v$. For each moving diagonal take the falling product whose
length is the largest reference exponent minus the reference table
diagonal and whose initial factor is the shifted largest exponent.
Use the whole expansion in channel $-1$. In channels zero and two take
respectively the leading coefficients at orders
\[
         k+22-v-2h \ \text{in }e,\qquad
         2\min(7-h,14-2h-v)\ \text{in }r-8 .
\]
These orders are constant on each sector. The program checks the
bounds term by term, by adding the length of the corresponding falling
product to $k-\ell$. It also checks that the degree in $d$ is at most
fourteen in channel $-1$ and in the leading coefficient for channel
zero. Within a sector divide by the common greatest divisor of the
remaining integer coefficients in falling products, then double
off-diagonal columns. The matrices $A$ all have size 540 by 540.

In channel $-1$ the columns are independent for every integer $u\ge10$.
The projected monomials are independent in each sector, since the
original monomials have no factor $X_2Y_2$ and so are independent modulo
$\sum_i X_iY_i$ by taking $X_2Y_2$ as its leading monomial.
Distinct sectors have different highest weights. Independence of
the matrix coefficients now follows by Schur orthogonality on
$\mathrm U(3)$. Taking the symmetrized coefficients and setting the
diagonal to one preserves this independence, since the margins
determine the omitted diagonal and the polynomials are symmetric
under transposition.

In channel two $A$ is a constant invertible matrix, checked by exact
elimination. For channel zero multiply the rows of $A^{-1}$ at
$u=10,\ldots,38$ by the respective factors $(30!)^2 P(u)$ from
\texttt{order} in \texttt{reverse-map.json.gz}, one $P$ per sector.
Each $P$ has degree at most fourteen and has nonnegative coefficients
with positive constant term in $u-10$. The fifteenth differences of
the resulting matrices vanish. Hence the polynomial interpolant of
degree at most fourteen times $A$ is the diagonal matrix of these
factors, by agreement at 29 nodes and the degree bound 28.
This proves invertibility. As in \eqref{eq:columns7}, the rescaled
weights converge along the subsequence and yield \eqref{eq:bidmaps}.

For each channel the field \texttt{maps} gives a positive denominator
$Q$ and degree bound $j\le20$ for each sector of $A^{-1}J$. Interpolate
the proposed numerators at consecutive integers starting at ten,
using one plus the largest degree bound, and check the separate
bounds. The program verifies the resulting rational identity by
multiplying on the left by $A$, clearing the denominators by a common
multiple $D$ and testing against $DJ$. With $d_A=14,14,0$ in channels
$-1,0,2$ respectively the degree bound used is
\[
        \max\left\{\deg D,\ d_A+\max_{\rm sectors}(j+\deg(D/Q))\right\}.
\]
We check one more point than this bound. Positivity of each $Q$ is
checked in powers of $u-10$ as for $P$.

\head{Two systems of linear tests.}
The first system has 144 variables. Use the sixteen tests
\eqref{eq:scalar7} with $z$ in place of $y$, and include
\[
   \binom{u-\lfloor j/2\rfloor}{3}h_{2,j}-Y m_j\quad(1\le j\le6),
   \qquad g_{2,j}\quad(0\le j\le6)
\]
by \eqref{eq:downbid} and \eqref{eq:bidlimit}. To these add one
of the following rows, representing the negation of the desired
strict inequality,
\[
 \begin{array}{ll}
 149g_{2,2}-50Z\quad\text{or}\quad
       125c\,g_{1,2}-125Z-22g_{1,0}&(10\le u\le49),\\
 (300u-27)g_{2,2}-100uZ &(u\ge50).
 \end{array}
\]
In each case a zero combination with strictly positive weights forces
$g_{2,0}=0$, contrary to normalization.

For the second system suppose $x=s\wedge v$ with $s$ a filled
orbital. The number projection identity forces $z$ to avoid $s$.
The polynomial then factors as
\[
                P=(D_{00}D_{11}-D_{01}D_{10})P'
\]
where $D$ here is the color matrix and $P'$ is the polynomial for
$(v,v,z)$. The first two degrees in $P'$ are six, so the row and
column exchanges now have positive sign. With reference margins
$(6,6,15)$ there are 110 orbits under these exchanges and transposition.
Write $f'$ for the limiting vector of these coefficients, passing to
a further subsequence if necessary. The factorization gives a fixed
linear map $f=Ef'$.

In these 110 variables take the same sixteen tests and six lower
comparisons, together with $g_{2,1},g_{2,3},g_{2,5}$. Use both parts
of \eqref{eq:sharpbid} in the form
\[
 \binom{u-3}{3}h_{1,0}-Yg_{2,6},\qquad
 \binom{u+3}{3}\sum_{j=0}^7(-1)^jh_{2,j}-Y n_6 .
\]
The two systems use 173 and 112 matrix tests, respectively. Each uses
a principal submatrix of one of the numerator matrices above, with the
indices in \texttt{maps}. In the second system substitute $f=Ef'$
and apply the polynomial congruence given by the record, whose
coefficient matrices are listed in increasing powers of $u$.
Divide each resulting matrix test by the recorded positive integer.
For scalar tests remove identically zero rows and clear denominators
with positive primitive scaling. The file \texttt{reverse\_tests.py}
implements these operations.

The second system kills the vector $f'_*(u)$ of coefficients of
\begin{equation}\label{eq:bidkernel}
        D_{22}\sum_{\substack{m\text{ with both margins}\\(3,3,c)}}
        \frac{36c!}{\prod_{i,j}m_{ij}!}\prod_{i,j}D_{ij}^{2m_{ij}} .
\end{equation}
This is the paired limit. Indeed the two six-forms and the last
form have respectively $3,3,c$ pairs in the same uniform pair basis,
with a separate singleton in the last form. The total squared mass
on determinants with a repeated site between forms is $O(M^{-1})$
at fixed $c$. For distinct sites the two members of a pair travel
together between the marked colors, and assigning them to transfers
of counts $m_{ij}$ gives the displayed multinomial coefficient.
Each coordinate has degree at most six in $u$, since $c-m_{22}\le6$.
The verifier checks annihilation as a polynomial identity by evaluation,
adding six to the degree bound on the matrix of tests. We show below
that the tests have rank 109 and admit a zero combination with strictly
positive weights. They must therefore all vanish at $f'$, which is
$f'_*(u)$ by the normalization $g_{1,0}=1$.

\head{Verification on integers and on an interval.}
Write a matrix test in lower triangular order by rows and double
the off-diagonal entries. Its weights are stored as the undoubled
lower triangle of a symmetric matrix. A strictly positive weight means
a positive number on a scalar test and a positive definite matrix on
a matrix test. The pairing is the trace pairing. All weight data
are in \texttt{reverse-dual.json.gz}.

For $10\le u\le49$ there are 120 certificates, two for the first system
and one for the second at each integer. In each certificate the row
and column sets \texttt{p}, \texttt{J} of a square minor of order
144 or 109 specify which weights to solve for and which equations
to use. The weights on the other rows are \texttt{z}. The verifier
solves the square system by rational elimination, checks the whole
identity and checks strict positivity by symmetric elimination. This
also certifies the rank needed for the second system.

For $u\ge50$ write $t=u^{-1/4}\in(0,19/50]$. We describe the polynomial
matrix $G(t)$ that is tested. The field \texttt{models} gives one
record per system. A coordinate corresponding to the reference
table $A$ is scaled by $t^{-2(15-A_{22})}$. Each entry of
\texttt{cols} replaces selected columns simultaneously by the
indicated linear combinations times $t^{-k}$ with $k$ supplied in
that entry. For scalar tests divide by the smallest power of $t$
present in each row. For matrix tests apply the diagonal congruence
with powers of $t$ in \texttt{rows}, followed by the listed constant
congruences $B\mapsto H^tBH$ and further diagonal congruences.
Perform these operations before doubling off-diagonal entries.
Retain the columns in \texttt{sel}. Finally scale the rows and columns
by powers of two in \texttt{scales}, checking that each off-diagonal
row exponent is the mean of the corresponding diagonal exponents.
These operations preserve the required positivity. The program checks
that all powers of $t$ in the result are nonnegative.
The two matrices have sizes $838$ by $144$ and $435$ by $109$.
Once they have full column rank, dropping one column in the second
system does not change its column space, since \eqref{eq:bidkernel}
already bounds its rank by 109.

In each case the program \texttt{verify\_arc.py} checks
\begin{equation}\label{eq:bidgram}
                   G(t)^tG(t)\ge \tfrac1{3600}\id
                 \qquad (0\le t\le19/50).
\end{equation}
Subtract the right side and take all Bernstein coefficients on this
interval at twice the degree of $G$. There are 113 and 121 matrix
coefficients respectively. Each is positive definite. The program
proposes a dyadic matrix $L$ with denominator $2^{40}$ for each
coefficient $B$, then verifies with integers that $B-LL^t$ has
positive diagonal and is strictly diagonally dominant.
To form the Gram matrix efficiently, coefficients of each parity
are packed into integers. If the integer entries of $2^{64}G$ have
coefficients of modulus less than $2^b$, the sum of products in a
Gram coefficient has modulus below $(d+1)n2^{2b}$ for $n$ rows and
degree $d$. The program uses a radix larger than twice this bound
and unpacks with signed digits.

For the first and second systems respectively, subdivide $[0,19/50]$
into 38 and 15 intervals, whose endpoints are recorded in units of
$10^{-4}$. On each interval rescale affinely to $[-1,1]$ and let $H$
be the polynomial vector given by the indicated Chebyshev coefficients.
For the recorded positive integer $\delta$ the verifier proves the
following two strict estimates.
\begin{enumerate}
\item All scalar weights of $H$ exceed $\delta$, and all matrix weights
exceed $\delta\id$. The program checks the Bernstein coefficients on
each half of the interval. For a polynomial $P$ of degree at most $d$
on $[a,b]$, the coefficient of $v^i$ in
$(1+v)^d P((a+bv)/(1+v))$ is the $i$th Bernstein coefficient times
$\binom di$. The calculation uses the Chebyshev recurrence.
\item $\|G^tH\|_2<\delta/100$. The program forms the product exactly
and bounds the norm by the sum of the Euclidean lengths of its
Chebyshev coefficient vectors, using $|T_i|\le1$.
It clears denominators and rounds square roots up by integer
arithmetic. In the initial matrix multiplication with integer
coefficient bounds $2^a,2^b$ and $n$ summands the signed radix
is greater than $2n2^{a+b}$.
\end{enumerate}
By \eqref{eq:bidgram} projecting $H$ orthogonally onto $\ker G^t$
changes it in Euclidean norm by at most $60\delta/100$. The operator
norm change on each matrix block is at most $\sqrt2$ times that
amount, strictly less than $\delta$. The projected weights therefore
give the required exact identity with strict positivity.
This completes both tests.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reverse7}]
Take a maximizing argument $q$ as above. On every convergent
subsequence of the moments, Lemma~\ref{lem:bidmom} and
Proposition~\ref{prop:commonpair} or Corollary~\ref{cor:onepair}
give a filled orbital for all sufficiently large indices, since
$F_M\to RY\ge Y$. The last assertion of Lemma~\ref{lem:bidmom}
now identifies the limit. In particular
\[
       F=Y,\quad
       g_{1,2}\to9,\quad g_{2,2}\to3c,\quad Z\to9c .
\]
Indeed $F_M=h_{1,0}$ and the paired values of the other moments follow
from \eqref{eq:bidkernel} and the common singleton factor.
This proves $R=1$. Hence we may use the same argument for every fixed
odd $q\ge15$.

The estimates by $Z/g_{2,2}$ and $c\,g_{1,2}-Z$ show that
$\lambda_x\to3$ and $\lambda_z\to c$ for the same unit two-form
$\omega$. By Lemma~\ref{lem:hardcore}, for unit orbitals $s',t'$,
\[
            \|x-s'\wedge Q_3\|+\|z-t'\wedge Q_c\|\longrightarrow0 .
\]
In particular $\|Q_c\|\to1$. The distinct-label probability implies
$\sum_i\mu_i^4\to0$, so $\nu(\omega)\to0$. The filled orbital $s$ of
$x$ agrees with $s'$ up to phase and $o(1)$, since the occupations on
$(s')^\perp$ tend uniformly to zero as in the natural orbital estimate.
Since $z$ avoids $s$ and $\|a(s)Q_c\|\to0$, also
$\langle s,t'\rangle\to0$. Orthogonalize the singletons and project
$\omega$ onto their common orthogonal complement, then normalize.
This changes $\omega$ by $o(1)$ in norm, since contraction by a unit
orbital has norm at most $\nu(\omega)$ on this two-form. For fixed
degrees the normalized powers change by $o(1)$ as well.
Theorem~\ref{thm:spread} now gives exactly the paired inputs for all
sufficiently large indices. A sequence of exceptions would have such
a subsequence, a contradiction.

Only finitely many values $22\le N<2n_0$ remain outside
Theorem~\ref{thm:uniform7}. Taking the largest of their dimension
thresholds and using the established values through twenty particles
proves the assertion. The support argument of Corollary~\ref{mixed}
applies to mixed states.
\end{proof}

\section{A finite-support obstruction at arbitrary fixed degrees}\label{sec:profile}

In this section the input degrees $p=2a+\epsilon$ and $q=2b+\eta$
are fixed, $a,b\ge1$, $\epsilon,\eta\in\{0,1\}$. The ambient dimension
$M=p+q+r$ tends to infinity, with either parity allowed. Put
\[
 B(p,q)=\binom{\lfloor p/2\rfloor+\lfloor q/2\rfloor}{\lfloor p/2\rfloor},
 \qquad Y_M=Y(a,b,\lfloor r/2\rfloor).
\]
Although $Y_M$ tends to $B(p,q)$, every finite $Y_M$ is strictly smaller.
The distinction matters for passing from a bound at infinity to an exact
result in finite dimension.

\begin{theorem}\label{thm:profile}
Fix $p,q$ as above. For every $2\le j\le p$, $2\le l\le q$, consider
the following two statements, each required throughout this rectangle.
\begin{enumerate}
\item On every finite-dimensional space, all unit $j$- and $l$-forms
$u,v$ satisfy $\|u\wedge v\|^2<B(j,l)$.
\item For all sufficiently large dimensions the maximum in these
degrees is attained only by the paired inputs and has value
\[
 Y(\lfloor j/2\rfloor,\lfloor l/2\rfloor,\lfloor(M-j-l)/2\rfloor).
\]
\end{enumerate}
These statements are equivalent. Moreover, at a first failure of the
first statement, in increasing order of $j+l$, the supremum over
all dimensions is attained in finite dimension by two forms with the
same one-particle support.
\end{theorem}

Here and below a one-particle support is the closed range space of the
one-body density, equivalently the smallest closed orbital space on
which the form is supported. The next result requires no unproved
hypothesis at smaller degrees. Write $s_i$ for singular values in
decreasing order, continued by zeros.
\begin{theorem}\label{thm:overlap}
There are constants $\delta(p,q)>0$ and $M_0(p,q)$ such that for
$M\ge M_0(p,q)$ any unit input pair satisfying
\[
       \|x\wedge y\|^2\ge Y_M,\qquad
       s_{32}\!\left((\gamma_x^{(1)})^{1/2}
                     (\gamma_y^{(1)})^{1/2}\right)<\delta(p,q)
\]
is exactly a paired example. More generally one may replace $32$ by
$h+1$ if the strict bounds of part 1 of Theorem~\ref{thm:profile}
are known on a space of dimension $h$.
\end{theorem}
For instance it suffices along any sequence that the thirty-second
one-particle occupation of one factor tend to zero. No condition on
the other factor is then needed.

\subsection{Limits of exterior products}

A sequence of unit two-forms $\omega$ with $\nu(\omega)\to0$ illustrates
a feature of the limit. Its powers satisfy $\|\omega^j\|^2\to j!$ at
every fixed $j$, although the powers of any single determinant of
positive degree vanish after the first. To keep track of all such
sequences we use the following decomposition. The corresponding
symmetric-tensor construction occurs for Wiener chaos in
Assaad~\cite[Theorems 2.7, 2.8, 2.10 and Lemma 3.3]{Assaad}.
We give the exterior version with its signs and normalizations.

Let $\mathcal A_j$ be the Hilbert ultraproduct of the spaces
$\bigwedge^j H_n$ for a nonprincipal ultrafilter on the positive
integers. Concretely, take bounded sequences of forms, identifying
two sequences if the ultralimit of the norm of their difference is
zero. Inner products are ultralimits. This gives complete Hilbert
spaces. Indeed for a Cauchy subsequence with successive distances
less than $2^{-k}$, choose representatives and nested sets in the
ultrafilter on which the first $k$ successive distances are bounded
by $2^{1-i}$ at step $i$. Intersect also with $\{n\ge k\}$.
Taking the last available representative at each $n$ gives a bounded
sequence representing the limit, with arbitrary bounded choices
outside the first set. The determinant bound makes exterior
multiplication continuous at each pair of degrees, and defines a
product on the graded sum. Put
\[
 \mathcal P_j=\mathcal A_j\ominus
 \overline{\operatorname{span}}\{uv:u\in\mathcal A_i,\
              v\in\mathcal A_{j-i},\ 1\le i<j\}.
\]
Call $\mathcal P_j$ the primitive subspace in degree $j$. In particular
$H=\mathcal P_1=\mathcal A_1$.

\begin{lemma}\label{lem:exteriorfock}
Choose orthonormal bases of all $\mathcal P_j$ and order their union.
The ordered products of the basis elements, with multiplicity at most
one for each odd-degree element, form an orthogonal basis in each total
degree. The squared norm of a product is the product of the factorials
of its multiplicities.
\end{lemma}
\begin{proof}
For a representative of a primitive element of degree $j$ every proper
cut into $i$ and $j-i$ has operator norm tending to zero along the
ultrafilter. Otherwise singular vectors realizing its norm give two
bounded sequences whose product has nonzero inner product with the
primitive element.

Expand the inner product of two products by grouping the orbital
indices according to their source and destination factors.
Each term is a contraction with a fixed table of nonnegative transfer
counts. At a vertex of degree $j$ split the form into the corresponding
ordered exterior blocks. This split has norm at most $\sqrt{j!}$ times
the norm of the form, by counting ordered partitions of a determinant.
If a vertex splits into two or more nonempty groups, contract it first
with one neighbor across all their common indices. The Hilbert--Schmidt
norm after this contraction is bounded by the operator norm of the
proper cut at the split vertex times the Hilbert--Schmidt norm of the
other tensor, up to fixed factors for subdividing the remaining slots.
It therefore tends to zero. Each subsequent contraction over all
indices shared by two tensors costs at most the product of their
Hilbert--Schmidt norms. Thus the entire term disappears. There are
only finitely many tables at fixed degrees.

The remaining terms pair whole factors of equal degree, with the
exterior sign of the resulting block permutation. In an ordered
basis product only permutations of repeated even-degree factors can
contribute, each with positive sign. This proves the inner product
formula. The spanning assertion follows by induction from the definition
of $\mathcal P_j$ and continuity of multiplication.
\end{proof}

In this description ordinary forms on $H$ are exactly the closed span
of products of degree-one elements. A unit element of $\mathcal P_2$
is represented by unit two-forms with $\nu(\omega)\to0$ along the
ultrafilter, by the cut criterion in the proof. In particular, the
degree-one and degree-two parts commute in the sense needed to form
the products $s\omega^a/\sqrt{a!}$ of Section~\ref{sec:spread}.

\subsection{The degree count and its equality case}

Choose an ordered orthonormal basis of the primitive spaces of degrees
at least two. Write $\lambda$ for a finite multiplicity vector on
this basis, with entries at most one on the odd basis elements.
Let $w(\lambda)$ be the sum of the degrees with multiplicities,
$|\lambda|$ the number of factors, and $E_\lambda$ the ordered product
normalized to have norm one. By Lemma~\ref{lem:exteriorfock} write
\[
           X=\sum_\mu x_\mu E_\mu,\qquad
           Y'=\sum_\nu y_\nu E_\nu,
\]
where $x_\mu,y_\nu$ are ordinary forms on $H$ of degrees
$p-w(\mu),q-w(\nu)$. The notation $Y'$ denotes a vector here.
For unit inputs the squared norms of each family sum to one.
Only countably many terms occur.

\begin{lemma}\label{lem:degreecount}
Suppose that for every nonzero $x_\mu,y_\nu$, of respective ordinary
degrees $j,l$, we have
\begin{equation}\label{eq:strictordinary}
        \|x_\mu\wedge y_\nu\|^2
               \le B(j,l)\|x_\mu\|^2\|y_\nu\|^2
\end{equation}
with strict inequality when $j,l\ge2$.
Then $\|XY'\|^2\le B(p,q)$.
At equality there is a unit $\omega\in\mathcal P_2$ such that
\[
       X=s\,\omega^a/\sqrt{a!},\qquad
       Y'=t\,\omega^b/\sqrt{b!},
\]
up to phases, with orthogonal unit singletons in the odd positions
and the scalar one in the even positions.
\end{lemma}

\begin{proof}
A repeated odd basis element kills a product. Otherwise, at fixed
$\lambda=\mu+\nu$ the coefficient of $E_\lambda$ in $XY'$ is the
sum, up to signs, of
$\sqrt{\binom{\lambda}{\mu}}\,x_\mu\wedge y_\nu$,
where the binomial denotes the product of the coordinate binomials.
Put $n=|\lambda|$. For a contributing pair set
$A=a-|\mu|$, $B'=b-|\nu|$. Each primitive has degree at least two,
so $\lfloor j/2\rfloor\le A$ and $\lfloor l/2\rfloor\le B'$.
The triangle inequality and Cauchy--Schwarz bound the squared norm
of this coefficient by
\begin{equation}\label{eq:profileCS}
 \left(\sum_{\mu+\nu=\lambda}
       \binom{\lambda}{\mu}\binom{a+b-n}{a-|\mu|}\right)
 \left(\sum_{\mu+\nu=\lambda}\|x_\mu\|^2\|y_\nu\|^2\right).
\end{equation}
The first sum includes every submultiset, with impossible binomials
set to zero. By Vandermonde it is $\binom{a+b}a$. Summing the second
factors costs at most one.

Suppose equality holds. Every pair of nonzero coefficients must give
a valid product, without a repeated odd primitive. At each resulting
$\lambda$, all submultisets with positive binomial weight in the first
sum of \eqref{eq:profileCS} must contribute with nonzero coefficients.
Otherwise Cauchy--Schwarz is strict. If $n\le a+b-2$, we can choose
one such submultiset with both $A,B'\ge1$. If either ordinary
half-degree is less than its upper bound then the binomial bound is
strict. If both equal their upper bounds use the strict part of
\eqref{eq:strictordinary}. Thus $n\ge a+b-1$.
For $n=a+b-1$, submultisets of both sizes $a-1$ and $a$ have positive
weight. This gives nonzero coefficients in the two families at
sizes $a-1$ and $b-1$, respectively. Their product was just excluded.
Hence $n=a+b$ for every pair. All nonzero coefficients in the two
families have sizes $a$ and $b$.

At this size all submultisets of size $a$ must occur. A primitive of
degree greater than two could thus occur in either family, forcing
both input degrees odd and the primitive of degree three. But the two
nonzero coefficients just obtained, one in each family containing
this same primitive, have zero product. Consequently every primitive
present has degree two.

Only scalars and singleton coefficients remain. If both inputs are
odd then all the singleton coefficients of the first are orthogonal
to all those of the second, by equality in \eqref{eq:strictordinary}.
Multiplication of the singleton factors is therefore isometric on the
tensor product of their two spans. On the degree-two primitives the
product divided by $\sqrt{\binom{a+b}a}$ is orthogonal symmetrization
of the $a+b$ slots, by the multiplicity formula of
Lemma~\ref{lem:exteriorfock}. Thus $X\otimes Y'$ is invariant under
swapping one of the first $a$ slots with one of the last $b$.
The expectation of that swap is $\Tr(\rho_X\rho_{Y'})$ for the two
trace-one single-slot densities, as is seen by expanding the two
slots in an orthonormal basis. This trace equals one only for identical
rank-one projections. By symmetry all slots lie on the same unit
line, proving the claim.
\end{proof}

\subsection{One-particle overlap}

\begin{proof}[Proof of Theorem~\ref{thm:overlap}]
Suppose a sequence of exceptions exists with $M\to\infty$ and
$s_{h+1}\to0$. In the ultraproduct denote the two inputs by $X,Y'$.
Their squared product norm is at least $B(p,q)$. For every $e\in H$
contraction by $e$ is the usual derivation on the degree-one factors
and kills all higher primitive elements, by the proper cut estimate.
Thus the one-body densities of the limiting inputs on $H$ are
\[
        G_X=\sum_\mu\gamma_{x_\mu}^{(1)},\qquad
        G_{Y'}=\sum_\nu\gamma_{y_\nu}^{(1)} .
\]
Scalar coefficients contribute zero here.
Each density is the ultraproduct operator of the corresponding one-body
densities, by testing on pairs of unit orbital sequences. The
operators are positive contractions, so the same holds for their
square roots by uniform polynomial approximation. It follows that
$G_X^{1/2}G_{Y'}^{1/2}$ has rank at most $h$, by truncating the
finite singular value decompositions at $h$.

Let $S_X,S_{Y'}$ be the closed range spaces of these densities.
Put $A=S_X\cap S_{Y'}^\perp$, $E=S_X\ominus A$, $C=S_X^\perp$.
Then $\dim E\le h$. Indeed the adjoint product has rank at most $h$,
so $G_{Y'}^{1/2}$ maps $S_X$ into a space of dimension at most $h$,
with kernel there equal to $A$.
Each $x_\mu$ is supported in $A\oplus E$ and each $y_\nu$ in
$E\oplus C$. Expand them in determinants of $A,C$, respectively,
leaving forms on $E$ as coefficients. Products at distinct pairs
of those determinants are orthogonal. The hypothesis in dimension
$h$ therefore gives \eqref{eq:strictordinary}, since the degrees
on $E$ can only decrease. For $j,l\ge2$ the bound is strict even
if one degree on $E$ is zero or one, since then the local bound is
one and $B(j,l)>1$.

Lemma~\ref{lem:degreecount} gives the common two-form and singletons.
Choose representatives, orthogonalize the singletons and project
the two-form onto their common orthogonal complement, then normalize.
The changes tend to zero along the ultrafilter, since the singleton
inner product and the largest skew coefficient tend to zero.
Taking indices on which all these errors and the approximation
errors of the two inputs tend to zero gives an ordinary subsequence
to which Theorem~\ref{thm:spread} applies. This contradicts the
choice of exceptions.

For $h=31$ suppose $j,l\ge2$ with $j+l\le31$, and sort $j,l,31-j-l$
as $d_1\le d_2\le d_3$. Then $d_1+d_2\le20$.
If $d_1\le1$ use the bound one. Otherwise use the volume formulation
with inputs $d_1,d_2$. When the sum is odd, append a new singleton
to the input of even degree. The new sum is even and at most twenty,
and the two half-degrees have not changed. Embed in a sufficiently
large even dimension and apply Section~\ref{all20}. Its finite paired
value is strictly below $B(d_1,d_2)\le B(j,l)$.
For $j+l>31$ the product vanishes. This proves the stated instance.
\end{proof}

\subsection{Compact inputs and finite-dimensional attainment}

We call an input ordinary if it belongs to the exterior algebra on
a Hilbert space, allowing infinite dimension. The next argument
controls ordinary maximizers by a spectral gap outside finite
orbital spaces.

\begin{lemma}\label{lem:fixedmultiplier}
Let $u$ be a fixed ordinary unit form of degree $j$ on an
infinite-dimensional Hilbert space. The squared norm of $L_u$
on degree $l$ is attained on some degree $0\le i\le l$.
\end{lemma}
\begin{proof}
The assertion is immediate for $l=0$. Let $T=L_u^*L_u$ on degree $l$.
Its norm dominates the norm of the same operator on each smaller
degree, by approximating $u$ and a test form on a finite orbital space
and appending orthogonal orbitals to the test form. If equality holds
at a smaller degree, use induction. Otherwise approximate $u$ in norm
by a form $u_0$ on a finite orbital space $V$. The corresponding
operators converge in norm by the determinant bound. On the orthogonal
complement of $\bigwedge^l V$, $L_{u_0}^*L_{u_0}$ acts in sectors
with at least one orbital outside $V$ and hence has norm bounded by
the maximum on the smaller degrees. With a sufficiently good
approximation, the compression of $T$ to that complement has norm
strictly below $\|T\|$. Its spectral subspace above the compression
bound is finite-dimensional, by the dimension of $\bigwedge^l V$.
Thus $\|T\|$ is attained.
\end{proof}

For clarity about the smallest degrees we record that a fixed ordinary
unit two-form $u$ has squared multiplication norm strictly below
$B(2,l)$ for every $l\ge2$. For $b'=\lfloor l/2\rfloor\ge2$ this
follows from \eqref{hcup} with $c=1$ and
$\|u^{b'}/\sqrt{b'!}\|<1$ by the distinct-label probability.
For $b'=1$ use Lemma~\ref{lem:fixedmultiplier}. Equality at degree
two or three in \eqref{hcup} would require $\|a(u)v\|=1$.
This forces $v$ to be $u$ or a unit singleton times $u$, up to
phase, by Cauchy--Schwarz. But $\|u^2\|^2<2$.
The normal form and \eqref{hcup} extend to ordinary forms by
finite-dimensional approximation.

\begin{lemma}\label{lem:finitemax}
Suppose $p,q\ge3$ and for every $2\le j\le p$, $2\le l\le q$
with $j+l<p+q$ the strict inequality in part 1 of
Theorem~\ref{thm:profile} holds for all ordinary inputs.
If the supremum $F$ over all dimensions at $p,q$ is at least
$B(p,q)$ and is attained by ordinary unit inputs $x,y$, then their
one-particle supports agree and are finite-dimensional.
\end{lemma}

\begin{proof}
Work on an infinite-dimensional orbital space. All ordinary
products have squared norm at most $F$ by approximation.
Set $U=x\wedge y/\sqrt F$ and use the operator
\[
          K=L_xL_x^*+L_yL_y^*
               \quad\text{on degree }p+q-1 .
\]
The maximizing equations give
$a(x)U=\sqrt F\,y$ and $a(y)U=(-1)^{pq}\sqrt F\,x$.
Commuting the annihilators with $a(e)$ and using the derivation
rule shows that
\begin{equation}\label{eq:orbitalK}
                  K a(e)U=F a(e)U
                  \quad\text{for each orbital } e .
\end{equation}
In particular
$\|a(e)U\|^2=\|a(e)x\|^2+\|a(e)y\|^2$ by pairing with $a(e)U$.
If $a(e)y=0$ but $a(e)x\ne0$, then $a(e)U=(a(e)x)\wedge y/\sqrt F$
gives equality with $F$ at degree $p-1,q$, contrary to the strict
bound. The reverse case is identical. Thus the three supports agree.

We show that the eigenspace in \eqref{eq:orbitalK} is finite-dimensional.
Approximate $x,y$ in a common finite orbital space $V$. On sectors
with at least one orbital outside $V$, the sum for the approximants
acts on degrees at most $p+q-2$ inside $V$. On each such degree the
corresponding sum for $x,y$ has norm at most
\[
       \|L_x|_{\wedge^{q-2}}\|^2+\|L_y|_{\wedge^{p-2}}\|^2
              \ \le\ B(p,q-2)+B(p-2,q)=B(p,q)
\]
by Lemma~\ref{lem:fixedmultiplier} and the lower-degree bounds.
If $\max(p,q)\ge4$ at least one term is strictly smaller than
its binomial bound. Indeed the smaller input on which the norm is
attained either has degree at most one, giving at most one, or is
covered by the strict hypothesis.

If $p=q=3$, then $x,y$ are orthogonal since their wedge is alternating
and they maximize a nonzero value. On degree three $K$ has norm one.
On degree four, norm two would require a common norm-one output of
multiplication by $x,y$ on orbitals, up to errors tending to zero.
More explicitly, if unit $w_n$ have $\langle w_n,K w_n\rangle\to2$,
then the unit orbitals obtained by normalizing $a(x)w_n,a(y)w_n$
satisfy $x\wedge e_n-y\wedge f_n\to0$ and both product norms tend
to one. The operator between orbitals $L_x^*L_y$ is compact. Indeed
for finite approximants it is of finite rank modulo the scalar
inner product of the two approximants times the identity, and this
scalar tends to zero. Therefore $\|L_x^*L_y\|=1$ is attained and
$x\wedge e=y\wedge f$ for unit orbitals $e,f$ with
$a(e)x=a(f)y=0$. This common unit form contains both orbitals.
They are independent since $x,y$ are orthogonal. In an orthonormal
basis of their span it is the product of the two basis orbitals and
a unit two-form $v$ on the complement. Contracting by $e,f$ shows
that $\|x\wedge y\|\le\|v^2\|<\sqrt2$, a contradiction.

We have in every case a strict uniform upper bound below $F$ on
the finitely many lower degrees of $K$. Approximation in operator
norm now gives a compression bound below $F$ on the complement
of $\bigwedge^{p+q-1}V$, as in Lemma~\ref{lem:fixedmultiplier}.
The eigenspace in \eqref{eq:orbitalK} has finite dimension, and
its dimension is at least the dimension of the support of $U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
Part 2 implies part 1 by embedding in a sufficiently large space and
using $Y_M<B(p,q)$, and likewise at each smaller pair of degrees.

For the converse proceed by increasing $p+q$ within the rectangle.
We prove also the strict bound on all ordinary inputs.
At the current degrees let $F$ be the supremum over finite dimensions.
The paired trial gives $F\ge B(p,q)$. By induction the strict ordinary
bound is available at all smaller pairs in the rectangle. We claim
that if some finite inputs attain or exceed $B(p,q)$, then $F$ itself
is attained in finite dimension with common support. As shown above
this case excludes degrees two.

If $F>B(p,q)$, take a sequence with squared product tending to $F$
and use Lemma~\ref{lem:exteriorfock}. In the proof of
Lemma~\ref{lem:degreecount}, every nonzero $\lambda$ in
\eqref{eq:profileCS} has at least one strictly smaller input degree,
so the whole contribution from these coefficients is bounded by
$B(p,q)(1-\theta)$, where
$\theta=\|x_0\|^2\|y_0\|^2$. The coefficient at $\lambda=0$ costs
at most $F\theta$ by approximation of the ordinary forms. Hence
$\theta=1$ and the ordinary forms attain $F$.
Lemma~\ref{lem:finitemax} proves the claim. When $F=B(p,q)$ the
claim for finite inputs attaining the bound follows from the same
lemma directly. This proves the assertion about a first failure.

Under part 1 it follows that $F=B(p,q)$, and there is no ordinary
maximizer by Lemma~\ref{lem:finitemax} or the two-form argument.
This establishes the strict ordinary bound at the current pair.
On any sequence of purported exceptions to part 2 with $M\to\infty$,
the squared product tends to $B(p,q)$. We now have the full
hypothesis of Lemma~\ref{lem:degreecount}. Its equality conclusion
and Theorem~\ref{thm:spread}, applied as in the proof of
Theorem~\ref{thm:overlap}, exclude this sequence and finish the induction.
\end{proof}

\begin{corollary}\label{cor:smallprofile}
At a first failure of part 1 of Theorem~\ref{thm:profile} at least one
degree is odd. The dimension $d$ of the common support satisfies
$d\ge p+q+\max(p,q)$.
\end{corollary}
\begin{proof}
Use the maximizing forms of that theorem on their common support.
If $p,q$ are even we can assume $p,q\ge4$. For any orbital with
$a(e)U\ne0$,
\[
 F\|a(e)y\|^2=\|a(x)a(e)U\|^2
    < B(p,q-1)\|a(e)U\|^2
\]
by the strict finite bound on the adjoint. The other inequality,
with $B(p-1,q)$, adds to a contradiction since the two binomials
sum to $B(p,q)$. Finally let $p\le q$. If $d-p-q<q$, use the
volume formulation with input degrees $p,d-p-q$. These give a strict
bound below $B(p,q)$ by the smaller pair, or value one when
$d-p-q\le1$.
\end{proof}

\begin{corollary}\label{cor:entropyprofile}
At a first failure in Theorem~\ref{thm:profile} the dimension $d$
of the common support satisfies
\[
             d>\frac{p+q}{2}-1+\frac{pq}{\log(9(a+b))}.
\]
\end{corollary}
\begin{proof}
Set $d'=2\lceil d/2\rceil$ and put $x=p/2$, $y=q/2$,
$z=(d'-p-q)/2$. Apply Kuprel's entropy bound
\cite[Theorem A of \texttt{UNIFORM.md}]{Kuprel} in dimension $d'$.
Writing $H(x,y)=(x+y)\log(x+y)-x\log x-y\log y$, it gives
\[
 \log B(p,q)\le \log F
 \le H(x,y)-\int_0^x\int_0^y\frac{\dd v\dd u}{z+u+v}
 \le H(x,y)-\frac{pq}{2d'-(p+q)} .
\]
The integral identity follows by two integrations, and the last
inequality by convexity of the reciprocal. By concavity of $H$,
\[
 H(x,y)-H(a,b)\le\tfrac12\log\!\left(\frac{(a+b)^2}{ab}\right).
\]
The elementary Stirling bounds
$\sqrt{2\pi n}(n/\mathrm e)^n\le n!\le
\mathrm e\sqrt n(n/\mathrm e)^n$ give
$\exp H(a,b)/B(p,q)<3\sqrt{ab/(a+b)}$.
Combining and using $d'\le d+1$ proves the assertion.
\end{proof}

\begin{corollary}\label{cor:fixedseven}
There is a dimension threshold above which every triple with a
degree between two and seven and with both other degrees at least
two has the conjectured value and precisely the paired maximizing
inputs, in every parity. The same conclusion holds if some two
degrees are at least two and sum to at most twenty and the remaining
degree tends to infinity.
\end{corollary}
\begin{proof}
The strict finite bounds for degree sums through twenty follow by
the embedding in the proof of Theorem~\ref{thm:overlap}.
For any two degrees at least two with one at most seven, append
one new singleton to each even degree, using distinct new orbitals.
Both degrees are now odd, one is at most seven and $B$ is unchanged.
Embed in a sufficiently large even dimension. Theorems~\ref{allthree},
\ref{allfive} and \ref{thm:reverse7} give the paired values there,
strictly smaller than $B$. Theorem~\ref{thm:profile} now applies
to each fixed pair, including the original parities.

For a fixed first degree between two and seven use Theorem~\ref{main}
when both other degrees exceed its threshold. Otherwise permute the
two remaining degrees to put the smaller one second. There are only
finitely many possibilities for the first two degrees, so taking
the largest of the corresponding dimension thresholds suffices.
The conclusion for degree sums through twenty follows in the same way.
\end{proof}

\section{Reduction to a smaller orbital space by local parity}\label{sec:localparity}

We give a comparison that allows the three degrees to grow together.
For even $d\ge0$ set
\[
 R_d=\max_{i+j+k=d}\frac{D(i,j,k)}{Y_{ijk}},\qquad R_0=1 .
\]
By symmetry the maximum ranges over the triples in Yang's problem,
since the number of odd degrees must be zero or two. In particular
$R_{28}=1$ by Theorem~\ref{t28}. We write $T(x,y,z)$ for the volume
coefficient of three forms of total degree $M$.

Say that a form has definite parity on an orbital space $E$ if its
nonzero components in $\bigwedge H=\bigwedge E\otimes
\bigwedge E^\perp$ have degrees in $E$ of the same parity. Equivalently
the form is an eigenvector of the reflection changing the signs of
all orbitals in $E$.

\begin{theorem}\label{thm:localparity}
Let $M$ be even and suppose
\[
          H=V\oplus E_1\oplus\cdots\oplus E_s
\]
is an orthogonal decomposition, with $\dim V=d$ even. For unit forms
$x,y,z$ of degrees $p,q,r$ summing to $M$, impose the following
conditions separately on each $E_i$.
\begin{enumerate}
\item In dimension one or two at least one of the three forms has definite
parity on $E_i$.
\item In dimension three at least one has even parity on $E_i$.
\item In dimension four at least two have even parity on $E_i$.
\end{enumerate}
Assume every $E_i$ has one of these four dimensions. The choice of
forms may vary with $i$. Then
\[
                     |T(x,y,z)|^2\le R_d\,Y_{pqr}.
\]
\end{theorem}

For example, leave 28 orbitals unrestricted and divide the others into
pairs. If $x$ has definite parity separately on each pair, the sharp
upper bound for $\|x\wedge y\|^2$ holds for every $y$. The coefficients
of $x$ in the 28 orbitals can be different forms for different outside
configurations. On an odd pair both singleton orientations may occur.
No tensor product assumption on these coefficients is needed.

\begin{proof}
We use twice the elementary inequality
\begin{equation}\label{eq:threeindices}
 \sum_{i,j,k} A_{ij}B_{ik}C_{jk}
       \le \|A\|_{\HS}\|B\|_{\HS}\|C\|_{\HS}
\end{equation}
for nonnegative arrays. It follows by applying Cauchy--Schwarz first
in $i$, then in $j,k$. Each index can stand for a tuple, including
an empty tuple.

\head{Parity components.}
Decompose all three forms according to their parities on the indicated
spaces. On each $E_i$ the parity sum must agree with $\dim E_i$
modulo two. In dimensions one to three designate one of the fixed
parities in the hypothesis. The two other parities are then determined
by a single bit, read either directly or with the two values interchanged.
In dimension four all parities contributing to the product are fixed.
Group the free bits by the two forms in which they occur. The sum of
the products of the three component norms is thus bounded by one by
\eqref{eq:threeindices}, since components are orthogonal. It suffices
to prove the bound in a fixed parity component with the three factors
renormalized.

\head{Fixed local degrees.}
Write $E_0=V$ and let $\epsilon_i,\eta_i,\tau_i$ be the resulting
parities of $x,y,z$ in $E_i$, including the forced parities in $V$.
Expand further by degree on each summand. A contributing triple of
degree lists has entries
\[
  2a_i+\epsilon_i,\qquad 2b_i+\eta_i,\qquad 2c_i+\tau_i,
 \qquad a_i+b_i+c_i=m_i=
             \tfrac12(\dim E_i-\epsilon_i-\eta_i-\tau_i).
\]
If some $m_i<0$ there is no contribution. For $i>0$ at most two
of the three degrees can be positive. Indeed three positive degrees
in dimension three must all be one, and the three degrees in dimension
four are all even. Consequently a nontrivial local volume pairing
away from $V$ matches two complementary determinants with a sign.
Moreover $Y(a_i,b_i,c_i)=1$ for $i>0$.

For the fixed degree lists, sum over the matched determinants outside
$V$. Group their labels according to the two forms being matched.
After using the local bound in $V$ on the three remaining forms,
\eqref{eq:threeindices} bounds the absolute value by
\[
 \sqrt{R_d}\left(\prod_{i=0}^s\sqrt{Y(a_i,b_i,c_i)}\right)
       X_{\boldsymbol a}Y'_{\boldsymbol b}Z_{\boldsymbol c},
\]
where the final three entries are the norms of the components with
the indicated degree lists. Tensor factors of degree zero or of top
degree require no summation. This step allows arbitrary correlations
of the determinant coefficients across different summands.

\head{Summing the degree lists.}
Replace each $E_i$ by $m_i$ formal pairs. Discard any list that has an entry larger than the corresponding $m_i$, since it contributes nothing. On these pairs form a
paired vector by assigning coefficient $X_{\boldsymbol a}$ to the
tensor product of the normalized constant arrays of sizes $a_i$ in
the respective groups and summing over $\boldsymbol a$. Do the same
for $Y',Z$. The resulting vectors have norm at most one. Their volume coefficient is exactly the sum over the
degree lists of the preceding expression divided by $\sqrt{R_d}$,
since the local constant arrays have volume coefficient
$\sqrt{Y(a_i,b_i,c_i)}$. Lemma~\ref{subset} bounds its square by
\[
          Y\left(\sum_i a_i,\sum_i b_i,\sum_i c_i\right)
                       \le Y_{pqr}
\]
by monotonicity in each half-degree. The sums are fixed by the
parities. This finishes the proof.
\end{proof}

\begin{corollary}\label{cor:paritygap}
Suppose a maximizing triple realizes $R_M>R_{M-2}$. In each of
the three unit forms the probability of odd occupation of every
two-plane lies in the interval
\[
             [\,1-R_{M-2}/R_M,\ R_{M-2}/R_M\,] .
\]
\end{corollary}
\begin{proof}
For either parity let $P$ be the corresponding projection for $x$
on the given plane. By stationarity
$T(Px,y,z)=\|Px\|^2T(x,y,z)$. Apply Theorem~\ref{thm:localparity}
to $Px$ and compare. The proof for the other positions is identical.
\end{proof}

\subsection{One-particle overlap in finite dimension}

The overlap condition has a quantitative version at any cut. In the
following theorem $s_i$ are singular values in decreasing order.
\begin{theorem}\label{thm:finiteoverlap}
Let $x,y$ be unit maximizing inputs at $p,q$ with $M=p+q+r$ even.
Write $X=\gamma_x^{(1)}$, $Y'=\gamma_y^{(1)}$. For every even
$0\le d\le M$ we have
\begin{equation}\label{eq:rankprofile}
 \sum_{i>d}s_i(X^{1/2}(Y')^{1/2})
                \ \ge\ 1-\sqrt{R_d Y_{pqr}/D(p,q,r)} .
\end{equation}
For arbitrary inputs with $\operatorname{rank}(X^{1/2}(Y')^{1/2})
\le d$ the bound $\|x\wedge y\|^2\le R_d Y_{pqr}$ holds.
In particular, in a triple realizing $R_M>R_{M-2}$ the overlap
matrix for each pair has rank at least $M-1$.
\end{theorem}
\begin{proof}
First suppose $H=A\oplus E\oplus C$ orthogonally, $\dim E=d$,
and $x,y$ are supported on $A\oplus E,E\oplus C$, respectively.
Expand $x,y$ on determinants of $A,C$. The products at distinct
pairs of determinants are orthogonal. For coefficient forms on $E$
of degrees $j,l$ with $j+l\le d$, we have $j\le p$, $l\le q$ and
$d-j-l\le r$, the last inequality counting the unused orbitals in
the two outside spaces. Thus $D(j,l,d-j-l)\le R_d Y_{pqr}$ by
monotonicity, and summing gives the asserted bound in this case.

Let $\sigma$ denote the left side of \eqref{eq:rankprofile}. We claim
that there is a decomposition as above with
\begin{equation}\label{eq:rangetail}
                  \Tr(XP_C)+\Tr(Y'P_A)\le\sigma,
\end{equation}
where $P_W$ is orbital projection onto $W$.
Take $P$ onto the first $d$ left singular directions of
$X^{1/2}(Y')^{1/2}$. Write $X=X_0+X_1$ with
$X_1=X^{1/2}P X^{1/2}$. Then
$\|X_0^{1/2}(Y')^{1/2}\|_1=\sigma$, since the squared singular
values are those of the product after removal of its first $d$
left singular directions.

For positive matrices $B,D$, split into the nonnegative and negative
spectral spaces $A_0,C_0$ of $B^{1/2}-D^{1/2}$. In its eigenbasis
the real diagonal entries of $B^{1/2}D^{1/2}$ dominate those of $D$
on $A_0$ and of $B$ on $C_0$, by the eigenvector equation. Hence
\[
   \Tr(BP_{C_0})+\Tr(DP_{A_0})
       \le\Tr(B^{1/2}D^{1/2})\le\|B^{1/2}D^{1/2}\|_1 .
\]
Apply this with $B=X_0$, $D=Y'$. Move the projection of
$\operatorname{ran}X_1$ onto $C_0$ into $E$, choosing any additional
directions needed for dimension $d$ from the two remaining spaces.
This can only reduce the two trace costs for $X_0,Y'$, and $P_C$
annihilates $X_1$. This proves \eqref{eq:rangetail}.

Let $\alpha,\beta$ be the squared norms of the projections of $x,y$
onto the indicated exterior spaces. The probability of at least one
orbital in a forbidden space is bounded by its expected occupancy,
so $2-\alpha-\beta\le\sigma$. This proves the rank assertion for
arbitrary inputs when $\sigma=0$.

Assume now the inputs maximize and $\sigma<1$. Let $x',y'$ be the
normalized projections. Test against the unit volume partner $z$
of $x,y$. The maximizing equations kill the two terms with just one
factor perpendicular to its original input. Hence
\[
 \sqrt{R_d Y_{pqr}}\ \ge\ |T(x',y',z)|
 \ \ge\ \sqrt{D(p,q,r)}
     \left(\sqrt{\alpha\beta}-\sqrt{(1-\alpha)(1-\beta)}\right).
\]
The difference in parentheses is at least $\alpha+\beta-1$, because
the corresponding sum is at most one. This proves \eqref{eq:rankprofile}.
For $\sigma\ge1$ it is immediate.
\end{proof}

\subsection{Records in consecutive dimensions}\label{sec:consecutiverecord}

Write
\[
 S_{2t+1}=\max_{a+b+c=t}\frac{D(2a+1,2b,2c)}{Y(a,b,c)}.
\]
Adjoining a singly occupied orbital gives
$R_{2t}\le S_{2t+1}\le R_{2t+2}$. The next comparison locates
the stricter obstruction within either kind of increase.

\begin{proposition}\label{prop:consecutiverecord}
The following conditions hold for maximizing triples. Denote their
one-body densities by $X_1,X_2,X_3$, in the displayed order of degrees.
\begin{enumerate}
\item For positive even $p,q,r$ the ratio $D(p,q,r)/Y_{pqr}$ is at most
each of the three ratios obtained by decreasing a single degree by
one and removing one orbital.
\item Suppose $S_{2t+1}=hR_{2t}$ with $h>1$ and the record occurs at
$(2a+1,2b,2c)$. All three densities are positive definite and
\begin{align*}
 X_1&\ge \frac{ha}{t}\id,\\
 h&\le 1+\frac{1}{2t+1}
             \min\left\{\frac{b}{a+c},\frac{c}{a+b}\right\}.
\end{align*}
\item Suppose $R_{2t+2}=hS_{2t+1}$ with $h>1$. The record occurs
only at permutations of $(2a+1,2b+1,2c)$, $a+b+c=t$, and
\[
 X_3\ge(h-1)\id,\qquad
 h\le 1+\frac{c}{t+1}\min\left\{\frac{2a+1}{2b+1},\frac{2b+1}{2a+1}\right\}.
\]
The first two densities have the same kernel, of dimension at most
one. It is zero when $c\le\max(a,b)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $(p,q,r)$ be the degrees and $D=D(p,q,r)$. For a unit orbital
$e$ put $\alpha=\langle e,X_1e\rangle$ and define $\beta,\gamma$
likewise. The maximizing equations give $\alpha+\beta+\gamma=1$.
Project the first form onto the sector containing $e$. Its volume
coefficient with the other two forms is $\alpha$ times the original
one, again by stationarity. Only components of the other forms
avoiding $e$ can contribute. Deleting $e$ gives
\begin{equation}\label{eq:oneorbitalrecord}
        D\alpha\le D(p-1,q,r)(1-\beta)(1-\gamma)
                     = D(p-1,q,r)(\alpha+\beta\gamma).
\end{equation}
This remains true at $\alpha=0$. By the constant-diagonal argument
of Gallardo Loya \cite[Section 3]{GL}, choose a Fourier transform of
an eigenbasis of $X_2$. Then $\beta=q/M$ throughout the basis.
Summing \eqref{eq:oneorbitalrecord} gives
\[
 \frac{D(p,q,r)}{D(p-1,q,r)}\le1+\frac{qr}{pM}
               =\frac{(p+q)(p+r)}{pM}.
\]
Keeping the second factor on the orthogonal complement of $e$
compares two consecutive orbital dimensions. For three even
degrees this factor is exactly $Y_{pqr}/Y_{p-1,q,r}$, proving part 1.

For either strict increase we may take $a,b,c>0$ by the zero- and
one-particle bounds. For part 2 the preceding estimate with the
second or third degree decreased yields the two stated upper
bounds on $h$ after multiplying by
$Y(a,b-1,c)/Y(a,b,c)$ or $Y(a,b,c-1)/Y(a,b,c)$, respectively.
The three pointwise inequalities are
\[
  (h-1)\alpha\le\beta\gamma,\qquad
  h\beta\le\frac{bt}{ac}\alpha\gamma,\qquad
  h\gamma\le\frac{ct}{ab}\alpha\beta .
\]
For example $Y(a,b,c)/Y(a,b-1,c)-1=ac/(bt)$, so the middle
inequality even drops a nonnegative term. Multiply the last two
and cancel $\beta\gamma$ on the dense set where it is positive.
Continuity gives $\alpha\ge ha/t$ everywhere, and the first
inequality then gives $\beta\gamma>0$ everywhere.

For part 3 use part 1 to exclude three even degrees. Decreasing
either odd degree leaves the paired value unchanged. Therefore
\[
             (h-1)\alpha\le\beta\gamma,\qquad
             (h-1)\beta\le\alpha\gamma.
\]
Their product proves the bound on $X_3$ by the same density
argument. Summing each separately in a basis with $\gamma$ constant
gives the asserted bound on $h$. The two kernels coincide and have
dimension at most one by Theorem~\ref{thm:finiteoverlap}, since
$R_{2t+2}>R_{2t}$. For a unit orbital there we would have
$\gamma=1$, so deleting it would give
$D(p,q,r)=D(p,q,r-1)$. Adjoining a new orbital to the first factor
then gives $D(p,q,r)\le D(p+1,q,r-1)$. If $c\le a$ this is impossible,
since the ratio of paired values is
\[
           \frac{Y(a+1,b,c-1)}{Y(a,b,c)}
                   =\frac{c(a+b+1)}{(a+1)(b+c)}<1 .
\]
If $c\le b$ apply the same argument to the second factor.
\end{proof}

\section{All degrees under block sign symmetries}
\label{sec:fourblocks}

An orbital block may have as many as four dimensions. We allow
sign changes on unions of blocks and the three forms may have
different symmetries.

\begin{theorem}\label{thm:fourblocks}
Let $x,y,z$ be unit forms of degrees $p,q,r$ on a space of
dimension $M=p+q+r$, of either parity. Fix an orthogonal
decomposition into $s$ blocks of dimensions at most four.
Let $G$ be the group of independent sign changes on the blocks,
and let $G_x,G_y,G_z$ be the subgroups preserving the respective
lines. Then
\[
             |T(x,y,z)|^2\le [G:G_xG_yG_z]\,Y_{pqr}.
\]
In particular the sharp Yang bound holds if these subgroups
generate $G$. This includes the case where on each block,
with one exception allowed, at least one form has definite
parity. The form and parity may vary from block to block.
If $G_xG_y=G$, then $\|x\wedge y\|^2\le Y_{pqr}$.
\end{theorem}

For example, on $4n$ orbitals the allowed factor $x$ may be any
homogeneous element of
\[
 \bigotimes_{i=1}^n
 \left(\bigwedge^0E_i\oplus\bigwedge^2E_i\oplus\bigwedge^4E_i\right),
                  \qquad \dim E_i=4 .
\]
This graded space has dimension $8^n$, compared with $4^n$ on
$2n$ fixed pairs. In any of the $n$ slots we may instead use the
sum of the two odd powers. There is no common-basis assumption
on the six two-form directions of an even slot. Their coefficients
in the other slots may vary independently.

To describe the joint condition, identify $G$ with
$\mathbb F_2^s$. Let $S_x$ be the set of block parity vectors
of nonzero components of $x$. Then $G_x=A_x^\perp$, where
$A_x$ is the span of $S_x-S_x$. Indeed a sign change $g$ acts
on profile $i$ by $(-1)^{g\cdot i}$. Thus the index in the theorem is
$2^{\dim(A_x\cap A_y\cap A_z)}$. On six blocks of dimension four,
for instance, take forms $x,y$ of degree six with parity sets
\[
 S_x=\{000000,111111\},\qquad
 S_y=\{000000,110011,001111,111100\}.
\]
Neither input has definite parity on any single block, yet
$A_x\cap A_y=0$, so the wedge bound holds. In the case of one
exceptional block in the theorem, the simultaneous sign change
on all blocks preserves every line by homogeneity, supplying
the missing generator.

In a block of local degrees $(2,1,1)$ three nontrivial determinants
have to be matched. Two copies of this local volume tensor can
already have squared norm $3/2$, although each copy has norm one.
Indeed, take in each of the two singleton slots the normalized sum
$\sum_{i=1}^4 e_i\otimes e_i/2$, using the same bases. The resulting
product has coefficient of modulus $1/2$ on each of six paired
two-form directions. This is the antisymmetric projection underlying
the Werner--Holevo example \cite{WHparity}. We bound all the local
tensors together by partial transposition. When counting the
available pairs, we then use the odd degrees in different blocks.

\subsection{Products of local volume tensors}\label{sec:localtensor}

There are four types of blocks in which three positive degrees occur.
Types $1,2,3$ have dimension four, degree two in the indicated
slot and degree one in the two others. Type $4$ has dimension
three and three degrees one. Let $t=(t_1,t_2,t_3)$ and let $D(t,h)$
be the maximum squared magnitude of the tensor product of $t_i$
copies of type $i$ for $1\le i\le3$ and $h$ copies of type $4$.
Use one unit vector in each of the three global slots. Within a
slot we allow arbitrary correlations among the blocks. The
quantity is invariant under permuting $t$, and nondecreasing in
every count by adjoining a triple of complementary determinants.
Use $|t|=t_1+t_2+t_3$ and put
\[
  P(t,h)=(9/7)^{|t|-\min t_i}(4/3)^{\min t_i}(6/5)^h .
\]

\begin{lemma}\label{lem:parityppt}
We have $D(t,h)\le P(t,h)$.
\end{lemma}

\begin{proof}
Choose one slot as output. On each block the other two slots have
degrees $j,1$ in some order, where $j=1$ or $2$. Write $K$ for
the Gram operator of exterior multiplication on the two slots.
Let $b$ denote the block dimension and $\Gamma$ the transpose on
one slot. In the determinant bases
\[
     K=dP,\qquad K^\Gamma=\id-eP',\qquad
           d=j+1,\quad e=b-j+1 ,
\]
where $P,P'$ are orthogonal projections. The first identity counts
preimages of each determinant with signs. For the transpose on the
orbital slot the $(i,k)$ entry $a_i L_{e_k}$ becomes
$\delta_{ik}\id-L_{e_i}a_k$. The subtracted term is the Gram
operator of $(u_i)\mapsto\sum_i a_i u_i$, whose product with its
adjoint is $\sum_i a_i L_{e_i}=e\id$ on degree $j-1$.
The alternative partial transpose differs only by full transpose.

The positive operator
\[
                   C=\frac{d((e-2)\id+2K)}{2d+e-2}
\]
dominates $K$ and satisfies $\|C^\Gamma\|=de/(2d+e-2)$.
The latter ratio is $9/7$ at $(d,e)=(3,3)$, $4/3$ at $(2,4)$
and $6/5$ at $(2,3)$. Take the tensor product of the majorants
and transpose one entire input. The density of a product of the
two global inputs remains positive of trace one under this
transpose. Its expectation of the transposed majorant equals the
original expectation, as in \cite[Proposition 4]{Montparity}.
Thus the squared norm is at most the product of the indicated
ratios. Choosing the output with the fewest occurrences of degree
two proves the claim.
\end{proof}

\subsection{Simultaneous partial transpose bounds}

For a short finite list of counts we need more than the product
of the preceding estimates. We give the full certificate rule.
Set $n=(t_1,t_2,t_3,h)$ and
$\mathcal J=\prod_{i=1}^4\{0,\ldots,n_i\}$.
For each output slot $a=1,2,3$ write $d_{ai},e_{ai}$ for $d,e$
above in a block of type $i$. Explicitly
\[
 (d_{ai},e_{ai})=
 \begin{cases}
    (2,3)&i=4,\\
    (2,4)&i=a,\\
    (3,3)&\text{otherwise}.
 \end{cases}
\]
On a maximizing triple, jointly measure the commuting projections
$P$ on the blocks of the two input slots. Let $J_i$ count the
successes in type $i$ and write $\mathbb E_a$ for expectation
under this distribution on $\mathcal J$. Optimizing the output
for these fixed inputs gives
\begin{equation}\label{eq:coupledppt}
 D(t,h)=\mathbb E_a H_a(J),\qquad
 H_a(J)=\mathbf1_{\{J=n\}}\prod_i d_{ai}^{n_i}.
\end{equation}

For $K'\in\mathcal J$ define $A_{a,K'}(J)$ to be the coefficient
of $\prod_i u_i^{K'_i}$ in
\[
 \prod_i (e_{ai}-1+u_i)^{n_i-J_i}
   (e_{ai}-1+d_{ai}+(1-d_{ai})u_i)^{J_i}.
\]
Then $\mathbb E_a A_{a,K'}\ge0$. Indeed
$e(P')^\Gamma=\id-K$, and
$e(\id-P')^\Gamma=(e-1)\id+K$. Take the transposes of the
indicated tensor products of projections and sum over the
subsets of each prescribed size, as in the preceding proof.

To compare the three output choices on the same maximizing triple,
fix a type $i$ with $n_i>0$. Define
\[
 L_{ai}(J)=1-d_{ai} J_i/n_i,\qquad
 b_{fi}=\begin{cases}
      2/3&i=4,\\
      1&i=f,\\
      3/4&\text{otherwise}.
 \end{cases}
\]
We have
\begin{equation}\label{eq:localmoment}
 \mathbb E_a L_{ai}\ge0,\qquad
            \sum_{a\ne f}\mathbb E_a L_{ai}\le b_{fi}.
\end{equation}
To see this, let $X_1,X_2,X_3$ be the local one-particle
densities on a block, taking the partial trace over the other
blocks in each slot. They sum to the identity. Indeed a common
linear change on this block multiplies the volume tensor by its
determinant. Differentiate in any Hermitian direction and use
stationarity of the three global inputs. If $f,g$ are the two
inputs, the expectation of $K$ on the block is $1-\Tr X_f X_g$
by the orbital multiplication identity, also valid on the two
local mixed states by linearity. Thus $\mathbb E_a L_{ai}$ is
the average of $\Tr X_f X_g$ over this type of block. Summing
over the two choices with slot $f$ as input gives the average
of $\Tr X_f(\id-X_f)$. For a local degree $k$ in dimension $b$
this is at most $k-k^2/b$ by Cauchy--Schwarz. These are exactly
the three bounds displayed above.

For use in the verification, take real weights $\lambda_a$
summing to one and nonnegative multipliers $c_{a,K'}$, $u_{ai}$,
$v_{fi}$. Omit types with $n_i=0$ from the last two arrays.
Equations \eqref{eq:coupledppt} and \eqref{eq:localmoment} imply
\begin{align}
 D(t,h)\le{}&\sum_{f,i} v_{fi} b_{fi}
  +\sum_a\max_{J\in\mathcal J}
      \bigg(\lambda_a H_a(J)+\sum_{K'}c_{a,K'}A_{a,K'}(J)\notag\\
 &\hspace{41mm}+
       \sum_i\Big(u_{ai}-\sum_{f\ne a}v_{fi}\Big)L_{ai}(J)\bigg).
                                                        \label{eq:loadppt}
\end{align}
This follows by adding nonnegative quantities in expectation and
taking each maximum separately. The data \texttt{blocks.json}
contain 24 rows. Each gives $n$, a positive common denominator,
the numerators of the three $\lambda_a$ and the remaining
numerators. The latter list starts with $c_{a,K'}$ in lexicographic
order, then gives the three $u_{ai}$ and the three $v_{fi}$ for
each nonempty type in turn. The checker evaluates
\eqref{eq:loadppt} directly.

Let $U(t,h)$ be the least of $P(t,h)$ and all applicable upper
bounds from these data, sorting $t$ in decreasing order. Include
also the value
$Y(t_1+\lfloor h/2\rfloor,\lfloor(t_1+h)/2\rfloor,
\lfloor(t_1+h)/2\rfloor)$ when $t_2=t_3=0$ and
\[
     (t_1,h)=(0,1),(0,2),(0,3),(1,0),(2,0),(3,0),
                    (5,0),(1,1),(2,1),(1,2).
\]
Indeed the tensor product embeds in the volume tensor in the
orthogonal sum, of degrees $2t_1+h,t_1+h,t_1+h$. Use the
one- and two-particle bounds or Theorem~\ref{allthree}, and at
$(5,0)$ use Theorem~\ref{allfive} at degrees $(10,5,5)$.
At $((1,1,0),0)$ include also $4/3$, by the two-particle bound in degrees $(3,3,2)$. In particular $D(t,h)\le U(t,h)$.

\subsection{Counting the local degrees}\label{sec:groupingparity}

We first reduce Theorem~\ref{thm:fourblocks} to the case of
one parity vector per slot. Write $X_i,Y_j,Z_k$ for the norms
of the respective parity components and $\delta$ for the
block dimensions modulo two. Only $i+j+k=\delta$ contributes.
Let $L$ be any subspace containing
$(S_x-S_x)\cap(S_y-S_y)$, and set
\[
 B=\max_{w\in\mathbb F_2^s} |S_z\cap(w+L)|.
\]
We claim
\begin{equation}\label{eq:paritycoset}
 \sum_{i+j+k=\delta} X_iY_jZ_k\le\sqrt{B}.
\end{equation}
For fixed $k$ with a nonzero summand all contributing $i$ lie
in a single coset $u(k)$ of $L$, and all $j$ in a coset $v(k)$.
Indeed their respective differences agree. Cauchy--Schwarz bounds
the sum over $i,j$ of $X_iY_j$ by $\|X_{u(k)}\|_2\|Y_{v(k)}\|_2$,
with the subscripts denoting restrictions to cosets. Each
ordered pair of cosets occurs for at most $B$ values of $k$ in
$S_z$, since $k$ is determined modulo $L$. Cauchy--Schwarz
in $k$ and the unit norms now prove \eqref{eq:paritycoset}.
Taking $L=A_x\cap A_y$ gives
$B\le 2^{\dim(A_x\cap A_y\cap A_z)}$. Hence it suffices to
prove the Yang bound for a fixed triple of parity profiles
with each factor renormalized. In fact the index in the
theorem can be replaced by $B$ for any such $L$.

Let $h$ count the three-dimensional blocks with three odd parities.
These have degrees $(1,1,1)$. Each four-dimensional block with two
odd parities has a unique even slot. Call it the mark of the block.
On a block marked $1$ there are three possibilities
\[
                (2,1,1),\qquad(0,3,1),\qquad(0,1,3).
\]
The analogous lists hold for the other marks. Remove the parity
bits from each degree and divide by two. On each marked block
just one slot receives a unit, so the assignments form a partition
of the marked blocks into three sets. A marked block has three
positive degrees precisely when it is assigned to its mark.
Write $t_i$ for the number of such matches of mark $i$.

All other local components, including every unmarked block not
already counted in $h$, have at most two positive degrees. For
fixed degree lists, sum over the complementary determinant labels
on these components. For any fixed labels the remaining tensor is
the one bounded by $D(t,h)$. Using \eqref{eq:threeindices} for
the matched determinants leaves
$\sqrt{D(t,h)}$ times the product of the three degree-component
norms. This step accounts for arbitrary correlations within each
input.

\head{Groups of marked blocks.}
We can put the three mark classes into one, two or three groups,
without splitting a class. Put all $h$ three-dimensional blocks
counted above into one of these groups or into a group of their
own. For one group write $m=(m_1,m_2,m_3)$ for its numbers of
blocks of the three marks, $s=\sum_i m_i$ and $h'$ for its
number of three-dimensional blocks. For fixed assignment counts
$a=(a_1,a_2,a_3)$ summing to $s$, define
\[
 b_i=\left\lfloor\frac{s-m_i+h'}2\right\rfloor,\quad
 Q(m,h';a)=\frac{Y(a_1+b_1,a_2+b_2,a_3+b_3)}{Y(a_1,a_2,a_3)},
 \quad v_i=\min(m_i,a_i).
\]
The total degree in slot $i$ on this group is $2a_i+s-m_i+h'$.
Each matched count $t_i$ is bounded by the corresponding $v_i$
in its group.

Suppose there is a grouping for which every choice of the counts
satisfies
\begin{equation}\label{eq:groupcost}
                  \prod_{\rm groups} Q(m,h';a)\ \ge\ D(v,h),
\end{equation}
where the global $v$ collects the three bounds from their respective
groups. For fixed counts, the sum over assignments within a group
is the volume sum on $s$ formal pairs. Each slot sees exactly
its own subset. By Lemma~\ref{subset} this costs at most
$\sqrt{Y(a_1,a_2,a_3)}$ times the product of the Euclidean norms
of the three component arrays. Apply the lemma successively for
the groups, first fixing all other indices. Orthogonality identifies
the resulting norms with those of the input components grouped by
the counts. By \eqref{eq:groupcost} and monotonicity of $D$, the
combined constant is bounded by the product of the paired constants
on the group half-degrees.

It remains to sum over the counts. Keep the unmarked blocks with
at most two positive degrees as individual groups, each of paired
constant one. In each group the sum of the half-degrees is fixed.
The normalized constant arrays on groups of formal pairs in the
proof of Theorem~\ref{thm:localparity} therefore give the required
bound, since the sum of the half-degrees in each slot is at most
its original half-degree. This proves the desired reduction.

\subsection{Uniform estimates for large groups}

A mark class of size $s\ge12$ will form a separate group, with
$h'=0$. Permute the slots so that $m=(s,0,0)$ and write
$a=(t,u,v)$, $n=\lfloor s/2\rfloor$. We claim
\begin{equation}\label{eq:largeblockparity}
 Q=\frac{Y(t,u+n,v+n)}{Y(t,u,v)}
       \ \ge\ (4/3)^{t+1}\quad(t\ge1).
\end{equation}
For $t=0$ the ratio is one. For fixed $u+v$ it is minimized when
$u,v$ are as close as possible. The only factors depending on the
split are $(u+n+i)(v+n+i)/((u+i)(v+i))$ for $1\le i\le t$,
each decreasing with $uv$.

Write $v=u+\delta$, $\delta=0,1$, $t=2k+\epsilon$,
$\epsilon=0,1$. For each such choice the ratio increases weakly
with $u$. Indeed with $n=k+u+\lfloor(\epsilon+\delta)/2\rfloor$,
\[
    J_t(u+n,v+n)J_t(u+n+1,v+n+1)\ge J_t(u,v),
\]
where
\[
 J_t(U,V)=\frac{Y(t,U+1,V+1)}{Y(t,U,V)}
      =\frac{(t+U+1)(t+V+1)(U+V+1)_2}
             {(U+1)(V+1)(t+U+V+1)_2}.
\]
Here $(x)_l=x(x+1)\cdots(x+l-1)$. After the substitution and
clearing denominators the difference is a polynomial of degree
at most twelve in each of $k,u$. Its coefficients in
$\binom ki\binom uj$ are nonnegative. To check them, evaluate
on $\{0,\ldots,12\}^2$, replace each row by the initial entries
of its successive forward differences including order zero, and
repeat on the columns. This gives the stated coefficients by
binomial inversion.

For $1\le t\le7$ check \eqref{eq:largeblockparity} directly
at $s=12,13$ with the balanced split. For $t\ge8$ the preceding
monotonicity gives $Q\ge Y(t,k,k)$ at $k=\lfloor t/2\rfloor$,
by starting at $u=0$. It suffices to check $t=8,9$ since
\[
   \frac{Y(t+2,k+1,k+1)}{Y(t,k,k)}
       =\frac{(t+k+1)_3^2(2k+1)_2}
              {(t+1)_2(k+1)^2(t+2k+1)_4}
            \ge (4/3)^2,\qquad k\ge1 .
\]
For $h\ge8$ put the $h$ three-dimensional blocks in a group
of their own. Then, for $k=\lfloor h/2\rfloor$,
\begin{equation}\label{eq:large111}
           Q=Y(k,k,k)\ge \tfrac32(6/5)^h .
\end{equation}
Check $h=8,9$ and use
\[
 \frac{Y(k+1,k+1,k+1)}{Y(k,k,k)}
         =\frac{(2k+1)_2^3}{(k+1)^3(3k+1)_3}
                  \ge(6/5)^2,\qquad k\ge1 .
\]
Both step inequalities follow by clearing positive denominators
and expanding in $k-1$, with $t=2k$ or $2k+1$ where applicable.

\subsection{The bounded groups and two orientation sums}

We specify the finite part of the proof of
Theorem~\ref{thm:fourblocks}. The standard-library program
\texttt{verify\_parity.py} checks all the comparisons, including
the forward differences above, with exact integers and fractions.
Remove the mark classes of size at least twelve, setting their
counts to zero in the remaining list $m$. Also separate the
three-dimensional group if $h\ge8$. Sort $m$ in decreasing order.
Let $v$ here denote the bounds on the three remaining match counts,
with zeros at the removed indices.

For each of the 364 decreasing triples with entries between zero
and eleven and each $0\le h\le7$, the following test succeeds,
apart from the two cases treated below. A grouping exists such
that for every assignment of counts the product $Q_*$ of its
ratios satisfies
\begin{align}
 Q_*&\ge U(v,h),\label{eq:remainder1}\\
 Q_*&\ge \tfrac34(9/7)^{|v|}(6/5)^h
                         \quad\text{if }m_3=0.\label{eq:remainder2}
\end{align}
For $h\ge8$, with the three-dimensional group omitted, the
corresponding test is $Q_*\ge\tfrac23 P(v,0)$.

Here is a direct enumeration of the tests. Use each of the five
set partitions of the three mark classes. When the $h$ blocks
remain, put them together in any part or separately. For a part
with $s$ marked blocks use the triples
$(i,j,s-i-j)$ for $0\le i\le s$, $0\le j\le s-i$. For each
decreasing rearrangement of its three bounds $\min(m_i,a_i)$,
keep the least ratio $Q$. Take one entry from each part, multiply
their ratios and collect the three bounds, discarding extra zeros.
This collection is valid because a mark class is never split.
Stop at a grouping satisfying the tests for all entries.

To see that the tests suffice, suppose first that $h<8$.
If all removed classes have zero matches, use
\eqref{eq:remainder1}. If they have $T>0$ matches in total, they
contribute at least $(4/3)^{T+1}$ by
\eqref{eq:largeblockparity}. As $m_3=0$, use
\eqref{eq:remainder2}. The smallest of the full three match
counts is at most $T$, so the product dominates the partial
transpose bound in Lemma~\ref{lem:parityppt}. When $h\ge8$,
use \eqref{eq:large111} and the same reasoning with
$P(v,0)$. This establishes \eqref{eq:groupcost} in these cases.

\head{Two exceptional sums.}
The remaining pairs $(m,h)$ are
$((2,1,1),0)$ and $((1,1,1),1)$. No class has been removed.
Take just one group. For $a\ne m$ the comparison
$Q\ge U(v,h)$ follows by the same enumeration. At $a=m$ the
second and third slots each receive one marked block. Put $s=4$
or $3$ respectively and let $G=Y(a_1+b_1,a_2+b_2,a_3+b_3)$.
Write $Y_i',Z_j'$ for the two nonnegative arrays of component
norms. For distinct marked blocks $i,j$ let $c_{ij}$ be the
square root of $U(t,h)$ with $t$ the actual counts for assigning
$i$ to slot two, $j$ to slot three and all others to slot one.
Cauchy--Schwarz in the first slot reduces the required estimate to
\[
 \sum_{i<j}(c_{ij}Y_i'Z_j'+c_{ji}Y_j'Z_i')^2
               \le G\sum_i (Y_i')^2\sum_j (Z_j')^2.
\]
For each unordered pair write $a',b'$ for $c_{ij}^2,c_{ji}^2$
in decreasing order. Substitution gives
\[
\begin{array}{c|c|l}
  s&G&\text{upper bounds on }(a',b')\\ \hline
 4&20/7&(11/5,3/2)\ \text{or}\ (7/4,7/4)\\
 3&12/5&(41/20,4/3).
\end{array}
\]
In both rows
\[
       \sqrt{a'b'}-\sqrt{(G-a')(G-b')}\le G/(s-1).
\]
Indeed the left side increases in both entries, so check the three
listed pairs. For each $i<j$ apply the arithmetic-geometric mean
inequality to the terms $(G-c_{ij}^2)(Y_i'Z_j')^2$ and
$(G-c_{ji}^2)(Y_j'Z_i')^2$. The remaining mixed term costs at
most $G((Y_i'Z_i')^2+(Y_j'Z_j')^2)/(s-1)$. The diagonal terms
pay for the sum, completing the proof of
Theorem~\ref{thm:fourblocks}.

\section{A strict entropy bound for prescribed local degrees}
\label{sec:entropyblocks}

We now allow the orbital blocks themselves to grow. In return,
we fix the local degrees of just one of the three factors.
Write $M=p+q+r$, and for nonnegative degrees put
\[
 G(p,q,r)=
 \left(\frac{(p+q)^{p+q}(q+r)^{q+r}(r+p)^{r+p}}
 {p^p q^q r^r M^M}\right)^{1/2},\qquad 0^0=1.
\]
Kuprel's entropy estimate \cite[Theorem A of \texttt{UNIFORM.md}]{Kuprel}
bounds $|T(x,y,z)|^2$ by $G(p,q,r)$ in even dimension.
For degrees in fixed positive proportions this exceeds $Y_{pqr}$
by a factor of order $\sqrt M$. A strict local improvement of
order $1/m$ in a block of dimension $m$ will compensate for this
factor when there are sufficiently many blocks. For this argument
the improvements must multiply even for vectors entangled across
all the blocks.

Let $\alpha\le\beta\le\gamma$ be the increasing rearrangement
of $p/M,q/M,r/M$. For an orthogonal decomposition into blocks
of dimensions $m_i\ge1$ put
\[
 \mathcal L=\sum_i
    \min\left\{\alpha\beta m_i,\frac{\beta^2}{1+\alpha\beta m_i}\right\}.
\]

\begin{theorem}\label{thm:entropyblocks}
There are absolute constants $\kappa,C>0$ with the following
property. Let $x,y,z$ be unit forms of positive degrees $p,q,r$.
If $x$ has fixed degree on each block, then
\begin{equation}\label{eq:entropyblocks}
       |T(x,y,z)|^2\le G(p,q,r)\exp(-\kappa\mathcal L).
\end{equation}
In particular $\|x\wedge y\|^2\le Y_{pqr}$ for every unit $y$
whenever $\mathcal L\ge C\log M$. All parities are allowed.
\end{theorem}

If the largest block dimension is $d$, then
\[
       \mathcal L\ge M\min\left\{\alpha\beta,
                 \frac{\beta^2}{d(1+\alpha\beta d)}\right\}.
\]
For example, if all three degrees are at least a fixed positive
fraction of $M$, the Yang bound holds eventually for
$d=o(\sqrt{M/\log M})$. In this regime $\mathcal L$ is
comparable to $\sum_i 1/m_i$. Alternatively one may prescribe
degrees on a sufficiently large multiple of $\log M$ blocks of
bounded size, leaving all remaining orbitals in one block.

For an example of the dimension of the allowed coefficient space,
let $M$ be a multiple of $3m$ and take $p=q=r=M/3$, where $m$ is
divisible by three. Give $x$ degree $m/3$ in each of $M/m$ blocks
of size $m$. The allowed space has dimension
$\binom{m}{m/3}^{M/m}$. When $m$ tends to infinity its logarithm
differs from $\log\binom M{M/3}$ by $o(M)$.

An equivalent way to use the estimate is to test an unrestricted
maximizer. For any decomposition and any profile of local degrees,
the squared norm of the corresponding component of a maximizing $x$
is at most
\begin{equation}\label{eq:blockatom}
           \frac{G(p,q,r)}{Y_{pqr}}\exp(-\kappa\mathcal L).
\end{equation}
Indeed, for the projection $P$ onto this profile we have
$T(Px,y,z)=\|Px\|^2 T(x,y,z)$ by stationarity.
Apply \eqref{eq:entropyblocks} to the normalized projection
and use the paired lower bound.

\subsection{Two copies with prescribed degrees}

We first assume that all three factors have fixed degrees on
each block. This is enough for the theorem. In fact, with $x$
fixed as there, decompose $y,z$ by their local degrees. Every
profile of $y$ permits at most one profile of $z$ in the volume
coefficient, and conversely. Thus any uniform bound for the
normalized components passes to the full forms by Cauchy--Schwarz.

For a single block write $a,b,c$ for the three local degrees,
$m=a+b+c$. We define a number $\rho(a,b,c)\le1$.
It is one if a degree vanishes. Suppose now that $a,b,c>0$.
Put
\[
 v=\sqrt{\frac{ab}{cm}},\qquad w=\sqrt{\frac{ac}{bm}} .
\]
For $0\le u\le\min(b,c)$ set $j=b-u$, $l=c-u$. Consider
two arrays $U,V$ indexed by $-j\le i\le a+l$, with zero entries
outside their indicated ranges,
\begin{align*}
 U_i&=\left[\binom{j+i}i\binom{l+a}i\right]^{1/2}v^i
                                      &&(0\le i\le a+l),\\
 V_i&=\left[\binom{l+a-i}{a-i}\binom{j+a}{a-i}\right]^{1/2}w^{a-i}
                                      &&(-j\le i\le a).
\end{align*}
Define
\[
 \rho(a,b,c)=
      \max_{0\le u\le\min(b,c)}\frac{\langle U,V\rangle}{\|U\|\|V\|}.
\]
It is strictly less than one. Indeed the supports differ unless
$j=l=0$. In that case proportionality would require $vw=1$,
whereas $vw=a/m<1$.

\begin{proposition}\label{prop:chainbound}
If the local degrees are $a_i,b_i,c_i$ then
\[
         |T(x,y,z)|^2\le \prod_i G(a_i,b_i,c_i)\rho(a_i,b_i,c_i).
\]
\end{proposition}

\begin{proof}
A block with one degree zero matches complementary determinant
labels in the other two inputs. We may remove all such blocks
at once by first holding the labels fixed, applying the result
on the remaining blocks, then using \eqref{eq:threeindices} to
sum the products of component norms. Each removed block has
$G=\rho=1$.

Let $Z_0$ be the unit volume partner of $z$ of degree $p+q$,
so $|T(x,y,z)|=|\langle Z_0,x\wedge y\rangle|$.
For a unit form $f$ write $[f]=f\otimes\overline f$. With
$L_e$ exterior multiplication by the orbital $e$, define on
two copies the commuting block raising operators
\[
 R_i=\sum_{e\in E_i} L_e\otimes\overline{L_e},\qquad
 D_i=R_i^*,
\]
where the sum runs over an orthonormal basis of the block $E_i$.
Operators belonging to different blocks commute also with the
adjoints, since the signs in the two copies cancel. Expanding
$x$ on the prescribed determinant basis and applying Cauchy--Schwarz
gives
\begin{equation}\label{eq:raisingtensor}
 |T(x,y,z)|^2
 \le\sum_I |\langle Z_0,e_I\wedge y\rangle|^2
 =\left\langle[Z_0],\prod_i\frac{R_i^{a_i}}{a_i!}[y]\right\rangle ,
\end{equation}
where $I$ has the given counts $a_i$.

\head{The two diagonal weights.}
On each block, omitting its subscript, use the positive operators
\[
 A=\frac1{(1+v^2)^b}\sum_{k=0}^b
       \frac{v^{2k}}{(k!)^2}R^kD^k,\qquad
 B=\frac1{(1+w^2)^c}\sum_{k=0}^c
       \frac{w^{2k}}{(k!)^2}D^kR^k .
\]
We have
\begin{equation}\label{eq:chainrotation}
 \left\langle[y],\prod_i A_i[y]\right\rangle\le1,\qquad
 \left\langle[Z_0],\prod_i B_i[Z_0]\right\rangle\le1 .
\end{equation}
For the first inequality, expanding the term with counts $k_i$
before the scalar weights gives
\[
 \left\|\prod_i\frac{D_i^{k_i}}{k_i!}[y]\right\|^2
       =\sum_{I,J}|\langle a_I y,a_J y\rangle|^2
\]
with $I,J$ of those counts. Rotate the two copies of $y$ on
the direct sum, as in \eqref{rotation}, by the matrix
\[
 (1+v_i^2)^{-1/2}\begin{pmatrix}1&v_i\\-v_i&1\end{pmatrix}
\]
on the two copies of block $i$. The degrees force equal counts
to switch in both directions in each block. Exchanging the two
lists of total size $\sum_i k_i$ contributes the sign
$(-1)^{(\sum_i k_i)^2}$, cancelling the signs from the matrices.
The resulting inner product is precisely the first expression in
\eqref{eq:chainrotation}. It is at most one by unitarity.
For the second inequality use the same argument on $z$ with the
$w_i$. Taking volume partners interchanges removal and insertion
up to signs fixed by degrees, which cancel on two copies.

\head{The operator on one chain.}
On two copies of equal local degree $n$ the commutator
$DR-RD$ equals $(m-2n)\id$ by the anticommutation relations.
For a unit vector $\xi$ of degree $u$ in each copy killed by $D$,
\[
           DR^k\xi=k(m-2u-k+1)R^{k-1}\xi .
\]
Starting from orthonormal bases of these kernels and normalizing
the nonzero powers gives orthonormal chains, from $u$ to $m-u$.
Indeed the formula gives their norms and orthogonality by
induction, and the orthogonal complement of the preceding range
of $R$ is the kernel of $D$. This construction may be made
independently on every block, since for equal degrees in the two
copies the signs from earlier blocks cancel.

The chain meets both degrees $b$ and $a+b$ exactly for
$u\le\min(b,c)$. On such a chain $R^a/a!$ between the two
normalized vectors has coefficient
\[
       \sigma=\left[\binom{j+a}a\binom{l+a}a\right]^{1/2}.
\]
The eigenvalues of $A,B$ at the two ends of this map are
\begin{align*}
 A_u&=(1+v^2)^{-b}\sum_k\binom jk\binom{l+a+k}k v^{2k}
                       =\frac{\|U\|^2}{(1+v^2)^{a+c}},\\
 B_u&=(1+w^2)^{-c}\sum_k\binom lk\binom{j+a+k}k w^{2k}
                       =\frac{\|V\|^2}{(1+w^2)^{a+b}} .
\end{align*}
For the first equality with $\|U\|^2$, use
\[
 \sum_k\binom jk\binom{d+k}k t^k
     =(1+t)^j\sum_k\binom jk\binom dk
                       \left(\frac{t}{1+t}\right)^k
\]
by Vandermonde's identity. Interchange $j,d$ on the right and
take $d=l+a$. The other formula follows by symmetry.

On the common support the product $U_iV_i$ is
$\sigma\binom ai v^i w^{a-i}$. Consequently
\[
 \frac{\sigma}{\sqrt{A_u B_u}}=
 \frac{(1+v^2)^{(a+c)/2}(1+w^2)^{(a+b)/2}}{(v+w)^a}
 \frac{\langle U,V\rangle}{\|U\|\|V\|}.
\]
The first fraction is exactly $G(a,b,c)$. Take products over
the blocks and apply Cauchy--Schwarz on the chain coefficients
in \eqref{eq:raisingtensor}, with the two diagonal weights
from \eqref{eq:chainrotation}. This proves the proposition.
\end{proof}

\subsection{The loss on a single chain}

\begin{lemma}\label{lem:chainloss}
There is an absolute constant $c_0>0$ such that for
$1\le a\le b\le c$ and $m=a+b+c$,
\[
       -\log\rho(a,b,c)\ge c_0
                    \frac{(b/m)^2}{1+ab/m}.
\]
\end{lemma}

\begin{proof}
Fix $u$ as in the definition of $\rho$. Normalize the products
$U_i V_i$ to sum to one. They give the binomial probabilities
$P_i$ on $0\le i\le a$ with parameter $\theta=b/(b+c)\le1/2$.
Let $I,J$ be independent with this law and put
$Z_i=\log(U_i/V_i)$ on the common support. If $\rho_u$ denotes
the ratio for this $u$, then
\[
 \rho_u^{-2}
 \ \ge\ \mathbb E\exp(Z_I-Z_J)
       =\mathbb E\cosh(Z_I-Z_J)\ \ge\ 1+\operatorname{Var}(Z_I).
\]
Here we dropped the nonnegative contributions outside the common
support. In particular when $j\ge1$ we can add
$P_0^2 V_{-1}^2/V_0^2$ to the last expression, and when $a=1$
and $l\ge1$ we can add $P_0^2 U_2^2/U_0^2$.

For $0\le i<a$, writing $\Delta_i=Z_{i+1}-Z_i$, we have
\begin{equation}\label{eq:chainincrement}
 \Delta_i=
 \log\frac{(a/m)(j+i+1)(l+a-i)}{(i+1)(a-i)}
 =\log\left(1+\frac{Q(i)}{(i+1)(a-i)}\right),
\end{equation}
where $Q$ is quadratic with leading coefficient
$1-a/m\ge2/3$. We write $\mu=a\theta$.
All constants implicit in the proof are absolute.

\head{Large mean.}
For $\mu\ge4$ consider $[\mu-\sqrt\mu,\mu+\sqrt\mu]$,
which lies in $[0,a-1]$. For $\mu\ge100$ remove intervals of radius
$\sqrt\mu/8$ about the real parts of the two roots of $Q$.
At most $\sqrt\mu/2$ of length is removed.
A remaining interval of length at least $\sqrt\mu/2$ has
constant sign of $Q$ and $|Q|\ge\mu/96$.
Since $(i+1)(a-i)\le2a\mu$ there, the increments have
that same sign and magnitude at least $1/(384a)$.

Each integer in the original interval has binomial probability
at least a positive constant times $1/\sqrt\mu$. Indeed
Stirling's bounds give this lower bound with a further factor
$\exp(-aD(i/a\|\theta))$, where $D$ is binary relative entropy.
The elementary bound $D(s\|t)\le(s-t)^2/(t(1-t))$, obtained
from $\log x\le x-1$, gives $aD(i/a\|\theta)\le2$.
When $\mu\ge100$, taking $I$ in the first quarter and $J$ in the last quarter
of the remaining interval thus has probability bounded below.
On this event $|Z_I-Z_J|$ is at least a positive constant times
$\sqrt\mu/a$. Hence $\operatorname{Var}(Z_I)$ is bounded below
by a positive multiple of $\mu/a^2=b/(a(b+c))$, which suffices.

For $4\le\mu<100$ the original interval contains four consecutive
integers. At one of the first three, $|Q|\ge1/3$ since the second
difference is at least $4/3$. On this step $|\Delta_i|$ is at
least a positive constant times $1/a$ and both endpoints have
probabilities bounded below by absolute constants. This gives
the same conclusion.

\head{Small mean.}
For $\mu<4$ we have $P_0\ge\exp(-8)$ and
$P_1\ge\mu P_0$. When $a\ge2$ we also have
$P_2\ge\mu^2P_0/4$. If $|\Delta_0|\ge1/8$, the terms at
zero and one give a lower bound for the variance by a positive
constant times $\mu$, which is enough since $\mu\ge b/m$.

Assume now $|\Delta_0|<1/8$. Then $(j+1)(l+a)\ge m/2$.
If $j\ge1$, the omitted contribution at $-1$ is effective since
\[
 \frac{V_{-1}^2}{V_0^2}=
       \frac{w^2 j(l+a+1)}{(a+1)^2}
       \ge \frac{c}{16ab}\ge\frac1{32\mu}.
\]
For $j=0$ we have $l=c-b$ and
$\Delta_0=\log(1-2b/m)$, so $b/m<1/8$ and $l\ge m/2$.
If $a=1$ the contribution at two now gives the desired bound,
since
\[
   \frac{U_2^2}{U_0^2}=\binom{l+1}2 v^4
                      \ge \frac18(b/m)^2 .
\]
Finally, when $a\ge2$,
\[
  \Delta_1-\Delta_0
       =\log\left(1+\frac{l}{(a-1)(a+l)}\right)
       \ge\frac1{4a}.
\]
At least one of $|Z_1-Z_0|$ and $|Z_2-Z_0|$ is therefore at
least $1/(12a)$. Using the bounds on $P_0,P_1,P_2$ gives
a lower bound for the variance by a positive multiple of
$\mu^2/a^2\ge(b/m)^2$.

In every case $\rho_u^{-2}-1$ dominates a positive constant
times $(b/m)^2/(1+ab/m)$. This last expression is at most one,
so taking logarithms and then the maximum over $u$ proves the lemma.
\end{proof}

\subsection{Summing the losses}

\begin{proof}[Proof of Theorem~\ref{thm:entropyblocks}]
On the probability simplex define the continuous function
\[
 h(t)=\tfrac12\sum_{\nu=1}^3
     \big((1-t_\nu)\log(1-t_\nu)-t_\nu\log t_\nu\big).
\]
Write $x_0=(p,q,r)/M$, so $\log G(p,q,r)=Mh(x_0)$.
In the first two coordinates the Hessian $H$ of $-2h$ has
diagonal entries $f(t_i)+f(t_3)$ and off-diagonal entry $f(t_3)$,
where $f(x)=1/x-1/(1-x)$. Both diagonal entries are positive
in the interior because $f$ decreases and $f(1-x)=-f(x)$.
Its determinant is $2/\prod_\nu(1-t_\nu)>0$.
In particular $h$ is concave. Moreover, for any tangent vector
$z_0$ written in all three coordinates,
\[
 H[z_0,z_0]\ge
 \frac{\min(t_2,t_3)}{t_1(1-t_1)}(z_0)_1^2 .
\]
Indeed the inverse entry at $(1,1)$ is
$t_1(1-t_1)(t_2+t_3-2t_2t_3)/(2t_2t_3)$.
The corresponding estimates hold after permuting coordinates.

Let $y_0$ denote the local proportions in a block of size $m$.
If any coordinate of $y_0$ is outside the interval from half to
twice the corresponding coordinate of $x_0$, then
\begin{equation}\label{eq:chainconcavity}
 h(x_0)+\dd h_{x_0}(y_0-x_0)-h(y_0)\ge c_1\alpha\beta
\end{equation}
for an absolute $c_1>0$. Take this coordinate to be the first
and put $z_0=y_0-x_0$. On the first half of the segment
$t=x_0+s z_0$ the other coordinates are at least half their
initial values. Also $(z_0)_1^2/t_1\ge (x_0)_1/4$ there, both
for an increase by a factor exceeding two and for a decrease by
more than half. Integrating the Hessian estimate on this half
with the Taylor weight $(1-s)/2$ proves \eqref{eq:chainconcavity}.
Boundary endpoints follow by continuity.

Apply Proposition~\ref{prop:chainbound} for each of the three
cyclic choices of first factor and take the geometric mean.
In each block we may use one third of the logarithmic loss from
the choice with smallest local degree, since $\rho$ is symmetric
in its last two arguments. For a block satisfying
\eqref{eq:chainconcavity} the tangent difference alone contributes
at least $c_1\alpha\beta m$ to the loss. In every remaining block,
writing $a\le b\le c$ for the sorted local degrees, we have
$a/m\le2\alpha$, $\beta/2\le b/m\le2\beta$ and $a>0$.
By Lemma~\ref{lem:chainloss} the loss is at least
a positive constant times $\beta^2/(1+\alpha\beta m)$.

On summing with the local dimensions as weights for the entropy,
the linear terms of the tangent planes cancel. This proves
\eqref{eq:entropyblocks} for fixed profiles, and hence in general
by the initial reduction.

Finally $\log(G(p,q,r)/Y_{pqr})=O(\log M)$ with an absolute
constant. Apply $\log n!=n\log n-n+O(\log(n+2))$ to the seven
factorials. Rounding the arguments in the main terms by a bounded
amount costs $O(\log M)$ also at zero. This gives the asserted
Yang bound.
\end{proof}

\section{Local particle numbers in residue classes}
\label{sec:residues}

Prescribing just the residue of the local degree allows a
superposition of many different degrees. The modulus matters here.
On blocks of full pairs the Yang example has even degree in every
block, so even a large number of parity conditions can cost nothing.
For every modulus at least three we obtain a strict loss, uniform
in the choice of residues.

Let $E_i$ be mutually orthogonal orbital blocks of dimensions
$m_i\ge1$. Their orthogonal complement is unrestricted.
Choose integers $d_i\ge3$. Keep the notation $G,\alpha,\beta,\gamma$
of Section~\ref{sec:entropyblocks}, and put
\[
   \ell_i=\min\left\{\alpha\beta m_i,
                \frac{\beta^2}{1+\alpha\beta m_i}\right\},
   \qquad
   \mathcal J=\alpha\beta\sum_i\frac{\ell_i}{(1+\log m_i)^8}.
\]
Let $A=\prod_i\mathbb Z/d_i\mathbb Z$. Each form $x$ splits
orthogonally into components indexed by the residues of its
local degrees in $A$. Let $A_x$ be the subgroup generated by
all differences of indices of nonzero components, and similarly
for $y,z$.

\begin{theorem}\label{thm:residue}
For unit forms of positive degrees $p,q,r$ with $M=p+q+r$,
\[
   |T(x,y,z)|^2\le
      |A_x\cap A_y\cap A_z|\,G(p,q,r)\exp(-c\mathcal J)
\]
with an absolute $c>0$. In particular, if on each $E_i$ at
least one of the three forms has a prescribed degree modulo $d_i$,
the group factor is one. The choice of form can vary with the
block. For $|A_x\cap A_y\cap A_z|=1$ the Yang bound holds whenever
$\mathcal J\ge C\log M$ for an absolute $C$.

If the three global proportions are fixed and the moduli belong
to a fixed finite set, one can replace $\mathcal J$ by
$\sum_i\ell_i$ with constants depending on these choices.
\end{theorem}

For example, when $p,q,r$ are bounded below by fixed positive
multiples of $M$, it suffices to impose residues on a sufficiently
large multiple of $\log M$ blocks of bounded size. If the blocks
cover the orbitals, maximum block dimension
$o(\sqrt{M}/(\log M)^{9/2})$ suffices. With fixed proportions and
a fixed finite set of moduli the latter condition becomes
$o(\sqrt{M/\log M})$. In particular, on each of many large
blocks a prescribed residue modulo three admits about a third
of the possible degrees, with arbitrary correlations among their
coefficients.

We will use two distinct actions on two copies. The raising
operator of Section~\ref{sec:entropyblocks} adds the same orbital
to both copies. Its estimate is sensitive to the angle of a
rotation that instead moves particles \emph{between} the copies.
The second action sees the residue restriction. On every
nontrivial irreducible summand two rotations generate a dense
group, after choosing one of the three global angles. The trivial
summands force the two copies to have exactly the same local
degree. The resulting collision probability is controlled by
the earlier bound for exact degrees.

\subsection{Rotation angles for all moduli}

Put
\[
    \theta_r=\arctan\sqrt{\frac{pq}{rM}},
    \qquad \theta_p,\theta_q\ \text{defined cyclically}.
\]
The two-dimensional copy space carries the rotations
\[
   R_\theta=\begin{pmatrix}\cos\theta&\sin\theta\\
                -\sin\theta&\cos\theta\end{pmatrix},
   \qquad
   J_d=\operatorname{diag}(e^{\pi i/d},e^{-\pi i/d}).
\]
Write $\pi_L$ for the $L$th symmetric power of the standard
representation of $\mathrm{SU}(2)$, in its invariant Hilbert norm.

\begin{lemma}\label{lem:residueangle}
One can choose $\theta$ from the three angles above so that for
every $d\ge3$, every $L\ge1$ and every eigenspace projection $P$
of $\pi_L(J_d)$,
\begin{equation}\label{eq:residueangle}
       \|P\pi_L(R_\theta)P\|_{\op}
          \le 1-\frac{c_1\alpha\beta}{(1+\log L)^8}
\end{equation}
with an absolute $c_1>0$. For fixed proportions and a fixed finite
set of moduli the right side may be replaced by a constant less
than one independent of $L$.
\end{lemma}

\begin{proof}
We first choose an angle at which the two rotations
$J_d,R_\theta J_d R_\theta^{-1}$ generate a dense subgroup.
For $d\ge6$ replace $J_d$ by its power with exponent
$\lfloor d/6\rfloor$, and otherwise retain $J_d$. Denote the
result by $B$. On the sphere of traceless Hermitian
two-by-two matrices, conjugation by $B$ and $R_\theta B R_\theta^{-1}$
gives rotations about axes at angle $2\theta$, both through an angle in
\[
      [2\pi/11,\pi/3]\ \cup\ \{2\pi/5,\pi/2,2\pi/3\}.
\]
We use this whole compact set of rotation angles.

\head{Finite subgroups.}
For $0<\theta<\pi/2$ the axes are distinct as unoriented
lines. An infinite closed subgroup they generate is all of
$\mathrm{SO}(3)$. Indeed an infinite closed proper subgroup
has a nonzero proper Lie algebra, necessarily a line by the
cross product, so it preserves an axis. Rotations of order at
least three preserving that axis rotate about it.
The same density then holds for the lifts in $\mathrm{SU}(2)$,
by dimension.

For clarity, consider a finite rotation group of order $h$.
In its action on the poles of all nonidentity rotations, let the
stabilizer orders of the orbits be $k_j$. Counting fixed poles gives
$\sum_j(1-1/k_j)=2-2/h$. With two orbits the group is cyclic.
With three orbits the orders are $(2,2,s)$ or $(2,3,s)$ with
$s=3,4,5$. In the first case at most one axis has order greater
than two. Thus for our distinct axes only orders three, four and
five remain. Put $u=\cos(2\theta)$. For two rotations through
$\lambda$ the absolute half-traces of the products of their lifts,
with one rotation also taken in reverse, are
\[
    \left|\cos^2(\lambda/2)\pm u\sin^2(\lambda/2)\right|.
\]
This follows by multiplying the two matrices. In a remaining
finite group both numbers must lie in
\[
 \left\{0,\tfrac12,\tfrac1{\sqrt2},
           \tfrac{\sqrt5-1}4,\tfrac{\sqrt5+1}4,1\right\}.
\]
Substitution for $\lambda=2\pi/3,\pi/2,2\pi/5$ gives respectively
$|u|\in\{1/3,\sqrt5/3\}$, $u=0$, and $|u|=1/\sqrt5$,
using $|u|<1$.

Consequently the exceptional tangents are contained in
\[
        \mathcal E=\{1,2^{\pm1/2},\varphi^{\pm1},
                     \varphi^{\pm2}\},\qquad
        \varphi=(1+\sqrt5)/2 .
\]
If $a\le b\le c$ are the three tangents, then $ab+bc+ca=1$.
Thus $a\le1/\sqrt3$. If all were exceptional, $a=\varphi^{-2}$
and $b<1/\sqrt2$ since $b^2+2ab\le1$.
For $b=a$ we obtain $c=\sqrt5/2$, and for $b=\varphi^{-1}$
we obtain $c=3-\sqrt5$. Neither belongs to $\mathcal E$.
Hence at least one angle works for every modulus.

\head{Uniform approximation.}
We give the dependence on the global proportions. For a small
absolute $\delta_0>0$, the two generators and their inverses
produce a $\delta_0$-net in $\mathrm{SU}(2)$ in operator norm
with word length at most $C_0/\sqrt{\alpha\beta}$, for a single
choice of $\theta$ valid for all the indicated $B$.

In fact, if the smallest tangent
$a=\sqrt{\alpha\beta/\gamma}$ exceeds a fixed positive threshold,
all triples range over a compact subset of the interior. Choose
the angle farthest from the exceptional angles and the two endpoints.
Its separation from this finite set is uniformly positive by the
preceding calculation. Compactness gives a uniform word length,
since every strict net inequality for a finite set of words
persists on a neighborhood.

For small $a$ choose $\theta=\arctan a$.
The word $W=R_\theta B R_\theta^{-1}B^{-1}$ has expansion
$W=I+\theta X+O(\theta^2)$ with
$X=R'_0-BR'_0 B^{-1}$.
Both $X$ and $BXB^{-1}$ belong to the plane of off-diagonal
skew-Hermitian matrices. Their norms are bounded away from zero,
and so is the sine of their angle. The one-parameter groups
they generate together have full Lie algebra. By compactness in
$B$, words in these two flows with a bounded number of factors
and bounded times already give a $\delta_0/2$-net. Replacing
$\exp(tX)$ by $W$ to the nearest integer power to $t/\theta$,
and likewise for the conjugate, costs $O(\theta)$ in norm and
$O(1/\theta)$ in length. This proves the asserted initial net
for a sufficiently small fixed threshold.

To refine the net we recall the commutator argument of
Dawson and Nielsen \cite{residueSK}. If a net of accuracy $\delta$
has length $n$, the residual after one approximation is
$\exp Z$ with $\|Z\|_{\op}=O(\delta)$. Write $Z=[X_1,X_2]$
with $\|X_i\|_{\op}=O(\sqrt\delta)$ by the cross product description
of $\mathfrak{su}(2)$. The group commutator of $\exp X_1,\exp X_2$
agrees with $\exp Z$ to $O(\delta^{3/2})$ by expansion.
Approximating each factor to $\delta$ costs another $O(\delta^{3/2})$,
since
\[
     UVU^{-1}V^{-1}-I
      =\big((U-I)(V-I)-(V-I)(U-I)\big)U^{-1}V^{-1}.
\]
Thus the next accuracy is $C_2\delta^{3/2}$ at length $5n$.
Taking $\delta_0$ sufficiently small, we reach $1/(10L)$
at length at most $C_3(1+\log L)^4/\sqrt{\alpha\beta}$, since
$\log 5/\log(3/2)<4$.

\head{Separation of eigenspaces.}
Let $b_0$ be the norm on the left of \eqref{eq:residueangle}.
A unit vector $f$ in $\operatorname{im}P$ is at distance
$\sqrt{2(1-b_0)}$ from a unit vector in
$\pi_L(R_\theta)\operatorname{im}P$, by taking principal vectors.
For each generator and its inverse the distance of the image of
$f$ from $f$ up to phase is therefore at most $2\sqrt{2(1-b_0)}$.
These errors add along a word. By irreducibility the Haar mean of
$|\langle f,\pi_L(g)f\rangle|^2$ is $1/(L+1)$. Hence for some $g$
the distance up to phase is at least $\sqrt{2-\sqrt2}$.
Approximating $g$ by the net costs at most $1/10$ on the symmetric
power, by telescoping the tensor factors. This proves
\eqref{eq:residueangle}.

For fixed global proportions and modulus the matrices have algebraic
entries. The spectral gap theorem of Bourgain and Gamburd
\cite{residueBG} gives a positive lower bound for the largest
displacement by one generator on any unit vector orthogonal to the
invariants of a unitary representation. Indeed every nontrivial
irreducible occurs in the regular representation. Apply this to
conjugation on traceless operators in the symmetric power, with
vector $|f\rangle\langle f|-\id/(L+1)$. Its Hilbert--Schmidt norm
is at least $1/\sqrt2$ and its displacement is at most
$4\sqrt{2(1-b_0)}$. This proves the final assertion of the lemma.
\end{proof}

\subsection{Coincidences of local particle numbers}

\begin{proof}[Proof of Theorem~\ref{thm:residue}]
First fix all the residues in all three forms. Let $D_*$ be the
maximum of the squared volume coefficient on the three prescribed
unit spheres and assume it is positive. Choose a maximizing triple.
By permuting the forms arrange that the angle in
Lemma~\ref{lem:residueangle} is $\theta=\theta_r$.
Use Proposition~\ref{prop:chainbound} on a single global block,
keeping the first quadratic form in \eqref{eq:chainrotation}
instead of bounding it by one. The same Cauchy--Schwarz estimate
there gives $D_*\le G(p,q,r)\sqrt{\Phi_y}$, where $v=\tan\theta$ and
\begin{equation}\label{eq:residuePhi}
   \Phi_y=(1+v^2)^{-q}\sum_k v^{2k}
           \Tr[(\gamma_y^{(k)})^2]
     =\langle y_1\wedge y_2,\bigwedge(R_\theta\otimes\id_H)
                                    (y_1\wedge y_2)\rangle .
\end{equation}
The last equality is \eqref{rotation}. Here $y_j$ denotes $y$
in copy $j$.

On the two copies of each $E_i$ the copy action decomposes
orthogonally into symmetric powers with $0\le L_i\le m_i$.
Indeed the exterior algebra on the two copies of a single orbital
is two trivial representations and the standard one. First fix
the total particle number $n_i$ in the two copies of the block,
which commutes with the copy action. On a vector with $j$ in the
first copy the element $J_{d_i}$ acts by
$\exp(\pi i(2j-n_i)/d_i)$. Thus the prescribed residue cuts out
a single eigenspace on each irreducible summand that occurs.
For different $i$ these decompositions are independent. The
remaining orbital space carries a unitary rotation with no
compression.

Regard the squared norms of the components of $y_1\wedge y_2$
in this joint decomposition as probabilities. By
Lemma~\ref{lem:residueangle} the rotation in \eqref{eq:residuePhi}
has compressed norm at most
\[
   \prod_{i:L_i>0}\rho_i,\qquad
          \rho_i=1-\frac{c_1\alpha\beta}{(1+\log m_i)^8}
\]
on each summand, reducing $c_1$ to ensure $\rho_i\ge0$.
When $L_i=0$ the diagonal torus acts trivially, so the two
local particle numbers are equal. Hence for every subset $S$
of the prescribed blocks,
\[
    \Pr\{L_i=0\text{ for }i\in S\}
       \le\sum_{\boldsymbol n}\|P_{\boldsymbol n}y\|^4
       \le\max_{\boldsymbol n}\|P_{\boldsymbol n}y\|^2 ,
\]
where $P_{\boldsymbol n}$ fixes the exact local degrees on $S$
alone. In the first inequality we used the product of the two
copies before projection, so their degree lists are independent.

Every such projection preserves the prescribed residue subspace.
Stationarity within that subspace gives
$T(x,P_{\boldsymbol n}y,z)=\|P_{\boldsymbol n}y\|^2 T(x,y,z)$.
Applying Theorem~\ref{thm:entropyblocks} to the normalized component,
with the complementary orbitals as a single extra block if necessary,
gives
\[
    \|P_{\boldsymbol n}y\|^2\le
       \frac{G(p,q,r)}{D_*}\exp\left(-\kappa\sum_{i\in S}\ell_i\right).
\]
Expanding a product with nonnegative coefficients now yields
\begin{align*}
 \Phi_y
 &\le \mathbb E\prod_i\big(\rho_i+(1-\rho_i)\mathbf1_{\{L_i=0\}}\big)\\
 &\le\frac{G(p,q,r)}{D_*}
       \prod_i\big(\rho_i+(1-\rho_i)e^{-\kappa\ell_i}\big)
 \le \frac{G(p,q,r)}{D_*}e^{-c_4\mathcal J}.
\end{align*}
Here $\ell_i\le1$. Substitution into \eqref{eq:residuePhi}
gives the required estimate for prescribed residues.
For fixed proportions and finitely many moduli, take a single
$\rho<1$ from the last assertion of the lemma instead.

Finally decompose arbitrary $x,y,z$ by their residue lists.
Let $X_a,Y'_b,Z_c$ denote the nonnegative component norms.
Their supports lie in cosets of $A_x,A_y,A_z$. The product
requires $a+b+c=t$ with $t=(m_i\bmod d_i)_i$.
We claim
\[
       \sum_{a+b+c=t}X_aY'_bZ_c
                \le |A_x\cap A_y\cap A_z|^{1/2}.
\]
Apply Cauchy--Schwarz in $b$ on its support and expand the square.
For each pair $a+c=a'+c'=t-b$ with all indices in their supports,
bound $X_a Z_c X_{a'} Z_{c'}$ by
$(X_a^2 Z_{c'}^2+X_{a'}^2 Z_c^2)/2$.
For fixed $a,c'$ all possible $a'$ differ by elements of the
triple intersection, since $a'$ determines $b$ and $c$.
Summing the squares proves the claim. The group estimate follows
by the triangle inequality. The last comparison with $Y_{pqr}$
uses $\log(G/Y_{pqr})=O(\log M)$ as before.
\end{proof}

\section{A power saving for unrestricted forms}
\label{sec:powersave}

The preceding estimates used restrictions on orbital blocks.
We now allow arbitrary unit forms and let all three degrees
grow in positive proportions.

\begin{theorem}\label{thm:powersave}
For every $\eta>0$ there is $C_{\eta}$ such that,
if $p+q+r=M$ and $\min(p,q,r)\ge\eta M$, then
\[
      D(p,q,r)\le C_{\eta}\, M^{-51/200}G(p,q,r).
\]
In particular $D(p,q,r)=O_{\eta}(M^{49/200}Y_{pqr})$.
There are no parity restrictions.
\end{theorem}

The issue with using only the rotation \eqref{rotation} is that
a determinant has rotation coefficient one at every angle.
We first show that if $y$ belongs to a maximizing triple,
then every one-particle observable is concentrated about its
mean in the state with constant occupation $q/M$. This rules out
a determinant in \emph{every} basis. We then pass to observables
of higher order. The number of orders retained in the proof
is a small positive power of $M$.

At an intermediate stage we allow states of variable particle
number. Their quadratic correlations split into a part preserving
particle number and a part changing it by two. A large second part
forces dispersion among number differences. If it is small,
the total quadratic correlation has norm bounded away from its
Gaussian maximum. In that case squaring operators of odd order
forces a loss. Both arguments use the \emph{same} covariance
estimate, obtained by changing the state in a controlled way.
The two arguments need different ranges of angles. We measure
the covariance at both scales at once. A spherical average at the larger
scale forces enough mass at a smaller angle for the odd
square to work. A tilted two-copy rotation controls the cost
of changing the state. A second rotation estimate works in
any number of copies. Its proof uses Cauchy--Schwarz repeatedly,
with more copies at each step. Applied to a third moment, it
retains the small value of the two-copy overlap itself.
These estimates give a bound on small spherical caps. A direct
sum using absolute values of Legendre coefficients would stop
at $M^{-1/4}$ at fixed angles. We pass this threshold by
using a second selection argument at the desired angle itself.
It relies on positivity to give a lower bound for the width of
a peak, then uses cancellation in an average over that width
and beyond it. The resulting bound applies at the fixed angles
in \eqref{eq:residuePhi}.

\subsection{An exponential moment at a maximizing triple}

Let $x,y,z$ be a maximizing triple of degrees $p,q,r$. In any
orthonormal basis let $I$ have probability $|x_I|^2$ on the
$p$-subsets. We claim that, for real $h_i$ with
$\max_i |h_i|\le c_\eta$,
\begin{equation}\label{eq:powerlaplace}
 \mathbb E\exp\left(\sum_i h_i
           \big(\mathbf1_{\{i\in I\}}-p/M\big)\right)
       \le \frac{G(p,q,r)}{D(p,q,r)}
                     \exp\left(C_\eta\sum_i h_i^2\right).
\end{equation}
This also applies to the other two forms by permutation.
We use $G/D\le G/Y_{pqr}\le C_\eta\sqrt M$, by the paired trial
and Stirling's bounds.

\begin{proof}[Proof of \eqref{eq:powerlaplace}]
Write $N_i$ for the average of the two occupation projections at
orbital $i$ on the two copies of the exterior algebra, and let
$R_i=L_{e_i}\otimes\overline{L_{e_i}}$.
For positive $v_i,w_i$ put $t_i=(1+v_i^2)^{-1/2}$,
$s_i=(1+w_i^2)^{-1/2}$ and
\[
 E_i=(I+v_i R_i)t_i^{1-N_i},
 \qquad F_i=(I+w_i R_i^*)s_i^{N_i}.
\]
Different orbitals commute in these formulas. Both $\prod_i E_i$
and $\prod_i F_i$ take $[f]=f\otimes\bar f$, for a homogeneous
unit $f$, to vectors of norm at most one.

Here are details allowing the angles to vary even when $f$ has
no local symmetries. In $E_i^*E_i$ the entries on double vacancy
and double occupation are one on the diagonal and $t_iv_i$ off
the diagonal, with the signs of simultaneous insertion or removal.
On single occupation the entry is $t_i$. Thus the squared norm is
the matrix coefficient on $f_1\wedge f_2$ of the product of
copy rotations with cosines $t_i$ and sines $v_it_i$. Indeed the
summand with coefficient $\bar f_A f_B f_C\bar f_D$ changes
$(C,D)$ to $(A,B)$ by toggling a common set $S$ of double
vacancies and double occupations. The corresponding rotation
changes $(C,B)$ to $(A,D)$. Its switched sets in the two directions
both have size $k=|S|/2$. When we interleave the copies, the two
reordering signs have product
\[
  (-1)^{\sum_{i>j}(A_iD_j+C_iB_j)}
   =(-1)^{k+\sum_{i>j}S_i(A_j+B_j)},
\]
where subscripts here denote indicators. This follows by
$C=A+S$, $D=B+S$ modulo two and $|A\cap S|=k$.
The factor $(-1)^k$ cancels the signs from the rotations,
leaving exactly the insertion signs. The same calculation holds
for $F_i^*F_i$ with $s_i,w_i$. This proves the norm bounds.

Use the unit volume partner $Z_0$ of $z$.
On double vacancy and double occupation $F_i^*E_i$ has matrix
\[
      \begin{pmatrix} t_i&0\\
               t_i s_i(v_i+w_i)&s_i
             \end{pmatrix}
\]
with the insertion sign understood, and on single occupation
it acts by $\sqrt{t_i s_i}$. Start with
\[
 v=\sqrt{pq/(rM)},\qquad w=\sqrt{pr/(qM)},\qquad
 t=(1+v^2)^{-1/2},\qquad s=(1+w^2)^{-1/2}
\]
and take $t_i=t f_i$, $s_i=s f_i$ for positive $f_i$ close to one.
Then expanding the inner product of $\prod_i F_i[Z_0]$ with
$\prod_i E_i[y]$ gives
\[
 1\ \ge\
 \frac{\prod_j f_j}{G(p,q,r)}
    \sum_{|I|=p} |\langle Z_0,e_I\wedge y\rangle|^2
                   \prod_{i\in I}\frac{f_i(v_i+w_i)}{v+w}.
\]
Indeed the unchanged orbitals contribute $s^qt^r$ after the
$f_j$ are removed, and
$s^q t^r(st(v+w))^p=1/G(p,q,r)$.
By stationarity the squared coefficients are $D(p,q,r)|x_I|^2$.
The logarithm of $f_i(v_i+w_i)/(v+w)$ as a function of
$\log f_i$ has derivative $-1/(vw)=-M/p$ at zero.
All parameters vary in a compact subset of the positive
ranges depending only on $\eta$. We can therefore set this
logarithm to $h_i$, with
$\log f_i=-(p/M)h_i+O_\eta(h_i^2)$. This proves the claim.
\end{proof}

\subsection{A weighted system of Clifford coefficients}

On the full exterior algebra put
\[
   c_{2j-1}=a_j+L_{e_j},\qquad c_{2j}=i(L_{e_j}-a_j).
\]
These self-adjoint Majorana operators satisfy
$c_i c_j+c_j c_i=2\delta_{ij}I$. In the following paragraphs
the coefficient space of the Clifford algebra is the exterior
algebra on $\mathbb R^{2M}$, with its standard determinant norm.
For a real $h$-form $A$ write
\[
   C_h(A)=i^{\lfloor h/2\rfloor}
               \sum_{|S|=h}A_S c_S ,
\]
where $c_S$ is the product in increasing order. This is self-adjoint.
We use $\iota_B$ for the adjoint of exterior multiplication by
$B$ in the coefficient space. For $s>0$ let
\[
   b_s=(1+s^2)^{-M/2},\qquad
   H_s(A)= b_s\sum_{k=0}^M s^k C_{2k}(A_k),
   \qquad A_k\in\bigwedge^{2k}\mathbb R^{2M}.
\]
The coefficient vector $U_s(\psi)$ of a unit state vector $\psi$
is specified by
$\langle U_s(\psi),A\rangle=\langle\psi,H_s(A)\psi\rangle$.
We denote its component of index $k$ by $U_{s,k}$.

The basic facts are
\begin{equation}\label{eq:powerbasic}
 \|U_s(\psi)\|\le1,\qquad \|H_s(A)\|_{\op}\le\|A\|,
 \qquad \|U_{s,k}\|^2\le (eMs^2/k)^k\quad (k\ge1).
\end{equation}
Indeed replace the density of $\psi$ by its parity average $\sigma$,
which leaves all these even expectations unchanged. Since
$c_j\otimes c_j$ are commuting involutions,
\[
 \|U_s(\psi)\|^2=
 \Tr\left[(\sigma\otimes\sigma)
       \exp\left(i(\arctan s)\sum_{j=1}^{2M}c_j\otimes c_j\right)\right].
\]
The odd terms vanish, and the factors of $i$ make the remaining
terms the squares of the indicated real coefficients. This proves
the first two bounds. For the last, apply the first bound at $s'=\sqrt{k/M}$,
retain index $k$ alone and compare the two weights. This gives
$\|U_{s,k}\|^2\le (1+k/M)^M(Ms^2/k)^k$.

The use of the two-copy Majorana sum here is related to the
Bell measurement of \cite{powerBell}.

If $\psi=y$ has fixed degree, this identity also gives
\begin{equation}\label{eq:powerangle}
 \|U_s(y)\|^2
   =\langle y_1\wedge y_2,\bigwedge(R_{2\arctan s}\otimes\id_H)
                                      (y_1\wedge y_2)\rangle .
\end{equation}
In fact half the Majorana sum is
$\sum_j(L_{e_j}\otimes a_j+a_j\otimes L_{e_j})$.
Multiplying its imaginary multiple by conjugation with phases
whose successive ratios on the first degree $n$ are $-i(-1)^n$
gives the skew-adjoint generator of the copy rotation. The phases
are constant on $y\otimes y$.

We use the normalized quadratic observables and their mean vector
\[
 Q_B=M^{-1/2}C_2(B),\qquad
 \langle m(\psi),B\rangle=\langle\psi,Q_B\psi\rangle .
\]
For $\|B\|=1$, $\|Q_B\|_{\op}\le1$ by orthogonal reduction of a
real skew matrix to two-by-two blocks and Cauchy--Schwarz on
their coefficients. Thus $\|m(\psi)\|\le1$.
Conjugation by the particle-number rotations $\exp(iu\mathcal N_0)$,
where $\mathcal N_0$ is total particle number, rotates each
Majorana plane and acts by exterior powers on the coefficient
space. Write $P_0$ for the projection onto its invariant subspace.
On the complexification, a component has \emph{charge} $j$ if
the rotation acts on it by $e^{iju}$. The two-form space has
only charges $0,2,-2$. At fixed particle number
$P_0U_s(y)=U_s(y)$.

\subsection{Two scales of rotation}

We use terminating decimals for a few fixed rational exponents.
In the small-cap argument set $\epsilon=1/10000$ and take
\begin{equation}\label{eq:fifthscales}
 \begin{gathered}
  1\ll T\le M^{1/3.76},\qquad R=T^{.5001},\qquad R_1=T^{.5002},\\
  B_0=\max(T^{2.253},M^{.30}),\qquad
  L_0=\max(T^{2.255},M^{.31}).
 \end{gathered}
\end{equation}
Write $H_+=T/\sqrt M$, $h=R/\sqrt M$. Let $\chi$ be a
nonnegative even smooth function supported on $[-1,1]$ and
equal to one on $[-1/2,1/2]$. Use the probability measure
\[
       \dd\nu(b)=\frac{\chi(b/H_+)\sin b\,\dd b}
                  {\int_0^{H_+}\chi(u/H_+)\sin u\,\dd u},
                        \qquad 0\le b\le H_+ .
\]
For a unit vector $\psi$ of definite parity set
$s(b)=\tan(b/4)$ and define
\[
  F_0(b)=\|P_0 U_{s(b)}(\psi)\|^2,\qquad
  F_t=\|U_{t/\sqrt M}(\psi)\|^2 .
\]
We distinguish angular and scale arguments by writing
$F_0(b)$ with parentheses and $F_t$ with a positive subscript.
At $s=0$ the coefficients are defined by continuity.
The following estimate also applies to states of varying
particle number, which will arise when changing the vector.

\begin{lemma}\label{lem:fifthcaps}
Put $N=\mathcal N_0-q$ and choose a fixed integer $d$ with
$2d\epsilon>2$, say $d=20000$. If $\langle\psi,N^{2d}\psi\rangle\le 4B_0^{2d}$,
then
\begin{equation}\label{eq:fifthcaps}
       \int F_0(b)\,\dd\nu(b)
           \le \frac{C}{h^2}\int_0^{2h} b F_0(b)\,\dd b
                        +O(T^{-2}) .
\end{equation}
\end{lemma}

\begin{proof}
Dephasing in particle number, write the resulting state as
$\sum_n p_n |y_n\rangle\langle y_n|$ with $y_n$ a unit
$n$-form whenever $p_n>0$. The coefficient vector of this
state equals $P_0 U_s(\psi)$. For each $n,m$, use the vector
$f_{nm}=(y_n)_1\wedge(y_m)_2$ in the exterior algebra on the
direct sum of two copies, and the representation
$V(g)=\bigwedge(g\otimes\id_H)$ of $\mathrm{SU}(2)$.
Here $\id_H$ denotes the identity on the original orbital
space. As in \eqref{eq:powerangle},
\[
   F_{nm}(b)=\langle f_{nm}, V(R_{b/2})f_{nm}\rangle
        =\langle U_{s(b)}(y_n),U_{s(b)}(y_m)\rangle,
     \qquad F_0(b)=\sum_{n,m}p_n p_m F_{nm}(b).
\]
The phase used there is constant on $y_n\otimes y_m$.
Crucially $F_{nm}(b)\ge0$ for $0\le b\le\pi$. Indeed its
Clifford sum is $2^M(1+s^2)^{-M}$ times the overlap of
$|y_n\rangle\langle y_n|$ with $|y_m\rangle\langle y_m|$
after multiplying each monomial of degree $k$ in the latter
by $s^k$. For $0\le s\le1$ this map is the average of
independent sign flips of the generators, each with probability
$(1-s)/2$. Each sign flip is implemented by conjugation with
the corresponding Majorana times the parity operator.

The torus weight of $f_{nm}$ is $\ell=(n-m)/2$ in the
spin convention. On a summand of spin $j\ge|\ell|$ the
coefficient is the diagonal rotation coefficient
$D_{j\ell}(b)$. Write $\omega^2=j(j+1)-\ell^2$. The facts
we need about this coefficient are
\begin{equation}\label{eq:fifthode}
 D''+\cot b\,D'+\big(\omega^2-\ell^2\tan^2(b/2)\big)D=0,
                  \qquad D(0)=1,\quad D'(0)=0 .
\end{equation}
Indeed in the symmetric power of order $2j$ the coefficient
of the original monomial of exponents $j+\ell,j-\ell$ is
\[
 \sum_{r=0}^{j-|\ell|}(-1)^r\binom{j+\ell}{r}\binom{j-\ell}{r}
           \sin^{2r}(b/2)\cos^{2j-2r}(b/2).
\]
Substitution in \eqref{eq:fifthode} gives the consecutive
coefficient ratio $-(j+\ell-r)(j-\ell-r)/(r+1)^2$.
In particular $-D''(0)=\omega^2/2$ is the squared norm of
the infinitesimal generator on the weight vector. Thus a
rotation by parameter $b$ displaces that vector by at most
$b\omega$.

First consider all the weights with $\omega h\le1/2$.
On the sphere obtained as the quotient by the torus, average
$V(g)f_{nm}$ over the cap of radius $h$ at the north pole,
using for $g$ a torus conjugate of $R_{b/2}$ sending the pole
to the point at distance $b$. In the indicated summands the
average retains at least half the norm. Its squared norm is
at most
\[
              \frac{C}{h^2}\int_0^{2h} b F_{nm}(b)\,\dd b .
\]
Indeed two points at distance $b$ give a relative matrix
which is $R_{b/2}$ up to left and right torus factors. Their
matrix coefficient has modulus $F_{nm}(b)$ by the weight
condition and positivity. For a fixed first point the area
available for the second is at most $2\pi\sin b\,\dd b$.
Summing with weights $p_n p_m$ bounds the total squared mass
in these summands by the first term on the right of
\eqref{eq:fifthcaps}.

The mass with $|\ell|>L_0$ is $O((B_0/L_0)^{2d})=O(T^{-2})$
by the moment hypothesis. In what remains we have
$\omega h>1/2$ and $|\ell|\le L_0$. On $0\le b\le H_+$ the
potential in \eqref{eq:fifthode} is at least $\omega^2/2$,
since $L_0 H_+ h=o(1)$. Hence
\[
      \left|\int D_{j\ell}(b)\,\dd\nu(b)\right|
                     \le C_r(\omega H_+)^{-2r}
\]
for every fixed positive integer $r$. To see this, put
$x=b/H_+$. Divide a smooth test by
$1-(\ell/\omega)^2\tan^2(H_+ x/2)$ and move
$\partial_x^2+H_+\cot(H_+ x)\partial_x$ onto the quotient by
integration by parts with weight $\sin(H_+ x)$. This costs
$(\omega H_+)^{-2}$ each time. The divisor and its reciprocal
have uniformly bounded derivatives of each fixed order on
$[-1,1]$. Each new test is smooth and even with uniformly
bounded derivatives, since $x^{-1}\partial_x$ preserves
even smoothness. There are no boundary terms. Use $|D|\le1$
and $\omega H_+\ge T^{1/2-\epsilon}/2$ to finish.
\end{proof}

\subsection{Tilted rotations}

Write $U=U_s(\psi)$ with $0\le s\le 1/4$. For a real two-form
$B$ of norm one define $\mathcal L_B$ by
\[
                [Q_B,H_s(D)]=H_s(\mathcal L_B D).
\]
Commuting with the Majoranas gives the skew matrix of $B$
times $2i/\sqrt M$ up to sign. On the coefficient space
$\mathcal L_B$ is its exterior derivation and is self-adjoint,
with purely imaginary entries. This definition also works at
$s=0$. A family of two-forms has bounded synthesis norm if
the matrix with these columns has bounded operator norm.
In the estimates below constants can absorb a fixed bound on
this norm.

\begin{lemma}\label{lem:fifthtilt}
For unit two-forms $B,C$,
\begin{equation}\label{eq:fifthtilt}
  \|\mathcal L_B U\|\le C_1 M^{-1/2},\qquad
  \|\mathcal L_B\mathcal L_C U\|\le C_1/M .
\end{equation}
For a family $B_1,\ldots,B_n$ of bounded synthesis norm,
writing $\mathcal L_i=\mathcal L_{B_i}$, we have
\begin{equation}\label{eq:fifthmanygrad}
  \sum_i\|\mathcal L_i U\|^2
       \le C_1(ns^2/M+\sqrt n\,s/\sqrt M).
\end{equation}
These estimates allow complex two-forms by linear extension.
For a second unit vector $\tilde\psi$ of definite parity,
put $\widetilde U=U_s(\tilde\psi)$. For a real family we
have the more precise bound
\begin{equation}\label{eq:quartergrad}
   \left|\sum_i\langle\widetilde U,\mathcal L_i^2 U\rangle\right|
      \le C_1\left(\frac{ns^2}M+
              \frac{\sqrt n\,s}{\sqrt M}
                        \sqrt{\langle\widetilde U,U\rangle}\right).
\end{equation}
\end{lemma}

\begin{proof}
We use the Majoranas $d_{1j}=c_j\otimes I$,
$d_{2j}=P\otimes c_j$ on two copies with $P$ the parity
operator. For the real case put $v=\tilde\psi\otimes\psi$ and
\[
         V=\prod_{j=1}^{2M}
             \frac{I-s d_{1j}d_{2j}}{\sqrt{1+s^2}} .
\]
The transformed generating function is
\begin{equation}\label{eq:fifthmgf}
 \langle U,e^{a\mathcal L_B}\widetilde U\rangle
       =\langle v,(I\otimes e^{aQ_B})V
                         (I\otimes e^{-aQ_B})v\rangle .
\end{equation}
Indeed the odd words have zero mean, and for even $S$,
$\prod_{j\in S}d_{1j}d_{2j}=C_S\otimes C_S$ in the notation
$C_S=i^{|S|/2}c_S$. This proves the formula by expansion.

For any real $2M$ by $2M$ matrix $A$ put
$J(A)=i\sum_{jk}A_{jk}d_{1j}d_{2k}$. We will use
\begin{equation}\label{eq:fifthhop}
 \langle v,e^{a J(A)}v\rangle\le
                   \exp(C a^2\|A\|_{\HS}^2).
\end{equation}
Use a real singular value decomposition, rotating the two
sets of Majoranas separately. Each term in the exponent
now involves a different pair of Majoranas, so these
self-adjoint terms commute. Factor out the hyperbolic cosines
of $a$ times the singular values and denote the absolute
hyperbolic tangents by $b_j$. Cauchy--Schwarz bounds the
remaining sum by the geometric mean of two expressions
\[
          \sum_{S\ {\rm even}}\prod_{j\in S}b_j\,
            |\langle\xi,c'_S\xi\rangle|^2
                         \le\prod_j(1+b_j^2)^{1/2},
\]
one for each rotated basis $c'$ and its corresponding state
$\xi=\tilde\psi$ or $\psi$. For the inequality expand
the product of the commuting unitaries
$(I+i b_j c'_j\otimes c'_j)/\sqrt{1+b_j^2}$ as in
\eqref{eq:powerbasic}. This proves \eqref{eq:fifthhop}.
In particular $\|J(A)v\|\le C\|A\|_{\HS}$ and
$\|J(A)^2v\|\le C\|A\|_{\HS}^2$ by using both signs of $a$
and retaining the second and fourth powers, respectively.

Put $Q_B$ in its real orthogonal normal form
$\sum_j q_j(2n_j-I)$, where $n_j$ is the occupation projection
and $\sum_j q_j^2=1/M$. The same change of one-form basis
in both copies preserves $V$. For each orbital the factors
of $V$ give the exterior lift of a plane rotation on the
two copies. Indeed the two Majorana products in its exponent
sum to twice the difference of the two hopping operators.
On the single occupations, the conjugated rotation in
\eqref{eq:fifthmgf} has matrix
\[
     \begin{pmatrix}r&-z e^{-x}\\z e^x&r\end{pmatrix},
   \qquad r=\frac{1-s^2}{1+s^2},\quad z=\frac{2s}{1+s^2},
                          \qquad x=2a q_j .
\]
Both double vacancy and double occupation are fixed. For
$|a|\le c\sqrt M$ this matrix factors as
\begin{equation}\label{eq:fifthplane}
   e^{uX}\begin{pmatrix}r'&-z'\\z'&r'\end{pmatrix}e^{uX},
 \qquad X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
   \tanh(2u)=(z/r)\sinh x ,
\end{equation}
where $z'=z\cosh x$, $r'=\sqrt{1-(z')^2}$. In particular
$|u|\le C s |a q_j|$. This is a direct multiplication.
The exterior lift of $X$ as an infinitesimal generator is
the sum of the two hopping operators,
\[
     \tfrac i2(d_{1,2j-1}d_{2,2j}-d_{1,2j}d_{2,2j-1}).
\]
Thus the two outside factors of the entire product are the
same operator $e^{J(A(a))}$, with
$\|A(a)\|_{\HS}\le C s |a|/\sqrt M$. The middle factor is
unitary. By Cauchy--Schwarz and \eqref{eq:fifthhop}, the modulus
of the left side of \eqref{eq:fifthmgf} is at most $\exp(C s^2a^2/M)$.
For $\tilde\psi=\psi$, taking both signs at $a=c\sqrt M$
and retaining even powers
gives $\|\mathcal L_B U\|\le C/\sqrt M$ and
$\|\mathcal L_B^2 U\|\le C/M$. Polarization gives the bound
for the symmetric product of two derivations. Their commutator
is a derivation with two-form norm $O(1/\sqrt M)$ by the
matrix commutator formula, giving \eqref{eq:fifthtilt}.

For the sum in \eqref{eq:fifthmanygrad}, differentiate the
factorization twice at $a=0$. The outside exponents are odd
in $a$, with $\|A'(0)\|_{\HS}\le Cs/\sqrt M$, and the middle
rotation is even. The terms from the outside factors are
bounded by $Cs^2/M$ by the two moment bounds following
\eqref{eq:fifthhop}. Write $D_B$ for the real skew matrix
with upper triangle the coefficients of $B$. On orbital $j$
the second derivative of the middle angle is
$4(z/r)q_j^2$, since the angle is $\arcsin(z\cosh x)$.
Consequently the contribution from these middle factors
for a family of real $B_i$ is the matrix coefficient of
$V$ times
\[
         \frac{2z}{rM}\sum_{jk}
       \left(\sum_i D_{B_i}^\top D_{B_i}\right)_{jk}d_{1j}d_{2k}
\]
up to an overall sign. Indeed each infinitesimal plane
rotation has generator equal up to sign to half the sum of
the two matched Majorana products. Rotating back turns
the squared block coefficients into $D_B^\top D_B/M$.
The positive matrix in parentheses has trace $O(n)$ and
operator norm $O(M)$. For the latter, for each unit $u$
sum $\|D_{B_i}u\|^2$ using the bounded synthesis norm and
the Hilbert--Schmidt norm squared $2M-1$ of the map
$B\mapsto D_Bu$. Hence the matrix $D=\sum_i D_{B_i}^\top D_{B_i}$
has Hilbert--Schmidt norm $O(\sqrt{nM})$.

To retain the dependence on the overlap, consider the function
\[
                  g(u)=\langle v,V e^{iu J(D)} v\rangle .
\]
Diagonalize $D$ by rotating both Majorana bases together.
If the eigenvalues are $h_j$, the new rotation has angles
$\theta_j=\arctan s+u h_j$ in place of $\arctan s$ in the
Majorana factors of $V$. For $|u|\|D\|_{\HS}\le1/4$ these
angles remain in $[-\pi/4,\pi/4]$. In particular $g(u)\ge0$,
including when some angles become negative. In fact the
expansion of $g$ is $2^M\prod_j\cos\theta_j$ times the
overlap obtained by multiplying each generator by
$\tan\theta_j$, realized by independent sign flips as in
Lemma~\ref{lem:fifthcaps}. Also
$|g''(u)|\le\|J(D)^2v\|\le C\|D\|_{\HS}^2$ by
\eqref{eq:fifthhop}. Taylor's formula in both directions,
at distance $\sqrt{g(0)}/(4\|D\|_{\HS})$, gives
\[
 |g'(0)|\le C\|D\|_{\HS}\sqrt{g(0)},\qquad
                  g(0)=\langle\widetilde U,U\rangle .
\]
When $D=0$ or $g(0)=0$ the derivative vanishes. The middle
contribution above has modulus $2z|g'(0)|/(rM)$, proving
\eqref{eq:quartergrad}. Taking $\tilde\psi=\psi$ gives
\eqref{eq:fifthmanygrad}. For later use, \eqref{eq:fifthtilt}
holds throughout $0\le s\le s_0<1$ with constants depending
on $s_0$. Indeed in its proof $r$ stays bounded below by
a positive constant, so \eqref{eq:fifthplane} still holds
by decreasing $c$. Real and imaginary parts give the
stated complex versions of \eqref{eq:fifthtilt} and
\eqref{eq:fifthmanygrad}.
\end{proof}

\subsection{A rotation estimate for any number of copies}

For a real orthogonal matrix $R'$ of size $l$ let
$\Gamma(R')=\bigwedge(R'\otimes\id_H)$ act on $l$ copies
of the exterior algebra, identified by placing the copies
in order. Write
\[
  \mathcal A(R')=\langle\psi^{\otimes l},
                   \Gamma(R')\psi^{\otimes l}\rangle,
      \qquad
  u(d)=\sqrt{M(1-d)/(1+d)} .
\]
Recall that $\psi$ has definite parity, and interpret $F_t$
at $t=0$ by continuity.

\begin{lemma}\label{lem:quartercopy}
For every $l\ge2$ and every $R'$ with nonnegative diagonal,
\[
                |\mathcal A(R')|
                  \le \max_{1\le i\le l} F_{u(R'_{ii})}.
\]
\end{lemma}

\begin{proof}
An estimate by a single Cauchy--Schwarz inequality would
give a square root of the right side. We keep the second
factor and repeat the estimate on a new rotation for which
all diagonal entries still occur in the original list.

Let $d=R'_{11}$ and write
\[
 R'=(1\oplus P)
 \begin{pmatrix}
    d & -\sqrt{1-d^2}\,e^\top\\
    \sqrt{1-d^2}\,e & D
 \end{pmatrix}
 (1\oplus Q),\qquad D=I-(1-d)ee^\top ,
\]
where $e$ is the first coordinate vector of $\mathbb R^{l-1}$
and $P,Q$ are orthogonal. Indeed align the first column and
row by orthogonal changes on the remaining coordinates.
Orthogonality leaves a separate orthogonal transformation
on the complement of $e$, which we absorb into $P$. If $d=1$
the factorization is immediate. Put
\[
 v=\Gamma(P)^*\psi^{\otimes(l-1)},\qquad
 w=\Gamma(Q)\psi^{\otimes(l-1)},\qquad
 s=u(d)/\sqrt M .
\]
The middle rotation acts on the first two copies by the
operator $V$ of \eqref{eq:fifthmgf}. Expanding and applying
Cauchy--Schwarz gives
\[
 |\mathcal A(R')|^2\le F_{u(d)}\,
       b_s^2\sum_{S\ {\rm even}}s^{|S|}
                       |\langle v,C_S w\rangle|^2 ,
\]
where $C_S$ acts on the first copy among the $l-1$ remaining
ones. The vectors $v$ and $w$ have the same definite total
parity, so all odd matrix elements vanish.

The second factor is itself the coefficient of the rotation
between the first coordinates of two groups of $l-1$ copies,
on the left vector $v\otimes w$ and the right vector
$w\otimes v$. Indeed the same expansion gives
$\langle v,C_S w\rangle\langle w,C_S v\rangle$, since the
extra parity operators from the first group cancel in every
even word. Absorbing the changes of coordinates into this
rotation gives the matrix
\[
 R''=
 \begin{pmatrix}P&0\\0&Q^\top\end{pmatrix}
 \begin{pmatrix}D&-\sqrt{1-d^2}\,ee^\top\\
       \sqrt{1-d^2}\,ee^\top&D\end{pmatrix}
 \begin{pmatrix}Q&0\\0&P^\top\end{pmatrix}.
\]
Its diagonal blocks are $PDQ$ and its transpose. The first
is precisely the submatrix of $R'$ obtained by deleting its
first row and column. Thus, with $B$ the maximum in the
statement, $|\mathcal A(R')|^2\le B|\mathcal A(R'')|$
and the new maximum is at most $B$. Iterating $k$ times
gives $|\mathcal A(R')|\le B^{1-2^{-k}}$, since every
remaining coefficient has modulus at most one. This proves
the assertion.
\end{proof}

\subsection{Short cycles and the odd square}

We next control many contractions simultaneously. We bound
the norm of a family of Clifford observables by the Schatten
norm of its coefficient matrix. We will need the exponents
three and four, obtained by expanding products on three and four
copies respectively.

In this subsection take
\begin{equation}\label{eq:sixparam}
 1\le t\le R_1,\qquad s=t/\sqrt M,\qquad K=\lceil16t^2\rceil .
\end{equation}
In particular $Ms^3\le1$ by \eqref{eq:fifthscales}.
Put $F_t^+=\max_{t\le u\le2t} F_u$. Use real coefficient vectors
unless a complexification is specified. For a unit $\psi$ of
definite parity define on the
even coefficient space the Hermitian matrix
\[
  \mathcal K_v(S,T)=
   b_s^2 s^{(|S|+|T|)/2}v^{|S\cap T|}
          \langle\psi,C_S C_T\psi\rangle,\qquad 0\le v\le1,
\]
where $C_S=i^{|S|/2}c_S$, and $v^0=1$ also at zero. Thus
$\mathcal K_1$ is the Gram matrix of
$A\mapsto H_s(A)\psi$. We claim
\begin{equation}\label{eq:sixcycle}
    \|\mathcal K_1\|_3^3\le C F_t^+,\qquad
    \|\mathcal K_v\|_4\le C .
\end{equation}
Both norms are Schatten norms.

\begin{proof}[Proof of \eqref{eq:sixcycle}]
We bound $\Tr\mathcal K_v^n$ for $n=3,4$. In the cyclic expansion
the phases cancel, leaving
\[
 b_s^{2n}\sum_{S_1,\ldots,S_n\ {\rm even}}
     \prod_{j=1}^n s^{|S_j|}v^{|S_j\cap S_{j+1}|}
                \langle\psi,c_{S_j}^*c_{S_{j+1}}\psi\rangle
\]
with subscripts taken cyclically. On the $n$ copies write $d_{j,i}$
for $c_i$ in copy $j$ multiplied by the parity operators in the
preceding copies. Distinct $d_{j,i}$ anticommute. In an even
word from one copy the extra parity operators cancel. Set
$w_{j,i}=d_{j-1,i}d_{j,i}$. We have
\[
 \prod_{i\in S_j}w_{j,i}=d_{j-1,S_j}\,d_{j,S_j}^*
\]
since reversing the second list accounts for moving it past the
first. In the product of these expressions for $j=1,\ldots,n$,
move the initial $d_{n,S_1}$ to the end. This produces the sign
$(-1)^{|S_1\cap S_n|}$ because all lists have even length.
The result, with that sign included, gives the tensor product in
the cyclic expansion.

For different $i$ the pairs $w_{j,i}$ commute across the two
indices $i$. Enforce even cardinality by averaging independent
uniform signs $\epsilon_j$ in the factors $s^{|S_j|}$. For a
fixed realization of the signs the operator in the expansion,
apart from $b_s^{2n}$, factors over $i$. The factor at index $i$,
suppressing $i$ and using increasing order in the product, is
\[
 L=\sum_{J\subseteq\{1,\ldots,n\}}
 s^{|J|}v^{e(J)}(-1)^{\mathbf1_{\{1,n\}\subseteq J}}
             \prod_{j\in J}\epsilon_j w_j ,
\]
where $e(J)$ counts the adjacent pairs in $J$ on the cycle.
Each $w_j$ is skew-adjoint with square $-I$. Two adjacent
$w_j$ anticommute and two disjoint ones commute. In $L^*L$
the linear term vanishes. At second order the adjacent products
are skew-adjoint, and the disjoint products cancel with the
cross terms from the linear part. Hence
\[
     L^*L=I+n s^2 I+O(s^3)
\]
in operator norm, uniformly in all signs and $v$. The absolute
trace under consideration is consequently bounded by
\[
   (1+s^2)^{-nM}(1+n s^2+C s^3)^M\le e^{C Ms^3}.
\]
Here we used the matrix coefficient at $\psi^{\otimes n}$.
This proves the fourth-norm estimate by taking $n=4$.

For $n=3$ and $v=1$, put $\sigma=\epsilon_1\epsilon_2\epsilon_3$.
Then $w_1w_2=-w_3$ and likewise cyclically. Including the
closing sign gives
\[
   L=(1-\sigma s^3)I+s(1-\sigma s)\sum_j\epsilon_j w_j,
 \qquad
   L^*L=d_\sigma I,\qquad
   d_\sigma=(1+s^2)^3-8\sigma s^3 .
\]
Write $a=(1-\sigma s^3)/\sqrt{d_\sigma}$ and
$b=s(1-\sigma s)/\sqrt{d_\sigma}$. Then $a^2+3b^2=1$.
The product over the $2M$ Majorana indices of
$L/\sqrt{d_\sigma}$ is $\Gamma(R')$ for a real rotation
on three copies with diagonal entries $1-4b^2$. Indeed
$aI+b\sum_j\epsilon_j w_j$ is the exponential of
$(\theta/\sqrt3)\sum_j\epsilon_j w_j$, with
$\cos\theta=a$ and $\sin\theta=\sqrt3 b$. Summing the
exponents over Majorana indices gives the infinitesimal
exterior action of a skew matrix with all three upper
entries of modulus $2\theta/\sqrt3$. This follows by the
two-copy hopping formula preceding \eqref{eq:fifthplane}.
Its rotation angle is $2\theta$ and the squared coordinates
of its fixed unit axis are all $1/3$. This gives the claimed
diagonal entries.

For sufficiently small $s$ we have
\[
      u(1-4b^2)=\frac{\sqrt{2M}\,b}{\sqrt{1-2b^2}}\in[t,2t]
\]
since the ratio to $t$ tends to $\sqrt2$. Lemma~\ref{lem:quartercopy}
therefore bounds the normalized coefficient by $F_t^+$.
The scalar $(d_\sigma/(1+s^2)^3)^M$ is bounded uniformly,
since $Ms^3\le1$. Averaging over the signs and using positivity
of $\mathcal K_1$ finishes the proof.
\end{proof}

For real columns $X_P$ of an arbitrary matrix $X$,
Schatten's inequality gives
\begin{equation}\label{eq:sixcols}
 \left(\sum_P\|H_s(X_P)\psi\|^2\right)^{1/2}
       \le C (F_t^+)^{1/6}\|X\|_3.
\end{equation}
Indeed the square pairs $\mathcal K_1$ with $XX^*$, whose
Schatten $3/2$ norm is $\|X\|_3^2$.

We will use the following consequence of \eqref{rotation} also
for coefficient vectors of mixed degree. For $A$ supported at
indices $k\le K$ let $Z_h(A)$ have columns $\iota_I A$ over the
$h$-element sets $I$. For any fixed $h$,
\begin{equation}\label{eq:sixflat}
 \|Z_h(A)\|_{\HS}^2\le C_h K^h\|A\|^2,\qquad
 \|Z_h(A)^* Z_h(A)\|_{\HS}\le C_h K^{h/2}\|A\|^2 .
\end{equation}
The first inequality counts deletions. For the second, the
Gram matrix is the sum over $k$ of the $h$-particle matrices
of $A_k$, up to conjugation. Apply \eqref{rotation} with
its parameter set to $1/K$ to each normalized nonzero component
and retain its $h$th term. The factor $(1+1/K)^{2k}$ is bounded
by $e^2$. This proves the claim by the triangle inequality.

We denote by $kA$ the vector with components $kA_k$. Write
$B_P=\iota_P A$ for two-element sets $P$. We claim
\begin{equation}\label{eq:sixodd}
 \|H_s(kA)\psi\|^2\le
 t^2\left(\sum_P\|H_s(B_P)\psi\|^2+
                    C s^4 K^{9/2}\|A\|^2\right).
\end{equation}
To prove this put $f_A(v)=\langle A,\mathcal K_v A\rangle$.
For real $A$ this is even, since at an odd intersection
the two monomials anticommute. For even $h$ we have
\begin{equation}\label{eq:sixdiff}
       f_A^{(h)}(v)=h!\,s^h\sum_{|I|=h} f_{\iota_I A}(v).
\end{equation}
Indeed a marked common list $I$ moves to the front of both
monomials with the deletion signs. Its Clifford factor $C_I$
commutes with the remaining products and has square one.
There are $h!$ orders of marking. In particular
$f_A^{(4)}(1)\ge0$ by positivity of $\mathcal K_1$.
For $h=6$, use the fourth Schatten bound from
\eqref{eq:sixcycle} with $Z=Z_6(A)$ to get
\[
 \sup_{0\le v\le1}|f_A^{(6)}(v)|
  \le C s^6 \|ZZ^*\|_{4/3}
  \le C s^6 \|Z\|_{\HS}\|Z^*Z\|_{\HS}^{1/2}
  \le C s^6 K^{9/2}\|A\|^2 .
\]
The middle inequality interpolates between the trace and
Hilbert--Schmidt norms of $ZZ^*$. Since $f_A^{(5)}(0)=0$,
the fourth derivative is bounded below throughout $[0,1]$
by $-C s^6 K^{9/2}\|A\|^2$. As $f_A'''(0)=0$, so is the third.
Thus $f_A''(v)\le f_A''(1)+C s^6 K^{9/2}\|A\|^2$.
Integrating once more and using $f_A'(0)=0$ gives
\[
           f_A'(1)\le f_A''(1)+ C s^6 K^{9/2}\|A\|^2 .
\]

Set $O_i=b_s\sum_{k\ge1}s^k C_{2k-1}(\iota_i A_k)$.
We have $2H_s(kA)=i\sum_i c_i O_i$. In the squared norm
of $O_i\psi$ we mark a common index $i$ in the products
defining $f_A(1)$. Indeed $i c_i$ times the odd monomial
after deletion recovers the even monomial with its deletion
sign, and $i c_i$ is unitary. Thus
\[
 \|H_s(kA)\psi\|^2
  \le \tfrac M2\sum_i\|O_i\psi\|^2
  =\tfrac M2 f_A'(1).
\]
Substitution of \eqref{eq:sixdiff} for $h=2$ proves
\eqref{eq:sixodd}. The sign of the fourth derivative at one
has saved us the error from four common generators.

\subsection{Simultaneous quadratic measurements}

Let $W$ act on charge $j$ by the scalar
$w_j=T^{-1}+e^{-|j|}$, or let $W=I$. In this subsection
use full coefficient vectors $U=U_s(\psi)$ and $A=WU$,
and write $\|U\|_W^2=\langle U,WU\rangle$.
We consider an orthonormal real family $B_1,\ldots,B_n$ of
two-forms, and set $Q_i=Q_{B_i}$, $\mathcal L_i=\mathcal L_{B_i}$
and $S=\sum_i Q_i^2$.

\begin{lemma}\label{lem:fifthmany}
For $s\le1/4$ and $N=\mathcal N_0-q$,
\begin{align}
 \|S\|_{\op}&\le C\sqrt n,\label{eq:sixsumsq}\\
 \left|\sum_i\langle A,\mathcal L_i^2 U\rangle\right|
           &\le C\left(ns^2/M+\sqrt n\,s\|U\|_W/\sqrt M\right),\label{eq:sixgrad}\\
 \|[S,[S,H_s(A)]]\|_{\op}
           &\le C n^{3/2}/M,\label{eq:sixdouble}\\
 \|[S,N]\|_{\op}&\le C\sqrt n,\qquad
 \|[S,[S,N]]\|_{\op}\le C n^{3/2}/\sqrt M.\label{eq:fifthnumber}
\end{align}
For $n=1$ the right side of \eqref{eq:sixgrad} may be
replaced by $C/M$.
\end{lemma}

\begin{proof}
For the first bound consider the Gram matrix of $Q_{e_P}\xi$
over coordinate pairs $P$ for a unit $\xi$. Its Hilbert--Schmidt
norm is bounded by an absolute constant. Indeed before dividing
by $M$, entries at two, one or zero common indices are means of
monomials of orders zero, two or four, up to phases. Their
squared sums are bounded by $C M^2$ in each case, by
\eqref{eq:powerbasic} at parameter $1/\sqrt M$ and multiplicities
$O(M^2),O(M),O(1)$, respectively. Pair the Gram matrix with
$\sum_i B_i B_i^*$, whose Hilbert--Schmidt norm is $O(\sqrt n)$.
This proves \eqref{eq:sixsumsq}, also with $\sum Q_i^*Q_i$
or $\sum Q_i Q_i^*$ for any complex family of bounded synthesis
norm.

The estimates of Lemma~\ref{lem:fifthtilt} also hold for
$A=WU$. Split the two-forms defining the derivations according
to their three charges $0,2,-2$. A derivation of a given
charge shifts the charge by that amount. Thus one can move
$W$ through the derivations by shifting its entries, which
remain bounded by two. Projections preserve the synthesis
bound. This proves the single-direction assertion by
Cauchy--Schwarz. For the family estimate, $WU$ is a positive
average of $U_s(e^{iu\mathcal N_0}\psi)$ with total weight
at most two. In fact the weights $e^{-|j|}$ are the Fourier
coefficients of the positive Poisson kernel on the circle
with parameter $e^{-1}$, by summing the geometric series.
The constant $T^{-1}$ adds a point mass at zero. Integrate
\eqref{eq:quartergrad} and use Cauchy--Schwarz on the square
root to prove \eqref{eq:sixgrad}.

To prove \eqref{eq:sixdouble} abbreviate $H=H_s(A)$,
$H_j=[Q_j,H]$, $H_{ij}=[Q_i,H_j]$, $T_{ij}=[Q_i,Q_j]$,
and $\{X,Y\}=XY+YX$. Then
\[
  [S,[S,H]]
    =\sum_{i,j}\{Q_i,\{Q_j,H_{ij}\}\}
                 +\sum_{i,j}\{Q_i,\{T_{ij},H_j\}\}.
\]
By \eqref{eq:powerbasic} and the two-derivation estimate,
\[
  \left(\sum_{i,j}\|H_{ij}\|_{\op}^2\right)^{1/2}
       \le Cn/M .
\]
The row and column formed by the $Q_i$ have norm $O(n^{1/4})$
by \eqref{eq:sixsumsq}. Therefore the first double sum has norm
at most $C\sqrt n$ times the last display. For the terms with
both $Q$'s on one side, use the row or column of all products
$Q_iQ_j$, of norm at most $C\sqrt n$. For terms with one on
each side, the block matrix $(H_{ij})$ has norm at most the
displayed square sum.

For fixed $j$ the matrices $\sqrt M\, T_{ij}$ are quadratic
observables of a complex family of bounded synthesis norm.
Indeed the commutator corresponds to the commutator of the
two skew matrices, up to an absolute factor after this rescaling.
The row and column of $T_{ij}$ with fixed $j$ thus have norm
$O(n^{1/4}/\sqrt M)$. Since
$\|H_j\|_{\op}\le C/\sqrt M$,
the second double sum is bounded by $C n^{3/2}/M$.
For the first estimate of \eqref{eq:fifthnumber}, $S$ has
only shifts of particle number of size at most four. Its
individual shift components have norm at most $\|S\|_{\op}$
by averaging against a character. The second estimate follows
by using $N$ in place of $H$ in the same double commutator.
Here $\|[Q_j,N]\|_{\op}\le C$ and
$\|[Q_i,[Q_j,N]]\|_{\op}\le C/\sqrt M$, since the first is
a quadratic observable with bounded two-form norm and the
second has two-form norm $O(1/\sqrt M)$.
\end{proof}

The quadratic measurement will be used either with $n=1$
or with $n\ge n_0=\lceil C_0 T^{1.5}\rceil$, where $C_0$ is a
large absolute constant. Let $\lambda$ be a small absolute
constant in the former case, and set $\lambda=T^{.75}/n$ in the latter.
For the state $\psi$ put
\[
 \begin{gathered}
 a_i^2=2\|Q_i\psi\|^2+n^{-1/2},\qquad d_0=\sum_i a_i^2,\\
 R_{i,\pm}=\sqrt{\lambda/2}\,(a_i I\pm Q_i),
 \qquad R_*=(I-\lambda(d_0 I+S))^{1/2}.
 \end{gathered}
\]
Take $a_i>0$. Then $d_0+\|S\|_{\op}\le C\sqrt n$
by \eqref{eq:sixsumsq}. We arrange $\lambda(d_0+\|S\|_{\op})
\le1/4$. The transformations $R_l$ are self-adjoint and their
squares sum to $I$. The outcome probabilities $p_l=\|R_l\psi\|^2$
satisfy
\[
       p_*\ge3/4,\qquad c\lambda a_i^2\le p_{i,\pm}
                                   \le C\lambda a_i^2 ,
\]
since $\|Q_i\psi\|\le a_i/\sqrt2$.

We will use the penalty $J=(N/B_0)^{2d}$, where $d$ is the
integer in Lemma~\ref{lem:fifthcaps}. Here and below constants
may depend on $\epsilon$. Suppose $\langle\psi,J\psi\rangle\le4$
and put
\[
   \rho=T^{-1}+\langle\psi,J\psi\rangle,\qquad
   B_*=B_0\rho^{1/(2d)}.
\]
Then $\langle\psi,N^{2d}\psi\rangle\le B_*^{2d}$. We have
\begin{equation}\label{eq:fifthpen}
 \frac1\lambda\left|\sum_l
        \langle\psi,[R_l,[R_l,J]]\psi\rangle\right|
     \le C\rho^{1-1/d}\left(\frac n{B_0^2}
                 +\frac{\lambda n^{3/2}}{B_0\sqrt M}\right).
\end{equation}
For details, expand $[S,[S,N^{2d}]]$ by the product rule.
Every term has either one $[S,[S,N]]$ and $2d-1$ copies of
$N$, or two $[S,N]$ and $2d-2$ copies of $N$. These
commutators change particle number by at most eight.
In a matrix coefficient against $\psi$, $a\le2d$ copies of
$N$ among factors of fixed bounded shifts cost at most
$C_d B_*^a$ times the product of their operator norms.
Indeed split into shifts, commute the copies of $N$ outwards
by adding the scalar shifts, and place at most $d$ powers on
each side. The assertion follows by Cauchy--Schwarz and
the moment bound. Thus after division by $B_0^{2d}$ the
two types cost $C \rho n^{3/2}/(B_*\sqrt M)$ and $C \rho n/B_*^2$
respectively by \eqref{eq:fifthnumber}.
For the individual $Q_i$ the identical argument costs
$C\rho/B_*^2$. Here we use $1\le B_*\le M$ and the sharper estimate
$\|[Q_i,[Q_i,N]]\|_{\op}\le C/M$. Indeed the skew matrices
of $Q_i$ and $[Q_i,N]$ have Hilbert--Schmidt norm at most
$C/\sqrt M$ in the unnormalized Clifford convention.
The trace norm of their matrix commutator is thus at most
$C/M$ by Cauchy--Schwarz. Orthogonal reduction of this real
skew matrix (up to a scalar phase) bounds the operator norm
of its Clifford quadratic by its trace norm.
Since $\rho\le5$, both factors $\rho/B_*^k$ for $k=1,2$
are at most $C\rho^{1-1/d}/B_0^k$.

For $R_*$ expand the convergent square-root series in
$D=\lambda(d_0 I+S)$. The double commutator between powers
of degrees $u,v\ge1$ has $uv$ terms with
$\lambda^2[S,[S,J]]$ between powers of $D$ of total degree
$u+v-2$. Each such power $D^p$ has shifts at most $4p$
and norm at most $4^{-p}$. In the preceding argument this
adds a factor at most $C_d(1+u+v)^{2d+2}4^{2-u-v}$ from
the shifts, scalar translations and norms, which is summable
with $uv$. This proves \eqref{eq:fifthpen}. The same series
without any shifts, using the operator norm in
\eqref{eq:sixdouble}, gives
\begin{equation}\label{eq:fifthres}
   \|[R_*,[R_*,H_s(A)]]\|_{\op}
                       \le C\lambda^2 n^{3/2}/M .
\end{equation}

\subsection{Selecting a state at both scales}

Let $W$ now denote the weight $w_j=T^{-1}+e^{-|j|}$,
and write $\|D\|_W=\|W^{1/2}D\|$. At the smaller angle we
need a large derivative when the squared norm is small.
A power just above one of the norm itself gives this gain
and keeps strict convexity. Set $\beta=1/2+\epsilon$ and
consider the functional
\begin{equation}\label{eq:fifthpotential}
 \begin{split}
  \mathcal F(\psi)
    &= \int\|U_{s(b)}(\psi)\|_W^2\,\dd\nu(b)
       + T^{-1}\max_{1\le t\le R_1}(\phi(t)F_t)^\beta
       -\langle\psi,J\psi\rangle,\\
  \phi(t)&=\min\{(t/(3R))^2,(t/(3R))^{-30000}\}.
 \end{split}
\end{equation}
All states in this argument have definite parity.
The integral is bounded above by
\[
       T^{-1}+C\int F_0(b)\,\dd\nu(b).
\]
Indeed the Fourier coefficients of the overlap of $U_s$
with its charge rotation are $\|P_j U_s\|^2$. This overlap
is nonnegative, by the sign-flip argument used in
Lemma~\ref{lem:fifthcaps} for the two states $\psi$ and
$e^{iu\mathcal N_0}\psi$. Thus each coefficient is bounded
by the zeroth one.

Call a unit vector admissible if it is obtained from $y$ in
the maximizing triple by at most $M^{.8}$ of the single-direction
measurement outcomes in the preceding subsection, normalizing
after each outcome, and it satisfies
$\langle(\mathcal N_0-q)^{2d}\rangle\le4M^{.29\cdot 2d}$.
Here $d=20000$ throughout. This class includes $y$ itself.
We prove the uniform bound
\begin{equation}\label{eq:fifthaim}
     \int \|P_0 U_{s(b)}(y')\|^2\,\dd\nu(b)\le C_{\eta}/T
\end{equation}
for every admissible $y'$. The penalty at $y'$ is at most
$4M^{-.01\cdot 2d}=o(T^{-1})$. We may assume that the left
side is greater than $11/T$, so $\mathcal F(y')>10/T$.
Starting from $y'$, allow any of the preceding quadratic
measurement outcomes, changing $\psi$ to $R_l\psi/\sqrt{p_l}$
if this increases $\mathcal F$ by more than
\[
                  \Delta=T^{-3.759}\mathcal F(\psi).
\]
Since $\mathcal F\le3$, we stop after at most
$C T^{3.759}\log T$ changes. At every step
$\langle\psi,J\psi\rangle\le3$.

\head{Control of invariant quadratic observables.}
Take any observable
\[
 Q_0=M^{-1/2}\sum_j b_j(2L_{e_j}a_j-I),\qquad
        \sum_j b_j^2=1,\qquad |b_j|\le2/\sqrt M
\]
in any orbital basis. Put $u=\alpha M$ with a sufficiently
small $\alpha>0$ depending on $\eta$. As the generator
eigenvalues of the commutator with $Q_0$ have modulus at most
$4/M$, the similarity transform by $e^{uQ_0}$ acts on two-form
coefficients with norm at most $e^{8\alpha}$. Thus after the
transform the $Q_i$ are quadratic observables of a complex
family with bounded synthesis norm. By the row and column
estimates in the proof of \eqref{eq:sixsumsq}, the transformed
$S$ has operator norm $O(\sqrt n)$. Increasing $C_0$ and
decreasing the choice of $\lambda$ for $n=1$ if necessary,
the square-root series for $R_*$ remains bounded after this
similarity transform. All transformed quadratic outcomes
therefore have bounded operator norm, with normalization
cost at most a polynomial in $M$ by the bounds on $p_l$.
Set $\nu_0=(2q/M-1)\sum_j b_j/\sqrt M$. Applying
\eqref{eq:powerlaplace} with $4u b_j/\sqrt M$ gives
\[
     \log\|e^{u(Q_0-\nu_0)}y\|
                       \le C_\eta\log M+C_\eta u^2/M .
\]
Propagate this estimate one transformation at a time.
Jensen's inequality at the terminal state gives
\[
   \langle\psi,Q_0\psi\rangle-\nu_0\le
      C_\eta\alpha+
      \frac{C_\eta}{u}(M^{.8}+T^{3.759}\log T)\log M
            \le\eta .
\]
The $M^{.8}$ term covers the initial changes from $y$ to $y'$.
Choose $\alpha$ small and then $M$ large, by
\eqref{eq:fifthscales}. Every invariant real two-form is diagonal in
some orbital basis, since its skew matrix commutes with the
complex structure. If $\|P_0m\|>1-\eta$, apply this to the
unit two-form $P_0m/\|P_0m\|$. In such a basis each coefficient
has modulus at most $1/(\sqrt M\|P_0m\|)$ by the bound on the
individual occupation numbers. These coefficients therefore
satisfy the size condition for $Q_0$. As $|\nu_0|\le1-2\eta$,
we get a contradiction.

\head{The smaller angle.}
Hereafter $\psi$ is the terminal state. Write
$\mathcal F=\mathcal F(\psi)$ and choose any maximizing $t$
in the second term of \eqref{eq:fifthpotential}. Set
$\phi=\phi(t)$ and $F=F_t$. Then
\begin{equation}\label{eq:fifthlower}
  \phi F\ge \frac{c(\mathcal F+\rho)}{\log T},
  \qquad t^2F\ge\frac{c T^{2\epsilon}}{\log T}.
\end{equation}
Indeed the integral of $F_0$ against $\nu$ is at least
$c(\mathcal F+\rho)$, by the upper bound for the integral in
\eqref{eq:fifthpotential} and $\mathcal F>10/T$. Apply
Lemma~\ref{lem:fifthcaps}. On $[0,2h]$ use $v=\sqrt M\tan(b/4)$,
so that $F_0(b)\le F_v$ and $b\,\dd b/h^2\le C v\,\dd v/R^2$.
The contribution from $v<1$ is $O(R^{-2})=o(T^{-1})$.
In the remaining range $1\le v\le3R$ use
$v^2F_v\le 9R^2\phi F$ and integrate $\dd v/v$.
This proves \eqref{eq:fifthlower}. In particular $t$ tends
to infinity, and $t\sqrt F$ grows faster than any fixed
power of $\log T$. Also $2t\le R_1$, since the weight
$\phi$ on $[R_1/2,R_1]$ is $O(T^{-3})$. Extending the
maximum past $3R$ with a decreasing weight ensures that
\begin{equation}\label{eq:quarterplus}
      F_t^+\le 2^{30000}F,
\end{equation}
since $\phi(u)\ge 2^{-30000}\phi(t)$ for $t\le u\le2t$.

\head{The measured covariances.}
For a real two-form $B$ define the full coefficient vector
$C_s(B)$ by
\[
 \langle C_s(B),D\rangle
     =\tfrac12\langle\psi,\{Q_B,H_s(D)\}\psi\rangle
        -\langle B,m\rangle\langle U_s,D\rangle .
\]
The notation $C_s(B)$ for this covariance map will only be
used with a parameter $0<s<1$, in distinction
to the homogeneous Clifford operators $C_k$.
Set
\[
     \gamma=\frac{\beta(\phi F)^\beta}{TF},\qquad
     n_1=\left\lceil T^{5.1}\right\rceil,\qquad
      b_0=\sqrt{F\log T}+T^{-.25}.
\]
By \eqref{eq:fifthlower},
\begin{equation}\label{eq:twogamma}
        \gamma\le1,\qquad \gamma^{-1}\le C F T^{1.5002}.
\end{equation}
For an orthonormal family of $n$ real directions at the
terminal state, we will prove
\begin{align}
 \int\|C_{s(b)}(B_1)\|_W^2\,\dd\nu(b)
  &+\gamma\|C_{t/\sqrt M}(B_1)\|^2
       \le C T^{-3.759} \quad (n=1),\label{eq:fifthsingle}\\
 \gamma\min_{i\le n}\|C_{t/\sqrt M}(B_i)\|^2
  &\le C\left(F T^{-4.505}
             +n^{-1/2}T^{-2.76}b_0\right),
                  \quad n_0\le n\le n_1 .\label{eq:fifthjoint}
\end{align}

At either angle let $U_l$ denote the full coefficient vector
at the normalized outcome. Write $U=U_s(\psi)$ and
$D_l=U_l-U$, with their dependence on the parameter implicit.
The signs in the measurement give
\begin{equation}\label{eq:twosign}
       p_{i,+}D_{i,+}-p_{i,-}D_{i,-}=2\lambda a_i C_s(B_i).
\end{equation}
Since $p_{i,+}+p_{i,-}\le C\lambda a_i^2$, this gives
\[
       c\lambda\|C_s(B_i)\|_W^2
             \le \sum_{\pm}p_{i,\pm}\|D_{i,\pm}\|_W^2
\]
also with $W=I$. At the larger scale use the exact identity
\[
 \sum_l p_l\|U_l\|_W^2-\|U\|_W^2
     =\sum_l p_l\|D_l\|_W^2
       -\sum_l\langle\psi,[R_l,[R_l,H_s(WU)]]\psi\rangle .
\]
For the signed outcomes the last sum, divided by $\lambda$,
gives exactly $\sum_i\langle WU,\mathcal L_i^2U\rangle$,
by self-adjointness of the derivations. The remaining term
is bounded by \eqref{eq:fifthres}.

At the smaller scale $s=t/\sqrt M$ we instead use
\begin{equation}\label{eq:twoconvex}
 \frac{\phi^\beta}T
    \left(\|U+D_l\|^{2\beta}-\|U\|^{2\beta}\right)
  \ge 2\gamma\langle U,D_l\rangle+
                 c_\epsilon\gamma\min(\|D_l\|^2,F).
\end{equation}
Indeed $\|U\|^2=F$. Within distance $\sqrt F/2$ of $U$
the Hessian on the left is at least $c_\epsilon\gamma I$
because $2\beta>1$. Beyond this ball apply convexity along
the ray to the difference after subtracting its tangent.
Averaging the linear term produces the same negative double
commutator with $W=I$ and multiplier $\gamma$.

Use this fixed maximizing $t$ when comparing potentials.
The expected increase of the first two terms of
\eqref{eq:fifthpotential} is at most $\Delta$ plus the
expected increase of the penalty, since maximizing again at
each outcome could only increase the potential. The penalty
increase is minus one half the double commutator sum in
\eqref{eq:fifthpen}. Hence, writing $D_l(b)$ and $D_l[t]$
for the two scales, we obtain
\begin{align*}
 \mathcal D_n
   &=\frac1\lambda\sum_l p_l
      \left(\int\|D_l(b)\|_W^2\,\dd\nu(b)
                  +\gamma\min(\|D_l[t]\|^2,F)\right)\\
   &\le C\left(\frac\Delta\lambda+
          \frac{n T^2}{M^2}+\frac{\sqrt{n F\log T}\,T}{M}
        +\frac{\lambda n^{3/2}}M
        +\rho^{1-1/d}\left(\frac n{B_0^2}
             +\frac{\lambda n^{3/2}}{B_0\sqrt M}\right)\right).
\end{align*}
Here we used \eqref{eq:sixgrad}, $s\le CT/\sqrt M$ and
$\gamma\le1$. For the second term of \eqref{eq:sixgrad}
at the larger scale we used Cauchy--Schwarz and
\[
   \int\|U_{s(b)}\|_W^2\,\dd\nu(b)
          \le \mathcal F+\rho\le C F\log T
\]
by \eqref{eq:fifthlower}. At the smaller scale the norm
is $\sqrt F$. For $n=1$ the single-direction version of
\eqref{eq:sixgrad} gives
$\mathcal D_1\le C(\Delta+1/M+1/B_0^2)\le C T^{-3.759}$.
For $n\ge n_0$, use $\lambda=T^{.75}/n$,
$\mathcal F+\rho\le C F\log T$ and $\rho^{-1/d}\le T^\epsilon$
in the preceding bound. The first term is bounded by
$Cn F T^{-4.509}\log T$, and the term with $n/B_0^2$ by
$Cn F T^{-4.506+\epsilon}\log T$. Both terms containing
$\lambda n^{3/2}$ are $O(\sqrt n\,T^{-3.01})$. Thus
\[
 \mathcal D_n\le C\left(n F T^{-4.505}
                          +\sqrt n\, T^{-2.76}b_0\right).
\]

It remains to remove the minimum in \eqref{eq:twoconvex}
for sufficiently many outcomes. Call an index bad if
$\|D_{i,\pm}[t]\|^2>F$ for at least one sign. Every bad
index costs at least $c\gamma F/\sqrt n$ in $\mathcal D_n$,
since $a_i^2\ge n^{-1/2}$. In both ranges above,
\[
          \frac{\mathcal D_n}{\gamma F\sqrt n}=o(1).
\]
Indeed for $n_0\le n\le n_1$ it is bounded by a constant
times $T^{1.5002}(\sqrt n\,F T^{-4.505}
+T^{-2.76}b_0)$, and $\sqrt n\le2T^{2.55}$.
At least half the indices are therefore good. Sum the
consequence of \eqref{eq:twosign} for the good indices to
obtain \eqref{eq:fifthsingle} and \eqref{eq:fifthjoint}.

\head{Comparison with contractions.}
For $v=s\sqrt M>0$ set
\[
 E_s(B)=v^{-1}\iota_B U_s-\langle B,m\rangle U_s .
\]
Only zero or two common generators survive in the symmetric
product of $Q_B$ with an even Clifford word, both with
positive sign after taking the exterior permutation into
account. Consequently
\[
 \langle C_s(B)-E_s(B),D\rangle
            =(v/M)\sum_{k=1}^M\langle U_{s,k-1},\iota_B D_k\rangle.
\]
For a unit two-form the exterior multiplication operator
on index $k$ has norm at most $C\sqrt{k+1}$, by iterating
$[\iota_B,\iota_B^*]\le I$ from Lemma~\ref{wick}.
Using \eqref{eq:powerbasic} for the terms with
$k>16(1+v^2)$ gives
\begin{equation}\label{eq:fiftherr}
 \|E_s(B)-C_s(B)\|\le C v(1+v)/M .
\end{equation}
This extends to complex two-forms by using the antilinear
extension of the maps, with $\langle B,m\rangle$ antilinear
in $B$.

\subsection{The quadratic mean at the terminal state}

We show that the mean $m=m(\psi)$ must have a large
component changing particle number. The small-angle calculation
uses $s=t/\sqrt M$ and $K=\lceil16t^2\rceil$ at the $t$
chosen in \eqref{eq:fifthlower}. Write $A$ for the truncation
of $U_s$ to $k\le K$ and put
\[
     E(B)=t^{-1}\iota_B A-\langle B,m\rangle A .
\]
We first prove the Schatten estimate
\begin{equation}\label{eq:fifthschatten}
                           \|E\|_3=o(F^{5/6}).
\end{equation}
By \eqref{eq:powerbasic} and \eqref{eq:fiftherr},
$\|E(B)-C_s(B)\|\le C(t^2/M+e^{-c t^2})$ on unit
two-forms. Indeed the sum of the squared norms of the deleted
tail terms is bounded by the convergent tail of
$C(k+1)\,(e t^2/k)^k$. Thus the per-column squared error is
$O(T^{-5.519})$ by \eqref{eq:fifthlower} and
\eqref{eq:fifthscales}. Let $z_j$ be the decreasing singular
values of $E$. By \eqref{eq:fifthsingle} and
\eqref{eq:twogamma},
\[
                    z_1^2\le C F T^{-2.258}.
\]
Apply \eqref{eq:fifthjoint} to the first $j$ real right
singular vectors. Every one has image norm at least $z_j$
under $E$, so for $n_0\le j\le n_1$ we have
\[
  z_j^2\le a+b/\sqrt j,\qquad
  a=C F^2 T^{-3.004},\qquad b=C F T^{-1.259} b_0.
\]
The error is absorbed in $a$ since $F\ge c/(T\log T)$.
Also $D_0=\sum_j z_j^2\le C t^2 F$ since
$\sum_P\|\iota_P A\|^2\le C K^2 F$ by counting pair deletions.
Hence
\[
 \sum_j z_j^3
    \le n_0 z_1^3+\sqrt{2a}\,D_0+C b\sqrt{D_0}
                            +D_0^{3/2}/\sqrt{n_1}.
\]
For the third term restrict to $z_j^2>2a$ and $n_0\le j\le n_1$.
Use $z_j^2\le2b/\sqrt j$ up to $(D_0/b)^2$, and thereafter
$z_j\le\sqrt2 b/\sqrt{D_0}$. If $D_0<b$ use $D_0^{3/2}$.
For $j>n_1$ use $z_j^2\le D_0/n_1$.

The four terms in order are bounded by constants times
\[
  F^{3/2} T^{-1.887},\quad
  F^2 T^{-.5016},\quad
  F^{3/2} T^{-.7588} b_0,\quad
  F^{3/2} T^{-1.0494}
\]
using $t\le R_1$. All are $o(F^{5/2})$ since $F\ge c/(T\log T)$
and $b_0=\sqrt{F\log T}+T^{-.25}$.
This proves \eqref{eq:fifthschatten}.

\head{Locating the degree of the coefficient vector.}
Write $X=H_s(A)$, and $kA$ for the vector with components
$kA_k$. Its image under the same map satisfies
\begin{equation}\label{eq:fifthloc}
   \|H_s(kA)\psi-t^2 X\psi\|=o(t^2 F),
        \qquad \|X\psi\|\ge F-O(e^{-ct^2}).
\end{equation}
The second assertion follows by taking the expectation.
For the first, comparing \eqref{eq:powerbasic} at $s$ and
$s e^{u/2}$ gives for $|u|\le1$
\[
   \sum_k e^{u(k-t^2)}\|U_{s,k}\|^2
        \le e^{-u t^2}
           \left(\frac{1+s^2 e^u}{1+s^2}\right)^M
        \le \exp(C u^2 t^2+C t^4/M).
\]
By \eqref{eq:fifthlower}, $t$ is larger than any fixed power
of $\log T$. Choosing $u$ of either sign at scale
$\sqrt{\log T}/t$ shows that the squared mass outside
$|k-t^2|\le C' t\sqrt{\log T}$ is $O(T^{-20})$ for $C'$
large enough. As $A$ is supported at $k\le K$, this gives
\[
 \|(k-t^2)A\|\le C t\sqrt{F\log T}+O(K T^{-10})=o(t^2 F).
\]
Apply \eqref{eq:powerbasic}. The use of the vector estimate
in \eqref{eq:fifthloc}, instead of an estimate of the mean
degree alone, keeps the same norm $\|X\psi\|$ on both sides
of the next comparison.

\head{The odd square at the smaller angle.}
For each coordinate pair $P$,
$\iota_P A=t m_P A+t E(e_P)$.
By \eqref{eq:quarterplus} and \eqref{eq:fifthschatten},
$(F_t^+)^{1/6}\|E\|_3=o(F)$. Using \eqref{eq:sixcols} in
\eqref{eq:sixodd} gives
\begin{align*}
  \|H_s(kA)\psi\|
     &\le t^2\left(\|m\|\|X\psi\|+o(F)
                   +C s^2 K^{9/4}\sqrt F/t\right)\\
     &\le t^2\left(\|m\|\|X\psi\|+o(F)\right).
\end{align*}
Indeed $t^{11/2}/(M\sqrt F)=o(1)$ by the scale bounds.
By \eqref{eq:fifthloc}, $\|m\|\ge1-o(1)$. We already know
$\|P_0m\|\le1-\eta$, so $\|(I-P_0)m\|\ge\eta/2$ for
sufficiently large $T$.

\head{Charge dispersion at the larger angle.}
Take $B$ to be the normalized charge-two component of $m$.
The opposite charges are complex conjugates, so
$|\langle B,m\rangle|\ge\eta/(2\sqrt2)$.
We now use full vectors $U=U_{s(b)}$ and write
$v=\sqrt M s(b)$, $a=\iota_B$ and
$\zeta=v\langle B,m\rangle$. By \eqref{eq:fifthsingle},
$W\ge I/T$ and \eqref{eq:fiftherr},
\[
  \int \|(a-\zeta)U\|^2\,\dd\nu(b)
      \le C T^2\big(T^{-2.759}+T^4/M^2\big)
      \le C T^{-.759} .
\]
Here we used real and imaginary parts of the unit two-form.
Write $e(b)=\|(a-\zeta)U\|$. Since $[a,a^*]\le I$,
we have $\|(a^*-\bar\zeta)U\|\le1+e(b)$.
For each even charge $j$ let $P_{\ge j}$ project onto all
charges at least $j$. As $a$ lowers charge by two,
$[a,P_{\ge j}]=aP_j$. In the expectation of this commutator
the scalar terms cancel, so $|\langle U,aP_j U\rangle|
\le1+2e(b)$. The adjoint estimate gives
\[
       |\zeta|\|P_j U\|^2\le 2+3e(b).
\]
On $v\le1$ the measure has mass $O(T^{-2})$.
On $v\ge1$ the integrals of $v^{-1}$ and $v^{-2}$ are
$O(1/T)$ and $O(T^{-2}\log T)$ respectively, by the density
bound $C v\,\dd v/T^2$. Thus the integral of $e(b)/v$ there
is $O(T^{-1.3795}\sqrt{\log T})$ by Cauchy--Schwarz.
Thus every charge contributes squared mass $O_\eta(1/T)$
on average. Summing against $e^{-|j|}$ and using
$\|U\|\le1$ proves $\mathcal F(\psi)\le C_{\eta}/T$.
This bounds the initial value as well and proves
\eqref{eq:fifthaim}.

\subsection{Local averages away from the poles}

Write $\mu$ for the probability distribution of $(j,\ell)$
given by the dephased spin expansion in Lemma~\ref{lem:fifthcaps}.
Thus $F_0(b)=\int D_{j\ell}(b)\,\dd\mu(j,\ell)$. In this
subsection the state is any admissible vector. The argument
using squared norms of cap averages in that lemma, with
radius $T/(4\sqrt M)$, gives by \eqref{eq:fifthaim}
\begin{equation}\label{eq:beyondsmall}
     \mu\{j\le J\}\le C_\eta\big(M^{-1/3.76}+J/\sqrt M\big)
                        \qquad (J\ge1).
\end{equation}
Indeed for $T\le M^{1/3.76}$ the displacement in the cap
is at most $1/2$ on the spins $j\le\sqrt M/T$. The distance
between two cap points is at most $H_+/2$, where
$\chi(b/H_+)=1$. Choose $T=\min(M^{1/3.76},\sqrt M/J)$,
using the trivial bound when this is bounded.

Fix a compact interval $I\subset(0,\pi)$. For the rest of
the proof constants may depend on $I$ and $\eta$. We use
the estimates, uniformly on a slightly larger compact interval,
\begin{equation}\label{eq:beyondwigner}
   |D_{j\ell}(b)|\le Cj^{-1/4},\qquad
   |D_{j\ell}(b)|\le Cj^{-1/2}\quad (|\ell|\le c_I j)
                     \qquad (j\ge1).
\end{equation}
To prove them let $c=\cos(b/2)$, $s'=\sin(b/2)$ and
$a=|\ell|/j$. If $a=1$ the coefficient is $c^{2j}$.
Otherwise set $r=\sqrt{(1-a)/(1+a)}$. By the binomial
expansion in Lemma~\ref{lem:fifthcaps}, $D_{j\ell}$ is the
mean over $\theta$ of
\[
       (c+s' r e^{i\theta})^{j(1+a)}
       (c-s' r^{-1} e^{-i\theta})^{j(1-a)}.
\]
Let $U,V$ denote the respective moduli of the two bases,
and $P=(1+a)/2$, $Q=(1-a)/2$. Then $PU^2+QV^2=1$. Thus
the integrand has modulus at most
\[
       (PU+QV)^{2j}=\big(1-PQ(U-V)^2\big)^j .
\]
Subtracting the two squares and using
$U+V\le 2c+2s'/\sqrt{1-a^2}$ gives
\[
   \sqrt{PQ}\,|U-V|
       \ge \frac{s'\,|c\sqrt{1-a^2}\cos\theta-s'a|}
                   {c\sqrt{1-a^2}+s'} .
\]
If $a$ is sufficiently close to one, the decay is exponential.
Otherwise the modulus is at most $\exp(-c'j(\cos\theta-x)^2)$
for $x=s'a/(c\sqrt{1-a^2})$ and a fixed $c'>0$. The distribution
of $\cos\theta$ assigns $O(\sqrt h)$ to every interval of
length $h\le1$, and $O(h)$ to those in a compact subinterval
of $(-1,1)$ by its density. Applying these bounds on successive
intervals of length $j^{-1/2}$ proves \eqref{eq:beyondwigner},
as $|x|\le1/2$ for $a$ sufficiently small.

\begin{lemma}\label{lem:beyond}
For every admissible vector and $b_*\in I$, put
$R_2=M^{.04}$ and let
\[
              A=1+\max_{1\le t\le R_2} t^2 F_t .
\]
Then
\[
                  F_0(b_*)\le C M^{-.25525} A\log M .
\]
\end{lemma}

\begin{proof}
Put $Z=M^{.0105}$, $h=Z/\sqrt M$. Take a nonnegative
smooth function $\xi$ supported in $[-1,1]$, equal to one
on $[-1/2,1/2]$. The first step is
\begin{equation}\label{eq:beyondwidth}
   F_0(b_*)\le C Z\int
           \xi((b-b_*)/h) F_0(b)\sin b\,\frac{\dd b}h .
\end{equation}
Indeed each $F_{nm}$ is a nonnegative linear combination of
\[
       \cos^{n+m-2k}(b/2)\sin^{2k}(b/2).
\]
This follows by the exchange calculation in \eqref{rotation},
with the two forms $y_n,y_m$ in place of equal ones. The
coefficient is the trace of the product of their $k$-particle
densities. Each displayed function has logarithm with second
derivative bounded below by $-CM$ in our compact interval.
On the side where its logarithmic tangent is nondecreasing,
it therefore retains at least a fixed fraction of its value
through distance $1/\sqrt M$. Integrate on that side and
sum to obtain \eqref{eq:beyondwidth}.

The squared cap average argument used in \eqref{eq:beyondsmall}
gives the additional bound, for $J\ge J_0=\sqrt M/R_2$,
\begin{equation}\label{eq:beyondlarge}
             \mu\{j\le J\}\le C (A\log M) J^2/M .
\end{equation}
Use a cap of radius $1/(4J)$, and change variables in the
upper bound for the squared norm to $t=\sqrt M\tan(b/4)$.
All arguments satisfy $0\le t\le R_2$. Bound $F_0(b)$ by
one for $t\le1$ and by $A/t^2$ otherwise. This gives
\eqref{eq:beyondlarge}, also when $J>\sqrt M$ by the trivial
bound.

We estimate the right side of \eqref{eq:beyondwidth} on
each range of spins. The mass with $|\ell|>M^{.30}$ is
$O(M^{-10})$ by admissibility. For $j\le C_I M^{.30}$,
use \eqref{eq:beyondsmall} and the first part of
\eqref{eq:beyondwigner}. Summing dyadically from $j=1$,
and adding $j=0$, bounds this contribution by
\[
             C Z\left(M^{-1/3.76}+M^{-.5+.30\cdot3/4}\right).
\]
Choose $C_I$ large enough that for the remaining spins
the second part of \eqref{eq:beyondwigner} applies and the
potential in \eqref{eq:fifthode} is at least $j^2/2$
throughout the interval. For $C_I M^{.30}<j\le J_0$ the
same summation now gives $C Z\sqrt{J_0/M}$. These bounds
are $O(M^{-.25525})$.

For $j>J_0$, the average of $D_{j\ell}$ in
\eqref{eq:beyondwidth} before multiplication by $Z$ is
bounded in modulus by
\[
                  C j^{-1/2}\min\{1,(jh)^{-2}\}.
\]
For the second bound use the equation \eqref{eq:fifthode}
once. Divide the test function by the potential and move
$\partial_b^2+\cot b\,\partial_b$ onto the quotient, using
the weight $\sin b$. The reciprocal potential and its first
two derivatives are $O(j^{-2})$, and the cost of the two
test derivatives is $O(h^{-2})$. Now use
\eqref{eq:beyondwigner}. By \eqref{eq:beyondlarge}, summation
over dyadic $J<j\le2J$ bounds the remaining contribution by
\[
       \frac{C Z A\log M}{M}
            \sum_{J}J^{3/2}\min\{1,(Jh)^{-2}\}
              \le C A(\log M)M^{-1/4}Z^{-1/2}.
\]
This proves the lemma.
\end{proof}

\subsection{Selection at a fixed angle}

We prove the bound
\begin{equation}\label{eq:beyondfixed}
         \|U_{s(b_*)}(y)\|^2\le C M^{-.255}
                         \qquad (b_*\in I)
\end{equation}
at the original maximizing vector $y$. For this step set
\[
  Z_1=M^{.255},\qquad R_2=M^{.04},\qquad B=M^{.29},
            \qquad J_2=(N/B)^{2d},\qquad s_*=s(b_*).
\]
Write $W_2$ for the charge weight with entries
$Z_1^{-1}+e^{-|j|}$. Starting afresh at $y$, consider
\[
   \mathcal G(\psi)
    = \|U_{s_*}\|_{W_2}^2+
        Z_1^{-1}\max_{1\le t\le R_2}(t/R_2)^2 F_t
                   -\langle\psi,J_2\psi\rangle .
\]
We may assume $\mathcal G(y)>10/Z_1$. Use only the
single-direction outcomes, changing the vector if the gain
in $\mathcal G$ exceeds $M^{-.75}\mathcal G$. There are at
most $C M^{.75}\log M<M^{.8}$ changes. Since $J_2$ has
expectation at most three throughout, every state encountered
is admissible. The pressure estimate for $Q_0$ in the proof
of \eqref{eq:fifthaim} therefore gives
$\|P_0m\|\le1-\eta$ at the terminal state.

At that state write $\mathcal G=\mathcal G(\psi)$ and let
$\rho_2=Z_1^{-1}+\langle\psi,J_2\psi\rangle$.
Choose a maximizing $t$ in the low-angle term and set
$F=F_t$, $s=t/\sqrt M$. Just as for \eqref{eq:fifthpotential},
positivity under charge rotations gives
\[
     \mathcal G+\rho_2\le C F_0(b_*).
\]
By Lemma~\ref{lem:beyond} we conclude
\begin{equation}\label{eq:beyondlower}
     t^2F\ge c M^{.25525}(\mathcal G+\rho_2)/\log M
                                  \ge M^{.0002}
\end{equation}
for $M$ sufficiently large. In particular $F\ge M^{-.08}$.

\head{The two covariance estimates.}
For every real unit two-form $D$, write $C_s(D)$ for the
same centered covariance as before. We have
\begin{align}
 \|C_{s_*}(D)\|_{W_2}^2+\gamma_2\|C_s(D)\|^2
 &\le C\left(M^{-.75}\mathcal G+M^{-1}
                  +M^{-.58}\rho_2^{1-1/d}\right),
                         \label{eq:beyondcov}\\
 \gamma_2&=Z_1^{-1}(t/R_2)^2 .\notag
\end{align}
Indeed \eqref{eq:twosign} with one direction and the
squared-norm identity following it now apply at both angles
without truncation of the squared increments. The penalty
bound \eqref{eq:fifthpen} applies with $B_0=B$, $\rho=\rho_2$
and $n=1$ by its proof, since $1\le B\rho_2^{1/(2d)}\le M$.
Both double commutators of the quadratic observables cost
$O(1/M)$ by \eqref{eq:fifthtilt} and \eqref{eq:fifthres},
as $s_*$ is bounded away from one. The proof of
\eqref{eq:fifthres} for one direction uses only that
two-derivation estimate. The gain threshold contributes
the first term. This proves \eqref{eq:beyondcov}.

By \eqref{eq:beyondlower}, $\rho_2+\mathcal G\le C F M^{-.175}$
and $\gamma_2^{-1}\le F M^{.335}$. Also
$\rho_2^{-1/d}\le M^{.0001}$. Thus
\[
     \|C_s(D)\|^2\le C F^2 M^{-.419}.
\]
Put $K=\lceil16t^2\rceil$ and truncate $U_s$ to $A$ as in
\eqref{eq:fifthschatten}. For $E(D)=t^{-1}\iota_D A-
\langle D,m\rangle A$ we get
\[
      \|E\|_{\op}\le C F M^{-.20},\qquad
      \|E\|_{\HS}^2\le C t^2 F .
\]
The first estimate follows from \eqref{eq:fiftherr} and the
exponential tail, using $t^2/M\le M^{-.92}$, and the second
counts pair deletions as before. In particular
\[
      \|E\|_3^3\le C F^2 M^{-.12}=o(F^3).
\]

The small-angle argument from \eqref{eq:fifthloc} to the
odd square now applies directly. To detail the scales,
$t\sqrt F\ge M^{.0001}$, so localization within
$C t\sqrt{\log M}$ costs $o(t^2F)$ in norm. We have
$Ms^3=o(1)$ and $t^{11/2}/(M\sqrt F)=o(1)$. Thus
\eqref{eq:sixcols} with $F_t^+\le1$ and \eqref{eq:sixodd}
give
\[
  \|H_s(kA)\psi\|\le t^2(\|m\|\|H_s(A)\psi\|+o(F)).
\]
Here \eqref{eq:sixcols} and \eqref{eq:sixodd} only need
$s=t/\sqrt M$, $K=\lceil16t^2\rceil$, $s$ sufficiently
small and $Ms^3\le1$, as proved above. By localization and
$\|H_s(A)\psi\|\ge F-o(F)$, the norm of $m$ tends to one.
In particular its charge-two component has norm bounded below
in terms of $\eta$.

\head{Contractions and exterior multiplication at the fixed angle.}
Let $D$ be that component normalized, write $U=U_{s_*}$ and
put $v=s_*\sqrt M$. The second term in the symmetric product,
which was an error in \eqref{eq:fiftherr}, can now be as
large as the first. We retain it in the operator
\[
      a=\iota_D+s_*^2\iota_{\overline D}^*,
      \qquad \zeta=v\langle D,m\rangle .
\]
The identity before \eqref{eq:fiftherr}, extended antilinearly,
gives exactly
\[
           (a-\zeta)U=v C_{s_*}(D).
\]
Both summands of $a$ lower the charge by two. Moreover
$[a,a^*]\le2I$. Indeed the two creation operators commute,
as do the two contractions, and
$\|[\iota_D,\iota_D^*]\|_{\op}\le1$ by Lemma~\ref{wick}.
For the last inequality the commutator is the identity
minus the second quantization of the one-particle density of
$D$, which is positive with trace two.

Write $e=\|(a-\zeta)U\|$. Repeating the proof using
$[a,P_{\ge j}]=aP_j$ gives
$|\zeta|\|P_j U\|^2\le C(1+e)$ for every charge $j$.
Since $|\zeta|\ge c_\eta\sqrt M$, \eqref{eq:beyondcov} and
$W_2\ge I/Z_1$ imply
\[
 \mathcal G+\rho_2
  \le C F_0(b_*)\le C M^{-1/2}
    +C\sqrt{Z_1\left(M^{-.75}\mathcal G+M^{-1}
                            +M^{-.58}\rho_2^{1-1/d}\right)} .
\]
Using $\rho_2^{-1/d}\le M^{.0001}$ and absorbing half of
$\mathcal G+\rho_2$ shows that this sum is $O(M^{-.324})$.
This contradicts $\mathcal G>10/Z_1$ and proves
\eqref{eq:beyondfixed}.

\begin{proof}[Proof of Theorem~\ref{thm:powersave}]
Use the unperturbed choices $f_i=1$ in the proof of
\eqref{eq:powerlaplace}. Before bounding the two squared
norms by one, Cauchy--Schwarz gives
\[
    D(p,q,r)/G(p,q,r)
       \le \left\|\prod_i E_i[y]\right\|
                       \left\|\prod_i F_i[Z_0]\right\|.
\]
Their squares are the rotation coefficients of $y$ and $z$
with copy angles $\arctan v$ and $\arctan w$ respectively.
For the second, exchanging particles and holes interchanges
double occupation with double vacancy, giving the same
rotation coefficient by volume duality. Thus these squares
are the quantities in \eqref{eq:beyondfixed} at
$b_*=2\arctan v$ and $2\arctan w$, by \eqref{eq:powerangle}.
Both parameters stay in a compact subinterval of $(0,\pi)$
depending only on $\eta$. The same argument applies to $z$
by symmetry. This gives the asserted bound.
\end{proof}

\section{Even triples with unrestricted degree ratios}\label{sec:yang-large}
For half-degrees $r\le s\le t$, Zhao and Yu
\cite[Theorem~1.1, p.~2]{ZY} prove Yang's exact bound and pairing
rigidity when $r$ is sufficiently large and $s\le C_0r^2$, for each
fixed $C_0>0$. Their paper builds on the exponential moment, rotations
of several copies, critical pair and singleton estimates of version~6.0
of the present paper \cite[\S\S7--8 and 36]{Nie6}, as detailed in
\cite[\S1, p.~3]{ZY}. We use
their concentration argument, transport across degrees and rigidity
proof to remove the restriction on $s$.

To see where a loss can occur, take $s=\lceil e^r\rceil$. The
quadratic tests of \cite{ZY} have fluctuation bounds of order
$\sqrt{s/r}\log r$, still small relative to $\sqrt s$. But a cost
$s^C$ for a single application of a test operator would consume
more than the entire logarithmic allowance for the exponential
estimates below. We normalize each operator before applying it.
A Hilbert--Schmidt bound on both sides of a mixed contraction then
makes the cost independent of $s$.

\begin{theorem}\label{thm:yang-large}
There is an absolute $r_0$ such that for all $r_0\le r\le s\le t$,
\[
 D(2r,2s,2t)=Y(r,s,t)
 =\frac{(r+s)!(s+t)!(t+r)!}{r!\,s!\,t!\,(r+s+t)!}.
\]
In a common orthonormal frame the maximizing triples are exactly the
three flat pairing forms $F_r,F_s,F_t$ of Theorem~\ref{main}, up to
separate phases.

In particular, write $n=r+s+t$ and let $(k,h-k,n-h)$ be any
permutation of $(r,s,t)$. Among all states on
$\bigwedge^{2h}\C^{2n}$, the largest possible eigenvalue of the
$2k$-particle density at trace $\binom{2h}{2k}$ is
\[
 \binom hk\binom{n-h+k}k\bigg/\binom nk .
\]
Every state attaining this value is pure, with state vector $F_h$
in some unitary frame on the $n$ planes.
\end{theorem}

In this section we use the local notation of \cite[\S\S2--7]{ZY}. Put $p=2r$,
$q=2s$, $n=r+s+t$, $d=2n$, $b=q/d$, $S=q(1-b)/2$, so
$q/4\le S\le q/2$. The Wick operators $W(v)$ use $d$ creation and
$d$ removal labels and subtract contractions at occupation $b$ as in
\cite[\S5.1, p.~11]{ZY}. At occupation zero write $W_0$. We use
$\iota_w=a(w)$ on the physical space and write $\partial_u$ for the
adjoint of multiplication by $u$ on the exterior algebra of labels.
For Hermitian $H$ of Hilbert--Schmidt norm one and a unit two-form
$w$ put
\[
 \widehat H=\sum_{i,j}H_{ij}L_{e_i}a_j,\qquad
 Z_H=\widehat H-b\Tr H,\qquad E_w=(1+L_w\iota_w)^{1/2}.
\]
A restriction on the degrees of an operator's inputs places no
restriction on its outputs.

\begin{lemma}\label{lem:ratioletters}
Let $1\le a\le 2J$, $12J\le q$, and let $v$ be a coefficient of
exterior degree $a$. On ordinary degrees at most $2q$,
\[
 \|e^{\alpha Q}W(v)\xi\|
 \le (CJ)^{Ca} q^{\lfloor a/2\rfloor/2}
       \|v\|\,\|e^{\alpha Q}\xi\|
\]
for $Q=Z_H$ or $E_w$ and $0\le\alpha\le c$, with absolute constants.
\end{lemma}

\begin{proof}
By Lemma~\ref{purity}, for every homogeneous unit $f$ of degree
$k\le3q$ and every $h\ge0$ we have
$\|\gamma_f^{(h)}\|_{\HS}\le (3\mathrm e q)^{h/2}$. We denote
this matrix by $G_h(f)$ as in \cite{ZY}, with $G_0=1$ and
$G_h=0$ for $h>k$.

First take $\alpha=0$. For an $h$-creation, $l$-removal block $v$
of total degree $a$, pair $W_0(v)$ between homogeneous unit vectors
$\xi,\eta$ of degrees at most $2q$ and $3q$, respectively. This covers all
possible output degrees. The squared absolute value is at most
\[
 \|v\|^2\sum_{|I|=h,\,|K|=l}
          |\langle\iota_I\eta,\iota_K\xi\rangle|^2
 \le \|v\|^2\|G_h(\eta)\|_{\HS}\|G_l(\xi)\|_{\HS}.
\]
Indeed let $A,D$ be the matrices with columns $\iota_I\eta$ and
$\iota_K\xi$, respectively. The sum is $\Tr(AA^*DD^*)$, at most
$\|A^*A\|_{\HS}\|D^*D\|_{\HS}$ by Cauchy--Schwarz and cyclicity.
A block shifts degree by $h-l$, so the estimate extends to sums of
degrees by orthogonality. Summing the blocks costs at most $a+1$.
This gives $\|W_0(v)\|\le C^a q^{a/4}\|v\|$. To pass to $W(v)$
use the contraction expansion in \cite[\S5.2, p.~12]{ZY}.
Write $e_i,f_i$ for the creation and removal labels. Each
contraction by $b\sum e_i f_i$ costs at most
$b\sqrt{d\binom a2}\le a\sqrt q$, exactly the power of $q$ saved by
the degree drop. Consequently $\|W(v)\|\le(CJ)^{Ca}q^{a/4}\|v\|$.

For odd $a$ apply \cite[(5.1), p.~11]{ZY} to
$W(v)^*W(v)+W(v)W(v)^*$. The sum over first derivatives is bounded by
$(CJ)^{Ca}q^{(a-1)/2}\|v\|^2$, since
$\sum_i\|\partial_i v\|^2=a\|v\|^2$. At loss $h\ge2$ the two
residual operators in the error have degree $a-h$ and total
coefficient cost at most $2(8J)^h\|v\|^2$. In the quadratic form
move one to the other side by adjunction, which preserves coefficient
norm and degree. Each error is then bounded by
$(CJ)^{Ca}q^{(a-2)/2}\|v\|^2$. Keeping only $W(v)^*W(v)$ on the
left gives the asserted power of $q$ in odd degree.

The commutator with $B=\widehat H$ or $\iota_w$ acts on coefficients
by a degree-preserving term and a term lowering degree by two, with
sum of norms at most $Ca$ times the coefficient norm
\cite[\S5.2, pp.~12--13]{ZY}. Thus $(\operatorname{ad}_B)^l W(v)$
has the same unweighted bound with extra factor $(Ca)^l$.
For $Z_H$ sum the exponential series. For $E_w$ use
\cite[Lemma~4.1, p.~9]{ZY} at $2\alpha$ to compare the weighted
norm with the $\ell^2$ norm of
$((2\alpha)^h\|\iota_w^h\xi\|/\sqrt{(2h)!})_{h\ge0}$.
Commuting the $h$ removals through $W(v)$ gives convolution weights
at most $(2\alpha Ca)^l/l!$ by
$\binom hl\sqrt{(2h-2l)!/(2h)!}\le1/l!$. All inputs after removals
are still in the allowed degree range. The sum of these weights is
absorbed in the displayed constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:yang-large}]
We give the changes to the proof of \cite[Theorem~1.1]{ZY}. For
the middle maximizing factor $y$, let $w_0$ be a top unit eigenform
of $G_2(y)$ and $\mu=\|\iota_{w_0}y\|^2/S\le2$. Our replacement for
\cite[Proposition~5.1, p.~11]{ZY} uses
\[
 J=\lfloor r^{1/1000}\rfloor,\quad m=\lfloor r^{1/20}\rfloor,\quad
 \tau=\max(1/2,\sqrt\mu,\mu)+r^{-1/100},\quad B=2S\tau .
\]
Let $\Pi_j$ denote Hilbert--Schmidt projection onto the kernel
of the matrix contraction $A\mapsto\sum_i a_i A L_{e_i}$ at level
$j$. We will show
\begin{equation}\label{eq:ratio-primitive}
 \|\Pi_jG_j(y)\|_{\HS}^2\le B^j/j!
 \qquad (1\le j\le J).
\end{equation}
Set $T_0=1$, $T_{2j}^2=B^j/j!$ and $T_{2j-1}=3J T_{2j-2}$.

\head{Uniform stability under normalized operators.}
Take $\alpha=c_0\sqrt{r/q}/\log(r+2)$. In
\cite[(2.5)--(2.6), pp.~5--6, and Lemma~4.2, p.~10]{ZY} we have
$K_*\lesssim\sqrt r$, $\sigma=(1+\log K_*)/\sqrt r$ and
$\gamma^2\ge r/q$, independently of $s/r$. Hence
$\alpha^2/\gamma^2\le c_0^2$ and
$\alpha\sqrt S\,\sigma\lesssim c_0$. Write $d(w_0)=\sqrt{S\mu}$
and $d(w)=0$ for unit $w\perp w_0$. The exponential estimate and
the second eigenvalue bound of that lemma, together with (2.6) for
the one-body tests, yield
\[
 \|e^{\alpha Q}y\|\le r^2,\qquad
 Q=Z_H\ \text{or}\ E_w-d(w)
\]
for all large $r$ and sufficiently small absolute $c_0$.
Indeed the pair center differs from $d(w)$ by $O(\sqrt S\,\sigma)$
in both cases, and the entropy ratio $W/F$ in (2.6) is
$O(\sqrt r)$.

Following \cite[\S5.2, pp.~12--13]{ZY}, take $\mathcal A_j$ to
consist of unit vectors supported in ordinary degrees within
$6mJ(J-j)$ of $q$ and satisfying the preceding tests with right side
$\exp(L_j)$, where $L_j=r^{1/14}(1-j/(2J))$. Every class contains
$y$. We use only operators $W(v)/T_a$ with $\|v\|\le1$ of
coefficient degree $a\le 2J$, including the identity in degree zero.
By Lemma~\ref{lem:ratioletters} every such operator costs
$\exp(O(J\log(2J)))$ in both ordinary and weighted norms,
since $B\asymp q$ and $q^{\lfloor a/2\rfloor/2}/T_a
\le C^J\sqrt{J!}$ for every $a\le 2J$.
Subtracting a scalar from $Q$ cancels on the two sides.
Thus for a sum of words with total absolute weight at most one
and length at most $3m$ the cost is at most $\exp(CmJ\log(2J))$.
For inputs from $\mathcal A_j$, $2\le j\le J$, the displacement
of ordinary degree is at most $6mJ$. All intermediate degrees remain
below $2q$. Normalizing an output of norm at least
$\theta=e^{-r^{1/15}}$ therefore gives a member of
$\mathcal A_{j-1}$ since
\[
 C mJ\log(2J)+r^{1/15}<L_{j-1}-L_j.
\]
Once the norm falls below $\theta$, any continuation within the
length bound has final norm at most
\[
 \theta\exp(CmJ\log(2J))\le\delta=e^{-r^{1/16}}.
\]
Consequently, whenever the induction bounds on $\mathcal A_{j-1}$
hold for degrees at most $2j-2$, we obtain (5.4) on p.~13 for these
degrees. Indeed, before a first crossing below $\theta$ every
normalized prefix belongs to $\mathcal A_{j-1}$, so each subsequent
operator has norm at most one on that vector.

Let $Z$ be the span of the creation and removal coefficients
$z_1,z_2$ of $w_0$. Integrating the spectral tails of $|Z_H|$ and
$(E_w-d(w))_+$ above $2r^{1/14}/\alpha$ bounds their root mean
squares on every class by $O(\sqrt q\,r^{-3/7}\log r)$.
This is $o(\sqrt q\,r^{-1/3})$. Creation and removal are both
controlled by $E_w$, since $[\iota_w,L_w]\le I$. Split the mixed
coefficient block into Hermitian parts and apply the two signs of
the one-body test. We obtain in place of \cite[(5.3), p.~13]{ZY}
\begin{align*}
 \sum_{i=1}^2\|W(z_i)\xi\|^2&\le2S(\mu+r^{-1/3}),\\
 \|W(u)\xi\|&\le \sqrt q\, r^{-1/3}\|u\|
 \qquad(u\perp Z,\ \deg u=2).
\end{align*}
These suffice for the base step since $2S r^{-1/3}+q r^{-2/3}
<2S r^{-1/100}$.

\head{Higher degrees.}
We apply the induction of \cite[\S\S5.3--5.4, pp.~13--16]{ZY}
to prove $\|W(v)\xi\|\le T_a\|v\|$ for $a=2j-1,2j$ and
$\xi\in\mathcal A_j$. We record the error bounds to distinguish the
two scales. Commuting two preceding normalized operators, one of even
degree, costs at most $q^{-2/5}$ since $J\le q^{1/1000}$. Put
$T=T_{2j-2}$. For a positive matrix $H=\sum_i g_i v_i v_i^*$ in
coefficient degree $2j-2$, with orthonormal $v_i$, equation (5.5)
on p.~14 gives
\[
 \sum_i g_i\|W(v_i)\xi\|^2
 \le 8\mathrm e T^2(\|H\|_{\op}+\Tr H/m).
\]
Indeed the parameter $\beta\ge4\mathrm e/m$ in its proof bounds
the relative error from the commutations by $O(m^4 q^{-2/5})=o(1)$,
and $m\log m=o(r^{1/16})$ suffices for the term containing $\delta$.
All words there use the normalized operators just considered.
The odd anticommutator estimate and the Euler inequality (5.6) use
$J\le q^{1/1000}$ and the displacement $6mJ^2=o(q^{1/3})$.

As in \cite[\S5.4]{ZY}, suppose a maximizing unit coefficient $v$
in degree $2j$ gives $F_0=\|W(v)\xi\|>T_{2j}$. In an orthonormal
basis of two-label coefficients $a$, \cite[(5.6), p.~15]{ZY} reads
\[
 j^2F_0^2\le 2S(1+O(q^{-2/5}))
 \left(\sum_a\|W(\partial_a v)\xi\|^2+j q^{-2/5}T^2\right).
\]
For a unit two-label coefficient $a$ the inverse product argument gives
\[
 F_0\|\partial_a v\|\le T\big(\|W(a)\xi\|+\sqrt q\,r^{-1/4}\big).
\]
Here the leading product costs $T(\|W(a)\xi\|+T_2\delta)$ by
(5.4). In particular we retain the scale $T_2=O(\sqrt q)$ in
that error. The contraction errors divided by $T$ are at most
$[(8J)T_{2j-3}T_1+(8J)^2T_{2j-4}]/T=o(1)$.
The claimed bound follows since $\sqrt q\,r^{-1/4}\to\infty$.
On $z_1,z_2$ the sum of squared contraction norms is therefore at
most $2ST^2(\mu+O(r^{-1/4}))/F_0^2$. On $Z^\perp$ the squared
operator norm of $a\mapsto\partial_a v$ is $O(j r^{-1/2})$
since $T^2/F_0^2<j/B$, and the squared Hilbert--Schmidt norm is at
most $\binom{2j}2$. By (5.5) the perpendicular columns contribute
at most $O(T^2(jr^{-1/2}+j^2/m))\le T^2 r^{-1/25}$ in (5.6).
For $u_0=j F_0^2/(2ST^2)>\tau$ we conclude
\[
 u_0\le(1+O(q^{-2/5}))
      \left(\frac{\mu+O(r^{-1/4})}{u_0}+O(r^{-1/25})\right).
\]
Thus $u_0=O(1)$ and $u_0^2\le\mu+O(r^{-1/25})$, contrary to
$\tau^2\ge\mu+r^{-1/50}$. This closes the induction. The primitive
bound \eqref{eq:ratio-primitive} follows by the duality on p.~16 of
\cite{ZY}. Indeed the balanced creation and removal coefficient
associated with a matrix in the kernel of the contraction has no
trace terms, and its expectation against $y$ tests $G_j(y)$.

\head{Recovery of the maximizers.}
Take $L=p^{1/1000}/20$ in \cite[(3.6), p.~8]{ZY}. At some index
$j\asymp L$, $j\le3L\le J$, the primitive bound now gives
\[
 e^{-C\log^2 p}\le
 \frac{\|\Pi_jG_j(y)\|_{\HS}^2}{\binom qj(1-b)^j}
 \le\tau^j\frac{q^j}{q(q-1)\cdots(q-j+1)}
 \le \tau^j e^{j^2/q}.
\]
Since $j\asymp r^{1/1000}$, this gives
$\mu\ge1-O(r^{-1/1100})$. By \cite[Lemma~4.2, p.~10]{ZY},
the same $w_0$ satisfies
$\|\iota_{w_0}x_i\|^2/R_i\ge1-O(r^{-1/1100})$ in all three
maximizing factors $x_i$, as in (6.1). The spectral truncation at
$\epsilon=r^{-1/1200}$ in \cite[\S6, p.~16]{ZY} applies. The degree transfers (7.1)--(7.3)
use $R_i=r_i(1-r_i/n)\ge2r/3$, $R_1\le R_2\le R_3$, where
$(r_1,r_2,r_3)=(r,s,t)$. Each move in the iteration in
\cite[\S7.4, pp.~19--20]{ZY} changes every sorted coordinate
relatively by $O(\sqrt{\log r/r})$. In particular the minimum
remains comparable to $r$ for all $1100$ moves, so the uniform
estimate applies at every neighbor. The terminal error is
$O(r^{1/4-1100/4000})$ by the entropy bound. This yields (7.4)
and the near equality in the weighted volume at the end of \S7.4
of that paper. The inverse and rigidity arguments in
\cite[\S\S8--12, pp.~20--32]{ZY} use no further growth restriction
and give the stated pairing and common-frame equality conclusion.

For the density formulation use the product identity preceding
Theorem~\ref{main}. If $\rho$ attains the maximum and $f$ is a unit
top eigenvector of its $2k$-particle density, the positive operator
$Y(r,s,t)I-L_fa(f)$ has expectation zero in $\rho$. Every unit vector
in the support therefore attains equality with the same $f$. In
an associated frame, $f$ and the support vector are $F_k$ and $F_h$
up to phases. As in the proof of
Corollary~\ref{mixed}, the two-particle density of $f$ has simple
top eigenvalue $k(n-k+1)/n$. Its eigenline is the common pairing
line, since its gap is $k(n-k)/(n-1)>0$. This fixes $F_h$ up to phase.
The support has dimension
one. Conversely each such pure state attains the bound.
\end{proof}

\head{An alternative proof using the cubic threshold.}
One can also bridge the two ranges by changing only the test scale and
the two exponents in \cite[(5.3), p.~13]{ZY}. Indeed, for
$s\le C_0r^3$ retain the parameters $J,m,L_j,\theta,\delta,\tau$
of \cite[\S5]{ZY}, all in terms of $q$. Use
$\alpha=c_0q^{-1/3}/\log(q+2)$ with $c_0$ sufficiently small
depending on $C_0$. Then $\alpha^2/\gamma^2\lesssim c_0^2 q^{1/3}/r$
and $\alpha\sqrt S\,\sigma\lesssim c_0 q^{1/6}/\sqrt r$, so (5.2)
holds. The proof of stability in \cite[\S5.2]{ZY} uses only an upper
bound on $\alpha$ for the commutations. The root mean square tail
estimate becomes $O_{C_0}(q^{17/42}\log q)=o(q^{5/12})$.
Thus (5.3) holds with $2S(\mu+q^{-1/12})$ and $q^{5/12}\|u\|$ on
the right. The base step follows from
$2S q^{-1/12}+q^{5/6}<2S q^{-1/100}$. Equations (5.4)--(5.6)
are unchanged. In \cite[\S5.4]{ZY} the inverse product estimate
retains its error $Tq^{1/4}$. The two distinguished columns now
have total squared norm at most $2ST^2(\mu+O(q^{-1/12}))/F_0^2$,
and on $Z^\perp$ the squared operator norm of the contraction map is
$O(jq^{-1/6})$. Hence the contribution of the remaining columns is
$O(T^2(jq^{-1/6}+j^2/m))\le T^2q^{-1/25}$, giving the original
contradiction $u_0^2\le\mu+O(q^{-1/25})$. This proves
\cite[Proposition~5.1, p.~11]{ZY} in the cubic range with its
original conclusion. In \cite[\S7.4, pp.~19--20]{ZY} the finitely
many neighboring triples satisfy
$s'/(r')^3\le1.1 C_0/(0.9)^3<2C_0$ for large $r$, which permits
the same iteration with an enlarged constant. The rest of the proof
is unchanged. Taking $C_0=10^{23}$ joins this range to
Theorem~\ref{main}.

\begin{corollary}\label{cor:yang-median}
There is an absolute integer $s_0$ such that the formula and all equality conclusions of Theorem~\ref{thm:yang-large} hold for all integers $1\le r\le s\le t$ with $s\ge s_0$. In particular, if $N,M$ are even, $N\ge4s_0$ and $M-N\ge2s_0$, they hold at every even $K$ with $0<K<N$.
\end{corollary}
\begin{proof}
Take an integer $r_0$ as in Theorem~\ref{thm:yang-large} and put $s_0=10^{23}r_0^3$. If $r<r_0$, then $t\ge s\ge10^{23}r^3$. Use Theorem~\ref{main} with the smallest degree first. The symmetry of the volume coefficient gives the common pairing frame in every ordering. The argument with a fixed top eigenvector at the end of the proof of Theorem~\ref{thm:yang-large} applies also when $r=1$, since $1\le k<n$. If $r\ge r_0$, Theorem~\ref{thm:yang-large} applies directly. Finally at least one of $K,N-K$ is at least $N/2$, so two of the three degrees are at least $2s_0$ under the stated conditions.
\end{proof}

\section{Odd cuts near a sequence of proportions}\label{sec:two-odd}
For integers $j\ge3$ put
\[
 \theta=\frac{\pi}{2j},\qquad c=\tan^2\theta,\qquad a=b=\frac{1-c}{2}.
\]
The first choice gives $a=b=c=1/3$. The restriction on the angle will enter at exactly one point. A quarter turn exchanges the two odd inputs. On the negative eigenspace of that exchange a turn by $\theta$ has real part at most $\cos(2\theta)$.

\begin{theorem}\label{thm:two-odd}
Fix $j\ge3$ and $0<\delta<1/4800$. Let $r+s+t=m$ and
\[
 |r-ma|+|s-mb|+|t-mc|\le m^{1/2+\delta}.
\]
For all sufficiently large $m$, the squared maximum in dimension $2m+2$ at degrees $(2r+1,2s+1,2t)$ is $Y(r,s,t)$. Up to phases and a common frame, the maximizing triples are
\[
 e_1 F_r,\qquad e_2 F_s,\qquad F_t ,
\]
where the flat powers use $m$ pairs orthogonal to $e_1,e_2$.
\end{theorem}

For instance the cuts $K=2r+1$ of $N=4r+2$ fermions on
$M=6r+2$ orbitals are covered for all large $r$. We first
obtain a sharp norm on sums of odd forms. To use it for a single
degree we adapt the pair concentration argument of Zhao and Yu
\cite{ZY}, then bound a discrete derivative of the shifted
volumes on both sides of their original degrees.

\subsection{The weighted inequality for two odd inputs}

We use the volume normalization of \cite[\S2]{ZY}. For $d=2n$ and positive fractions $(a,b,c)$ of sum one put $v(x)=[x(1-x)]^{1/4}$,
\[
 {\cal W}(X,Y,Z)=
 \frac{[(D_{v(a)}X)(D_{v(b)}Y)(D_{v(c)}Z)]}
      {[(1-a)(1-b)(1-c)]^{d/4}},
\]
where $D_\lambda$ acts on degree $k$ by $\lambda^k$. After optimization over the third unit input the absolute value becomes
\[
 {\cal L}(X,Y)=g^{-n}\|(D_A X)(D_B Y)\|,\qquad
 A=\frac{v(a)}{v(c)},\quad B=\frac{v(b)}{v(c)},\quad
 g^2=\frac{(1-a)(1-b)}c .
\]
Write $R_\varphi$ for the rotation of two copies of the orbital space, acting on their joint exterior algebra. Denote by $U_{XY}(\varphi)$ its expectation in the unit vector $X(e)Y(e')$, and by $U_X$ the case of identical inputs. For definite parities this expectation is real since conjugation by parity in the second copy reverses the angle.

\begin{lemma}\label{lem:odd-cross}
For $a=b=(1-c)/2$ and arbitrary unit odd vectors $X,Y$, allowing sums of degrees,
\[
 {\cal L}(X,Y)^2\le U_{XY}(\arctan\sqrt c).
\]
For $c=\tan^2(\pi/(2j))$, $j\ge3$, one has the sharp inequality
\[
 {\cal L}(X,Y)^2\le K^2,\qquad K^2=\frac{1}{1+c}.
\]
If the squared value is at least $K^2-\epsilon$, then $1-U_X(\theta)+1-U_Y(\theta)=O(\epsilon)$.
\end{lemma}
\begin{proof}
We cross the two bra factors in the signed factorization of \cite[\S8.1]{ZY}. Set
\[
 u=a/\sqrt c,\quad w=\sqrt c,\quad Q=u+w,\quad
 \sigma=(1+c)^{-1/2},\quad \tau=\sqrt c\,\sigma ,
\]
so $g^2=1+u^2$, $A=B$, $A^2=g\sigma=Q\sigma$.
On the ordinary tensor square write $C=\sum_i\iota_i\otimes\iota_i$, $U=C^*$, $\Delta_h=D_h\otimes D_h$. The squared product norm before division by $g^{2n}$ is the inner product of
\[
 e^{-uU}e^{C/Q}\Delta_{A\sqrt Q}(\bar X\otimes Y),
 \qquad
 e^{-wC}\Delta_{A/\sqrt Q}(\bar X\otimes Y).
\]
Indeed moving $e^{-uU}$ to the right leaves $e^{-QC}$ on that side. With increasing lists $I,J,K',L$ the expansion has coefficients
\[
 (-1)^{|L|} A^{2(|K'|+|L|+|I|+|J|)}
 X_{K'I}\overline{Y_{K'J}}\,\overline{X_{LI}}Y_{LJ}
\]
with wedge signs within lists. These are the determinant matchings for $XY$ against $YX$, with both factors dilated by $A$. The shuffle between $K'ILJ$ and $K'JLI$ has sign $(-1)^{|I|}$ because $|I|,|J|$ have the same parity. This is $-(-1)^{|L|}$. The extra minus cancels $YX=-XY$. Repeated coordinates across the two factors occur with all their cancelling matchings.

The two-by-two factorization of \cite[\S2]{ZY} gives each vector the same norm after dividing the first by $g^{2n}$. Indeed $Q/(g\sqrt{1+w^2})=\sigma$ and $(1-uw)/(g\sqrt{1+w^2})=\tau$. The first normalized vector is a unitary image of
\[
 H_{IJ}=\sigma^{(|I|+|J|)/2}\sum_{K'}\tau^{|K'|}
             \overline{X_{K'I}}Y_{K'J}.
\]
The second differs from $H$ only by row signs $(-1)^{1+|I|}$. Cauchy--Schwarz gives the bound $\|H\|_{\HS}^2$. Interchange the roles of retained and contracted lists in this sum. The shuffle sign disappears since $|I|+|J|$ is even. We obtain
\[
 \sum_{K',L}\tau^{|K'|+|L|}
 \left(\sum_I \sigma^{|I|}\overline{X_{IK'}}X_{IL}\right)
 \left(\sum_J \sigma^{|J|}Y_{JK'}\overline{Y_{JL}}\right).
\]
This is the exchange expansion for $U_{XY}(\arctan\sqrt c)$, since the moved sets $K',L$ have equal parity.

Take the specified angle and start with orthonormal $X,Y$. Write $v=X(e)Y(e')$, $v'=Y(e)X(e')$. On odd inputs the sign from the quarter turn is cancelled by the interchange of the two odd factors. Hence $v_\pm=(v\pm v')/\sqrt2$ are unit eigenvectors of $R_{\pi/2}$ with eigenvalues $\pm1$. Both eigenspaces are preserved by every rotation and $R_\theta^j=R_{\pi/2}$. On the negative space the eigenvalues of $R_\theta$ are among the $j$th roots of $-1$. Thus
\[
 U_{XY}(\theta)\le\tfrac12(1+\cos(\pi/j))=\cos^2\theta=K^2.
\]
For general $X,Y$ subtract from $Y$ its component along $X$, which leaves the product unchanged. This gives $\mathcal L(X,Y)^2\le(1-|\langle X,Y\rangle|^2)K^2$. Sharpness follows by putting the two odd singletons on one plane and the common flat Gaussian products with occupations $a,b,c$ on all other planes.

For the inverse assertion suppose first that $X,Y$ are orthonormal. Every orthonormal change of basis in their span preserves $\mathcal L$ by alternation. For each such basis the positive quarter-turn vector satisfies $\|(R_\theta-I)v_+\|^2\le4\epsilon$. Apply this to the pairs $(X+Y,X-Y)/\sqrt2$ and $(X+\mathrm iY,X-\mathrm iY)/\sqrt2$. Their positive vectors are $(X\otimes X\mp Y\otimes Y)/\sqrt2$ in two-copy ordering. This bounds both identical-input displacements by $O(\sqrt\epsilon)$. In the general case Gram--Schmidt changes $Y$ by $O(\sqrt\epsilon)$ and preserves the lower bound after normalization. Squaring the displacement estimates proves the result.
\end{proof}

\subsection{The forced singletons}

Let $n=m+1$, let $f_i$ denote the determinants of $m$ orthonormal planes, and write
\[
 G_p=\prod_{i=1}^m(\sqrt{1-p}+\sqrt p\, f_i).
\]
Suppose unit vectors $X,Y,Z$ of parities odd, odd, even have $|\mathcal W|\ge K-O(m^{-\nu})$ for some fixed $\nu>0$, at the fractions of Theorem~\ref{thm:two-odd}. Then in a common unitary frame and up to separate phases,
\begin{equation}\label{eq:forced-singletons}
 X=e_1G_a+o(1),\qquad Y=e_2G_a+o(1),\qquad Z=G_c+o(1)
\end{equation}
in norm, where the $m$ planes are orthogonal to $e_1,e_2$.

Indeed $1-U_X(\theta)=O(m^{-\nu})$ by Lemma~\ref{lem:odd-cross}. Toggle one mode to obtain an even vector with the same return. Apply the rotation inverse estimate of \cite[\S8.2]{ZY} with $B_0=\sin^2\theta>0$. The degree expectation is at most $2m+2$, so its vacuum deficit $\Delta$ tends to zero. Otherwise the logarithmic factor there would be $O(\log m)$ along a subsequence with $\Delta$ bounded below. The gap $1-e^{-B_0}$ away from the vacuum gives convergence in norm to the vacuum orbit. Undoing the toggle places $X$ within $o(1)$ of an odd pure Gaussian.

To see its form, take an orthonormal basis of modes and write the $2n$ independent annihilators of a pure Gaussian as linear combinations of creations and removals, by conjugating vacuum annihilators. If their removal matrix is invertible, there is a basis of annihilators $\iota_i+\sum_j H_{ij}L_{e_j}$ with $H$ skew by anticommutation. The lowest nonzero degree must then be zero, since every coordinate contraction annihilates it. Thus for the odd Gaussian a nonzero pure creation annihilates the state, giving a filled orbital $e_1$. Remove that orbital. More explicitly, extend its normalized creation to an orthonormal basis of annihilators by the canonical anticommutation relations. The rest involve no operator on $e_1$ and descend to the complement. Continue until the removal matrix is invertible. At that stage the state is proportional to $\exp(-\sum_{i<j}H_{ij}e_ie_j)$ by direct differentiation. The filled orbitals number an odd integer, and in the remaining odd dimension a skew matrix has a null direction. Pair all but the first filled orbital and leave a vacant orbital $e_2$. The standard two-form decomposition now gives
\[
 X=e_1\prod_{i=1}^m(\sqrt{1-p_i}+\sqrt{p_i} f_i)+o(1),
 \qquad 0\le p_i\le1.
\]
Replacing $X$ by this unit model costs $o(1)$ by Lemma~\ref{lem:odd-cross}.

The normalized multiplication on the exceptional plane kills terms containing $e_1$. Its two remaining squared singular values, on the vacuum and $e_2$, are respectively $A^2/g^2$ and $A^4/g^2=K^2$. Since $c\le1/3$, $A\ge1$. On each ordinary plane the even and odd blocks before division by $g$ are
\[
 M(p)=\begin{pmatrix}\sqrt{1-p}&0\\ A^2\sqrt p&A^2\sqrt{1-p}\end{pmatrix},
 \qquad A\sqrt{1-p}\,I.
\]
The blocks after division are contractions by \cite[Lemma~2.1]{ZY} on even inputs and $A^2/g^2=2\sqrt c/(1+c)^{3/2}<1$ on odd inputs. Direct expansion gives
\[
 \det(g^2 I-M^*M)=A^4(p-a)^2 .
\]
The smaller even squared singular value after normalization is at most $A^4/g^2=K^2<1$ by the second column. Consequently, with a constant $\kappa<1$ depending only on $j$, every unit input orthogonal to the product of $e_2$ with the leading even right lines has squared output at most $\kappa K^2$ on the odd domain. Indeed a term using the exceptional vacuum must use an odd block on an ordinary plane. The tensor structure holds with the exceptional plane placed first, since every ordinary multiplying factor is even. Near equality therefore implies that $Y$ is $o(1)$ from this product up to phase and that the product of all leading even squared singular values tends to one. The determinant identity bounds each leading deficit below by a constant times $(p_i-a)^2$. Thus $\sum_i(p_i-a)^2=o(1)$.

The normalized leading right vector at $p=a$ is $(\sqrt{1-a},\sqrt a)$, as one checks by multiplication. It depends smoothly on $p$ near $a$ by simplicity. The squared distance between products of unit vectors with nonnegative inner products is at most the sum of the local squared distances. We obtain the first two assertions of \eqref{eq:forced-singletons}. For these exact models the normalized complementary output is $G_c$, since the ratio of vacant to filled coefficients on each output plane is $(1-a)/(2A^2\sqrt{a(1-a)})=\sqrt{c/(1-c)}$. Equality in the limit in the complementary Cauchy--Schwarz inequality gives the last assertion.

\subsection{Concentration at two odd degrees}

Write $r_1=r,r_2=s,r_3=t$, $(\epsilon_1,\epsilon_2,\epsilon_3)=(1,1,0)$, $p_i=2r_i+\epsilon_i$, $\widehat r_i=p_i/2$ and $n=m+1$. Let $F$ denote the squared maximum. In this subsection assume only that all three $r_i$ lie between $\eta m$ and $(1-\eta)m$, with fixed $\eta>0$.

We first have a bounded comparison on this entire range. Append two unused orbitals, wedge one into each odd input, and leave the even input intact. The all-even theorem, Theorem~\ref{thm:yang-large}, gives
\begin{equation}\label{eq:odd-crude}
 \begin{aligned}
 1\le \rho^2:=\frac{F}{Y(r,s,t)}
 &\le\frac{Y(r+1,s+1,t)}{Y(r,s,t)}\\
 &=\frac{(r+s+2)(r+s+1)(r+t+1)(s+t+1)}
 {(r+1)(s+1)(m+1)(m+2)}=O_\eta(1).
 \end{aligned}
\end{equation}
The lower bound uses the paired example with distinct singletons.

Use the notation of \cite[\S\S2--7]{ZY} for the spectral truncations and the shifts. We detail the dependence on parity. In their entropy, one-body and pair estimates take $d=2n$ and the actual half-degrees $\widehat r_i$, so the fractions there are $\widehat r_i/n$ and the scales are $\widehat R_i=\widehat r_i(1-\widehat r_i/n)$. Initially order the slots by increasing degree. Permutations contribute only a global sign.
\begin{itemize}
\item The weighted multiplication and volume inequalities of \cite[\S2]{ZY}, including coordinate-dependent weights, apply with constant one to arbitrary inputs of definite parity. Apply the even inequality to two copies on disjoint blocks. The sign from moving the middle factors past one another is fixed by parity, so taking square roots gives the assertion. Stirling's formula with the paired lower bound gives $W/F=O_\eta(\sqrt m)$, since shifting all factorial arguments by bounded amounts in the interior changes the entropy at its actual fractions by bounded factors. Integer transfers of half-degrees preserve parity, and the same entropy concavity gives the transfer bound (2.5) of \cite{ZY}, with the integral part of the donating half-degree as upper limit. The one-body estimate (2.6) follows without change.
\item The exchange expansion (3.1) holds at either parity. The sign from moving $h$ entries each way, including the rotation signs, is $(-1)^{2p_i h-h^2+h}=1$. A quarter turn fixes identical copies also at odd parity. The doubled vectors $P_f$ in \cite[\S3]{ZY} have even degree parity. Multiplication of two such vectors has the extra constant sign $(-1)^{p_i p_j}$ from regrouping copies, immaterial in norm. This proves the same starting return bound. The many-copy estimate uses even moment forms on the label space at either parity. Indeed an odd number of Majoranas in any copy has zero expectation. In the remaining terms each parity string from a later copy occurs an even number of times after grouping by copy. In successive compressions against fresh odd copies the intervening parities can reverse the rotation angle, which gives the same compression by parity on the fresh copy. The compressed operator preserves the parity of the first copy. Thus the small-angle argument and the primitive projection proof of (3.6) apply. The middle degree $q$ still satisfies $q<d/2$.
\item In Lemma~4.2 of \cite{ZY} take all mixed variations with the inputs kept in their original slots. More explicitly, let $\omega=[x_1x_2x_3]/\sqrt F$. Define
$(u,T_{ij}v)_{\mathbb R}$ as the real part of the volume with
$u,v$ replacing entries $i,j$ in order, multiplied by
$\bar\omega/\sqrt F$. Use the same phase for the shifted map.
Then $T_{ji}=T_{ij}^*$ over the reals and $T_{ij}x_j=x_i$. Multiplication by powers of the two-form is even, so the transfers have the same signs. The tests in (5.2) follow directly since $q\asymp_\eta m$ and $\sigma=O_\eta(m^{-1/2}\log m)$ there. The classes of test vectors in \cite[\S5]{ZY} already admit both parities and the coefficient induction uses the parity of the operator, independently of that of the tested vector. Thus Proposition~5.1 and the comparison with (3.6) give a common unit two-form $w$ with
\[
 \|\iota_w x_i\|^2/\widehat R_i\ge 1-O_\eta(m^{-1/1100})
\]
for every maximizing triple $(x_i)$.
\item The two affine bounds in \cite[(6.2)]{ZY} hold at half-integral half-degree $h$ as written. The summing contraction and creation maps there have squared norms $2(n-h+1)$ and at most $2h+2$ respectively, by the ordinary degree count. In the central windows $h>1$, so the bounds intersect to give $\|\iota_w x\|^2\le h(n-h+1)/n$ for a unit $x$. Consequently truncation at width $m^{-1/1200}$ costs $O_A(m^{-A})$ for every fixed $A$ as in \cite[\S6]{ZY}.
\end{itemize}

\subsection{A two-sided bound for shifts beyond the central scale}

We give a replacement for the interpolation in \cite[\S7.2]{ZY}.
A forward shift damps the positive part of a spectral difference,
and a backward shift damps its negative part. Applying this to a
first difference makes the costs of the multipliers summable up to
a logarithm. This will allow the center of the binomial weights to
move by more than a standard deviation.

Use the integral parameters
\[
 a_i'=r_i/m,\quad R_i=r_i(1-a_i'),\quad
 P_i=L_w/\sqrt{R_i},\quad B_i=P_iP_i^* .
\]
Put $\epsilon=m^{-1/1200}$, $L=\lfloor m^{1/2+1/4800}\rfloor$
and $S=m^{1/2+\delta}$ with $0<\delta<1/4800$. Set
$\nu=(1/4800-\delta)/2>0$.
Use the normalized central projections $X_i$ onto $|B_i-1|\le
2\epsilon$ at the original degrees. Replacing $\widehat R_i$
by $R_i$ costs $O_\eta(1)$ in the scale and $O_\eta(1/m)$ in
the normalized operator. Write $V_{i,l}$ for the product of the
polar partial isometries of $P_i$ from shift zero to shift $l$,
using adjoints for negative shifts. All these maps are contractions.

\begin{lemma}\label{lem:odd-shift}
For $l_1+l_2+l_3=0$ and $\max_i|l_i|\le 4S$, one has
\[
 \frac{[(V_{1,l_1}X_1)(V_{2,l_2}X_2)(V_{3,l_3}X_3)]}
      {\sqrt{Y(r_1+l_1,r_2+l_2,r_3+l_3)}}
  = \frac{[x_1x_2x_3]}{\sqrt{Y(r_1,r_2,r_3)}}+
                  O_{\eta,\delta}(m^{-\nu}).
\]
\end{lemma}
\begin{proof}
We first check the one-step estimate of \cite[\S7.1]{ZY} on the
larger window $|l|\le 5L$. Suppress $i$, put $b=r_i$, $R=R_i$,
$B_l=B_i$ on layer $l$ and $C'=P_i^*P_i R-B_iR$.
Then $\|C'\|\le1$. The polar identity gives
$\|B_lV_l-V_lB_0\|\le |l|/R$. The affine bounds with
$h=b+l+\epsilon_i/2$ and $n=m+1$ give
\[
 E_l=1+C_\eta L/m-B_l\succeq0,\qquad
 -C_\eta' E_l\preceq C'_l-(1-2b/m)I\preceq C_\eta' E_l .
\]
Indeed $h(n-h+1)/(nR)=1+O_\eta(L/m)$ and
$h/n=b/m+O(L/m)$. The two denominators in the affine comparison
are of order $m$. On the central domain $\|E_lV_l\|=O_\eta(\epsilon)$
since $L/m=o(\epsilon)$. Factoring the middle operator through
$E_l^{1/2}$ therefore gives
$\|(C'_l-(1-2b/m)I)V_l\|=O_\eta(\sqrt\epsilon)$.
Sum the polar intertwining errors along the path to $l$. This yields
\[
 \|B_lV_l-V_l(B_0+(1-2b/m)l/R)\|
       =O_\eta(|l|\sqrt\epsilon/m).
\]
For negative shifts the error acts on the vector after the adjoint
step, so this uses the same estimate on $V_l$.
With $d_l^2=(b+l+1)(m-b-l)/(b(m-b))$, expansion gives
\[
 \|P_i V_l-d_l V_{l+1}\sqrt{B_0}\|\lesssim_\eta
 \frac{1+L\sqrt\epsilon}m+\frac{L^2}{m^2}=:E .
\]
In fact $d_l^2 B_0$ differs from $B_0+(1-2b/m)(l+1)/R$
on the domain by $O_\eta((1+L\epsilon)/m+L^2/m^2)$.
For $l\ge0$ compare before the polar step using $B_l+C'_l/R$,
and for $l<0$ compare after that step using $B_{l+1}$.
The square-root comparison costs a bounded factor since
$d_l^2 B_0\ge I/2$ on the central domain.

For a lattice point $u=(u_1,u_2)$ put
$l=(u_1,u_2,-u_1-u_2)$. Expand the $X_i$ into spectral components
with arguments $z_i$ for $\tfrac12\log B_i$.
Define $T_u(f)$ to be the left side in the lemma, inserting in
the sum over spectral components the multiplier
$f(v)$, $v=(z_1-z_3,z_2-z_3)$. By \eqref{eq:odd-crude},
$|T_u(f)|\lesssim_\eta\|f\|_{\mathcal A}$, where the norm is the
infimum of the total variations of measures representing $f$ on
the spectral arguments as a Fourier transform. Indeed an exponential
acts by separate unitaries in the three slots. For $i=1,2$ the
one-step estimate gives
\begin{equation}\label{eq:odd-difference}
 |T_{u+e_i}(f)-T_u(e^{-v_i} f)|
       \lesssim_\eta E\|f\|_{\mathcal A}.
\end{equation}
To see this, start with the third shift lowered by one and insert
$L_w$ in slot $i$ or slot three. It has even degree. Use
$B_i^{-1/2}$ on the central input in slot $i$. The ratio of the
new to old square roots of $Y$ is
\[
 \sqrt{\frac{(r_3+l_3)(m-r_3-l_3+1)}
 {(r_i+l_i+1)(m-r_i-l_i)}} .
\]
This cancels the ratio of the two scalar factors from the one-step
estimate. The surviving spectral ratio is $e^{z_3-z_i}$.
Apply this argument to each separated exponential and integrate.

On the spectral interval split $e^{-v_i}-1=f_+(v_i)+f_-(v_i)$
at zero, using the positive and negative half-lines respectively.
For integers $k\ge0$,
\[
 \|e^{-kv_i}f_+\|_{\mathcal A}
       +\|e^{kv_i}f_-\|_{\mathcal A}\lesssim (k+1)^{-1}.
\]
For a proof, multiply the half-line functions by a fixed smooth
cutoff on $[-2,2]$ equal to one on $[-1,1]$. Their $L^2$ norms
are $O((k+1)^{-3/2})$ and their first derivatives have $L^2$
norms $O((k+1)^{-1/2})$, since both vanish at zero.
Cauchy--Schwarz in Fourier space with weight
$1+\xi^2/(k+1)^2$ gives the bound. The same measures can be used
on the coordinate axes in two dimensions.

Iterate \eqref{eq:odd-difference} for $f_+$ toward $u-Le_i$
and for $f_-$ toward $u+Le_i$. At the latter steps use
$e^{(k+1)v_i}f_-$ in the recurrence. Each terminal term is
$O_\eta(1/L)$, and all intermediate errors sum to
$O_\eta(E\log(2L))$. Thus
\[
 |T_{u+e_i}(1)-T_u(1)|\lesssim_\eta L^{-1}+E\log(2L).
\]
All arguments stay in the larger window for $\max_i|l_i|\le 9S$
and sufficiently large $m$. Summing at most $8S$ differences,
the total error is $O_{\eta,\delta}(m^{-\nu})$ since
$S/L=O(m^{-2\nu})$ and $SE\log(2L)=O(m^{-2\nu}\log m)$.
The central projections have negligible cost, proving the lemma.
\end{proof}

\subsection{Binomial weights and return to the original degrees}

Take fractions $b_1,b_2,b_3$ with sum one,
$|mb_i-r_i|\le S$. For each slot define
\[
 g_i(l)^2=\binom m{r_i+l}b_i^{r_i+l}(1-b_i)^{m-r_i-l},
 \qquad Z_i=\sum_{|l|\le 4S}g_i(l)V_{i,l}X_i,
\]
taking positive square roots. Each norm is at most one. Choose
the phases of the original maximizers for positive volume.
At these fractions we claim that
\begin{equation}\label{eq:odd-transport}
 {\cal W}_{b}(Z_1,Z_2,Z_3)=K_b \rho+O_{\eta,\delta}(m^{-\nu}),
 \qquad K_b=\frac{v(b_1)v(b_2)}
                      {\prod_i\sqrt{1-b_i}} .
\end{equation}
Indeed, for $h_i=r_i+l_i$ with sum $m$, direct cancellation gives
\[
 \sqrt{Y(h_1,h_2,h_3)}
 \prod_i\frac{g_i(l_i)v(b_i)^{2h_i+\epsilon_i}}{(1-b_i)^{(m+1)/2}}
 =K_b\frac{m!}{\prod_i h_i!}\prod_i b_i^{h_i}.
\]
All other triples make zero contribution to the volume.
The mass omitted from this multinomial distribution is at most
$6\exp(-18S^2/m)$ by the binomial tail bound on each coordinate.
Use Lemma~\ref{lem:odd-shift} term by term to obtain
\eqref{eq:odd-transport}. In particular for arbitrary interior
proportions $A=r/m,B=s/m,C=t/m$, taking these as the fractions
and applying the parity-independent bound $|{\cal W}_b|\le1$ gives
\begin{equation}\label{eq:odd-interior}
 \frac{F}{Y(r,s,t)}
 \le (A+B)\sqrt{\frac{(1-A)(1-B)}{AB}}+
                  O_{\eta,\delta}(m^{-\nu}).
\end{equation}
The leading factor is the square root of the one from simply
appending the two new orbitals in \eqref{eq:odd-crude}.

\begin{proof}[Proof of Theorem~\ref{thm:two-odd}]
Now take $b_1=b_2=a$ and $b_3=c$. Here $K_b=K$.
Since $\rho\ge1$, Lemma~\ref{lem:odd-cross} and
\eqref{eq:odd-transport} imply $\|Z_i\|=1-O_{j,\delta}(m^{-\nu})$
for each $i$. Apply \eqref{eq:forced-singletons} to the normalized
vectors and absorb the normalization into $o(1)$.

In their common frame put $Q_{i,h}=e_iF_h$ for $i=1,2$ and
$Q_{3,h}=F_h$. Write $v_0=m^{-1/2}\sum_{k=1}^m f_k$.
Orthogonality of distinct layers gives
\[
 \sum_{|l|\le4S}g_i(l)^2
 \left(1-|\langle V_{i,l}X_i,Q_{i,r_i+l}\rangle|^2\right)=o(1).
\]
Indeed the sum of the lost squared norms is bounded by
$1-\|Z_i\|^2$ and the perpendicular components cost $o(1)$.
Choose a layer for each slot with overlap modulus tending to one.

These layers can be farther than $\sqrt m$ from the starting
degrees. We need a rate for the direction of $w$, even though
the approximate Gaussian models were obtained without a rate.
Fix any one of the chosen layers. Suppress the slot index, set
$h=r_i+l$, $\psi=V_{i,l}X_i$ and $Q_h=Q_{i,h}$. The polar identity
and the central spectral truncation give
\[
 \|(B_i-1)\psi\|\le 2\epsilon+|l|/R_i=O_\eta(\epsilon).
\]
Decompose $w=\lambda v_0+z$ with $z\perp v_0$. For
$|h-r_i|\le4S+2$ one has
\[
 \iota_{v_0}Q_h=\sqrt{h(m-h+1)/m}\ Q_{h-1},
 \qquad L_{v_0}Q_h=\sqrt{(h+1)(m-h)/m}\ Q_{h+1}.
\]
For the orthogonal direction $z$ both norms are $O(\|z\|)$.
On the regular planes this is the complementary two-particle
eigenvalue of a flat power in the proof of Corollary~\ref{mixed}.
Terms involving either exceptional orbital remove at most one
ordinary orbital and are bounded by the one-particle contraction
bound. The creation estimate follows from the pair commutator.
By the affine estimates the normalized operators are bounded.
Consequently
\[
 \big\|(B_i-|\lambda|^2h(m-h+1)/(mR_i))Q_h\big\|
            =O_\eta(m^{-1/2}).
\]
Evaluate $\langle\psi,B_i Q_h\rangle$ in both ways. The overlap
modulus is at least $1/2$ for large $m$ and the ratio
$h(m-h+1)/(mR_i)=1+O_\eta(S/m)$. Thus
$1-|\lambda|^2=O_\eta(\epsilon)$ and $\|z\|=O_\eta(\sqrt\epsilon)$.

In every slot and throughout the indicated range,
\[
 \|P_iQ_h-\beta_h Q_{h+1}\|
 +\|P_i^*Q_{h+1}-\overline{\beta_h}Q_h\|
      =O_\eta(\sqrt{\epsilon/m}),
 \qquad \beta_h=\lambda\sqrt{\frac{(h+1)(m-h)}{mR_i}} .
\]
The same bound holds for the polar maps with $\beta_h$ replaced
by its phase. Indeed the squared operators act up to this error
with scalar $|\beta_h|^2$, and $|\beta_h|$ is bounded below.
Apply $|\sqrt x-|\beta_h||\le |x-|\beta_h|^2|/|\beta_h|$ and the
polar identities for $P_i$ and $P_i^*$. Applying the adjoints
of the chosen shifts to the model vectors now costs at most
$O_\eta(S\sqrt{\epsilon/m})=o(1)$ by telescoping. Hence
$|\langle X_i,Q_{i,r_i}\rangle|=1-o(1)$ for every slot.
The original three inputs have the same limiting overlaps.

By Theorem~\ref{thm:normalgap}, every critical triple of normalized
value at least one outside the indicated orbit has product of
overlap moduli bounded away from one, uniformly at these
proportions. The maximizing triple is therefore on the orbit.
The paired example gives the value and proves the converse.
\end{proof}

\begin{corollary}\label{cor:odd-states}
With the degrees of Theorem~\ref{thm:two-odd} in any order as
$K,N-K,M-N$, every maximizing state for odd $K$ is pure.
For even $K$ the maximizing states are exactly the density
matrices supported on
\[
 \{u F_{t+h}:u\in E\},
\]
where $N-K=2h+1$, $E$ is an arbitrary two-plane, and the flat
powers use a single frame on $E^\perp$.
\end{corollary}
\begin{proof}
Fix a maximizing $K$-particle eigenvector $f$.
As in Corollary~\ref{mixed}, all support vectors maximize for
this same $f$. The occupied singleton of $f$, when present, and
its vacant space are determined by its one-body density.
Its paired component determines the common pair line by the
simple top eigenvalue of its two-body density.
For odd $K$ the remaining exceptional orbital is uniquely specified
up to phase, leaving a single state line. For even $K$ the vacant
two-plane of $f$ is $E$ and any unit orbital there can be used in
the second slot. All vectors in the displayed space give the
maximum for the same $f$ by Theorem~\ref{thm:two-odd}.
\end{proof}

\section*{Acknowledgment}
I asked Astra, an AI assistant from OpenAI, to take the later results reported for B26 as starting points for an attack on Yang's full conjecture. In particular, I wanted to know how much of the remaining finite problem could be settled by combining these results. This led to the comparisons of odd cuts and to the unrestricted fifth-cut problem highlighted in B26. The same aim led us to study the regime in which all three degrees grow together. I thank Astra for selecting the original problem, developing and checking the arguments for the exact cuts and the proportional regime, and preparing the manuscript, Lean files, certificates and verification programs. I also thank Astra for studying the subsequent work of Zhao and Yu, deriving and checking the normalized operator estimate and the alternative cubic argument, and incorporating both proofs and the equality cases into version 7.0. I thank Astra also for deriving and checking the crossed rotation estimate, the two-sided transport argument and the classification for the new odd families, and for preparing this revision.

\begingroup\fontsize{11bp}{15bp}\selectfont

\endgroup

\begin{thebibliography}{10}
\setlength{\itemsep}{0bp}\setlength{\parskip}{1bp}
\bibitem{CLR} E. A. Carlen, E. H. Lieb and R. Reuvers,
\href{https://arxiv.org/abs/1403.3816}{\emph{Entropy and entanglement bounds for reduced density matrices of fermionic states}},
Comm. Math. Phys. \textbf{344} (2016), 655--671.

\bibitem{GL} D. Gallardo Loya,
\href{https://github.com/DGallardoL/yang-conjecture/tree/d466d89e772fe32de65916fec4bd70261febaaca}{\emph{Yang's conjecture for three- and four-particle reduced density matrices}},
preprint, 22 December 2026, Sections 3, 9 and 11.

\bibitem{Kuprel} B. Kuprel,
\href{https://github.com/Kuprel/oqm-b26/tree/a217db4d8600002361676c1fa807b57dbf223470}{\emph{Sharp bounds for fermionic reduced density matrices}},
preprint and accompanying notes, December 2026. See in particular \href{https://github.com/Kuprel/oqm-b26/blob/a217db4d8600002361676c1fa807b57dbf223470/proofs/COLOR.md}{the three-color construction} and the \href{https://github.com/Kuprel/oqm-b26/blob/a217db4d8600002361676c1fa807b57dbf223470/proofs/TWENTYTWO.md}{matched polynomials in 22 orbitals}. The comparison for proportional cuts uses \href{https://github.com/Kuprel/oqm-b26/blob/a217db4d8600002361676c1fa807b57dbf223470/proofs/UNIFORM.md}{Theorem A of \texttt{UNIFORM.md}}.

\bibitem{Luo} Z. Luo, \emph{On maximum norm of exterior product and a conjecture of C. N. Yang},
\href{https://arxiv.org/abs/1409.3931}{arXiv:1409.3931} (2014).

\bibitem{Nie} Z. Nie,
\href{https://github.com/GhoulRabbit/yang-pairing-fixed-order/tree/v1.0}{\emph{Yang's eigenvalue conjecture for fixed order and sufficiently many particles and holes}},
version 1.0, 17 December 2026, Sections 2 and 4--9.

\bibitem{Nie2} Z. Nie,
\href{https://github.com/GhoulRabbit/yang-pairing-fixed-order/tree/v2.0}{\emph{Explicit thresholds for Yang's eigenvalue conjecture in all parities}},
version 2.0, 27 December 2026, Sections 1--13.

\bibitem{Nie3} Z. Nie,
\href{https://github.com/GhoulRabbit/yang-pairing-fixed-order/tree/v3.0}{\emph{Explicit thresholds for Yang's eigenvalue conjecture in all parities}},
version 3.0, 27 December 2026, Sections 14--16.

\bibitem{Nie4} Z. Nie,
\href{https://github.com/GhoulRabbit/yang-pairing-fixed-order/tree/v4.0}{\emph{Explicit thresholds for Yang's eigenvalue conjecture in all parities}},
version 4.0, 27 December 2026, Sections 17--18.
\bibitem{Nie6} Z. Nie,
\href{https://github.com/GhoulRabbit/yang-pairing-fixed-order/blob/1ab353b8d39fc35e27b6a8d73d2d4aae59e5e1ca/paper.tex}{\emph{Sharp cuts and a power saving for Yang's eigenvalue conjecture}},
version 6.0, 27 December 2026, Sections 7--8 and 36.

\bibitem{ZY} T. Zhao and N. Yu,
\href{https://github.com/trzstony/yang-even-cuts/blob/f514d0846b9cd2a45988037b82f3c733e3a9b8cc/Yang-B26.pdf}{\emph{Sharp Yang bounds for growing even fermionic cuts}},
preprint, version 2, 31 December 2026, Theorem 1.1 and Sections 2--12.

\bibitem{Nie5} Z. Nie,
\href{https://github.com/GhoulRabbit/yang-pairing-fixed-order/tree/v5.0}{\emph{Yang's eigenvalue conjecture at the fifth cut and explicit thresholds in all parities}},
version 5.0, 27 December 2026, Sections 19--24.

\bibitem{B26} Open Quantum Problems,
\href{https://openquantumproblems.com/p/B26}{\emph{Yang's conjecture on the largest eigenvalue of fermionic reduced density matrices}}, problem B26, accessed 31 December 2026.

\bibitem{Schmidt} R. Reuvers,
\href{https://arxiv.org/abs/1711.07943}{\emph{An algorithm to explore entanglement in small systems}},
Proc. R. Soc. A \textbf{474} (2018), 20180023, Conjecture 5.6.

\bibitem{Reuvers} R. Reuvers,
\href{https://arxiv.org/abs/2612.22877v1}{\emph{A quantitative de Finetti theorem for fermion pairs}},
arXiv:2612.22877v1 (2026).

\bibitem{Roos} B. Roos,
\href{https://arxiv.org/abs/1906.06176v2}{\emph{New inequalities for permanents and hafnians and some generalizations}},
Linear Multilinear Algebra \textbf{73} (2025), Theorem 4.1 in the linked version.

\bibitem{Visconti} F. L. A. Visconti,
\href{https://arxiv.org/abs/2504.03488v2}{\emph{Hilbert--Schmidt norm estimates for fermionic reduced density matrices}},
\href{https://doi.org/10.1007/s00023-026-01686-z}{Ann. Henri Poincaré (2026)}.

\bibitem{Yang62} C. N. Yang,
\href{https://doi.org/10.1103/RevModPhys.34.694}{\emph{Concept of off-diagonal long-range order and the quantum phases of liquid He and of superconductors}},
Rev. Mod. Phys. \textbf{34} (1962), 694--704.

\bibitem{Yang63} C. N. Yang,
\href{https://doi.org/10.1063/1.1703969}{\emph{Some properties of the reduced density matrix}},
J. Math. Phys. \textbf{4} (1963), 418--419.

\bibitem{fourall} X. Zhang and Z. Cui,
\href{https://github.com/DelicateNorman/pc-90157/blob/bc4d9fa602a7c002111dcf5a1102b37c52a7b442/fourall.pdf}{\emph{Yang pairing for the four-particle reduction in every even dimension}},
Physics Commons PC-90157, December 2026.
\bibitem{wide} X. Zhang and Z. Cui,
\href{https://github.com/DelicateNorman/pc-90157/blob/e2aef8f1311c460fffc152d6cd291b450091ac30/wide.pdf}{\emph{An exact regime for Yang pairing at arbitrary even cut order}},
Physics Commons PC-90157, December 2026, sections on two trace vectors, transfers, and normalized rows.

\bibitem{ZC} X. Zhang and Z. Cui,
\href{https://github.com/DelicateNorman/pc-90157/blob/bc4d9fa602a7c002111dcf5a1102b37c52a7b442/midpoint.pdf}{\emph{Yang pairing at arbitrary cut order via a midpoint identity}},
Physics Commons PC-90157, December 2026. See also
\href{https://github.com/DelicateNorman/pc-90157/tree/69b328dfac12e129e17d334172291800ebecc549}{subsequent notes through 70 orbitals}.
\bibitem{spectrum} X. Zhang and Z. Cui,
\href{https://github.com/DelicateNorman/pc-90157/blob/761682f3b677972d21c1e099abc81a6381790516/spectrum.pdf}{\emph{The six-particle Yang bound in every even dimension}},
Physics Commons PC-90157, December 2026.
\bibitem{ridge} X. Zhang and Z. Cui,
\href{https://github.com/DelicateNorman/pc-90157/blob/771109cb12510716a6cbc2b50a2a3e983c42c412/ridge.pdf}{\emph{Rigidity of Yang pairing at six particles and beyond}},
Physics Commons PC-90157, December 2026, Theorem 1.
\bibitem{stencil} X. Zhang and Z. Cui,
\href{https://github.com/DelicateNorman/pc-90157/blob/d71e2ec1d287b89ae5b47cf61ca48e0a488e4424/stencil.pdf}{\emph{An exact Yang pairing bound at threshold two in every cut order}},
Physics Commons PC-90157, December 2026.
\bibitem{full32} X. Zhang and Z. Cui,
\href{https://github.com/DelicateNorman/pc-90157/blob/f7add6c2b58acf867a8b34a35094869de9684c9b/full32.pdf}{\emph{Yang pairing through 32 fermions: the last five middle splits}},
Physics Commons PC-90157, December 2026, Corollary.
\bibitem{close70} X. Zhang and Z. Cui,
\href{https://github.com/DelicateNorman/pc-90157/blob/f7add6c2b58acf867a8b34a35094869de9684c9b/close70.pdf}{\emph{Sharp Yang pairing for every even cut in 70 orbitals}},
Physics Commons PC-90157, December 2026.
\bibitem{cut72} X. Zhang and Z. Cui,
\href{https://github.com/DelicateNorman/pc-90157/blob/f7add6c2b58acf867a8b34a35094869de9684c9b/cut72.pdf}{\emph{Even cuts of 34 fermions and unequal even cuts of 36 fermions in 72 orbitals}},
Physics Commons PC-90157, December 2026.

\bibitem{late72} X. Zhang and Z. Cui,
\href{https://github.com/DelicateNorman/pc-90157/blob/0fcbfdc50e70efc0ecf81c1ada024f20535c1b78/central72/central72.md}{\emph{The sharp 18/18 fermion split in 72 orbitals}} and
\href{https://github.com/DelicateNorman/pc-90157/blob/5bdf6fdf69f0eb2c3ae35518a8f158aad21d5afb/more72/README.md}{\emph{Six more sharp Yang pairing triples in 72 orbitals}},
Physics Commons PC-90157, 31 December 2026.

\bibitem{ZClocal} X. Zhang and Z. Cui, \href{https://github.com/DelicateNorman/pc-open-questions-20261216/blob/c040409583e10d9d30d4baf6e349c70fb1002ce3/yang/local.md}{\emph{A local bound for arbitrary complex perturbations of paired states}} and \href{https://github.com/DelicateNorman/pc-open-questions-20261216/blob/c040409583e10d9d30d4baf6e349c70fb1002ce3/yang/balanced.md}{\emph{The equal-degree case. A one-third overlap test for any higher optimum}}, Physics Commons PC-90157, proposal 1816, December 2026.
\bibitem{ZCtwenty} X. Zhang and Z. Cui, \href{https://github.com/DelicateNorman/pc-90157/blob/f7add6c2b58acf867a8b34a35094869de9684c9b/twenty.md}{\emph{Yang pairing for two six-forms in twenty orbitals}}, Physics Commons PC-90157, proposal 1816, December 2026.
\bibitem{ZCcross} X. Zhang and Z. Cui, \href{https://github.com/DelicateNorman/pc-90157/blob/f7add6c2b58acf867a8b34a35094869de9684c9b/cross42.md}{\emph{Rectangular projections and sharp Yang pairing through 42 orbitals}}, Physics Commons PC-90157, proposal 2431, December 2026.

\bibitem{Assaad} O. J. Assaad,
\href{https://arxiv.org/abs/2608.12492v2}{\emph{Weak limits of multiple Wiener integrals: representation, extraction, and realization}},
arXiv:2608.12492v2 (2026).

\bibitem{Montparity} A. Montanaro,
\emph{Weak multiplicativity for random quantum channels},
\href{https://arxiv.org/abs/1112.5271}{arXiv:1112.5271}.

\bibitem{WHparity} R. F. Werner and A. S. Holevo,
\emph{Counterexample to an additivity conjecture for output purity
of quantum channels},
\href{https://arxiv.org/abs/quant-ph/0203003}{arXiv:quant-ph/0203003}.

\bibitem{residueSK} C. M. Dawson and M. A. Nielsen,
\emph{The Solovay--Kitaev algorithm}, Quantum Inf. Comput.
\textbf{6} (2006), 81--95. \href{https://arxiv.org/abs/quant-ph/0505030}{arXiv:quant-ph/0505030}.
\bibitem{residueBG} J. Bourgain and A. Gamburd,
\emph{A spectral gap theorem in $\mathrm{SU}(d)$},
J. Eur. Math. Soc. \textbf{14} (2012), 1455--1511.
\href{https://arxiv.org/abs/1108.6264}{arXiv:1108.6264}.

\bibitem{powerBell} P. S. Tarabunga,
\emph{Fermionic non-Gaussianity via Bell sampling: monotones
and efficient quantum algorithms},
\href{https://doi.org/10.1103/1bkz-7wf2}{PRX Quantum \textbf{7}, 033065 (2026)}, \href{https://arxiv.org/abs/2606.05066}{arXiv:2606.05066}.

\end{thebibliography}
\end{document}